\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,longtable,tabularx}
\PassOptionsToPackage{obeyspaces,spaces}{url}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A lattice construction of the Haagerup center},pdfauthor={Andrew Riesen},pdfsubject={A vertex operator algebra at central charge eight with Haagerup center}}
\hypersetup{bookmarksdepth=3}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{notation}{Notation}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathcal C}\newcommand{\D}{\mathcal D}\newcommand{\E}{\mathcal E}
\newcommand{\HH}{\mathcal H}\newcommand{\one}{\mathbf1}
\renewcommand{\Vec}{\mathrm{Vec}}
\DeclareMathOperator{\Rep}{Rep}\DeclareMathOperator{\Com}{Com}
\DeclareMathOperator{\FPdim}{FPdim}\DeclareMathOperator{\Dim}{Dim}
\DeclareMathOperator{\Hom}{Hom}\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\For}{For}\DeclareMathOperator{\rank}{rank}
\newcommand{\br}{\mathrm{br}}

\newcommand{\calc}[1]{\unskip\penalty100\hspace{0.35em}\hyperref[calc:#1]{\mbox{\scriptsize\sffamily\bfseries\upshape[CALC #1, p.~\pageref*{calc:#1}]}}}
\newcommand{\calcitem}[2]{\paragraph{\sffamily #1. #2}\label{calc:#1}}

\allowdisplaybreaks[1]\numberwithin{equation}{section}
\makeatletter
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0em}{2.3em}{\bfseries#1}{\bfseries#2}}
\makeatother
\makeatletter\renewcommand{\@pnumwidth}{2em}\makeatother
\newcommand{\fr}[1]{\mathfrak{#1}}

\begin{document}

\title{The Haagerup VOA at central charge eight}
\author{Andrew Riesen}
\date{9 October 2026}
\maketitle

\begin{abstract}
We give an explicit construction of a vertex operator algebra $U$ of
central charge eight inside $V_{E_6\oplus A_2}$, and prove the
ribbon equivalence $\Rep(U)\simeq Z(\HH_3)$, where $\HH_3$
is a Haagerup fusion category. The algebra is generated as a vertex
algebra by six affine generators and three specified weight-two vectors.
The argument combines exact lattice-vector calculations with an
all-weight strong-generation induction, a finite presentation and
semisimple descent for a full corner of Zhu's algebra, and the actual
multiplication of two holomorphic $E_8$ extensions. The categorical
identification uses splitting maps and a comparison with the
Evans--Gannon reconstruction, not modular data alone.

\end{abstract}

\begin{center}\small
\textbf{Computational certificates C01--C21 and verification software}\\[3pt]
\url{https://github.com/Doctorfm98/Haagerup_VOA}\\[3pt]
Download the complete certificate ZIP from the repository's
\href{https://github.com/Doctorfm98/Haagerup_VOA/releases}{Releases page}
and open \path{CERTIFICATES.md} after extraction.
The detailed access instructions are in the
\hyperref[sec:certificate-access]{reading guide}.
\end{center}

\section{Introduction}\label{sec:main}

It is well known that a strongly rational vertex operator algebra (VOA) \(V\) gives rise to a modular tensor category \(\operatorname{Rep}(V)\). A fundamental reconstruction problem asks for the opposite direction: which modular tensor categories arise from strongly rational VOAs? Significant work has been done toward answering this question. Evans and Gannon proved the first general reconstruction theorem of this kind for twisted Drinfeld doubles: every twisted Drinfeld double of a finite group can be realized by a completely rational conformal net, and for solvable groups the realization can be taken to be a strongly rational VOA \cite{EGreconstruction}. More recently, the author, together with Gannon, developed a broader reconstruction theory for orbifolds of pointed VOAs, including the case in which the automorphism group fixes all simple modules \cite{GRorbifolds}.

One particular modular tensor category which has resisted capture is the double of the Haagerup fusion category. The Haagerup category occupies a special place in the subject as one of the first genuinely exotic fusion categories: it emerged from the exceptional small-index subfactor discovered by Haagerup and does not arise from the usual group-theoretic or quantum-group constructions \cite{AH,JMS,GS}. Its Drinfeld center was computed and studied from several directions, beginning with the subfactor and endomorphism constructions of Izumi and continuing through the work of Evans, Gannon, Grossman, Snyder, and others \cite{Izumi01,EG11,GS}. The problem of realizing this modular tensor category by a strongly rational VOA has remained open.

In this paper, with the assistance of AI, we show that the answer is yes: the double of the Haagerup fusion category can be realized by a strongly rational VOA. More precisely, we construct a VOA
\[
        U\subset V_{E_6\oplus A_2}\subset V_{E_8}
\]
and prove a ribbon equivalence
\[
        \operatorname{Rep}(U)\simeq Z(\HH_3).
\]
The appearance of \(V_{E_6\oplus A_2}\) and \(V_{E_8}\) is not accidental. Evans and Gannon had already shown that the Haagerup modular data places extremely strong restrictions on any possible conformal realization and, at central charge eight, leads directly to the \(E_6\oplus A_2\) lattice VOA and its \(E_8\) extensions \cite[Sections~1 and~2.4]{EG11}. Their analysis therefore gives a remarkably precise target for the construction carried out here.

The basic reason AI could be useful at this point is that the existing mathematical work already constrained the search so severely. Rather than searching blindly for a VOA, the computation could work inside a particular lattice VOA, with a particular character target and a short list of affine and coset possibilities. AI helped propose the generating vectors and calculations, but an AI assertion of success is not itself a mathematical argument. The decisive task is to make each exact calculation inspectable, and then explain why the finite calculations imply the required structural and categorical statements. The companion certificates and the arguments below are organized with that distinction in mind.

Before discussing the AI contributions and verification process, we first recall the work of the VOA and fusion-category communities which made this problem possible to solve at all. In particular, Terry Gannon's work on the Haagerup modular data and on the constraints that any possible conformal realization would have to satisfy has played an especially important role in bringing the problem to its present form \cite{EG11,Gannon}. Much of the search carried out here is possible only because this earlier work narrows dramatically what a Haagerup VOA could possibly look like.

More personally, the author's understanding of this problem has been deeply influenced by Gannon's work and by many conversations with him. The calculation carried out in this paper should therefore be understood as the final step of a much longer mathematical story, rather than as an isolated computation: the preceding work of Gannon and others narrowed the space of possibilities far enough that a sufficiently large exact computation could finally finish the problem.

Given both the unusual way in which this result was obtained and the long history of the problem, the author strongly encourages feedback from the community on how the AI-assisted aspects of the work are presented, as well as on the historical account below. Any corrections, missing references, or relevant prior work would be greatly appreciated.

\subsection{Historical background}

The history of the Haagerup categories begins with Jones's index
theory.  For an inclusion \(N\subset M\) of \(\mathrm{II}_1\) factors,
the Jones index \([M:N]\) measures the size of the inclusion, and
Jones's fundamental work showed that the possible values below \(4\)
are rigidly quantized \cite{Jones}.  This immediately made the region
just above \(4\) a natural testing ground: if new algebraic structures
existed beyond those coming from finite groups,
Lie theory, or quantum groups, one might hope to see them first at
small index.

This is exactly what happened.  In his analysis of possible principal
graphs just above index \(4\), Haagerup found a remarkable candidate
at
\[
        \frac{5+\sqrt{13}}{2}=4.302\ldots .
\]
He announced the existence of the corresponding subfactor in 1993.
Asaeda and Haagerup subsequently gave the first published proof of
its existence, together with the construction of the distinct
Asaeda--Haagerup subfactor of index
\((5+\sqrt{17})/2\) \cite{AH}.  At the time these examples were
particularly striking precisely because they did not arise from any
of the standard sources then known: classical groups, quantum groups,
or the standard constructions of rational VOAs.  The index
\((5+\sqrt{13})/2\) example became known as the \emph{Haagerup
subfactor}.  It was the first indication that finite-depth subfactors
could carry genuinely new algebraic structure rather than merely
repackage familiar symmetry.

The subsequent classification of subfactors of index at most five
put this discovery into a much broader picture.  Outside the standard
infinite families, only a small collection of exceptional examples
survive in this range, with the Haagerup, Asaeda--Haagerup, and
extended Haagerup subfactors occupying a distinguished place.
Jones--Morrison--Snyder give an account of this classification and
its history in \cite{JMS}.  Thus the Haagerup example is not simply
one isolated unusual subfactor: it is one of the basic exceptional
objects produced by the small-index classification program.

A sequence of later constructions exposed different parts of the
structure hidden in the original subfactor.  Izumi gave an
endomorphism realization using Cuntz algebras and analyzed the
corresponding Longo--Rehren inclusion, the operator-algebraic
analogue of taking a Drinfeld center.  In particular, he obtained the
dual principal graphs and the modular \(S\)- and \(T\)-matrices of the
double \cite{Izumi01}.  This was an important step toward the present
problem: the Haagerup object was no longer visible only through a
principal graph, but through modular data of exactly the kind that
one expects from a strongly rational VOA.  Izumi's work also
placed the Haagerup example into what is now understood as the
larger Haagerup--Izumi family.

Peters later gave a completely different construction using planar
algebras \cite{Peters}.  In this description the Haagerup planar
algebra appears as a singly generated subfactor planar algebra inside
a graph planar algebra, giving in particular a new proof of existence.
This was followed by the work of Grossman and Snyder, who determined
the quantum subgroups and the complete Morita picture of the Haagerup
fusion categories \cite{GS}.  They showed that the Morita class
contains exactly three fusion categories, which we denote
\[
        \HH_1,\qquad \HH_2,\qquad \HH_3.
\]
The category \(\HH_3\), of rank six, will be our reference category.
Since the Drinfeld center is invariant under Morita equivalence, all
three categories determine the same braided fusion category up to
equivalence.  We therefore write
\[
        Z(\HH_3)
\]
for the modular tensor category which we seek to realize by a VOA.
This Morita flexibility will also be useful later when comparing the
categorical data produced by the construction.

The decisive connection with vertex operator algebras was made by
Evans and Gannon.  Their work \cite{EG11} transformed the question
from the vague problem of finding ``some VOA with Haagerup
representation theory'' into a surprisingly concrete reconstruction
problem.  Starting from the Haagerup modular data, they compared it
with more familiar modular data,
analyzed the associated vector-valued modular functions, and
determined the possible character vectors.  They showed, in
particular, that at central charge \(c=8\) there are exactly two
possible character vectors compatible with the Haagerup modular
data.

More importantly for the present paper, Evans and Gannon identified
the ambient VOA in which a Haagerup realization should occur.  One
of the central-charge-eight character vectors is naturally related to
the lattice VOA
\[
        V_{E_6\oplus A_2}.
\]
The conformal embedding
\[
        L_1(\mathfrak{sl}_3)\otimes L_1(\mathfrak e_6)\subset L_1(\mathfrak e_8)
\]
places this VOA inside \(V_{E_8}\).  Their analysis of modular
invariants, the relation with the Drinfeld double of \(S_3\), and the
corresponding branching data led them to an extremely concrete
prediction: the desired Haagerup VOA should occur as a conformal
subalgebra of \(V_{E_6\oplus A_2}\).  Indeed, at the end of their
analysis they identify the remaining task as constructing the Haagerup
VOA inside \(V_{E_6\oplus A_2}\) \cite[Section~2.4]{EG11}.

The present paper can in a very literal sense be viewed as completing
this program.  The ambient algebra, the central charge, the expected
characters, and much of the necessary branching information were
already forced by Evans and Gannon.  What remained was the difficult
part that modular data alone cannot supply: to write down the
subalgebra itself, prove that the proposed vectors actually generate
the required VOA, prove the necessary finiteness and rationality
properties, construct its modules, and finally identify its full
braided representation category with \(Z(\HH_3)\).  In this sense
the large calculation carried out below does not search blindly for a
Haagerup VOA.  It begins only after the preceding theory has narrowed
the problem to a remarkably rigid configuration.

This point is especially important for understanding the role of
Terry Gannon's work in the present paper.  Together with David Evans,
Gannon supplied the modular and conformal framework which makes the
construction possible in the first place: the target modular data,
the character analysis, the \(c=8\) constraint, the connection with
\(V_{E_6\oplus A_2}\), and the route through \(V_{E_8}\)
\cite{EG11}.  Their later endomorphism work gives further
reconstruction tools for Haagerup--Izumi categories and their doubles
\cite{EG}, while Gannon's extension and branching framework is used
directly in the identification carried out below \cite{Gannon}.
Thus the construction in this paper should not be thought of as
having discovered the Haagerup VOA from an unconstrained search.
The preceding work, and especially the program developed by Evans
and Gannon, had already determined much of what the answer was forced
to look like.  The problem was to turn that prediction into an actual
vertex operator algebra and then prove that it has the predicted
category of representations.

The Haagerup--Izumi program has continued to develop.  Most recently,
Gannon, Schopieray, and Yadav constructed Haagerup--Izumi categories
for every odd cyclic order and proved the Evans--Gannon conjectural
description of the modular data of their centers
\cite{GSY26}.  This substantially enlarges the family surrounding the
original Haagerup example and makes the question of conformal
realization still more natural.  At the same time, recent work of
Albert, Honda, Kaidi, and Zheng has returned directly to the
\(E_8\) picture, proposing a further construction of Haagerup
symmetry based on \(E_8\) \cite{AHKZ26}.  These developments give a second, rather different,
route back to the same remarkable appearance of \(E_8\).

Finally, the passage from an explicit candidate subalgebra to the
categorical statement
\[
        \operatorname{Rep}(U)\simeq Z(\HH_3)
\]
depends on a large amount of foundational work in vertex operator
algebras and tensor categories.  The lattice construction of
Frenkel--Lepowsky--Meurman supplies the ambient vertex operators
\cite{FLM}.  Results of Dong--Li--Mason and Dong--Lin provide the
affine-extension and unitary tools needed to control the subalgebra
and its extensions \cite{DLMcurrents,DM,DongLin}.  Zhu's algebra
turns the classification of ordinary modules into a finite
algebraic problem at lowest conformal weight \cite{Zhu}, while the
\(C_2\)-Poisson algebra and its structure, in the form used here,
provide the corresponding finiteness mechanism
\cite{Arakawa}.  McRae's theorem is then used in passing from these
structural properties to rationality \cite{McRae}.

On the categorical side, Huang--Kirillov--Lepowsky identify suitable
VOA extensions with commutative algebra objects in braided tensor
categories \cite{HKL}.  Davydov--M\"uger--Nikshych--Ostrik explain
how Lagrangian algebra objects recover Drinfeld centers
\cite{DMNO}, and the pivotal and positivity results of
Etingof--Nikshych--Ostrik supply the fusion-category structure used
in making the final identification \cite{ENO}.  These theorems are
the bridges which allow explicit vertex-operator calculations to end
in a statement about the full ribbon category of modules.

Thus, by the time one arrives at the present work, a remarkable
amount is already known.  The subfactor community constructed the
Haagerup categories and determined their Morita theory.  Izumi
computed the structure of their double.  Evans and Gannon determined
the modular target and, at \(c=8\), essentially identified where the
missing VOA had to live.  The VOA and tensor-category literature
supplied the machinery needed to pass from an explicit subalgebra to
a theorem about its representation category.  The new task is
therefore very concrete, although far from automatic: to construct
the predicted subalgebra inside \(V_{E_6\oplus A_2}\), prove the
required structural properties, and verify that the resulting
category is precisely \(Z(\HH_3)\).  That is the task undertaken
below.

\subsection{The result}
\begin{theorem}\label{thm:realization}
Let $U\subset V_{E_6\oplus A_2}$ be the conformal vertex subalgebra of
Definition~\ref{def:U}. Then $U$ is simple,
unitary, self-contragredient, and strongly rational, with
$U=\bigoplus_{n\geq0}U_n$, $U_0=\mathbb C\one$, and central charge $8$. Its weight-one Lie algebra is
$\mathfrak{sl}_2\oplus\mathfrak{sl}_2$, at levels $1$ and $39$.
It has twelve irreducible ordinary modules, and there is a
$\mathbb C$-linear ribbon equivalence
\[
\Rep(U)\simeq Z(\HH_3).
\]
\end{theorem}
\subsection{AI contributions and the author's role}
Generative AI was used extensively through author-directed conversations
with GPT Pro 6, Astra 6, and Sol 6.1. The systems proposed the explicit
candidate and generating lattice vectors, produced much of the code and
exact linear algebra, and drafted substantial parts of the initial
mathematical arguments and exposition. The supporting programs,
witnesses, and verification instructions document the finite calculations.

The author formulated the research objective, supplied and refined the mathematical constraints, and actively guided the development of the proof strategy. In particular, the author recognized that the holomorphic $E_8$ extensions should give rise to Lagrangian algebra objects and used this insight to guide the categorical identification. Throughout the project, the author contributed mathematical ideas, critically examined and refined AI-generated arguments, identified gaps requiring further justification, and directed independent and adversarial verification efforts. The author also undertook extensive revisions of the mathematical notation, organization, and exposition to make the arguments accessible to human mathematicians. A substantial part of the author's ongoing work consists of reconstructing, refining, and clarifying the AI-generated proofs and calculations into rigorous, transparent arguments that can be independently understood and verified by human readers.

The author takes responsibility for the mathematical claims and final
presentation. Appendix~\ref{app:certificate-status} states the exact inputs,
algorithms, witnesses, and scope of the finite computations. The global
mathematical deductions are given in the text. A second lattice-product
implementation replays specified calculations using an independent product
engine, while reusing generation words and linear-algebra choices.

\subsection{Proof strategy}
The proof has five logically distinct stages. We give the main mechanism of each stage and
indicate the explanatory appendix methods and their computational
certificates. The reading guide (p.~\pageref{sec:reader-guide})
records the established input for each stage, including the
associator and ribbon comparisons, and collects the principal
notation.

\subsubsection*{1. An explicit conformal subalgebra and its positive form}
Put
\[
W=V_{E_6\oplus A_2},\qquad
\mathcal A=L_1(\mathfrak{sl}_2)\otimes L_{39}(\mathfrak{sl}_2).
\]
The level-one factor comes from a chosen root $A_1$ in $E_6$.
The other factor is obtained by diagonally embedding the principal
$\mathfrak{sl}_2$ triples in the orthogonal $A_2\oplus A_5$ system;
the levels add to $4+35=39$. In the weight-two coset
$\Com(\mathcal A,W)$, an explicitly fixed four-dimensional basis
$b_0,\ldots,b_3$ gives commuting Virasoro vectors
\[
\begin{aligned}
\omega_C&=\omega_W-\omega_{\mathcal A}
       =\frac{8b_0+9b_1+2b_2+2b_3}{41},\\
e&=\frac{2b_0+6b_1}{31}
       +\frac{2-r}{93}b_2+\frac{2-2r}{93}b_3,
\qquad f=\omega_C-e,\quad r=\sqrt{13}>0.
\end{aligned}
\]
They have central charges $70/31$ and $2400/1271$. Let
$u_1,u_2,u_3$ be the specified exponential basis of the
weight-two affine highest-weight space of type $(1,13)$. We take
\[
v=\frac{-r+3q}{20}u_1+\frac{r+3q}{20}u_2+u_3,
\qquad q=\sqrt{-3}=i\sqrt3,
\]
and define
\begin{equation}\label{eq:intro-U}
  U=\langle \mathcal A,e,f,v\rangle_{\mathrm{VA}}\subset W.
\end{equation}
The six affine generators, together with $e,f,v$, are \emph{vertex-algebra}
generators, or in other words only weakly generate $U$; finite \emph{strong} generation requires a further proof.
As $\omega_{\mathcal A}+e+f=\omega_W$, the inclusion is conformal
and $c(U)=8$. The fixed lattice roots, cocycle, bases, and exact
product calculations define the candidate without an appeal to its
conjectured representation theory. The lattice enumeration,
coset-space solve, products, and seed calculation are explained in
Appendices~\ref{app:lattice-conventions}--\ref{app:seed-checks}.
\calc{C01}

An explicit transported conjugation of the lattice VOA preserves
$U$, including a direct calculation expressing the conjugate of
$v$ inside $U$. Restricting the positive invariant Hermitian form,
and using the resulting invariant bilinear form and a minimal-weight
ideal argument, gives unitarity, self-contragredience, and simplicity.
The inherited grading is nonnegative and integral, with $U_0=\mathbb C\one$. Appendix~
\ref{app:HGR-UASSUMP-v1} gives the form and extremal-lowering
calculations.\calc{C02}

\subsubsection*{2. Strong generation and $C_2$-cofiniteness}
The nine defining vectors generate $U$ under arbitrary vertex modes. To prove finite strong generation, we must find a finite set from which every vector of $U$ can be expressed using only derivatives and normal products. Exact lattice calculations first construct spaces of dimensions $120$ and $956$ in weights two and three. In weight two, the derivatives and normal products of the six affine currents span a $22$-dimensional space, leaving $98$ additional representatives. In weight three, derivatives and normal products of the lower-weight vectors span a $634$-dimensional space, leaving $322$ additional representatives. To bound further additions, we study zeroth products modulo derivatives and normal products, while controlling positive-mode actions separately. In these quotients, skew symmetry and the Jacobi identity make zeroth products behave as Lie brackets. Using $\mathfrak g$-equivariance, the resulting relation calculations show that at most three additional representatives are needed in weight four, and that the next zeroth products introduce none in weight five. Positive-mode recovery and a separate triangular induction then show that the chosen vectors strongly generate $U$ in \emph{all} weights. Thus the strong generating set contains at most $6$, $98$, $322$, and $3$ vectors in weights one, two, three, and four, respectively. The finite calculations supply the input to the induction; they do not alone establish strong generation. Appendix~\ref{app:strong-coordinates} explains the bases and finite maps, while Subsections~\ref{app:jacobi-proof}, \ref{app:positive-mode-recovery}, and \ref{app:triangular-proof} give the Jacobi relations, positive-mode recovery, and all-weight induction.\calc{C03}\calc{C04}\calc{C05}\calc{C06}

The strong generators make
\[
R_U=U/C_2(U)
\]
a finitely generated commutative Poisson algebra. Its nilradical is
a Poisson ideal in characteristic zero. Integrability puts the classes of the weight-one generators in this
ideal. Their zero-mode action then puts the classes of all nontrivial
irreducible $\mathfrak g$-modules in the ideal. Exact square identities deal with the remaining coset
invariant vectors $e,f$; the higher strong generators arise by the indicated
mode operations and likewise have nilpotent classes. Once every
positive-weight algebra generator of $R_U$ is nilpotent, $R_U$ is
finite-dimensional, proving $C_2$-cofiniteness. Subsection~
\ref{app:coset-square-method} constructs the square identities and
explains their exact residual checks.\calc{C07}

\subsubsection*{3. Semisimplicity of the Zhu algebra $A(U)$ through Morita equivalence and semisimple descent}
A central difficulty is to prove $U$ is strongly rationality without an explicit list of its irreducible $U$-modules or directly showing that Zhu's algebra $A(U)$ is semisimple. To that end, the key algebraic simplification is a simple current extension of $\mathcal{A}$:
\[
\mathcal A^+=\mathcal A\oplus J_{(1,39)}\subset U,
\]
whose $20$ simple modules supply explicit lowest-weight matrix
blocks $T_t$. We then decompose $A(\mathcal A^+)$ into matrix blocks corresponding
to the lowest-conformal-weight spaces of its simple modules.
All but one of these spaces are irreducible
$\mathfrak{sl}_2\oplus\mathfrak{sl}_2$-modules, determined by a single
highest weight. The exceptional space is
\[
T_{20}=V(0,20)\oplus V(1,19),
\]
whose two summands have the same lowest conformal weight. It contributes
a single matrix block $M_{61}(\mathbb C)$, since $21+40=61$.
$T_{20}=V(0,20)\oplus V(1,19)$, of dimension $21+40=61$.
Here $20$ is the affine label $j$; it becomes quiver vertex
$v=10$, since $j=2v$. We select the highest line in its $(0,20)$
constituent for the rank-one corner; the full affine matrix algebra
connects both constituents (Section~\ref{sec:zhu-matrix-coordinates}).
The inclusion preserves translation and conformal weights on
$\mathcal A^+$, and hence induces a unital map
$A(\mathcal A^+)\to A(U)$
(Proposition~\ref{prop:affine-zhu-map}). If $E^{(t)}_{ij}$ are the
images of matrix units, let
\[
e_{\mathrm Z}=\sum_t E^{(t)}_{11},\qquad
D=e_{\mathrm Z}A(U)e_{\mathrm Z}.
\]
The matrix-unit identity
\[
1=\sum_{t,i}E^{(t)}_{i1}e_{\mathrm Z}E^{(t)}_{1i}
\]
shows that the idempotent is full, even if certain blocks are killed
by the map. Hence $D$ is Morita equivalent to the \emph{whole}
Zhu algebra $A(U)$. Appendix~\ref{app:affine-source}, especially
Subsection~\ref{app:source-projectors}, gives the affine block
calculation and the selected idempotents.\calc{C10}

The strong-generation reduction yields $22$ Zhu generators: the
classes of six weight-one generators and sixteen highest-weight vectors
$[z_0],\ldots,[z_{15}]$. Decomposing the latter into normalized
matrix coefficients between the $T_t$ gives the arrows of a finite
quiver. We obtain explicit relations from kernels of three
$\mathfrak g$-equivariant maps of lattice vectors: $66$ families of symmetric
normal products of weight-two vectors, $408$ weight-three families involving
translations and zeroth products, and $446$ mixed weight-four
families. These are $920$ \emph{families of VOA identities}, not
$920$ scalar quiver relations: projecting a family to its matrix
coefficients can produce multiple path relations. Zhu's projection
is performed with its translation and lower-mode terms retained.
The resulting relations, along with conformal centrality and exact
eliminations, define an upper algebra $S_K$ over
$K=\mathbb Q(\sqrt{13},\sqrt{-3})$ with a surjection
\[
S_K\otimes_K\mathbb C\twoheadrightarrow D.
\]
It is enough to show that this upper algebra is semisimple; a
complete determination of the kernel is not needed for this step.
Subsections~\ref{app:zhu-conversion}--\ref{app:conformal-substitutions}
construct and convert the complete lattice-vector kernels; Subsection~
\ref{app:typed-exclusions} explains the typed vertex-unit witnesses
and quadratic saturation.\calc{C11}\calc{C12}\calc{C13}

For this, the relations are put into an integral form $S_R$ over the
local discrete valuation ring
\[
R=\mathbb Z[\theta]_{(10009,\theta-2914)},\qquad
\theta=\sqrt{13}+\sqrt{-3},\qquad S_R\otimes_RK=S_K.
\]
Integral shortening of every three-arrow path expresses it in a
span of $1{,}081$ specified paths of length at most two. This proves
that $S_R$ is \emph{finite over $R$ before reduction modulo the
prime}. The special fiber over $\mathbb F_{10009}$ has dimension
$546$ and an exact split semisimple matrix decomposition with block
sizes
\[
1,1,1,1,2,3,4,6,9,10,10,14.
\]
The nondegenerate regular trace pairing gives a separate
semisimplicity test. Removing $R$-torsion before applying the
integral semisimple-descent argument shows that $S_K$ is absolutely
semisimple, with at most twelve absolute simple blocks. In
particular, \emph{flatness of $S_R$ itself is not a prerequisite}
for this deduction. The quotient $D$ is therefore semisimple, and
fullness transfers this to $A(U)$. Applying McRae's rationality
criterion after establishing simplicity, self-contragredience,
the nonnegative integral grading with $U_0=\mathbb C\one$,
$C_2$-cofiniteness, and Zhu semisimplicity proves strong rationality
\cite[Corollary 5.19]{McRae}. Subsections~\ref{app:integral-coefficients}
and \ref{app:integral-shortening} explain coefficient regularity and
the integral spanning bound; Subsections~\ref{app:special-fiber-method}
and \ref{app:block-splitting} give confluence and splitting.
Subsection~\ref{app:local-ring} fixes the coefficient arithmetic.
\calc{C14}\calc{C15}\calc{C17}

\subsubsection*{4. Exhaustion of the twelve simple modules}
We first construct six
actual modules from lattice coset modules and verify their simplicity,
distinctness and self-duality using top-space intertwiners and an
invariant lattice pairing. They will eventually help show that every
block in a finite upper bound survives, but they are \emph{not}
used to infer Zhu semisimplicity. Appendix~\ref{app:module-matrices}
constructs the lowest-weight lattice vectors, exact matrices, and invariant
pairing.\calc{C08}\calc{C09}

The six explicit lattice modules have the following lowest weights
and top dimensions:
\[
\begin{array}{c|rrrrrr}
  &U&B&P&Q&X_+&X_-\\ \hline
  h&0&1&\frac13&\frac23&1&1\\
  \dim\mathrm{top}&1&80&3&27&81&81.
\end{array}
\]
The upper algebra gives at most twelve simple modules. A conformal
trace identity for $S_K$, computed modulo commutators, restricts the
six remaining lowest weights to
\[
\frac5{13},\ \frac6{13},\ \frac7{13},\
\frac8{13},\ \frac{11}{13},\ \frac{15}{13}.
\]
Lattice branching and positivity force at least one additional
actual simple module. Only \emph{after} strong rationality is
established do we apply modular Galois symmetry: the square-Galois
action on the relevant $T$-eigenvalues is transitive on these six
possibilities. One new module therefore forces all six. This both
exhausts the list and proves that every proposed block survives,
giving $12$ simple modules, $\dim D=546$, and
$\dim A(U)=36{,}625$. This is cyclotomic symmetry of the actual
modular category, not conjugation of the coefficient field $K$.
Subsection~\ref{app:conformal-cocenter} constructs the trace witness;
Subsection~\ref{subsec:module-galois} gives the square-Galois action
and its theorem hypotheses.\cite{DLN}\calc{C16}\calc{C17}

\subsubsection*{5. The category, including its associator and ribbon structure}
The discriminant group of $E_6\oplus A_2$ is
$G\cong\mathbb Z_3^2$, with quadratic form
\[
q(e,a)=\frac{2e^2+a^2}{3}\pmod{\mathbb Z}.
\]
Its two isotropic lines determine holomorphic $E_8$ lattice
extensions. Their \emph{actual} lattice multiplication maps produce
connected commutative separable algebra objects
\[
A_\pm=U\oplus B\oplus2X_\pm\qquad\text{in }\C=\Rep(U).
\]
Their local-module categories are trivial; hence $A_\pm$ are
Lagrangian. The center theorem of Davydov--M\"uger--Nikshych--Ostrik
gives braided equivalences
\[
\C\simeq_{\mathrm{br}}Z(\D_\pm),\qquad
\D_\pm=\C_{A_\pm}.
\]
The extension determines actual module-category tensor products,
not merely the branching of characters.\cite{HKL,DMNO}

The category $\D_+$ has six simple objects. Three are invertible,
forming a $\mathbb Z_3$ subgroup, and the other three form an orbit
under it. The complementary isotropic line of the lattice
discriminant form establishes that the associator \emph{restricted
to this pointed $\mathbb Z_3$ subcategory} is cohomologically
trivial. We make no claim that the associator of the whole fusion
category is trivial. A seven-dimensional finite Fourier calculation,
together with branching and positivity, determines the dimension
of the other orbit and the fusion rules
\[
\alpha^3=\one,\qquad \alpha\rho=\rho\alpha^2,\qquad
\rho^2=\one\oplus\rho\oplus\alpha\rho\oplus\alpha^2\rho.
\]
The global-dimension computation and the fusion rules use the
actual modular structure and are recorded separately from the
associator comparison. Subsections~\ref{app:fourier-method} and
\ref{app:complete-modular} explain the finite class-algebra and
Fourier construction and the Verlinde checks.\calc{C18}\calc{C19}

These fusion rules do \emph{not} by themselves identify a tensor
category. The final step chooses splitting inclusions and
projections for the four summands of $\rho^2$, compares their
compositions inside categorical Hom spaces, and normalizes the
resulting coefficients to the Evans--Gannon reconstruction
equations. The comparison is expanded to all tensor words to prove
full faithfulness of the resulting tensor functor. Together with
the classification and the positive pivotal structure, this
identifies $\D_+$ with $\HH_2$ or $\HH_3$. Those two categories are
Morita equivalent, so their centers agree. The chosen braiding
orientation and positive spherical structures then upgrade the
identification to the claimed \emph{ribbon} equivalence.
\cite{EG,GS} Appendix~\ref{app:categorical-normalization} develops
the typed coefficient comparison and full equivalence on words;
Appendices~\ref{app:normalization-equations} and
\ref{app:positive-solutions} explain the normalized actions and
finite solution check. Appendix~\ref{app:ribbon-comparisons} gives
the ribbon comparison.\calc{C20}\calc{C21}

The associated braid representations and hypergeometric functions
provided motivation for the search and possible consistency tests;
they are not being substituted here for the VOA calculations or the
categorical equivalence, and no independent derivation of those
functions from $U$ is claimed in this proof outline.

\subsection{How to follow a calculation}
A small bold sans-serif marker such as\calc{C01} identifies the
finite input behind the nearby assertion. Read the indicated explanatory
appendix subsection first: it describes the mathematical input, the
finite map or equations, how the computation is formed, and what its
output proves. The marker then opens the corresponding entry in
Appendix~\ref{app:certificate-status}, which gives the precise witness
files, reader guide, and verification command. Supplied witnesses and
reports generated by replay are distinguished in those guides. The
printed page number serves the same purpose on paper.

For example, the coset-square identities used in
Section~\ref{sec:c2} are constructed in
Subsection~\ref{app:coset-square-method}; C07 supplies their exact
coefficients and the command that reconstructs the identity and checks
every residual. Thus the reading route is mathematical assertion,
appendix method, then certificate. The reading guide
(p.~\pageref{sec:reader-guide}) records the wider proof dependencies
and the principal notation.

The substantive deductions remain in the text: in particular, the
all-weight induction, integral semisimple descent, module exhaustion,
associator normalization, and ribbon comparison are mathematical
arguments. A marker on an intermediate input identifies the finite
assertion needed to use that argument. Major conclusions inherit the
inputs explicitly marked in their proofs. The companion
\path{README.md} gives the installation steps and commands in copyable
form.

\paragraph{Background needed at each stage.}
Readers can approach the proof in parts. Section~\ref{sec:definition-U} and
Appendix~\ref{app:lattice-conventions} fix the lattice VOA and its
mode calculus. Sections~\ref{sec:strong}--\ref{sec:c2} introduce the
strong-generation spaces and the $C_2$ Poisson quotient, with the
closure arguments in Appendix~\ref{app:strong-coordinates}.
The Zhu operations are introduced in Definition~\ref{def:zhu-algebra};
affine matrix blocks and their relations are developed in
Sections~\ref{sec:affine-corner}--\ref{sec:relations} and
Appendices~\ref{app:affine-source}--\ref{app:zhu-coordinates}.
The local DVR and integral descent are explained in
Subsection~\ref{app:local-ring} and Lemma~\ref{lem:integral-descent}.
For the categorical part, Sections~\ref{sec:lattice-algebras}
and \ref{sec:ribbon} define the algebra objects and comparisons
being used; Appendices~\ref{app:categorical-normalization}--\ref{app:ribbon-comparisons}
supply the detailed coefficient, modular, and ribbon arguments.
Precise external theorem locators are given at their applications.

\subsection{Conventions and finite calculations}
We use $Y(a,z)=\sum_{n\in\mathbb Z}a_{(n)}z^{-n-1}$,
$Y(\omega,z)=\sum_{n\in\mathbb Z}L_nz^{-n-2}$,
$T=L_{-1}$, and $o(a)=a_{(\mathrm{wt}(a)-1)}$ for homogeneous $a$.
For a Heisenberg vector $h$, write $h(n)=(h(-1)\one)_{(n)}$.
All gradings are by conformal weight. Strong rationality means simplicity, self-contragredience,
rationality, $C_2$-cofiniteness, and a nonnegative integral grading
with weight-zero space $\mathbb C\one$. A $\mathfrak g$-module label $(r,j)$ denotes highest weights,
with finite dimension $(r+1)(j+1)$; certificate dimension labels are
converted to this convention. The reading guide
(p.~\pageref{sec:reader-guide}) collects these symbols and their
changes of meaning. Local tables specify matrix indices, path
directions, and the types of the maps at each step.

The affine algebra is $\mathcal A$, its extension is $\mathcal A^+$,
the $80$-dimensional-top module is $B$, and the Zhu corner is $D$.
We reserve $\D$ for a fusion category. Genus-one matrices use
$T=e^{-2\pi ic/24}\operatorname{diag}(\vartheta)$ and positive
vacuum normalization for $S$.

Finite spaces are defined over $K$ and scalar-extended to $\mathbb C$
for comparison with $U_n$. A nonzero modular minor proves a rank lower
bound; quotient upper bounds also require valid relations over $K$.
The Zhu argument proves an integral spanning bound before using the
special fiber. The appendices supply coordinates, full expansions,
and finite witnesses (Appendix~\ref{app:certificate-status}).

\clearpage
\begingroup\footnotesize\setlength{\parskip}{0pt}\tableofcontents\endgroup\clearpage

\clearpage
\section*{Reading guide and notation}
\addcontentsline{toc}{section}{Reading guide and notation}
\label{sec:reader-guide}
\paragraph{Where to find all 21 certificates.}\label{sec:certificate-access}
The companion computational package is hosted at
\url{https://github.com/Doctorfm98/Haagerup_VOA}.
To obtain it, open
\url{https://github.com/Doctorfm98/Haagerup_VOA/releases},
expand the release's \emph{Assets}, and download the author-uploaded ZIP
containing \path{CERTIFICATES.md}, \path{certificates/}, and
\path{shared/}. The automatically generated GitHub \emph{Source code}
archives are not the certificate download.
Extract the complete ZIP and open its root \path{CERTIFICATES.md}:
this index links to every guide, C01--C21, under
\path{certificates/}. Each guide identifies its input data, programs,
witnesses, and verification command; the shared data and programs are
under \path{shared/}. The root \path{README.md} gives installation
and reproduction instructions.
Throughout this manuscript, computational file paths and commands
are relative to the root of that extracted companion package.
The Hexagon submission contains the manuscript's LaTeX sources;
the computational package is downloaded separately from GitHub.
The clickable \textsf{CALC} markers lead to the detailed registry in
Subsection~\ref{app:calculation-locators}, which covers all 21 certificates.

The main argument and its computational evidence have different tasks.
The main text explains why each finite assertion is enough for the next
mathematical step. The indicated appendix explains how its vectors, maps,
or relation matrices are constructed. A \textsf{CALC} entry then identifies
the witness, the reader guide, and the command for exact verification.
For example, the square identities used in Section~\ref{sec:c2} are
constructed in Subsection~\ref{app:coset-square-method}; \textsf{C07}
provides their coefficients and replay. The file is the last stage of
that reading route, rather than a substitute for its mathematical explanation.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{0.23\linewidth}XX@{}}
\toprule
Step&Established input&Result and detailed explanation\\\midrule
Definition and positive form&Fixed lattice vectors and their conjugation&
Proposition~\ref{prop:structure}; Appendices~\ref{app:lattice-conventions}--\ref{app:HGR-UASSUMP-v1}\\
Strong generation&Finite closure and valid Jacobi relations&
Theorem~\ref{thm:strong}; Appendix~\ref{app:strong-coordinates}\\
$C_2$-cofiniteness&Strong generation, affine integrability, and two square witnesses&
Theorem~\ref{thm:c2}; Subsection~\ref{app:coset-square-method}\\
Semisimple Zhu algebra&An integral upper presentation, a spanning bound, and a split special fiber&
Section~\ref{sec:relations}; Appendix~\ref{app:zhu-coordinates}\\
Module exhaustion&Six actual lattice modules, trace profiles, branching, and Galois symmetry&
Section~\ref{sec:rank12}; Appendices~\ref{app:module-matrices}, \ref{app:zhu-coordinates}\\
Fusion and associator&Actual lattice multiplication, modular dimensions, and typed categorical comparisons&
Section~\ref{sec:lattice-algebras}; Appendices~\ref{app:categorical-normalization}, \ref{app:normalization-equations}\\
Ribbon equivalence&Positive pivotal structure and compatible braiding&
Section~\ref{sec:ribbon}; Appendix~\ref{app:ribbon-comparisons}\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{A few distinctions to keep in view.}
The spaces $S_i$ initially denote constructed finite spaces, not a claim
that every vector of $U_i$ has been found. The twenty affine blocks index
the matrix coordinates; they are not twenty ordinary $U$-modules.
An upper algebra maps onto the actual Zhu corner, and equality is proved
only after module exhaustion. Likewise the $1081$ integral paths form
a spanning set, whereas the $546$ normal paths form a basis in the
special fiber. Numerical matrices of the affine generators describe fixed intertwining
patterns; their unknown coefficients remain independent path variables.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{0.22\linewidth}X@{}}
\toprule
Notation&Meaning in the proof\\\midrule
$W=V_L$, $U$&Ambient lattice VOA and its explicitly generated conformal subVOA\\
$H$, $\mathfrak g$&Six-dimensional space of weight-one generators and its zero-mode Lie algebra\\
$T$, $L_n$&Translation $L_{-1}$ and Virasoro operators; modular $T$ is identified explicitly when used\\
$S_i,N_i,D_i$&Constructed weight spaces, lower-weight normal spans, and coefficient representatives modulo those spans\\
$A(U)$, $D$&Zhu algebra and the selected full corner $e_{\rm Z}A(U)e_{\rm Z}$\\
$e_t$, $e_{\rm Z}$&One rank-one affine matrix idempotent per block and their sum\\
$K$, $R$, $S_R$, $S_K$&Exact coefficient field, local DVR, integral upper algebra, and its generic fiber\\
$\mathcal C,\mathcal D$&The modular category $\Rep(U)$ and its category of modules over the lattice algebra\\
$R_0$, $K_7$&An intermediate categorical algebra and the seven-dimensional modular subspace, not the local ring or coefficient field\\
$[a]$&A quotient class: a $C_2$ class only in Section~\ref{sec:c2}, and a Zhu class in the Zhu-algebra part\\
\bottomrule
\end{tabularx}
\end{center}
Throughout, $\mathfrak g$ acts by the zero modes of the six weight-one
generators. A type $(r,j)$ denotes a finite-dimensional irreducible
$\mathfrak g$-module, and its lowering vectors are obtained by applying
$(F_s)_{(0)}$ and $(F_t)_{(0)}$ to a highest-weight vector. For an ordinary
module, its \emph{lowest space} or \emph{top} is the eigenspace of $L_0$
with least eigenvalue. A lattice module's lowest space is spanned by
the exponentials of the minimum-norm vectors in its lattice coset.
The subsequent local tables specify matrix entries, path directions,
coefficient encodings, and induction functors.

\part{The Construction}
\label{part:construction}

\section{The lattice subVOA \texorpdfstring{\(U\)}{U}}
\label{sec:definition-U}

The construction takes place inside
\[
W:=V_L,\qquad L=E_6\oplus A_2.
\]
The affine part consists of a root $\mathfrak{sl}_2$ and a diagonal
principal $\mathfrak{sl}_2$ in $A_2\oplus A_5$. The coset contributes
two Virasoro vectors. An additional weight-two vector has specified
affine highest weight and coset eigenvalues.
All products are inherited from the lattice VOA \cite[Ch.~8]{FLM}.
We fix the lattice coordinates, cocycle, and roots in
Appendix~\ref{app:lattice-conventions}; these choices are part of the
definition. The finite calculations used below are listed in
Appendix~\ref{app:certificate-status}.

\subsection{The commuting affine generators}
For the fixed root $s$, define
\begin{equation}
E_s=e^s,\qquad F_s=-e^{-s},\qquad H_s=s(-1)\mathbf1.
\label{eq:small-affine-generators}
\end{equation}
Put $t=\sum_i c_i\rho_i$, where the $c_i$ are the principal-triple
coefficients fixed in Appendix~\ref{app:lattice-conventions}.
\begin{equation}
E_t=\sum_i e^{\rho_i},\qquad
F_t=-\sum_i c_i e^{-\rho_i},\qquad H_t=t(-1)\mathbf1.
\label{eq:large-affine-generators}
\end{equation}
The coefficients $2,2$ and $5,8,9,8,5$ are the familiar $i(m-i)$
coefficients of the principal $\mathfrak{sl}_2$ triples in $A_2$ and
$A_5$. This explains the otherwise unusual level $39$: the diagonal
triple has level
\[
\sum_i c_i=(2+2)+(5+8+9+8+5)=4+35=39.
\]
Indeed, $(t,\rho_i)=2$, distinct positive simple roots have no root
difference, and the cocycle gives $(e^{\rho_i})_{(1)}(-e^{-\rho_i})=\one$.
Thus $(H_t)_{(0)}E_t=2E_t$, $(E_t)_{(0)}F_t=H_t$, and
$(E_t)_{(1)}F_t=39\one$. Orthogonality to $s$ gives commutation with
the level-one triple. Their nonzero brackets and pairings, and
the identification of their generated affine VOA, are explained in
Appendix~\ref{app:lattice-conventions}.\calc{C01} Let
\begin{equation}
\mathcal A:=\langle E_s,F_s,H_s,E_t,F_t,H_t\rangle_{\mathrm{VA}}
\cong L_1(\mathfrak{sl}_2)\otimes L_{39}(\mathfrak{sl}_2).
\label{eq:affine-subalgebra}
\end{equation}
Its Sugawara conformal vector \(\omega_{\mathcal A}\) is specified in
\eqref{eq:sugawara-formula}, and its central charge is
\[
c_{\mathcal A}=1+\frac{3\cdot39}{41}=\frac{158}{41}.
\]
Here \(\mathcal A\) is a vertex subalgebra with its own Sugawara
conformal vector; that vector differs from \(\omega_W\). Set
\begin{equation}
\omega_C:=\omega_W-\omega_{\mathcal A},\qquad
C_W:=\operatorname{Com}(\mathcal A,W).
\label{eq:coset-conformal-vector}
\end{equation}
The coset central charge is \(170/41\).

Concretely, since the affine generators generate $\mathcal A$, a vector belongs
to $C_W$ exactly when each affine generator $h$ satisfies $h_{(n)}x=0$ for
$n\geq0$. In weight two this is a finite system: the output has weight
$2-n$, so only $n=0,1,2$ can contribute. Appendix~\ref{app:coset-products}
builds that system before exhibiting its four-dimensional nullspace.

\subsection{The chosen coset plane}
The space \((C_W)_2\), graded by \(\omega_W\), has dimension four. Fix
the ordered basis \(b_0,b_1,b_2,b_3\) given by the complete coefficient
tables in Appendix~\ref{app:coset-basis}. In particular, the cocycle
transport in that appendix is part of the definition of these vectors.
Their products, bilinear pairings, and a full ambient dimension check
appear in Appendix~\ref{app:coset-products}.\calc{C01}
In this basis,
\begin{equation}
\omega_C=\frac{8b_0+9b_1+2b_2+2b_3}{41}.
\label{eq:omega-coordinates}
\end{equation}
Fix \(r=\sqrt{13}>0\), and choose
\begin{equation}
e=\frac2{31}b_0+\frac6{31}b_1+
\frac{2-r}{93}b_2+\frac{2-2r}{93}b_3,\qquad f=\omega_C-e.
\label{eq:chosen-axis}
\end{equation}
The singular products are given in \eqref{eq:virasoro-identities}.
Hence \(e,f\) are commuting Virasoro
vectors with
\[
c_e=\frac{70}{31},\qquad c_f=\frac{2400}{1271},\qquad
c_e+c_f=\frac{170}{41}.
\]
Their first-mode algebra is the semisimple plane
\(\mathbb C e\oplus\mathbb C f\), whose unit is \(\omega_C/2\).\calc{C01}

Here the product is $a*b=a_{(1)}b$. The displayed singular identities
give $e*e=2e$, $f*f=2f$, and $e*f=0$, so $e/2$ and $f/2$ are
orthogonal idempotents. Their sum $\omega_C/2$ acts as the identity
on this plane. We choose this particular plane by the explicit axis
formula, rather than asserting that every plane in $(C_W)_2$ has this
property. The multiplication table in Appendix~\ref{app:coset-products}
is what makes the choice checkable.

\subsection{The additional weight-two seed}
The fixed lattice vectors in \eqref{eq:beta-vectors} have Gram matrix
with diagonal four and off-diagonal two. The vectors
\(u_i=e^{\beta_i}\) form the entire weight-two affine highest-weight
space of type \((1,13)\), where the pair denotes highest weights.
The zero-mode highest-weight conditions and all positive affine-mode
conditions are checked in Appendix~\ref{app:seed-checks}.\calc{C01}

Fix \(q=\sqrt{-3}=i\sqrt3\), and choose the line represented by
\begin{equation}
v=\frac{-r+3q}{20}u_1+\frac{r+3q}{20}u_2+u_3.
\label{eq:chosen-seed}
\end{equation}
For exact arithmetic let \(\theta=r+q\). Then
\begin{equation}
\theta^4-20\theta^2+256=0,\qquad
K=\mathbb Q(\theta)=\mathbb Q(r,q).
\label{eq:coefficient-field}
\end{equation}
For arithmetic we use $v'=((-r+3q)/20)^{-1}v$, with coefficient
of $u_1$ equal to one. Its $K$-coordinates are given in
\eqref{eq:theta-seed}.
The seed's coset eigenvalues are
\begin{equation}
e_{(1)}v=\frac{13}{31}v,\qquad f_{(1)}v=\frac{180}{1271}v.
\label{eq:seed-eigenvalues}
\end{equation}
The four sign choices for \(r,q\) are recorded in
Appendix~\ref{app:galois-conjugates}.

The Virasoro eigenvalues select a two-dimensional space in this
three-dimensional multiplicity space. They do not specify a unique
seed. The displayed coefficients of $v$ choose the line used here.
The eigenvalue calculation is in Appendix~\ref{app:seed-checks}.\calc{C01}

The dimension three counts highest-weight vectors. Each generates an
irreducible $\mathfrak{sl}_2\oplus\mathfrak{sl}_2$-module of dimension
$(1+1)(13+1)=28$. A line in the multiplicity space therefore selects
one copy of this $28$-dimensional module.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lllX@{}}
\toprule
Vector&Weight&Normalization&Role\\\midrule
$v$&2&Equation~\eqref{eq:chosen-seed}&Defining seed\\
$v'$&2&Coefficient of $u_1$ is one&Arithmetic representative of the same line\\
$z_9$&2&Appendix~\ref{app:z-highest-vectors}&Certificate-normalized highest representative\\
\bottomrule
\end{tabularx}
\end{center}
In fact $z_9=v'=((-r+3q)/20)^{-1}v$, as the identical
coefficients in \eqref{eq:zgen-z9-theta} show. A nonzero
rescaling of the seed does not change the vertex subalgebra it generates.

\subsection{Definition and conformal structure}
\begin{definition}
\label{def:U}
Let \(U\) be the vertex subalgebra of \(W\) generated by the nine
explicit vectors
\begin{equation}
\boxed{E_s,\ F_s,\ H_s,\ E_t,\ F_t,\ H_t,\ e,\ f,\ v.}
\label{eq:generators-U}
\end{equation}
Equivalently,
\(U=\langle\mathcal A,e,f,v\rangle_{\mathrm{VA}}\subset W\).
Here generation means the smallest subspace containing \(\mathbf1\)
and these vectors, stable under translation and all inherited vertex
modes. It does not assert strong generation by these nine vectors.
\end{definition}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
Defining vectors&Weight&Purpose\\\midrule
$E_s,F_s,H_s,E_t,F_t,H_t$&1&Two commuting affine factors\\
$e,f$&2&The chosen coset plane and the complementary conformal vector\\
$v$&2&A highest-weight vector with specified affine type and coset eigenvalues\\
\bottomrule
\end{tabularx}
\end{center}
These nine vectors define $U$ using all modes. The finite list of strong
generators and the proof that it controls all weights come later.
At this stage we have a positively graded conformal subalgebra; its
positive form and simplicity are established in the next section.

The vector \(\omega_{\mathcal A}\) belongs to the vertex subalgebra
generated by the six affine generators, because \eqref{eq:sugawara-formula}
expresses it using their negative modes. Therefore
\[
\omega_W=\omega_{\mathcal A}+e+f\in U.
\]
Restricting the lattice conformal structure makes \(U\subset W\) a
conformal subVOA of central charge eight. Its vacuum, translation, and
Jacobi identities are inherited from \(W\). It has finite-dimensional
nonnegative integral weight spaces and \(U_0=\mathbb C\mathbf1\),
since it is a graded subspace of \(W\).

Finiteness, rationality, and the module category will be proved below.

\section{The positive form, simplicity, and duality}
\label{sec:HGR-UASSUMP-v1}

A conformal subalgebra of a unitary VOA need not be stable under its
unitary conjugation. Here the needed conjugation can be written down.
The point of the calculation is to show that it preserves the seed
line's generated algebra.

\begin{proposition}\label{prop:structure}
The defined $U$ is a simple unitary VOA with
$U=\bigoplus_{n\geq0}U_n$ and $U_0=\mathbb C\one$,
$U\cong U'$ as a $U$-module, and $L_1U_1=0$.
\end{proposition}
\begin{proof}
The grading and vacuum space were established in Section~\ref{sec:definition-U}.
Also $L_1W_1=0$, hence $L_1U_1=0$.

The standard conjugation exchanges positive and negative root
exponentials with unit coefficients. Our diagonal principal triple
has the unequal coefficients $c_i$ in its lowering affine generator. A lattice
character corrects exactly these coefficients: we require
$\chi(s)=1$ and $\chi(\rho_i)=c_i$. Transporting the form and conjugation
together preserves positivity and invariance, and reduces stability
of $U$ to the nine generator images below.

Define a positive lattice character $\chi$ by
\begin{equation}\label{eq:HGR-UASSUMP-v1-character}
(\chi(\alpha_0),\ldots,\chi(\alpha_7))
 =\left(2,2,1,5,\frac1{24},8,9,8\right).
\end{equation}
Let $\phi_0$ be the standard lattice conjugation, and set
$g(e^\lambda)=\chi(\lambda)^{-1/2}e^\lambda$, with $g$ fixing the
Heisenberg vectors. This is a VOA automorphism. Conjugating $\phi_0$
by $g$ gives the antilinear involution
\begin{equation}\label{eq:HGR-UASSUMP-v1-conjugation}
\phi\bigl(h_1(-n_1)\cdots h_\ell(-n_\ell)e^\lambda\bigr)
 =(-1)^\ell\chi(\lambda)
 h_1(-n_1)\cdots h_\ell(-n_\ell)e^{-\lambda},
\end{equation}
for real $h_i$, with complex conjugation of coefficients.
The cocycle of \eqref{eq:lattice-cocycle} satisfies
$\varepsilon(-a,-b)=\varepsilon(a,b)$ and
$\varepsilon(\lambda,-\lambda)=(-1)^{(\lambda,\lambda)/2}$,
so this is the standard lattice unitary normalization.
Transporting the standard positive form gives
\[
H_\chi(x,y)=H_0(g^{-1}x,g^{-1}y).
\]
Here Hermitian forms are linear in the first argument.

The generator images are
\begin{align}
\phi(E_s)&=-F_s,&\phi(F_s)&=-E_s,&\phi(H_s)&=-H_s,\notag\\
\phi(E_t)&=-F_t,&\phi(F_t)&=-E_t,&\phi(H_t)&=-H_t,\notag\\
\phi(e)&=e,&\phi(f)&=f,&
\phi(v)&=-\frac{(F_s)_{(0)}(F_t)_{(0)}^{13}v}{13!}.
\label{eq:HGR-UASSUMP-v1-generator-images}
\end{align}
The affine generator images follow from $\chi(s)=1$ and
$\chi(\rho_i)=c_i$. The two axes are fixed term by term.
The seed identity is the explicit highest-to-lowest-weight calculation
in Appendix~\ref{app:HGR-UASSUMP-v1}.\calc{C02}
All nine images belong to $U$. Since $\phi$ preserves vertex modes,
translation, and the vacuum, it therefore preserves the generated
algebra $U$. Its positive invariant form restricts to a unitary
structure on $U$ \cite[Proposition 2.6 and Theorem 4.12]{DongLin}.

\paragraph{Nondegeneracy and self-duality.}
Let $B_W$ be the normalized invariant lattice bilinear form.
The character automorphism preserves it, and
\[
H_\chi(x,y)=B_W(x,\phi y).
\]
Hence $B_U=B_W|_{U\times U}$ is nondegenerate: for $x\ne0$,
$B_U(x,\phi x)=H_\chi(x,x)>0$. Different weights are orthogonal,
so this is nondegenerate in every finite-dimensional grade.
Invariance makes $x\mapsto B_U(x,-)$ an isomorphism to the restricted
contragredient $U'=\bigoplus_n U_n^*$.

\paragraph{Simplicity.}
An ideal is stable under the diagonal operator $L_0$ and therefore
graded: the projection of any finite sum of weight vectors onto a
single weight is a polynomial in $L_0$ on that sum. A proper ideal
cannot contain the vacuum, so a proper nonzero ideal $I$ has $I_0=0$.
Choose $0\ne x$ of its least weight $n>0$; then $L_1x=0$.
Indeed $L_1x\in I_{n-1}=0$. In the invariant-form identity the
factor $e^{zL_1}$ consequently fixes $x$, while $(-z^{-2})^{L_0}$
contributes $(-1)^nz^{-2n}$. Its vacuum coefficient is therefore
the scalar displayed next.
Invariance and skew symmetry give
\[
\phi(x)_{(2n-1)}x=x_{(2n-1)}\phi(x)
 =(-1)^n H_\chi(x,x)\one\ne0.
\]
The left-hand side belongs to $I_0$, a contradiction.
Thus $U$ is simple.
\end{proof}

\begin{lemma}\label{lem:unitary-restriction}
Every lattice module $V_{L+\lambda}$ restricts to a completely
reducible ordinary $U$-module. After $C_2$-cofiniteness has been
proved, this is a finite direct sum.
\end{lemma}
\begin{proof}

We work with an ordinary restriction: the inherited $L_0$ is
diagonal, bounded below, and has finite-dimensional eigenspaces.
No rationality of $U$ is being assumed here. First positivity splits
off cyclic irreducible submodules; later $C_2$-cofiniteness bounds
the number and multiplicities of those summands.

The transported lattice forms are positive and invariant for $\phi$.
The adjoint formula makes the graded orthogonal complement of any
submodule invariant. Complete reducibility follows as in
\cite[Lemma 2.5]{DongLin}: split a lowest space into irreducible
summands for its adjoint-closed zero-mode algebra, generate cyclic
modules, and split them off orthogonally. A cyclic module so obtained
is irreducible, since a proper submodule would have an invariant
orthogonal complement containing its lowest-space generator.

Once $C_2$-cofiniteness is known, $A(U)$ is finite-dimensional.
There are finitely many possible irreducible ordinary modules,
by Zhu's correspondence. Each has a fixed lowest weight, and its
multiplicity is bounded by the finite dimension of that grade in the
lattice module. The sum is therefore finite.
\end{proof}

\part{Strong Generation and \texorpdfstring{$C_2$}{C2} Cofiniteness}
\label{part:Strg_Gen_c2_cofin}

\section{Strong generation: two finite obstructions}
\label{sec:finite-input}\label{sec:strong}

Strong generation asks whether every vector is a linear combination of
normal products of derivatives of finitely many generating vectors. The definition
of $U$ only gives generation by arbitrary modes. The difference is
precisely what must be controlled here.

The useful observation is that zeroth products behave like Lie
brackets after derivatives and normal products have been removed.
Indeed, on positive-weight vectors a zeroth mode preserves their span:
\[
a_{(0)}Tb=T(a_{(0)}b),\qquad
a_{(0)}(p_{(-1)}q)=(a_{(0)}p)_{(-1)}q+p_{(-1)}(a_{(0)}q).
\]
Skew symmetry becomes antisymmetry in this quotient, and the
zeroth-mode commutator becomes Jacobi. Thus the possible new generators
are controlled by relations among iterated brackets.

We organize the low-weight vectors into finite-dimensional irreducible
$\mathfrak{sl}_2\oplus\mathfrak{sl}_2$-modules. The calculation
leaves a set of representatives in weight three, at most three new
representatives in weight four, and none in weight five. An
all-weight lemma then proves that these representatives strongly
generate $U$.

\subsection{The finite input}
All calculations use the field $K$ of \eqref{eq:coefficient-field}.
For $K$-subspaces $P,Q\subset U$, write
\[
P_{(n)}Q:=\operatorname{span}_K\{p_{(n)}q:p\in P,\ q\in Q\}.
\]
We keep a vector or subspace index separate from its mode index;
for example, $(a_i)_{(0)}$ and $(S_2)_{(n)}Q$.
Let $\mathfrak g=\mathfrak{sl}_2\oplus\mathfrak{sl}_2$, acting by zero modes.
Let $H$ be the six-dimensional space of weight-one generators, and let $S_2\subset U_2$
be the $120$-dimensional space obtained from the defining weight-two
vectors, their zero-mode lowering vectors, and their first-mode products. Write
$V_{r,j}$ for the finite-dimensional irreducible $\mathfrak g$-module
of highest weight $(r,j)$.
The $\mathfrak g$-module decomposition of $S_2$ and its ordered basis are recorded in
Appendix~\ref{app:strong-coordinates}.\calc{C03}
The defining construction includes $TH$, $H_{(-1)}H$, and $\omega_W$.
Set
\[
N_3=TS_2+H_{(-1)}S_2,\qquad S_3=N_3+(S_2)_{(0)}S_2.
\]
The saved exact basis of $S_3$ has $956$ elements.\calc{C04}
At this point $S_2,S_3$ are constructed subspaces of $U$; their equality
with the full grades will follow from strong generation.

The notation distinguishes construction from conclusion. $S_i$ is a
finite space actually generated in weight $i$; $N_i$ is the part already
made by translation and normal products from lower weights. $D_3$
is a chosen complement to $N_3$, while $D_4$ below is a coefficient
space whose lifts span the quotient and need not remain independent.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lllX@{}}
\toprule
Space&Weight&Size&Meaning\\\midrule
$H$&1&6&Affine generators\\
$S_2$&2&120&Constructed $\mathfrak g$-stable space\\
$B_2$&2&22&Affine derivatives and normal products\\
$E$&2&97&Complement to $B_2+K\omega_W$\\
$N_3$&3&634&$TS_2+H_{(-1)}S_2$\\
$D_3$&3&322&Chosen representatives of $S_3/N_3$\\
$S_3$&3&956&$N_3+(S_2)_{(0)}S_2$\\
$N_4,S_4$&4&Defined below&Normal span and one further bracket\\
$D_4$&4&3&At most three new lifts\\
$N_5$&5&Defined below&Normal span in which all next brackets lie\\
\bottomrule
\end{tabularx}
\end{center}

\begin{proposition}[Finite mode closure]\label{prop:feedback}
With $S_0=K\one$, $S_1=H$, and $S_i=0$ for $i<0$, the constructed
spaces satisfy
\[
H_{(n)}S_i\subset S_{i-n}\quad(n\ge0),\qquad
(S_2)_{(n)}S_i\subset S_{i+1-n}\quad(n\ge1),\qquad i=2,3.
\]
In particular, $L_1S_i\subset S_{i-1}$ because $\omega_W\in S_2$.
\end{proposition}
\begin{proof}[Finite calculation]
The lattice products reduce with zero residual in the stated bases.
The input and basis conventions are fixed in
Subsections~\ref{app:finite-generator-spaces}--\ref{app:ordered-s3-basis}.
Zero-mode covariance gives
$[h_{(0)},a_{(n)}]=(h_{(0)}a)_{(n)}$; applying it repeatedly transports
the highest-input checks to products involving all zero-mode lowering
vectors. Thus the verification covers the lowering inputs as well as
the highest-weight vectors.
The bases are rebuilt from their lattice generation words and each
output is reduced in complete lattice-monomial coordinates.\calc{C03}\calc{C04}
The scalar outputs and all larger modes follow from the weight grading.
\end{proof}
\subsection{What can be new in weights four and five?}
Define the normal spans
\begin{equation}\label{eq:normal-spaces}
\begin{aligned}
N_4&=TS_3+H_{(-1)}S_3+(S_2)_{(-1)}S_2,&
S_4&=N_4+(S_2)_{(0)}S_3,\\
N_5&=TS_4+H_{(-1)}S_4+(S_2)_{(-1)}S_3.
\end{aligned}
\end{equation}
In each weight, $N_i$ contains what is already built from lower
weights by derivatives and normal products. The extra term in $S_4$
allows another bracket. The key assertion is that one more bracket
adds nothing new:
\begin{equation}\label{eq:weight-five-closure}
(S_2)_{(0)}S_4\subset N_5.
\end{equation}
We prove this by writing down the Jacobi relations among these
brackets and checking that they exhaust the possible new terms.

Let $B_2$ be the $22$-dimensional affine weight-two space. Choose the
$97$-dimensional $\mathfrak g$-stable complement $E$ recorded in
Appendix~\ref{app:strong-coordinates}, so that
\[
S_2=B_2+K\omega_W+E.
\]
Use the splitting $S_3=N_3\oplus D_3$ proved in
Appendix~\ref{app:strong-coordinates}, with $\dim N_3=634$ and
$\dim D_3=322$.\calc{C05}
Let $\pi:S_3\to D_3$ be the corresponding projection and put
\begin{equation}\label{eq:beta-map}
\beta(a,b)=\pi\left(\frac{a_{(0)}b-b_{(0)}a}{2}\right),
\qquad \beta:\Lambda^2E\longrightarrow D_3.
\end{equation}
Skew symmetry and the finite mode closure give
$a_{(0)}b-\beta(a,b)\in N_3$.
Thus $D_3$ represents the quotient by derivatives and affine generator normal
products.

\begin{proposition}[The two obstruction calculations]
\label{prop:jacobi-obstructions}
The map $\beta$ is onto. There is a three-dimensional coefficient
space $D_4$ and a lift $\rho:D_4\to S_4$ such that
\[
S_4=N_4+\rho(D_4).
\]
The further zeroth products $E_{(0)}\rho(D_4)$ lie in $N_5$.
Consequently \eqref{eq:weight-five-closure} holds.
\end{proposition}
\begin{proof}
The selected bracket minor proves that $\beta$ is onto.\calc{C06} Normal-input
terms contribute only to $N_4,N_5$, by \eqref{eq:automatic-normal}.
Thus possible new generators are represented by $E\otimes D_3$ in weight four,
and by $E\otimes D_4$ in weight five.

In weight four, Jacobi gives the cyclic relations
\eqref{eq:quartic-jacobi}. Their checked rank leaves three
representatives. Exact elimination gives the lift $\rho$ and the
reduction \eqref{eq:quartic-reduction}.\calc{C06}

In weight five, take a relation $\sum_i a_i\wedge b_i\in\ker\beta$.
The vector $\sum_i (a_i)_{(0)}b_i$ is then normal. Bracketing it with
$x\in D_3$ gives zero modulo $N_5$. The zeroth-mode commutator
turns this into the rows \eqref{eq:quintic-jacobi}; their checked
full column rank kills every remaining representative.\calc{C06}

These are relations over $K$ before reduction modulo the prime.
Their nonzero minors therefore give the required quotient upper
bounds. Appendix~\ref{app:jacobi-proof} gives the projected maps
and the complete argument.
\end{proof}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lrrX@{}}
\toprule
Calculation&Columns&Rank&Conclusion\\\midrule
Bracket map&4656&322&Surjects onto $D_3$\\
Quartic valid relations&31234&31231&At most three new weight-four lifts\\
Quintic valid relations&291&291&No new weight-five lift\\
\bottomrule
\end{tabularx}
\end{center}
A nonzero minor gives a rank lower bound. Here the rows are first
proved to be relations, so that lower bound gives the complementary
upper bound on the quotient of possible new generators. Subsection~\ref{app:strong-lifts}
explains the unit minors and column coverage. In particular, the three
weight-four free columns provide representatives; no assertion of
their independence in $U$ is needed.

\subsection{Why the calculation controls every higher weight}
The calculation has closed the chosen vectors under singular actions
by $H+S_2$. To conclude, we must control actions by the newly added
vectors as well. Each of them is a bracket of a weight-two vector with
a lower-weight expression. This is the triangular form used below.
We use the standard normal-product and mode identities
\cite[Section 2]{DeSoleKac}.

There is one additional closure step between the zeroth-mode calculation
and the lemma. For $a\in S_2$, $x\in S_4$,
\[
2a_{(1)}x=L_1(a_{(0)}x)-a_{(0)}L_1x-(L_1a)_{(0)}x.
\]
Its terms lie in $S_4$, using $a_{(0)}x\in N_5$ and
$L_1N_5\subset S_4$. Further $L_1$ commutators recover mode two,
but the coefficient of mode three is zero at that step. The $L_2$
identity recovers mode three, and then $L_1$ recovers mode four.
Subsection~\ref{app:positive-mode-recovery} gives each term and output
space. This is why the lemma has closure under every singular
$H+S_2$ action, rather than just the zeroth actions.

\begin{lemma}[Triangular strong generation]\label{lem:triangular}
Let $A\subset G$ be finite homogeneous positive-weight sets in a
nonnegatively graded vertex algebra, with vacuum space $K\one$.
Let $\mathcal N(G)$ span all parenthesized normal products of
arbitrary derivatives of members of $G$, together with the vacuum.
Suppose the following conditions hold.
\begin{enumerate}
\item $a_{(n)}g\in\mathcal N(G)$ for $a\in A$, $g\in G$, $n\ge0$;
\item Every $g\in G\setminus A$ of weight $d$ is a normal expression
in smaller-weight generators plus terms $a_{(0)}b$, where
$a\in A$, $\mathrm{wt}(a)\ge2$, and $b$ is a normal expression of
weight $d-\mathrm{wt}(a)+1<d$ in smaller-weight generators.
\end{enumerate}
Then $\mathcal N(G)$ is a vertex subalgebra strongly generated by $G$.
\end{lemma}
\begin{proof}
Write $N=\mathcal N(G)$. The zeroth modes of $A$ preserve $N$:
they commute with $T$, are derivations of normal products, and
preserve the generators by hypothesis 1.

If singular closure failed, choose homogeneous normal expressions
$x,y$ with $x_{(n)}y\notin N$, $n\ge0$, and smallest ordered pair
$(\mathrm{wt}(x)+\mathrm{wt}(y),\mathrm{wt}(x))$.

This is a well-founded lexicographic order on positive integers:
we first decrease total input weight, and only when it is unchanged
decrease the weight of the first input. For instance, a singular-product correction
$(x_{(j)}p)_{(n-1-j)}q$ from a normal second input has total outer
input weight $\mathrm{wt}(x)+\mathrm{wt}(p)+\mathrm{wt}(q)-j-1$,
strictly less than the original total. The remaining term is
a normal product of already controlled expressions.

Delete vacuum factors. The derivative and normal-product identities
reduce both inputs to generators: every singular-product correction has smaller
total input weight. Appendix~\ref{app:triangular-proof} gives the
expansions. A first input in $A$ is now covered by hypothesis 1.

For another generator, hypothesis 2 leaves a bracket $a_{(0)}b$
with $\mathrm{wt}(b)<\mathrm{wt}(a_{(0)}b)$. Its action is
\[
(a_{(0)}b)_{(n)}y
 =a_{(0)}(b_{(n)}y)-b_{(n)}(a_{(0)}y).
\]
The nested product $b_{(n)}y$ in the first term has smaller total input weight,
and the outer $a_{(0)}$ preserves $N$. In the second term, total
input weight is unchanged but the first input is the smaller $b$.
Both terms contradict minimality. Thus $N$ is a vertex subalgebra.

The conformal-weight filtration, with differentiation of degree zero,
then rewrites its normal expressions into the usual right-nested
form. Appendix~\ref{app:triangular-proof} gives this final step too.
\end{proof}

Apply the lemma with $A$ a basis of $H+S_2$, and add a basis of $D_3$
and the three lifts $\rho(D_4)$ to obtain $G$.
The definitions of $S_3,S_4$ give the triangular expressions.
Proposition~\ref{prop:feedback} and
\eqref{eq:weight-five-closure} control zeroth products.
The Virasoro commutators in Appendix~\ref{app:strong-coordinates}
recover all positive $S_2$-modes on $S_4$; affine modes are already
controlled by the definitions. Thus hypothesis 1 holds.
All these vectors lie in $U$, and $A$ contains the defining generators,
so $\mathcal N(G)=U$.

\begin{theorem}\label{thm:strong}
The VOA $U$ is strongly generated in weights at most four, by at most
$429$ generators: $6$ of weight one, $98$ of weight two, $322$ of weight
three, and $3$ of weight four. Moreover,
$U_1=H$, $U_2=S_2$, and $U_3=S_3$.
\end{theorem}
\begin{proof}
The preceding application proves strong generation.\calc{C06} Omit the $22$
affine weight-two vectors, which are derivatives and normal products
of affine generators. The count is
$6+(120-22)+322+3=429$: affine generators, the remaining weight-two
representatives, the weight-three complement, and the three
weight-four lifts. These are upper bounds on a strong generating
list, not a minimality assertion. Since
their normal expressions of weights one, two, and three lie in the
constructed $H,S_2,S_3$, those spaces are the full grades.
\end{proof}

In particular, the vacuum character begins
\[
\operatorname{ch}_U(\tau)
 =q_\tau^{-1/3}\bigl(1+6q_\tau+120q_\tau^2+956q_\tau^3+O(q_\tau^4)\bigr),\qquad q_\tau=e^{2\pi i\tau}.
\]
These dimensions agree with the central-charge-eight character
possibility in \cite{EG11}; the strong-generation
argument establishes them directly from the defining vectors.

\section{\texorpdfstring{$C_2$}{C2}-cofiniteness: the classical quotient is supported at a point}
\label{sec:c2}

Here $C_2(U)=\operatorname{span}_{\mathbb C}\{a_{(-2)}b:a,b\in U\}$.
Translation satisfies $Ta=a_{(-2)}\one$, so every derivative lies
in this subspace. Unlike Zhu's later star product, the product of
classes below is commutative and records only normal multiplication.

The $C_2$ quotient is the commutative Poisson algebra
\[
R_U=U/C_2(U),\qquad [a][b]=[a_{(-1)}b],\qquad
\{[a],[b]\}=[a_{(0)}b].
\]
Derivatives vanish in this quotient. Strong generation has already
made $R_U$ finitely generated. We need only show that its
positive-weight generators are nilpotent, rather than compute the
whole quotient. After affine integrability removes the weight-one generators and
the nontrivial irreducible $\mathfrak g$-summands, the only new input is two square
identities for the coset invariant vectors. We will prove that the reduced
algebra is $\mathbb C$: the associated variety is a single point.

The nilradical $\mathfrak n$ is a Poisson ideal. This follows from
an elementary fact: every derivation $D$ in characteristic zero
preserves nilpotence. If $x^N=0$, the Leibniz expansion gives
\[
0=D^N(x^N)=N!(Dx)^N+x y
\]
for some $y$. Every term except the one differentiating each factor
once contains an undifferentiated $x$. Hence $(Dx)^{N^2}=0$.
Apply this with the derivations $D=\{a,-\}$
\cite[Corollary 2.4.2]{Arakawa}.

\begin{lemma}\label{lem:c2-nil}
The classes of $H,S_2,S_3,S_4$ lie in $\mathfrak n$.
\end{lemma}
\begin{proof}
Pass to the reduced Poisson algebra
$\overline R=R_U/\mathfrak n$, and write $\overline a$ for the
image of a vector. We show that every positive-weight strong
generator has zero image.

For an affine raising generator at level $k$, integrability gives
$E_{(-1)}^{k+1}\one=0$, so $\overline E=0$. The Weyl action gives
$\overline F=0$, and $\{\overline E,\overline F\}=\overline H$
gives the Cartan affine generator. Thus every affine generator vanishes in
$\overline R$.

Let $\mathfrak g=\mathfrak{sl}_2\oplus\mathfrak{sl}_2$. For a
nontrivial finite-dimensional irreducible $\mathfrak g$-module $M$,
the submodule $\mathfrak gM$ is nonzero, so $M=\mathfrak gM$.
The same equality holds for finite direct sums of these modules.
Every vector in such a sum is therefore a sum of zero-mode images
of the weight-one generators. In $\overline R$, this action is the
Poisson bracket with their images, which are zero. Thus all these
vectors vanish in $\overline R$, as do derivatives and products
of the weight-one generators. The only weight-two images still to consider are the two
coset invariant vectors $\overline e,\overline f$.

The axis certificate gives complete lattice-vector equalities
\begin{equation}\label{eq:axis-nilpotence-input}
e_{(-1)}e,\ f_{(-1)}f
 \ \in\ TS_3+H_{(-1)}S_3+\mathcal I,
\end{equation}
where $\mathcal I$ is spanned by invariant normal products of pairs
of nontrivial irreducible $\mathfrak g$-modules in $S_2$. Every term on the right
vanishes in $\overline R$. Consequently
$\overline e^{\,2}=\overline f^{\,2}=0$. The algebra is reduced,
so $\overline e=\overline f=0$. These two identities suffice;
the certificate also checks $e_{(-1)}f$ in the same span.
Subsection~\ref{app:coset-square-method} explains the construction
and exact reduction of the $310$ candidate columns. The actual
coefficient witnesses and the independent replay are linked by
\textsf{C07}.\calc{C07}

Finally, $S_3$ and $S_4$ are built from $H$ and $S_2$ by translation,
normal products, and zeroth products. These become zero,
multiplication, and Poisson brackets in $\overline R$.
Their images therefore vanish too. This proves the lemma and
$\overline R=\mathbb C$.
\end{proof}

The preceding argument proves nilpotence of the classes; it does not
require $e$ or $f$ themselves to belong to $C_2(U)$, nor one uniform
nilpotence exponent. Finitely many strong generators permit finitely
many individual exponents, which is exactly what the next proof uses.

\begin{theorem}\label{thm:c2}
The VOA $U$ is $C_2$-cofinite.
\end{theorem}
\nopagebreak[4]
\begin{proof}
By Theorem~\ref{thm:strong}, the classes $x_1,\ldots,x_m$ of a finite
strong generating set generate $R_U$ as a commutative algebra
\cite[Corollary 2.6.2]{Arakawa}. By Lemma~\ref{lem:c2-nil}\calc{C07}, choose
$N_i$ with $x_i^{N_i}=0$. There is a surjection
\[
\mathbb C[X_1,\ldots,X_m]/(X_1^{N_1},\ldots,X_m^{N_m})\longrightarrow R_U.
\]
The source is spanned by the finitely many monomials with
$0\le a_i<N_i$. Hence $R_U$ is finite-dimensional.
\end{proof}

\part{Semisimplicity of the Zhu algebra}
\label{part:Zhu_ss}

We prove semisimplicity of $A(U)$ through four reductions.
\begin{enumerate}
\item Choose $22$ Zhu generators adapted to the Lie algebra $\mathfrak g=\mathfrak{sl}_2\oplus\mathfrak{sl}_2$.
\item Use the affine extension by an invertible module $\mathcal A\subset\mathcal A^+\subset U$ to obtain a finite block decomposition.
\item Take the highest-weight corner $D=e_{\rm Z}A(U)e_{\rm Z}$, where $e_{\rm Z}$ is the image in $A(U)$ of the chosen affine idempotent. This full corner is Morita equivalent to $A(U)$.
\item Express the corner generators as normalized highest-weight matrices, convert the VOA relations into path-algebra relations, and prove that the resulting presentation is semisimple.
\end{enumerate}

\section{Zhu algebra generators and reduction}

\subsection{Definition and identities}

For completeness, we recall the definition of the Zhu algebra and
establish a set of $22$ generators of $A(U)$: the six affine generator classes
corresponding to
$\mathfrak g=\mathfrak{sl}_2\oplus\mathfrak{sl}_2$, together with
the classes of sixteen $\mathfrak g$-highest-weight vectors in $S_2$.

\begin{definition}[Zhu algebra]\label{def:zhu-algebra}
For a homogeneous vector $a\in U$ of conformal weight $d$ and
$b\in U$, define
\begin{equation}\label{eq:zhu-products}
a*b=\sum_{j=0}^d\binom dj a_{(j-1)}b,
\qquad
a\circ b=\sum_{j=0}^d\binom dj a_{(j-2)}b,
\end{equation}
and extend these operations bilinearly.
Let $O(U)$ be the linear span of all $a\circ b$.
The \emph{Zhu algebra} is
\[
A(U)=U/O(U),
\]
with the associative product induced by $*$ and identity
$[\mathbf 1]$. We write $[a]$ for the class of $a$ in $A(U)$.
The construction and associativity are established in
\cite[Definition 2.1.2 and Theorem 2.1.1]{Zhu}.
\end{definition}

The notation $[a]$ in this part always means a Zhu class. The circle
relations remove precisely the vectors acting trivially on lowest
spaces, and the star product models composition there. Its lower-mode
terms distinguish it from the commutative $C_2$ product.

The Zhu algebra records the action of the operators $o_M(a)$ on lowest spaces.
On the lowest space $M_h$ of an ordinary module $M$, a homogeneous
vector $a$ of weight $d$ acts through
\begin{equation}\label{eq:zhu-lowest-action}
o_M(a)=a_{(d-1)}|_{M_h}.
\end{equation}
These operators satisfy
\[
o_M(a*b)=o_M(a)o_M(b),
\qquad
o_M(O(U))=0,
\]
and hence define an $A(U)$-module structure on $M_h$
\cite[Theorem 2.1.2]{Zhu}.
Zhu's correspondence says that simple lowest spaces determine
simple generated modules up to isomorphism
\cite[Section 2.2]{McRae}. This correspondence does not require
rationality of $U$.

\paragraph{General Zhu identities.}
Let $T=L_{-1}$ denote the translation operator.
For homogeneous vectors $u,v\in U$, with $d=\mathrm{wt}(u)$,
the definition of the Zhu product gives
\begin{equation}\label{eq:zhu-general-product}
[u]*[v]
=
\sum_{j\geq 0}\binom dj [u_{(j-1)}v];
\end{equation}
see \cite[Definition 2.1.2, equation (2.1.1)]{Zhu}.
The translation and commutator identities are
\begin{align}
[Tu]&=-d[u],
\label{eq:zhu-translation}\\
[u]*[v]-[v]*[u]
&=
\sum_{j\geq 0}\binom{d-1}{j}[u_{(j)}v].
\label{eq:zhu-general-commutator}
\end{align}
Equation~\eqref{eq:zhu-translation} is
\cite[Lemma 2.1.1]{Zhu}, which states that
$Tu+L_0u\in O(U)$.
Equation~\eqref{eq:zhu-general-commutator} is the mode
expansion of \cite[Lemma 2.1.3, equation (2.1.4)]{Zhu}.
All sums are finite by truncation.

\paragraph{Specialization to affine generators and weight-two vectors.}
Let $x\in U$ be homogeneous. The following specializations
are the formulas used in the later relation conversion:
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Operation&Class in $A(U)$\\\midrule
Translation&$[Tx]=-\mathrm{wt}(x)[x]$\\
Affine generator normal product&$[h_{(-1)}x]=[x]*[h]$\\
Weight-two zeroth product&$[a_{(0)}x]=[a]*[x]-[x]*[a]-[a_{(1)}x]$\\
Weight-two normal product&$[a_{(-1)}x]=[a]*[x]-2[a_{(0)}x]-[a_{(1)}x]$\\
\bottomrule
\end{tabularx}
\end{center}
The last terms are genuine corrections in the same algebra; they
are retained in Subsection~\ref{app:zhu-conversion}.

For an affine generator $h\in H$, we have $\mathrm{wt}(h)=1$.
Equations~\eqref{eq:zhu-general-product} and
\eqref{eq:zhu-general-commutator} therefore become
\[
[h]*[x]=[h_{(-1)}x]+[h_{(0)}x],
\qquad
[h]*[x]-[x]*[h]=[h_{(0)}x].
\]
Consequently,
\begin{align}
[h_{(-1)}x]
&=[h]*[x]-[h_{(0)}x],
\label{eq:zhu-affine-normal}\\
[h_{(0)}x]
&=[h]*[x]-[x]*[h].
\label{eq:zhu-affine-commutator}
\end{align}
In particular, affine generator zeroth products become commutators
in $A(U)$.

For $a\in S_2$, we have $\mathrm{wt}(a)=2$.
The same general identities now give
\begin{align*}
[a]*[x]
&=[a_{(-1)}x]+2[a_{(0)}x]+[a_{(1)}x],\\
[a]*[x]-[x]*[a]
&=[a_{(0)}x]+[a_{(1)}x].
\end{align*}
Rearranging yields the two formulas needed below:
\begin{align}
[a_{(0)}x]
&=[a]*[x]-[x]*[a]-[a_{(1)}x],
\label{eq:zhu-generators}\\
[a_{(-1)}x]
&=[a]*[x]-2[a_{(0)}x]-[a_{(1)}x].
\label{eq:zhu-weight-two-normal}
\end{align}

\subsection{Why weight one and two suffice}

Let $z_0,\ldots,z_{15}$ be the ordered highest-weight vectors
of $S_2$ used in calculation C03. The vectors $z_0,\ldots,z_{15}$ are listed
explicitly, with the certificate ordering and normalizations, in
Appendix~\ref{app:z-highest-vectors}. For example,
\[
z_0=TE_s,\qquad
z_1=(H_s)_{(-1)}H_s,\qquad
z_5=TE_t,
\]
and the certificate-normalized seed is
\[
z_9=e^{\beta_1}
+\left(\frac{11}{10}-\frac{3\theta^2}{40}\right)e^{\beta_2}
-\left(\frac{\theta^3}{32}+\frac{3\theta}{8}\right)e^{\beta_3}.
\]
The certificate constructs an ordered basis of $S_2$ by exact lattice
mode products and normalization at coordinate pivots over $K$. It then obtains
the $z_a$ by exact row reduction of the simultaneous equations
$(E_s)_{(0)}z=(E_t)_{(0)}z=0$ in each Cartan-weight subspace;
the precise normalization procedure is given in
Appendix~\ref{app:zgen-calculation}.
Their zero-mode lowering vectors span $S_2$.\calc{C03}

The sixteen labels count highest-weight representatives. Applying
the zero-mode lowering operators spans their irreducible $\mathfrak g$-modules. Together with the six affine generators they
give an associative generating list, not a minimality claim. In
particular this count is different from the $429$ strong generators:
the next proof expresses the Zhu classes of the weight-three and
weight-four strong generators using weight-one and weight-two classes.

\begin{proposition}[Twenty-two Zhu generators]
\label{prop:twenty-two-generators}
The Zhu algebra $A(U)$ is generated by the six affine generator classes
\[
[E_s],\ [F_s],\ [H_s],\ [E_t],\ [F_t],\ [H_t]
\]
and the sixteen highest-weight classes
\[
[z_0],\ldots,[z_{15}].
\]
Equivalently,
\begin{equation}\label{eq:twenty-two-generators}
A(U)=
\left\langle
[E_s],[F_s],[H_s],[E_t],[F_t],[H_t],
[z_0],\ldots,[z_{15}]
\right\rangle_{\mathrm{alg}}.
\end{equation}
\end{proposition}

\begin{proof}
Let $\mathscr B\subset A(U)$ be the unital subalgebra generated
by the classes of $H$ and $S_2$.
Recall the defining formulas for the next two spaces:
\begin{equation}\label{eq:zhu-recalled-spaces}
\begin{aligned}
S_3&=TS_2+H_{(-1)}S_2+(S_2)_{(0)}S_2,\\
S_4&=TS_3+H_{(-1)}S_3+(S_2)_{(-1)}S_2+(S_2)_{(0)}S_3.
\end{aligned}
\end{equation}
The second formula is the definition in
\eqref{eq:normal-spaces}, with $N_4$ expanded.
The finite mode closure of Proposition~\ref{prop:feedback}
gives, in particular,
\begin{equation}\label{eq:zhu-required-closure}
H_{(0)}S_i\subset S_i,
\qquad
(S_2)_{(1)}S_i\subset S_i,
\qquad i=2,3.
\end{equation}

First consider $S_3$.
Equation~\eqref{eq:zhu-translation} puts the classes of $TS_2$
in $\mathscr B$.
Equation~\eqref{eq:zhu-affine-normal}, together with
$H_{(0)}S_2\subset S_2$, does the same for $H_{(-1)}S_2$.
Finally, \eqref{eq:zhu-generators} expresses the class of
$a_{(0)}b$, for $a,b\in S_2$, as a commutator of classes in
$\mathscr B$ minus $[a_{(1)}b]$.
The correction lies in $\mathscr B$ because
$a_{(1)}b\in S_2$.
The first line of \eqref{eq:zhu-recalled-spaces} therefore
shows that $[S_3]\subset\mathscr B$.

Now consider $S_4$.
The same identities, using $[S_3]\subset\mathscr B$ and
\eqref{eq:zhu-required-closure}, put the classes of
$TS_3$, $H_{(-1)}S_3$, and $(S_2)_{(0)}S_3$ in $\mathscr B$.
For the remaining summand, \eqref{eq:zhu-weight-two-normal}
expresses $[a_{(-1)}b]$, with $a,b\in S_2$, in terms of
$[a]*[b]$, $[a_{(0)}b]$, and $[a_{(1)}b]$.
All three terms already belong to $\mathscr B$.
Hence $[S_4]\subset\mathscr B$.

By Theorem~\ref{thm:strong}, $U$ has a strong generating set
contained in $H+S_2+S_3+S_4$.
The classes of a strong generating set generate the Zhu algebra.

To see this directly, replace a derivative using
$[Ta]=-\mathrm{wt}(a)[a]$, and replace a normal product by the
star product minus its nonnegative-mode terms. Those correction
vectors have lower total conformal weight. Induction on that weight
therefore expresses every normal word as a polynomial in the strong
generator classes.
Since all these classes lie in $\mathscr B$, we obtain
$\mathscr B=A(U)$.

It remains to reduce the classes of $S_2$ to the sixteen
highest-weight classes.
Repeated application of
\eqref{eq:zhu-affine-commutator} gives
\[
\bigl[(F_s)_{(0)}^p(F_t)_{(0)}^q z_i\bigr]
=
\operatorname{ad}([F_s])^p
\operatorname{ad}([F_t])^q[z_i],
\]
where $\operatorname{ad}(u)(v)=u*v-v*u$.
The zero-mode lowering vectors of the $z_i$ span $S_2$, so every
class in $[S_2]$ belongs to the algebra generated by the six
affine generator classes and $[z_0],\ldots,[z_{15}]$.
These $22$ classes therefore generate $A(U)$.
\end{proof}

Consequently, irreducibility and homomorphisms of lowest spaces
can be checked against a fixed set of $22$ matrices.

\section{An affine extension makes the Zhu problem smaller}
\label{sec:affine-corner}

The $22$ generators still act on large irreducible $\mathfrak g$-modules. A rational
affine extension supplies matrix units that remove this repeated
$\mathfrak g$-module structure. Keeping one highest line in each source block
produces a full Morita corner: it retains every simple module and
every possible radical, while greatly reducing the matrix sizes.

\subsection{Finding the invertible affine module inside \texorpdfstring{$U$}{U}}
Put
\[
w=(s+t)/2=(1,1,3,5,5,9,7,4),\qquad (w,w)=20.
\]
Write $v'=u_1+\gamma_2u_2+\gamma_3u_3$, with the nonzero
coefficients of \eqref{eq:theta-seed}. The three seed lattice vectors have
pairwise inner product two, and $\beta_1+\beta_2+\beta_3=w+s$.
In $(e^a)_{(n)}e^b$, the required Heisenberg degree is
$-n-1-(a,b)$. The mode $-3$ therefore keeps only distinct seed
pairs, with no Heisenberg-mode factors. The next mode, $-5$, keeps only the
third distinct lattice vector. This leaves the six orders of the same
triple. Finally $(F_s)_{(2)}$ removes $s$, again without Heisenberg-mode factors.
The cocycle gives the same final sign, $+1$, in all six terms, so
\[
(F_s)_{(2)}\bigl(v'_{(-5)}(v'_{(-3)}v')\bigr)
 =6\gamma_2\gamma_3 e^w\ne0.
\]
Thus $e^w\in U$.

The intermediate conformal weights are $6$, $12$, and $10$:
for homogeneous vectors,
$\mathrm{wt}(a_{(n)}b)=\mathrm{wt}(a)+\mathrm{wt}(b)-n-1$.
Thus the final vector has exactly the weight $(w,w)/2$ of the pure
exponential. The Heisenberg-degree calculation explains why no
unseen Heisenberg terms accompany it; Subsection~\ref{app:cubic-seed}
checks every surviving order.
Appendix~\ref{app:affine-source} records the
cocycle check and the original exact coefficient.\calc{C10}

The Cartan eigenvalues show that $e^w$ is affine highest of type
$(1,39)$. Its affine Sugawara weight is
\[
h_{\mathcal A}(r,j)=\frac{r(r+2)}{12}+\frac{j(j+2)}{164},
\qquad h_{\mathcal A}(1,39)=10=\mathrm{wt}(e^w).
\]
Thus $L_0^Ce^w=0$.\calc{C10}

\begin{proposition}\label{prop:double-commutant}
For $C=\Com(\mathcal A,U)$, the double commutant is the actual
extension by an invertible module
\begin{equation}\label{eq:actual-affine-plus}
\Com(C,U)=\mathcal A^+=\mathcal A\oplus J_{(1,39)}.
\end{equation}
It is rational and regular.
\end{proposition}
\begin{proof}
First, $L_0^C$ has nonnegative eigenvalues. On the multiplicity
space of an affine highest weight, $L_0^C$ equals the total $L_0$
minus the fixed affine lowest weight, so its spectrum is discrete
and bounded below. The affine modes commute with $L_0^C$.
A vector $x$ of least $L_0^C$-eigenvalue is killed by $L_1^C$, and
$\|L_{-1}^Cx\|^2=2\langle L_0^Cx,x\rangle$ excludes a negative
least eigenvalue. On the zero eigenspace, the same identity gives
$L_{-1}^Cx=0$. For $c\in C$, all sufficiently large nonnegative modes act by zero on $x$;
descending with $[L_{-1}^C,c_{(n)}]=-n c_{(n-1)}$ shows that all
nonnegative modes act by zero on $x$. Conversely, the commutant condition
for $\omega_C$ forces $L_0^Cx=0$. Hence the zero eigenspace is
exactly $\Com(C,U)$.

It remains to identify the affine summands in this zero eigenspace.
There are two separate restrictions: the affine lowest weight must
be an integer, and a highest lattice vector at that weight must realize
the required Cartan eigenvalues with no excess norm.

Its affine highest weights must have integral $h_{\mathcal A}(r,j)$,
with $r=0,1$ and $0\le j\le39$. Reduction modulo $41$ leaves
$j=0,39$; checking $r$ leaves only $(0,0)$ and $(1,39)$.
The vacuum multiplicity is one. A lattice vector with Cartan eigenvalues $(1,39)$ has orthogonal projection $w$ onto
$\operatorname{span}\{s,t\}$. Its norm is at least $20$, with equality
only for $w$. At total weight ten the remaining Heisenberg degree is zero.
Thus the $(1,39)$ highest-weight multiplicity is also one, supplied
by \eqref{eq:affine-extension-witness}.

The module $J_{(1,39)}$ is an order-two invertible module of integral
weight ten. For rationality use \cite[Theorem~4.5 and Proposition~5.1]{DLMcurrents}.
The base $\mathcal A$ is rational, the group of summands has order two,
and the nontrivial summand is the tensor product of the two affine
invertible modules obtained by the Cartan shifts $H_s/2,H_t/2$.
Their zero modes are semisimple with integral eigenvalues on
$\mathcal A$, and their tensor product has integral lowest weight ten,
as already checked. The actual inherited multiplication provides the
VOA extension required by that theorem.
Finally $\mathcal A$ is regular and has the same Sugawara conformal
vector as $\mathcal A^+$. Hence \cite[Proposition~3.4]{DLM} upgrades
the rational extension to a regular one. These are properties of
the affine extension, before rationality of $U$ is known.
\end{proof}

There is a conformal-vector issue to check before using its matrix
algebra inside $A(U)$. The inclusion does not send the affine
Sugawara vector to $\omega_U$. What matters for the Zhu formulas,
however, is the weight and translation of each vector in the included
algebra. The double-commutant condition makes their coset contributions
zero, as the following proof shows.

\begin{proposition}[The homomorphism of Zhu algebras]
\label{prop:affine-zhu-map}
The inclusion \(\iota\colon\mathcal A^+\hookrightarrow U\)
induces a unital homomorphism of associative algebras
\[
\Phi\colon A(\mathcal A^+)\longrightarrow A(U),
\qquad
[a]_{\mathcal A^+}\longmapsto[a]_U.
\]
\end{proposition}

\begin{proof}
The coset conformal vector
\[
\omega_C=\omega_U-\omega_{\mathcal A}
\]
belongs to \(C\). For \(a\in\mathcal A^+=\Com(C,U)\),
the commutant condition gives
\[
c_{(n)}a=0
\qquad(c\in C,\ n\geq0).
\]
Applying this to \(c=\omega_C\), and writing
\(L_n^C=(\omega_C)_{(n+1)}\), gives
\[
L_{-1}^Ca=0,
\qquad
L_0^Ca=0.
\]
Consequently,
\[
L_0^Ua=L_0^{\mathcal A^+}a,
\qquad
T_Ua=T_{\mathcal A^+}a.
\]
Thus the conformal grading and translation on
\(\mathcal A^+\) agree with those inherited from \(U\).

The vertex operators on \(\mathcal A^+\) are also inherited
from \(U\). Hence, for homogeneous \(a\in\mathcal A^+\)
of common conformal weight \(d\), and \(b\in\mathcal A^+\),
the defining Zhu products satisfy
\[
\begin{aligned}
a*_{\mathcal A^+}b
 &=\sum_{j=0}^{d}\binom dj a_{(j-1)}b
  =a*_Ub,\\
a\circ_{\mathcal A^+}b
 &=\sum_{j=0}^{d}\binom dj a_{(j-2)}b
  =a\circ_Ub.
\end{aligned}
\]
Since \(O(\mathcal A^+)\) is spanned by these circle products,
\[
\iota\bigl(O(\mathcal A^+)\bigr)\subseteq O(U).
\]
The inclusion therefore descends to the stated map
\[
\Phi\colon
\mathcal A^+/O(\mathcal A^+)\longrightarrow U/O(U).
\]
The equality of star products proves that \(\Phi\) preserves
multiplication, and the common vacuum gives
\(\Phi([\mathbf1]_{\mathcal A^+})=[\mathbf1]_U\).
\end{proof}

\subsection{The \texorpdfstring{$\fr{g}$}{g}-module structure of \texorpdfstring{$A(\mathcal{A}^+)$}{A(A+)}}

\begin{definition}[Module notation]
\label{def:affine-source-modules}

These are modules for the regular affine extension. They supply a
coordinate system for the subsequent Zhu calculation, not yet a list
of ordinary $U$-modules.

Let
\[
\mathfrak g=\mathfrak{sl}_2\oplus\mathfrak{sl}_2,
\]
with the two ideals corresponding, respectively, to the
affine factors of levels $1$ and $39$.

Let $V(m)$ denote the simple finite-dimensional
$\mathfrak{sl}_2$-module of highest weight $m$, and set
\[
V(r,j):=V(r)\otimes V(j),
\qquad
\dim V(r,j)=(r+1)(j+1).
\]
The two ideals of $\mathfrak g$ act on the respective
tensor factors.

Let $L_k(m)$ denote the simple
$L_k(\mathfrak{sl}_2)$-module with finite highest weight
$m$, where $0\le m\le k$. Put
\[
\mathcal L_{r,j}:=L_1(r)\otimes L_{39}(j),
\qquad
r\in\{0,1\},\quad 0\le j\le39.
\]
These are the simple $\mathcal A$-modules. Their least
$L_0$-eigenvalues and corresponding eigenspaces are
\[
h_{\mathcal A}(r,j)
=
\frac{r(r+2)}{12}+\frac{j(j+2)}{164},
\qquad
(\mathcal L_{r,j})_{h_{\mathcal A}(r,j)}
\cong V(r,j).
\]
Write $\boxtimes_{\mathcal A}$ for the tensor product
in the category of ordinary $\mathcal A$-modules.
\end{definition}

\begin{lemma}[Simple modules of the extension]
\label{lem:affine-extension-simple-modules}
The module $\mathcal L_{r,j}$ induces an ordinary
$\mathcal A^+$-module precisely when $r+j$ is even.
Its induced module is then simple.

A complete set of pairwise nonisomorphic simple
ordinary $\mathcal A^+$-modules is
\[
M_t:=\mathcal A^+\boxtimes_{\mathcal A}\mathcal L_{0,t},
\qquad
t\in I:=\{0,2,\ldots,38\}.
\]
Their restrictions satisfy
\begin{equation}
\label{eq:affine-extension-module-restrictions}
M_t\big|_{\mathcal A}
\cong
\mathcal L_{0,t}\oplus\mathcal L_{1,39-t}.
\end{equation}
Thus the twenty modules correspond to the orbits
$\{(0,t),(1,39-t)\}$.
\end{lemma}

\begin{proof}
The module $J:=\mathcal L_{1,39}$ is invertible of
order two, and
\[
J\boxtimes_{\mathcal A}\mathcal L_{r,j}
\cong
\mathcal L_{1-r,39-j}.
\]
Its least $L_0$-eigenvalue is $10$. The induction
criterion for this extension
\cite{DLMcurrents,HKL} therefore reduces to
\[
h_{\mathcal A}(1-r,39-j)-h_{\mathcal A}(r,j)
\in\mathbb Z.
\]
The difference is
\[
10-\frac{r+j}{2},
\]
so the criterion is equivalent to $r+j$ being even.

No simple affine module is fixed by tensoring with
$J$, since $r\ne1-r$ for $r\in\{0,1\}$. The extension
induction theorem consequently gives one simple
ordinary module for each orbit satisfying this
criterion, and every simple ordinary extension
module arises in this way. Each orbit has a unique
representative $(0,t)$ with $t$ even, giving the
stated list and restriction formula.
\end{proof}

\begin{definition}[Lowest spaces and block labels]
\label{def:affine-source-blocks}
For $t\in I$, define
\[
h_t
=
\min\{h_{\mathcal A}(0,t),h_{\mathcal A}(1,39-t)\},
\qquad
T_t:=(M_t)_{h_t},
\qquad
\mathcal B_t:=\End_{\mathbb C}(T_t).
\]
The index $t$ labels the source block $\mathcal B_t$.
\end{definition}

\begin{lemma}[Decomposition of the lowest spaces]
\label{lem:affine-source-lowest-spaces}
The zero modes of the six weight-one generators give
the following $\mathfrak g$-module decomposition:
\[
T_t\cong
\begin{cases}
V(0,t),&t=0,2,\ldots,18,\\[2pt]
V(0,20)\oplus V(1,19),&t=20,\\[2pt]
V(1,39-t),&t=22,24,\ldots,38.
\end{cases}
\]
\end{lemma}

\begin{proof}
The least eigenvalues of the two affine summands in
\eqref{eq:affine-extension-module-restrictions}
differ by
\[
h_{\mathcal A}(1,39-t)-h_{\mathcal A}(0,t)
=
10-\frac t2.
\]
The first summand therefore has smaller least
eigenvalue when $t<20$, and the second when $t>20$.
Their least eigenvalues coincide only when $t=20$.

Vectors of positive grade in each affine summand have strictly
greater eigenvalue than the least eigenvalue of
their summand. Hence the least eigenspace of $M_t$
is the least eigenspace of the smaller summand,
or the direct sum of both least eigenspaces in
the equality case.
\end{proof}

The following table records the $\mathfrak g$-module structures used in the next section.
\begin{longtable}{ccl}
\caption{The twenty source blocks and their simple
modules restricted to $\mathfrak g$.}
\label{tab:affine-source-blocks}\\
\toprule
$t$ & $T_t$ as a $\mathfrak g$-module & $\mathcal B_t$\\
\midrule
\endfirsthead
\toprule
$t$ & $T_t$ as a $\mathfrak g$-module & $\mathcal B_t$\\
\midrule
\endhead
\bottomrule
\endfoot
$0$  & $V(0,0)$  & $\mathbb C$\\
$2$  & $V(0,2)$  & $M_3(\mathbb C)$\\
$4$  & $V(0,4)$  & $M_5(\mathbb C)$\\
$6$  & $V(0,6)$  & $M_7(\mathbb C)$\\
$8$  & $V(0,8)$  & $M_9(\mathbb C)$\\
$10$ & $V(0,10)$ & $M_{11}(\mathbb C)$\\
$12$ & $V(0,12)$ & $M_{13}(\mathbb C)$\\
$14$ & $V(0,14)$ & $M_{15}(\mathbb C)$\\
$16$ & $V(0,16)$ & $M_{17}(\mathbb C)$\\
$18$ & $V(0,18)$ & $M_{19}(\mathbb C)$\\
$20$ & $V(0,20)\oplus V(1,19)$ & $M_{61}(\mathbb C)$\\
$22$ & $V(1,17)$ & $M_{36}(\mathbb C)$\\
$24$ & $V(1,15)$ & $M_{32}(\mathbb C)$\\
$26$ & $V(1,13)$ & $M_{28}(\mathbb C)$\\
$28$ & $V(1,11)$ & $M_{24}(\mathbb C)$\\
$30$ & $V(1,9)$  & $M_{20}(\mathbb C)$\\
$32$ & $V(1,7)$  & $M_{16}(\mathbb C)$\\
$34$ & $V(1,5)$  & $M_{12}(\mathbb C)$\\
$36$ & $V(1,3)$  & $M_8(\mathbb C)$\\
$38$ & $V(1,1)$  & $M_4(\mathbb C)$\\
\end{longtable}

\begin{remark}[The exceptional block]
\label{rem:affine-exceptional-block}
Only the simple Zhu module $T_{20}$ becomes
reducible upon restriction to $\mathfrak g$.
Its decomposition is
\[
T_{20}\cong V(0,20)\oplus V(1,19),
\]
with both summands occurring once. Their least
$L_0$-eigenvalues agree:
\[
h_{\mathcal A}(0,20)
=
h_{\mathcal A}(1,19)
=
\frac{110}{41}.
\]
Their dimensions are $21$ and $40$, respectively.

Consequently, the exceptional source block is
the single simple algebra
\[
\mathcal B_{20}
=
\End_{\mathbb C}\bigl(V(0,20)\oplus V(1,19)\bigr)
\cong M_{61}(\mathbb C),
\]
including all linear maps between the two
$\mathfrak g$-summands.

Knowing the $\fr{g}$-summands of $T_t$ allows us to describe $A(U)$ as an associative algebra.

\end{remark}

\paragraph{Reading the exceptional block.}
At $t=20$ the two affine constituents have the same lowest weight.
Their sum is one simple $\mathcal A^+$-top of dimension $21+40=61$,
so its Zhu action is the full $61$ by $61$ matrix algebra, including
maps between the constituents. A rank-one line in its $(0,20)$
constituent consequently gives a full corner of this entire block.
It is not necessary to choose a second vertex for $(1,19)$.
Appendix~\ref{app:affine-source} describes the projector selecting that
line; the matrix-unit argument in the next section proves fullness.

\section{Matrix coordinates and normalized numerical products}
\label{sec:zhu-matrix-coordinates}

The affine extension supplies matrix units in $A(U)$.
They separate a known numerical matrix factor from the remaining
coefficients in the full corner $D$. This section fixes that
separation, the normalization of the highest-weight matrices,
and the numerical products used later in the relation calculation.
The next section replaces the coefficients by formal arrows and
extracts the path relations.

\subsection{The full corner and its matrix coordinates}
\label{subsec:full-zhu-matrix-coordinates}

For the quiver notation in this section, the vertices are indexed by $t=0,\ldots,19$: vertex $t$ denotes the affine summand previously indexed by $2t$. Thus the exceptional affine label $20$ becomes vertex $10$.

The affine Zhu algebra decomposes as
\[A(\mathcal A^+)\cong \bigoplus_{v=0}^{19}\mathrm{End}(T_v).\]
For each block $v$, choose elementary matrices $\tilde{E}_{ij}^{(v)}$
and write $E_{ij}^{(v)}:=\Phi(\tilde{E}_{ij}^{(v)})\in A(U)$ for
their images. Some of these matrix blocks may have zero image.

\begin{definition}[The Zhu corner]
Put $e_v=E_{11}^{(v)}$ and $e_{\rm Z}=\sum_{v=0}^{19}e_v\in A(U)$.
The Zhu corner is
\[D:=e_{\rm Z}A(U)e_{\rm Z}.\]
\end{definition}

For the exceptional block $v=10$ we order its constituents as
$V(0,20)\oplus V(1,19)$ and select the highest line of $V(0,20)$
for $E_{11}^{(10)}$. This is one rank-one idempotent in the
full $61$-dimensional source block; it does not split that block
into two vertices. Appendix~\ref{app:source-projectors} explains
the source projectors and the cross-constituent matrix units.

The following observation reduces semisimplicity of $A(U)$ to
semisimplicity of its smaller corner $D$.
\begin{lemma}
    The idempotent $e_{\rm Z}$ is a full idempotent:
    \[A(U)e_{\rm Z}A(U)=A(U).\]
    In particular, $D$ is Morita equivalent to $A(U)$ and so if $D$ is semisimple, then $A(U)$ is as well.
\end{lemma}
\begin{proof}
    Fullness follows from the identity
    \[1=\sum_{v,i}E_{ii}^{(v)}=\sum_{v,i}E_{i,1}^{(v)}e_{\rm Z} E_{1,i}^{(v)}.\]
\end{proof}

We now reconstruct $A(U)$ from the numerical matrix spaces and the corners of $D$.

For $a\in U$ and blocks $w,v$ of $A(\mathcal A^+)$, define

\[
c_{w\to v}^{i,j}(a):=E_{1i}^{(v)}[a]E_{j1}^{(w)}\in e_vDe_w.
\]
The full class can be recovered from these entries:
\[
[a]=\sum_{v,w,i,j}E_{i1}^{(v)}c_{w\to v}^{i,j}(a)E_{1j}^{(w)}.
\]
Collecting the corner entries gives
\[X_{w\to v}([a])\in \mathrm{Hom}_{\mathbb C}(T_w,T_v)\otimes_{\mathbb C}(e_vDe_w).\]
As the ordered pair of blocks varies, these maps preserve multiplication
and the $\mathfrak g$-action, as proved below.

The first tensor factor records where an entry sits in a known
affine matrix; the second records its unknown value in $D$.
For example, a contribution $\mathsf E_{23}^{v,w}\otimes d$ means
the actual element $E_{21}^{(v)}dE_{13}^{(w)}$.
Multiplying it by $\mathsf E_{31}^{w,s}\otimes c$ gives
$\mathsf E_{21}^{v,s}\otimes dc$. Thus the usual matrix-entry
calculation and the unknown coefficient multiplication are
separate operations. This lets us calculate numerical matrices of the affine generators before knowing the simple blocks of $U$.

\begin{proposition}[Matrix realization of $A(U)$]
\label{prop:zhu-matrix-realization}
The corner entries define an isomorphism of associative algebras
\[
X\colon A(U)\xrightarrow{\sim}
\bigoplus_{t,v}
\Hom_{\mathbb C}(T_t,T_v)
\otimes_{\mathbb C} e_vDe_t.
\]
For
$F\in\Hom_{\mathbb C}(T_t,T_v)$,
$G\in\Hom_{\mathbb C}(T_s,T_t)$,
$d\in e_vDe_t$, and $c\in e_tDe_s$, multiplication is
\[
(F\otimes d)(G\otimes c)
=(F\circ G)\otimes dc.
\]
Products with nonmatching intermediate blocks are zero.
The unit is $\sum_t\mathrm{id}_{T_t}\otimes e_t$.

This isomorphism is $\fr{g}$-equivariant, where
$\fr{g}$ acts on $A(U)$ by the Zhu commutator and on
the right-hand side by
\[
x\cdot(F\otimes d)
=
\bigl(\rho_v(x)F-F\rho_t(x)\bigr)\otimes d.
\]
In particular, the factors $e_vDe_t$ carry the trivial
action in this realization.
\end{proposition}

The last assertion specifies the action transported by $X$:
the affine generator acts on the numerical Hom space and leaves the
coefficient slot fixed. It is a statement about this realization,
whose verification follows below; no independent Lie algebra action
on an arbitrary abstract corner is being assumed.

\begin{proof}
The images of the affine matrix units satisfy
\[
E_{ij}^{(t)}E_{k\ell}^{(t)}
=\delta_{jk}E_{i\ell}^{(t)},
\qquad
E_{ij}^{(v)}E_{k\ell}^{(t)}=0
\quad(v\ne t),
\qquad
\sum_{t,i}E_{ii}^{(t)}=1.
\]
These identities remain valid even when a source block
vanishes in $A(U)$.

Write $\mathsf E_{ij}^{v,t}\in
\Hom_{\mathbb C}(T_t,T_v)$ for the numerical matrix
unit in the chosen bases. For $b\in A(U)$, its corner
matrix is
\[
X_{t\to v}(b)
=
\sum_{i,j}\mathsf E_{ij}^{v,t}
\otimes E_{1i}^{(v)}bE_{j1}^{(t)}.
\]
The second factor belongs to $e_vDe_t$, since
\[
e_vE_{1i}^{(v)}=E_{1i}^{(v)},
\qquad
E_{j1}^{(t)}e_t=E_{j1}^{(t)},
\qquad
e_vA(U)e_t=e_vDe_t.
\]
Thus these matrices define the stated linear map $X$.

Define a linear map in the opposite direction by
\[
\Psi(\mathsf E_{ij}^{v,t}\otimes d)
=
E_{i1}^{(v)}dE_{1j}^{(t)}
\qquad(d\in e_vDe_t).
\]
Equivalently, for a numerical matrix $F=(F_{ij})$,
\[
\Psi(F\otimes d)
=
\sum_{i,j}F_{ij}E_{i1}^{(v)}dE_{1j}^{(t)}.
\]
For $b\in A(U)$, the matrix-unit identities give
\[
\begin{aligned}
\Psi(X(b))
&=
\sum_{v,t,i,j}
E_{i1}^{(v)}
\bigl(E_{1i}^{(v)}bE_{j1}^{(t)}\bigr)
E_{1j}^{(t)}\\
&=
\sum_{v,t,i,j}E_{ii}^{(v)}bE_{jj}^{(t)}
=b.
\end{aligned}
\]
Conversely, extracting the corner entries of
$\Psi(\mathsf E_{ij}^{v,t}\otimes d)$ gives
\[
E_{1k}^{(w)}
\bigl(E_{i1}^{(v)}dE_{1j}^{(t)}\bigr)
E_{\ell1}^{(s)}
=
\delta_{wv}\delta_{st}\delta_{ki}\delta_{\ell j}\,d.
\]
Hence $X\circ\Psi$ is also the identity, proving
that $X$ and $\Psi$ are mutually inverse.

We next check multiplication. For composable tensors
$F\otimes d$ and $G\otimes c$ as in the statement,
\[
\begin{aligned}
\Psi(F\otimes d)\Psi(G\otimes c)
&=
\sum_{i,j,k,\ell}
F_{ij}G_{k\ell}
E_{i1}^{(v)}d
\bigl(E_{1j}^{(t)}E_{k1}^{(t)}\bigr)
cE_{1\ell}^{(s)}\\
&=
\sum_{i,j,\ell}
F_{ij}G_{j\ell}
E_{i1}^{(v)}dcE_{1\ell}^{(s)}\\
&=
\Psi\bigl((F\circ G)\otimes dc\bigr),
\end{aligned}
\]
where we used
$E_{1j}^{(t)}E_{k1}^{(t)}=\delta_{jk}e_t$
and $de_tc=dc$. If the intermediate blocks differ,
the corresponding product of matrix units is zero.
This proves the multiplication formula. Moreover,
\[
\Psi\left(\sum_t\mathrm{id}_{T_t}\otimes e_t\right)
=
\sum_{t,i}E_{i1}^{(t)}e_tE_{1i}^{(t)}
=
\sum_{t,i}E_{ii}^{(t)}
=1.
\]
Thus $X$ is an isomorphism of unital associative algebras.

Finally, let $x\in\fr{g}$. In the source Zhu algebra,
the affine generator class acts on $T_t$ by $\rho_t(x)$.
Its image in $A(U)$ therefore satisfies
\[
[x]
=
\sum_{t,i,j}\rho_t(x)_{ij}E_{ij}^{(t)}.
\]
In particular, its corner entries are
\[
E_{1i}^{(v)}[x]E_{j1}^{(t)}
=
\begin{cases}
\rho_t(x)_{ij}e_t,&v=t,\\
0,&v\ne t.
\end{cases}
\]
Consequently,
\[
X([x])=\sum_t\rho_t(x)\otimes e_t.
\]
Since $X$ preserves multiplication, it also preserves
commutators. On the $(v,t)$ tensor block, this gives
\[
\begin{aligned}
\left[
\sum_u\rho_u(x)\otimes e_u,\,
F\otimes d
\right]
&=
\rho_v(x)F\otimes e_vd
-
F\rho_t(x)\otimes de_t\\
&=
\bigl(\rho_v(x)F-F\rho_t(x)\bigr)\otimes d.
\end{aligned}
\]
This is precisely the usual action on
$\Hom_{\mathbb C}(T_t,T_v)$ with trivial action
on the multiplicity factor $e_vDe_t$.

This proves the asserted equivariance.
\end{proof}

Each $T_t$ is irreducible as a $\mathfrak g$-module except for the exceptional block, which has two constituents. We keep these constituent labels in every numerical matrix.

\begin{notation}
    Recall that $T_t\cong \bigoplus_{\lambda\in \Lambda_t}V(\lambda)$ and so there is a decomposition of $\fr{g}$-modules:
    \[\mathrm{Hom}_{\mathbb{C}}(T_t,T_v)\cong \bigoplus_{\lambda\in \Lambda_t,\mu\in \Lambda_v}\mathrm{Hom}_{\mathbb C}(V(\lambda),V(\mu)).\]
    Here $\Lambda_x$ denotes the highest weights of $T_x$ for a block $x$.

    For $b\in A(U)$, write $X_{t\to v}^{\lambda,\mu}(b)$ for the
    component of $X_{t\to v}(b)$ in
    $\mathrm{Hom}_{\mathbb C}(V(\lambda),V(\mu))\otimes e_vDe_t$.
\end{notation}

\subsection{Normalized highest-weight matrices}
\label{subsec:normalized-highest-matrices}

To extract coefficients in $D$ from the matrix realization, we
must fix the numerical matrix in each highest-weight line.
The normalization removes the scalar ambiguity and makes both
coefficient extraction and numerical multiplication explicit.
Recall that
\[
\fr{g}=A_1\oplus A_1,
\qquad A_1=\mathfrak{sl}_2.
\]
As motivation for the two-factor construction, we first describe
the normalization for one copy of $A_1$.

\begin{definition}[Normalization of highest-weight matrices]
In each irreducible $A_1$-module $V(n)$, use the fixed
unnormalized lowering basis
\[
v_0,fv_0,\ldots,f^nv_0.
\]
The space $\operatorname{Hom}_K(V(n),V(m))$ contains a
one-dimensional highest-weight line of weight $\ell$ precisely when
\[
\ell=|m-n|,|m-n|+2,\ldots,m+n.
\]
Put
\[
\delta=\frac{\ell-m+n}{2}.
\]
Normalize its highest-weight matrix by requiring that the entry
in row $1$, column $\delta+1$ is $1$.
Its potentially nonzero entries lie in positions
$(i+1,i+\delta+1)$, for $0\leq i\leq\min(m,n-\delta)$.
Writing these entries as $r_i$, they are determined by
\begin{equation}\label{eq:normalized-highest-recurrence}
r_0=1,\qquad
r_{i+1}
=
r_i\frac{(i+\delta+1)(n-i-\delta)}{(i+1)(m-i)},
\qquad
0\leq i<\min(m,n-\delta).
\end{equation}
All other entries are zero.

Rows refer to the target lowering basis and columns to the source
lowering basis. Matrix entries are numbered from one, while the
powers $f^i$ start at zero. For example,
$C_{4\to4}^{2}$ has entries $1,3/2,3/2,1$ in positions
$(1,2),(2,3),(3,4),(4,5)$. The entry $(1,3)$ of its square is
$1\cdot3/2$, so
$C_{4\to4}^{2}C_{4\to4}^{2}=(3/2)C_{4\to4}^{4}$.

For $\fr{g}=A_1\oplus A_1$, take the tensor product of the
two normalized one-factor matrices, with the second factor
varying fastest in the ordered tensor-product basis.
\end{definition}

\begin{notation}[Normalized highest-weight matrices]
Denote the normalized one-factor matrix by $C_{n\to m}^{\ell}$.
For $\lambda\in\Lambda_t$, $\mu\in\Lambda_v$, and
$\nu=(\nu_1,\nu_2)$, write
\[
C_{t\to v}^{\lambda,\mu}(\nu)
=
C_{\lambda_1\to\mu_1}^{\nu_1}
\otimes
C_{\lambda_2\to\mu_2}^{\nu_2}
\in\operatorname{Hom}_K(V(\lambda),V(\mu)),
\]
whenever both one-factor matrices exist.
This is the normalized highest-weight matrix of weight $\nu$
in the indicated constituent pair.
The constituent labels are retained separately, including
both constituents of the exceptional block.
\end{notation}

\begin{lemma}[Highest-weight coefficient factorization]
\label{lem:highest-weight-factorization}
Let $[z]\in A(U)$ be highest of $\fr{g}$-weight $\nu$.
For each constituent pair on which type $\nu$ occurs, there
is a unique coefficient
$\xi_{t\to v}^{\lambda,\mu}(z)\in e_vDe_t$ such that
\[
X_{t\to v}^{\lambda,\mu}([z])
=
C_{t\to v}^{\lambda,\mu}(\nu)
\otimes\xi_{t\to v}^{\lambda,\mu}(z).
\]
If type $\nu$ does not occur, that component is zero.
An admissible coefficient is allowed to be zero.
\end{lemma}

\begin{proof}
The matrix realization is $\fr{g}$-equivariant, and the
coefficient factor carries the trivial $\fr{g}$-action.
The numerical factor therefore lies in the corresponding
highest-weight line. The fixed normalization determines
its coefficient uniquely.
\end{proof}

The normalization also fixes the numerical multiplication table.
A product of two highest-weight matrices is either zero or a
scalar multiple of the normalized matrix of the summed weight.
When that output type occurs, the scalar is read at the entry
where the output matrix is normalized to $1$.
For $A_1\oplus A_1$, the structure coefficient is the product
of the two one-factor coefficients.
We state the resulting multiplication table in
Subsection~\ref{subsec:highest-matrix-algebra};
the detailed matrix construction and normalization conventions
are given in Appendix~\ref{app:highest-matrix-products}.
\subsection{The numerical highest-weight algebra}
\label{subsec:highest-matrix-algebra}

Put
\[
\mathscr M_{\mathrm{num}}
=
\bigoplus_{t,v}\operatorname{Hom}_K(T_t,T_v),
\]
with ordinary block composition. Its highest-weight subalgebra is
\[
\mathscr H_{\mathrm{num}}
=
\{F\in\mathscr M_{\mathrm{num}}:
E_s\cdot F=E_t\cdot F=0\}.
\]
It is closed under composition because the Lie algebra action
is a derivation. A basis consists of all the normalized matrices
$C_{t\to v}^{\lambda,\mu}(\nu)$ for all occurring highest weights,
not only the weights of the sixteen chosen vectors.

For one Lie algebra factor, the multiplication rule for composable
matrices with admissible output weight is
\begin{equation}\label{eq:highest-matrix-multiplication}
\begin{gathered}
\boxed{
C_{m\to p}^{b}C_{n\to m}^{a}
=
\frac{\binom{r+s}{r}\binom{n-s}{r}}
     {\binom{m}{r}}\,
C_{n\to p}^{a+b}
}\\[4pt]
r=\frac{b-p+m}{2},\qquad
s=\frac{a-m+n}{2}.
\end{gathered}
\end{equation}
If the output weight is inadmissible, the product is zero.
Products with mismatching intermediate constituent
labels are zero. For two Lie algebra factors, multiply the two
one-factor structure coefficients.

\begin{proof}
The product is highest of weight $a+b$. Its highest-weight
space in $\operatorname{Hom}_K(V(n),V(p))$ is at most
one-dimensional. The normalized output entry is in row $1$,
column $r+s+1$. At that position the product has the single
contribution from row $r+1$, column $r+s+1$ of the right-hand
matrix. Iterating \eqref{eq:normalized-highest-recurrence}
gives this entry as
$\binom{r+s}{r}\binom{n-s}{r}/\binom mr$.
If the output type does not occur, highest-weight covariance
makes the whole product zero.
\end{proof}

These multiplication rules, together with
\[
1=\sum_{\text{labelled constituents}}C_{n\to n}^{0},
\]
give a complete generators-and-relations presentation for the
numerical highest-weight algebra (using the corresponding
tensor-product identity matrices for two factors).
Every word reduces to a linear combination of the displayed
basis matrices, and those matrices are linearly independent.
The constituent labels in these rules are numerical labels;
the coefficient quiver will still have twenty block vertices.

Numerical composition also requires matching the intermediate
Lie algebra module constituent. Formal coefficient paths will only require
matching the affine block. These differ at the exceptional block,
where two constituents share one vertex. A zero numerical
composition contributes zero to an extracted relation; it does
not make its accompanying formal path zero. Only a proved
coefficient relation can do that.

\subsection{Lowering and the remaining tensor-product components}
\label{subsec:coupled-matrix-products}

The preceding multiplication rule concerns products of two
highest matrices. The relation families also contain
highest vectors formed from lowered inputs.
Their numerical evaluation is fixed by the same bases.
For a rectangular matrix define
\[
\mathcal L(C)=\rho_{\mathrm{target}}(f)C
             -C\rho_{\mathrm{source}}(f).
\]
Thus the matrix of an unnormalized lowering power is
$\mathcal L^i(C)$. The two Lie algebra factors act independently.

For composable highest matrices $A,B$ of one-factor weights
$a,b$ and $0\leq k\leq\min(a,b)$, the product of the highest-weight tensor-product component
indexed by $k$ is evaluated by
\[
\sum_{i=0}^{k}u_i\,\mathcal L^i(A)\mathcal L^{k-i}(B),
\qquad
u_0=1,\qquad
u_{i+1}
=
-u_i\frac{(k-i)(b-k+i+1)}{(i+1)(a-i)}.
\]
Its highest weight is $a+b-2k$. If that type occurs between
the outer constituents, the expression is a scalar multiple
of the normalized output matrix. That scalar is its entry at
the output normalization position. If the type does not occur,
the expression is zero. For two factors use the product of
the two Clebsch--Gordan coefficients and lower in both factors.
These are the Clebsch--Gordan conventions of
Appendix~\ref{app:zhu-coordinates}.

For the component of highest weight $a+b-2$, take $k=1$. The recurrence gives
$u_1=-b/a$, so the expression is
$A\mathcal L(B)-(b/a)\mathcal L(A)B$.
Take $A=B=C_{4\to4}^{2}$, hence $a=b=2$.
In the above lowering basis,
\[
\mathcal L(A)=\operatorname{diag}(-1,-1/2,0,1/2,1).
\]
The entry $(1,2)$ of $A\mathcal L(A)-\mathcal L(A)A$
is $-1/2-(-1)=1/2$. Its output weight is two, and this
entry is the normalization position of $C_{4\to4}^{2}$.
The entire highest-weight expression is therefore
$(1/2)C_{4\to4}^{2}$.
For two factors the position for lowering offsets
$(\delta_1,\delta_2)$ is row $1$, column
$1+\delta_1(\lambda_2+1)+\delta_2$.
This is the same unnormalized Clebsch--Gordan convention used
for the lattice descriptors, not a new rescaling of the inputs.

Consequently all needed numerical coefficients are determined
by the recurrence, lowering operators, and Clebsch--Gordan coefficients.
The relation calculation may record the needed input labels,
output labels, and exact scalars as one reusable numerical table.
The ordinary highest-weight multiplication table alone does
not include the other highest-weight tensor-product components.

\subsection{The independent coefficients generate the corner}
\label{subsec:corner-coefficient-generators}
\begin{proposition}[Generators of $D$]
\label{prop:D-generators}
Let $z_0,\ldots,z_{15}$ be the sixteen highest-weight
generators of $A(U)$, together with the six affine generators of
$\mathfrak{g}=\mathfrak{sl}_2\oplus\mathfrak{sl}_2$.
For each pair of blocks $t,v$ and weights $\lambda,\mu$,
let
\[
\xi_{t\to v}^{\lambda,\mu}(z_a)\in e_vDe_t
\]
denote the corresponding coefficient of
$X_{t\to v}(z_a)$, whenever admissible. Then
\[
D=\left\langle
e_t,\,
\xi_{t\to v}^{\lambda,\mu}(z_a)
\;\middle|\;
0\leq a\leq 15,\ t,v,\lambda,\mu
\right\rangle.
\]
\end{proposition}

\begin{proof}
Let $\mathscr B\subseteq D$ be the $\mathbb C$-subalgebra
generated by the displayed idempotents and coefficients.
The block space
\[
\bigoplus_{t,v}\operatorname{Hom}_{\mathbb C}(T_t,T_v)
\otimes e_v\mathscr B e_t
\]
is a unital subalgebra of the matrix realization.
It contains the matrices of the affine generators
$\sum_t\rho_t(x)\otimes e_t$ and the images of the sixteen
highest generators, by coefficient factorization.
The twenty-two-generator result therefore makes this
subalgebra the whole matrix realization of $A(U)$.
Extracting its $(1,1)$ entries in each block gives
$e_vDe_t=e_v\mathscr B e_t$ for every $t,v$.
Since $\sum_t e_t$ is the unit of $D$, it follows that
$\mathscr B=D$.
\end{proof}

The argument uses the $22$ associative generators before taking
the corner. Their numerical matrices and coefficient entries
generate the whole matrix realization, so the selected entries
generate $D$. Affine generators have known matrices with vertex-scalar
coefficients; the $z_a$ contribute the unknown coefficients.
An admissible arrow is included even when later relations prove
its value zero.

\section{From VOA identities to a finite presentation of the Zhu corner}
\label{sec:relations}

We have now arrived at the crucial section: constructing
a presented algebra that maps onto $D$. As mentioned
at the start, the idea is to use a particular path
algebra presentation and prove that the resulting
algebra is semisimple. This will imply that $D$,
and hence $A(U)$, is semisimple.

The construction keeps several algebras distinct. In the following
table, $(-)_{\mathbb C}$ means scalar extension through the fixed
embedding $K\subset\mathbb C$. Every displayed evaluation map is
surjective.
\begin{center}\small
\begin{tabular}{p{.25\linewidth}p{.17\linewidth}p{.49\linewidth}}
\toprule
Object&Coefficients&Role and map\\\midrule
$KQ$&$K$&Formal coefficient paths; $(KQ)_{\mathbb C}\twoheadrightarrow D$.\\
$KQ/\mathcal I$&$K$&Full projected identities; its complex algebra maps onto $D$.\\
$R_{\rm red}$&$K$&Equivalent upper presentation after vertex removal and generator substitutions.\\
$S_R$&Local DVR $R$&Integral rules on active arrows; $S_K=S_R\otimes_RK$.\\
$S_R/\mathfrak mS_R$&$\mathbb F_{10009}$&Special fiber: a computed split semisimple algebra.\\
$(S_K)_{\mathbb C}$&$\mathbb C$&Absolutely semisimple generic algebra; $(S_K)_{\mathbb C}\twoheadrightarrow D$.\\
$D=e_{\rm Z}A(U)e_{\rm Z}$&$\mathbb C$&Actual corner; equality with the upper algebra is proved in Section~\ref{sec:rank12}.\\
\bottomrule
\end{tabular}
\end{center}
The integral algebra is finite because its cubic words can be
shortened over $R$ (Appendix~\ref{app:integral-shortening}, C14).
Its special fiber is semisimple by a separate confluence,
trace, and splitting calculation
(Appendix~\ref{app:special-fiber-method}, C15).
Lemma~\ref{lem:integral-descent} then proves generic semisimplicity.
A special-fiber block can disappear when $R$-torsion is removed,
or when the generic algebra is quotiented onto $D$.
The later survival argument rules out both losses.

Before any of these reductions, a relation passes through five
explicit steps:
\[
\begin{aligned}
\text{lattice kernel vector}&\longmapsto
 \text{formal Zhu polynomial}\\
&\longmapsto\text{matrix with formal path coefficients}\\
&\longmapsto\text{coefficient polynomials in }KQ\\
&\longmapsto KQ/\mathcal I.
\end{aligned}
\]
Each step is defined below. Appendix~\ref{app:worked-zhu-relation}
follows one saved relation through the complete chain.

\subsection{The coefficient quiver and its evaluation}
\label{subsec:coefficient-quiver-evaluation}

\begin{definition}[The coefficient quiver and its path algebra]
\label{def:zhu-path-algebra}

The vertices
\[
Q_0=\{0,\ldots,19\}
\]
index the twenty matrix blocks of \(A(\mathcal A^+)\).
Their top spaces have the following \(K\)-models:
\[
T_t=\bigoplus_{\lambda\in\Lambda_t}V(\lambda),
\qquad
\Lambda_t=
\begin{cases}
\{(0,2t)\},&0\leq t\leq9,\\
\{(0,20),(1,19)\},&t=10,\\
\{(1,39-2t)\},&11\leq t\leq19.
\end{cases}
\]
In particular, \(t=10\) is one vertex with two highest-weight constituents.

Write \(\nu_a=(\nu_{a,1},\nu_{a,2})\) for the highest
Cartan weight of \(z_a\). These weights are
\[
\begin{aligned}
(\nu_0,\ldots,\nu_8)
 &=\bigl((2,0),(0,0),(0,0),(0,0),(0,0),
         (0,2),(2,2),(0,4),(0,4)\bigr),\\
(\nu_9,\ldots,\nu_{15})
 &=\bigl((1,13),(1,7),(1,5),(1,1),
         (0,12),(0,8),(0,8)\bigr).
\end{aligned}
\]
For \(t,v\in Q_0\), \(\lambda\in\Lambda_t\), and
\(\mu\in\Lambda_v\), the tuple
\((a,t,v,\lambda,\mu)\) is \emph{admissible} if
\(0\leq a\leq15\) and, for \(k=1,2\),
\[
|\mu_k-\lambda_k|
 \leq\nu_{a,k}\leq\mu_k+\lambda_k,
\qquad
\mu_k+\lambda_k-\nu_{a,k}\in2\mathbb Z.
\]
These are precisely the conditions for
\(\operatorname{Hom}_K(V(\lambda),V(\mu))\), with its
natural Lie algebra action, to contain a highest-weight vector
of weight \(\nu_a\).

The quiver \(Q\) has one formal arrow
\[
x_{t\to v}^{\lambda,\mu}(z_a)\colon t\longrightarrow v
\]
for each admissible tuple. Here \(t,v\) label the source
and target blocks, \(\lambda,\mu\) label their Lie algebra module constituents, and \(a\) labels the chosen vector.
The notation \(z_a\) in an arrow is a label;
it does not mean evaluation in \(D\).

A path of length \(m\geq1\), from \(t_0\) to \(t_m\), is
a formal word
\[
p=A_m\cdots A_1,
\qquad
A_i=x_{t_{i-1}\to t_i}^{\lambda_i,\mu_i}(z_{a_i}),
\qquad 1\leq i\leq m,
\]
where each arrow is admissible.
The traversal order is \(A_1,A_2,\ldots,A_m\).
Only consecutive block endpoints must agree:
no equality between \(\mu_i\) and \(\lambda_{i+1}\)
is required.
At each vertex \(t\), also include the length-zero path
\(\varepsilon_t\colon t\to t\).

Let \(\operatorname{Paths}(Q)\) be this set of paths.
The path algebra is the vector space
\[
KQ=\bigoplus_{p\in\operatorname{Paths}(Q)}Kp
\]
with the following multiplication.
For two positive-length basis paths
\[
\begin{aligned}
p&=A_m\cdots A_1\colon t_0\longrightarrow t_m,\\
q&=B_n\cdots B_1\colon v_0\longrightarrow v_n,
\end{aligned}
\]
define
\[
pq=
\begin{cases}
A_m\cdots A_1B_n\cdots B_1,&t_0=v_n,\\
0,&t_0\ne v_n.
\end{cases}
\]
In the first case, the resulting word traverses
\(B_1,\ldots,B_n,A_1,\ldots,A_m\), and is a path
from \(v_0\) to \(t_m\).

For the length-zero paths, define
\[
\varepsilon_vp=\delta_{v,t_m}p,\qquad
p\varepsilon_t=\delta_{t,t_0}p,\qquad
\varepsilon_v\varepsilon_t=\delta_{vt}\varepsilon_t.
\]
Finally, extend multiplication \(K\)-bilinearly:
\[
\left(\sum_p c_p p\right)\left(\sum_q d_q q\right)
 =\sum_{p,q}c_p d_q(pq),
\qquad c_p,d_q\in K,
\]
where all sums have finite support.
The unit is
\[
1_{KQ}=\sum_{t\in Q_0}\varepsilon_t.
\]
\end{definition}

For example, $x_{0\to0}^{(0,0),(0,0)}(z_4)$ records the
coefficient of the vector $z_4$ from block $0$ to block $0$,
between the indicated Lie algebra module constituents. Its normalized
numerical matrix is the $1\times1$ identity, but the arrow
itself is still a free loop. There are twenty block vertices
and twenty-one Lie algebra module constituents, because vertex $10$
has two constituents. If $x:t\to v$ and $y:s\to t$, the word
$xy$ travels $s\to t\to v$: multiplication is right to left.
The later notation $x_{k;t,s}$ likewise means an arrow $s\to t$.

The actual coefficients in Proposition~\ref{prop:D-generators}
give evaluation
\[
\widetilde\Xi:
KQ\otimes_K\mathbb C\twoheadrightarrow D,\qquad
\varepsilon_t\longmapsto e_t,\qquad
x_{t\to v}^{\lambda,\mu}(z_a)
\longmapsto\xi_{t\to v}^{\lambda,\mu}(z_a).
\]
This is surjective because these coefficients generate $D$.
At this stage the arrows are formal and no VOA relation
has yet been imposed on $KQ$.
\subsection{Step 1: exact VOA kernel relations}
\label{subsec:voa-relation-families}

We now describe the identities in $U$ from which the path relations
will be obtained. Let $S_2$ be the $120$-dimensional space spanned by
the zero-mode lowering vectors of $z_0,\ldots,z_{15}$, and let $T$ denote
translation. The relation calculations compare different expressions
for the same low-weight vector. Each comparison is a linear map from
a formal space of expressions to a homogeneous subspace of $U$;
a vector in its kernel is an actual VOA identity. Every calculation
is performed inside $V_{E_6\oplus A_2}$ using explicit lattice
coordinates in the required weights.

For $a,b\in S_2$, put
\[
N(a,b)=\frac{a_{(-1)}b+b_{(-1)}a}{2},
\qquad
B(a,b)=\frac{a_{(0)}b-b_{(0)}a}{2}.
\]
These have conformal weights four and three, respectively, since
$\mathrm{wt}(a_{(n)}b)=\mathrm{wt}(a)+\mathrm{wt}(b)-n-1$.

\paragraph{The target VOA relations: three families.}
\begin{enumerate}
\item \emph{Symmetric weight-four relations.}
We compute the kernel of
\[
\Phi_{\mathrm{sym}}\colon
\operatorname{Sym}^{2}S_2\longrightarrow U_4,
\qquad a\odot b\longmapsto N(a,b).
\]
Its elements give identities
$\sum_{i,j}c_{ij}N(a_i,a_j)=0$ between symmetrized normal products.

\item \emph{Weight-three relations.}
We compare translations, affine generator normal products, and alternating
zeroth products through the linear map
\[
\begin{aligned}
\Phi_3\colon
S_2\oplus(\fr{g}\otimes S_2)\oplus\Lambda^2S_2
&\longrightarrow U_3,\\
(v,h\otimes w,a\wedge b)
&\longmapsto Tv+h_{(-1)}w+B(a,b).
\end{aligned}
\]
Thus a kernel relation expresses a linear combination of alternating
zeroth products in terms of derivatives and affine generator products.
Its image is the previously constructed space $S_3$.

\item \emph{Mixed weight-four relations.}
Using these weight-three vectors, we compute the kernel of
\[
\begin{aligned}
\Phi_{\mathrm{mix}}\colon
S_3\oplus(\fr{g}\otimes S_3)\oplus
\operatorname{Sym}^{2}S_2
&\longrightarrow U_4,\\
(u,h\otimes v,a\odot b)
&\longmapsto Tu+h_{(-1)}v+N(a,b).
\end{aligned}
\]
These identities compare derivatives and affine generator products of
weight-three vectors with normal products of weight-two vectors.
\end{enumerate}

\begin{center}
\begingroup
\setlength{\fboxsep}{10pt}
\fbox{%
\begin{minipage}{0.6\linewidth}
\centering
\textbf{In summary, the VOA relations we wish to
calculate are precisely the kernels of the maps above:}
\[
\ker\Phi_{\mathrm{sym}},\qquad
\ker\Phi_{3},\qquad
\ker\Phi_{\mathrm{mix}}.
\]
\end{minipage}%
}
\endgroup
\end{center}

A key observation is that all of the maps $\Phi_{\mathrm{sym}}$, $\Phi_3$ and $\Phi_{\mathrm{mix}}$ are $\fr{g}$-equivariant. To see this, recall that the zero modes of the affine generators satisfy
\[
\begin{aligned}
x_{(0)}(a_{(n)}b)
&=(x_{(0)}a)_{(n)}b+a_{(n)}(x_{(0)}b),\\
x_{(0)}(Ta)&=T(x_{(0)}a)
\qquad(x\in\fr{g}).
\end{aligned}
\]
Consequently, all three maps are $\fr{g}$-equivariant and hence their
kernels are finite-dimensional $\fr{g}$-modules. In particular, let $L_{\Phi}$ be the formal domain of one of the three maps. If $\operatorname{HW}(L_{\Phi})$ denotes its highest-weight space, equivariance gives

\[\operatorname{HW}(\ker\Phi)=\ker(\Phi|_{\operatorname{HW}(L_{\Phi})}).\]

The highest-weight vectors generate the kernel as a $\mathfrak g$-module, so it suffices to compute the restricted kernel.

This reduces the lattice calculation to the highest-weight subspaces.

\begin{center}
\begingroup
\setlength{\fboxsep}{12pt}
\setlength{\fboxrule}{0.8pt}
\fbox{%
\begin{minipage}{\dimexpr
    \linewidth-2\fboxsep-2\fboxrule\relax}

\begin{center}
    \textbf{\large Reduction to highest-weight relations}
\end{center}

\begin{enumerate}
    \setlength{\itemsep}{10pt}

    \item \textbf{Determine the $\fr{g}$-module structure}
    of the three domains:
    \[
    \begin{aligned}
    \operatorname{Dom}(\Phi_{\mathrm{sym}})
      &= \operatorname{Sym}^2(S_2),\\[4pt]
    L_3=\operatorname{Dom}(\Phi_3)
      &= S_2 \oplus (\fr{g}\otimes S_2)
         \oplus \bigwedge^2 S_2,\\[4pt]
    L_4=\operatorname{Dom}(\Phi_{\mathrm{mix}})
      &= S_3 \oplus (\fr{g}\otimes S_3)
         \oplus \operatorname{Sym}^2(S_2).
    \end{aligned}
    \]
    In particular, decompose each domain into
    irreducible $\fr{g}$-modules.

    \item \textbf{Calculate the kernels restricted
    to highest-weight vectors:}
    \[
    \begin{gathered}
    \ker\left(
      \Phi_{\mathrm{sym}}
      \big|_{\operatorname{HW}(\operatorname{Sym}^2 S_2)}
    \right),\qquad
    \ker\left(
      \Phi_3\big|_{\operatorname{HW}(L_3)}
    \right),
    \qquad
    \ker\left(
      \Phi_{\mathrm{mix}}\big|_{\operatorname{HW}(L_4)}
    \right).
    \end{gathered}
    \]
\end{enumerate}

\medskip
\noindent

\end{minipage}%
}
\endgroup
\end{center}

The three kernels give $66$, $408$, and $446$ highest-weight
families, respectively.

The scalar dimensions and highest-family counts answer different
questions:
\begin{center}\small
\begin{tabular}{lrrrrl}
\toprule
Map&Domain&Image rank&Kernel&Highest families&Witness\\\midrule
$\Phi_{\rm sym}$&7260&5207&2053&66&\texttt{quadratic\_exact.json}\\
$\Phi_3$&7980&956&7024&408&\texttt{bracket\_exact.json}\\
$\Phi_{\rm mix}$&13952&6007&7945&446&\texttt{mixed\_exact.json}\\
\bottomrule
\end{tabular}
\end{center}
Here the targets are the full lattice vector spaces in weights
four, three, and four. The domain dimensions follow from
$\dim S_2=120$, $\dim S_3=956$, and $\dim\mathfrak g=6$.
The $920$ highest families generate all three kernels by
zero-mode lowering, since finite-dimensional $\mathfrak g$-modules are
completely reducible. Projection to different source and target
constituents later produces many more scalar path rows; $920$
is not that row count.
Appendix~\ref{app:kernel-construction} explains the exact
expansion and kernel solve before the C11 files are used.

\paragraph{Location of the decompositions and kernel certificates.}
The two stages of the calculation are documented as follows.
\begin{enumerate}
\item \textbf{$\mathfrak g$-module decompositions.}\par
Appendix~\ref{app:z-highest-vectors} specifies the sixteen
normalized highest-weight vectors and their lowering vectors.
Appendix~\ref{app:strong-coordinates} records the decomposition
of $S_2$ and the construction and Lie algebra actions of $S_3$;
the corresponding basis certificates are listed under
\textsf{C03--C04} in Appendix~\ref{app:certificate-status}.
The Clebsch--Gordan conventions used to construct highest-weight
bases of
\[
\operatorname{Sym}^2 S_2,\qquad
S_2\oplus(\mathfrak g\otimes S_2)\oplus\Lambda^2 S_2,\qquad
S_3\oplus(\mathfrak g\otimes S_3)\oplus
\operatorname{Sym}^2 S_2
\]
are given in Appendix~\ref{app:zhu-coordinates}.
The complete highest-weight domain descriptors, grouped by weight
and retaining every multiplicity, are stored in the
\textsf{R12} files
\path{shared/rank12/certificates/quadratic_discovery.json},
\path{shared/rank12/certificates/bracket_discovery.json}, and
\path{shared/rank12/certificates/mixed_discovery.json}, respectively.
These files also specify the modular image-pivot data.

\item \textbf{Highest-weight kernel relations.}\par
Appendix~\ref{app:zhu-coordinates} describes the three kernel
calculations for $\Phi_{\mathrm{sym}}$, $\Phi_3$, and
$\Phi_{\mathrm{mix}}$, which give respectively $66$, $408$,
and $446$ highest-weight relations.
Their exact coefficients, domain descriptors, selected image
coordinates, and mode-one corrections are stored in
\path{shared/rank12/certificates/quadratic_exact.json},
\path{shared/rank12/certificates/bracket_exact.json}, and
\path{shared/rank12/certificates/mixed_exact.json}.
The relations are verified as identities of complete lattice
vectors over $K$; their zero-mode lowering vectors recover the full
relation spaces.
The certificate locators and reproduction commands are collected
under \textsf{C11} in Appendix~\ref{app:certificate-status}.
\end{enumerate}

\paragraph{Output of Step 1.}
A highest relation $R$ is an explicit vector in one of the
three formal domains with $\Phi(R)=0$ as a complete lattice
vector. Its coefficients and Cartan weight are retained
for the next step.
\subsection{Step 2: formal Zhu polynomials}
\label{subsec:formal-zhu-conversion}
Next, we need to convert the VOA relations to relations in the Zhu algebra.

Three notations will be kept separate: $z_{a;i,j}$ is a lattice
vector, $[z_{a;i,j}]$ its actual Zhu class, and $Z_{a;i,j}$ a
free symbol before relations. The $120$ symbols for all of $S_2$
are useful for linear conversion of the kernel descriptors.
They deliberately exceed the eventual sixteen highest-weight vectors
and six affine generators generating the associative algebra.
The mode-one corrections below retain the lower-weight part of
the Zhu identity; omitting them would only describe a leading
graded relation, not the relation in $A(U)$.

The vector identities become associative polynomial identities using
the Zhu formulas from the preceding section. In particular,
\[
\begin{aligned}
{[N(a,b)]}
&=\frac{[a]*[b]+[b]*[a]}2+[c_+(a,b)],\\
[B(a,b)]
&=[a]*[b]-[b]*[a]-[c_-(a,b)],
\end{aligned}
\qquad
c_\pm(a,b)=\frac{a_{(1)}b\pm b_{(1)}a}{2}.
\]

To make these identities into explicit symbolic relations, we first
specify the symbols representing their correction terms.

\begin{definition}[Formal Zhu symbols]
\label{def:formal-zhu-symbols}
Write the fixed lowering basis of $S_2$ as
\[
z_{a;i,j}=(F_s)_{(0)}^i(F_t)_{(0)}^jz_a,
\qquad
0\leq a\leq15,\quad
0\leq i\leq\nu_{a,1},\quad
0\leq j\leq\nu_{a,2}.
\]
Thus the lowering powers use the zeroth vertex modes.
Let $\mathcal F$ be the free unital associative $K$-algebra
generated by $Z_{a;i,j}$ and the six affine generator symbols $J_x$,
for $x\in\{E_s,F_s,H_s,E_t,F_t,H_t\}$.
Extend $x\mapsto J_x$ linearly on $\fr{g}$, and define
\[
Z_2\colon S_2\longrightarrow\mathcal F,
\qquad
Z_2\left(\sum_{a,i,j}\gamma_{a;i,j}z_{a;i,j}\right)
=\sum_{a,i,j}\gamma_{a;i,j}Z_{a;i,j}.
\]
Evaluation is the $K$-algebra homomorphism
\[
\operatorname{ev}\colon\mathcal F\longrightarrow A(U),
\qquad
Z_{a;i,j}\longmapsto[z_{a;i,j}],
\qquad
J_x\longmapsto[x].
\]
Thus $\operatorname{ev}(Z_2(u))=[u]$.
The map $Z_2$ is linear, not multiplicative for VOA products.
The conformal class is already represented by $Z_2(\omega_U)$,
since $\omega_U\in S_2$.
\end{definition}

The closure $(S_2)_{(1)}S_2\subseteq S_2$ gives unique expansions
\[
c_\pm(a,b)
=\sum_{d,i,j}\gamma^\pm_{d;i,j}(a,b)z_{d;i,j},
\qquad
\gamma^\pm_{d;i,j}(a,b)\in K.
\]
To determine these coefficients, we compute the complete lattice-monomial coordinates of the correction and solve an exact linear
system in the fixed $S_2$ basis. The resulting equality is checked
in every lattice-monomial coordinate, not only in the rows used to solve
the system. Consequently,
\[
Z_2(c_\pm(a,b))
=\sum_{d,i,j}\gamma^\pm_{d;i,j}(a,b)Z_{d;i,j}.
\]
This is an explicit linear combination of existing symbols,
\emph{not an additional formal generator}.

The displayed Zhu identities therefore give the symbolic conversions
\[
\begin{aligned}
Z(N(a,b))
&:=\frac12\bigl(Z_2(a)Z_2(b)+Z_2(b)Z_2(a)\bigr)
   +Z_2(c_+(a,b)),\\
Z(B(a,b))
&:=Z_2(a)Z_2(b)-Z_2(b)Z_2(a)-Z_2(c_-(a,b)).
\end{aligned}
\]
Here $Z$ denotes conversion of formal expressions, extended
linearly on their domains. Both formulas are well-defined
noncommutative polynomials in $\mathcal F$, whose evaluations
are $[N(a,b)]$ and $[B(a,b)]$.
Different expressions for the same vector can give different
formal polynomials with the same evaluation.

The equivariance established above also applies to the correction
maps $c_+$ and $c_-$. Thus, for a highest vector $z$ of Cartan weight $\eta$ in the symmetric or alternating domain, its total
correction $c_z$, obtained by applying the appropriate correction
map term by term, is highest of weight $\eta$, or is zero.
It follows that
\[
c_z=\sum_{\nu_d=\eta}\beta_dz_d,
\qquad
Z_2(c_z)=\sum_{\nu_d=\eta}\beta_dZ_{d;0,0}.
\]
Every copy of type $\eta$ must be retained.
This conclusion uses the highest-weight property of $z$ in
the formal domain; the separate assertion that its vector image
vanishes is what supplies a relation after evaluation.
After converting all summands, each proved VOA relation gives
a polynomial $P_z\in\mathcal F$ with
$\operatorname{ev}(P_z)=0$.

\subsubsection{Converting the weight-three family}
We now apply the same conversion to the three summands of $L_3$.
For brevity, let $\alpha,\beta$ denote indices $(a,i,j)$ of the
fixed basis, and write $z_\alpha=z_{a;i,j}$ and
$Z_\alpha=Z_{a;i,j}$.
An ordered basis of $L_3$ consists of
\[
z_\alpha,\qquad
h\otimes z_\alpha,\qquad
z_\alpha\wedge z_\beta\quad(\alpha<\beta),
\]
with $h$ ranging over the fixed basis of the six weight-one generators. The first
two groups represent translations and affine generator normal products,
respectively.

\begin{definition}[Weight-three Zhu conversion]
Define the $K$-linear map $\zeta_3\colon L_3\to\mathcal F$
on the three summands by
\[
\begin{aligned}
\zeta_3(v)
&=-2Z_2(v),\\
\zeta_3(h\otimes v)
&=Z_2(v)J_h,\\
\zeta_3(a\wedge b)
&=Z_2(a)Z_2(b)-Z_2(b)Z_2(a)-Z_2(c_-(a,b)),
\end{aligned}
\]
where $v,a,b\in S_2$ and $h\in\fr{g}$.
\end{definition}

The factor $-2$ comes from translation in weight two, and the
order in the second line follows from
$[h_{(-1)}v]=[v]*[h]$.
The last line is the alternating conversion already established.
Consequently,
\[
\operatorname{ev}(\zeta_3(w))=[\Phi_3(w)]
\qquad(w\in L_3).
\]
Every $R\in\ker\Phi_3$ therefore gives the explicit formal
relation $P_R=\zeta_3(R)\in\ker\operatorname{ev}$.

\subsubsection{Fixing polynomial representatives of \texorpdfstring{$S_3$}{S3}}
The mixed family also requires a polynomial representing each
vector of $S_3$. Let $x_0,\ldots,x_{955}$ be its ordered exact
basis from Appendix~\ref{app:strong-coordinates}.
Regard $\Phi_3$ as a surjection onto $S_3$, and fix a
$\fr{g}$-equivariant linear section
\[
\sigma_3\colon S_3\longrightarrow L_3,
\qquad
\Phi_3\sigma_3=\operatorname{id}_{S_3}.
\]
Such a section is obtained by lifting a basis of the highest-weight
spaces of $S_3$ through the corresponding restricted maps,
retaining every multiplicity, and extending by zero-mode lowering.
The lifting coefficients are determined by exact linear systems
in complete lattice-monomial coordinates; each identity
$\Phi_3(\sigma_3(x_\ell))=x_\ell$ is verified in every coordinate.

Concretely, Appendix~\ref{app:strong-lifts} selects $87$
highest lifts from the recorded generation descriptors and
propagates them by lowering to the $956$ basis vectors.
A coordinate pivot chooses independent output coordinates; the section
chooses preimages in the formal input space $L_3$.
These are different choices. The following polynomial uses the
preimages, and the section-independence argument below shows why
the resulting combined relation ideal is unaffected.

Define
\[
Z_3\colon S_3\longrightarrow\mathcal F,
\qquad
Z_3(u):=\zeta_3(\sigma_3(u)).
\]
To make its meaning explicit, write the three components of a lift as
\[
\sigma_3(x_\ell)=
\left(
v_\ell,\;
\sum_h h\otimes w_{\ell,h},\;
\sum_{\alpha<\beta}
r_\ell^{\alpha,\beta}z_\alpha\wedge z_\beta
\right),
\]
where $v_\ell,w_{\ell,h}\in S_2$ and
$r_\ell^{\alpha,\beta}\in K$. Then
\[
\begin{aligned}
Z_3(x_\ell)
={}&-2Z_2(v_\ell)
+\sum_h Z_2(w_{\ell,h})J_h\\
&+\sum_{\alpha<\beta}r_\ell^{\alpha,\beta}
\bigl(
Z_\alpha Z_\beta-Z_\beta Z_\alpha
-Z_2(c_-(z_\alpha,z_\beta))
\bigr).
\end{aligned}
\]
Every term is expressed in the original generators of $\mathcal F$,
including the correction coordinates computed above.
Thus $Z_3(u)$ introduces \emph{no new formal generator}, and
$\operatorname{ev}(Z_3(u))=[u]$.

\subsubsection{Converting the mixed weight-four family}
The corresponding basis of $L_4$ consists of $x_\ell$,
$h\otimes x_\ell$, and $z_\alpha\odot z_\beta$ with
$\alpha\leq\beta$.

\begin{definition}[Mixed weight-four Zhu conversion]
Define the $K$-linear map $\zeta_{\mathrm{mix}}\colon L_4\to\mathcal F$
on its three summands by
\[
\begin{aligned}
\zeta_{\mathrm{mix}}(u)
&=-3Z_3(u),\\
\zeta_{\mathrm{mix}}(h\otimes u)
&=Z_3(u)J_h,\\
\zeta_{\mathrm{mix}}(a\odot b)
&=Z(N(a,b)),
\end{aligned}
\]
where $u\in S_3$, $h\in\fr{g}$, and $a,b\in S_2$.
The last line uses the symmetric conversion already defined.
\end{definition}

Here $-3$ is the translation factor in weight three.
Substituting the expressions for $Z_3(u)$ makes every mixed
conversion an explicit polynomial in the same formal symbols.
The Zhu identities give
\[
\operatorname{ev}(\zeta_{\mathrm{mix}}(w))
=[\Phi_{\mathrm{mix}}(w)]
\qquad(w\in L_4).
\]
Thus each mixed kernel vector gives a polynomial in
$\ker\operatorname{ev}$.

The section fixes the expressions used in this calculation.
If $\sigma'_3$ is another section, then
\[
Z'_3(u)-Z_3(u)
=\zeta_3\bigl((\sigma'_3-\sigma_3)(u)\bigr),
\qquad
(\sigma'_3-\sigma_3)(u)\in\ker\Phi_3.
\]
Hence changing the section changes the mixed polynomials only
by elements of the two-sided ideal generated by the converted
weight-three relations. Once those relations are imposed, the
combined presentation is independent of this choice.

\paragraph{Covariance and the output of Step 2.}
Give $\mathcal F$ the Lie algebra action by derivations determined by
\[
x\cdot Z_2(u)=Z_2(x_{(0)}u),\qquad
x\cdot J_y=J_{[x,y]}.
\]
The correction maps and the three conversion maps are
equivariant; the mixed conversion also uses the chosen
equivariant section. Thus a highest kernel vector $R$
gives a highest polynomial $P_R\in\mathcal F$ with
\[
\boxed{\operatorname{ev}(P_R)=0.}
\]
This polynomial is expressed entirely in the original
affine generator and $S_2$ symbols, including every lower-mode correction.

\subsection{Step 3: matrices with formal path coefficients}
\label{subsec:universal-path-matrices}

To substitute into $P_R$ before knowing $D$, use the algebra
\[
\mathscr M_Q=
\bigoplus_{t,v}\operatorname{Hom}_K(T_t,T_v)
\otimes_K\varepsilon_vKQ\varepsilon_t,
\]
with multiplication
\[
(F\otimes p)(G\otimes q)=(FG)\otimes pq
\]
for matching intermediate blocks, and zero otherwise.
Its unit is $\sum_t\operatorname{id}_{T_t}\otimes\varepsilon_t$.
The Lie algebra action operates on the numerical factor.

There is a $K$-algebra homomorphism
$\widehat X:\mathcal F\to\mathscr M_Q$ specified by
\[
\widehat X(J_x)=\sum_t\rho_t(x)\otimes\varepsilon_t
\]
and
\[
\widehat X(Z_{a;0,0})=
\sum_{t,v,\lambda,\mu}
C_{t\to v}^{\lambda,\mu}(\nu_a)
\otimes x_{t\to v}^{\lambda,\mu}(z_a),
\]
where the sum runs over admissible tuples.
For $Z_{a;i,j}$ lower this numerical matrix $i$ and $j$
times in the two Lie algebra factors, retaining the same formal
arrow coefficients. This determines $\widehat X$ on every
generator of $\mathcal F$, and hence on every polynomial.

Substitution is multiplication in $\mathscr M_Q$:
numerical matrices compose and formal coefficients concatenate
as paths. The numerical products are evaluated using
\eqref{eq:highest-matrix-multiplication} and the products of the
remaining highest-weight tensor-product components described in
Subsection~\ref{subsec:coupled-matrix-products}.
The exact normalization convention agrees with
Appendix~\ref{app:highest-matrix-products}.

\begin{center}\small
\begin{tabular}{lll}
\toprule
Notation&Type&Meaning\\\midrule
$z$&$U$&Lattice vector\\
$[z]$&$A(U)$&Actual Zhu class\\
$Z$&$\mathcal F$&Formal polynomial representative\\
$C_{t\to v}^{\lambda,\mu}$&$\Hom_K(V(\lambda),V(\mu))$&Known numerical matrix\\
$x_{t\to v}^{\lambda,\mu}$&$\varepsilon_vKQ\varepsilon_t$&Free path coefficient\\
$\xi_{t\to v}^{\lambda,\mu}$&$e_vDe_t$&Evaluated coefficient\\
\bottomrule
\end{tabular}
\end{center}
Substitution in $\mathscr M_Q$ is defined before any path
relations are imposed. The next identity compares that formal
substitution with evaluation in the actual Zhu algebra.

Let $\operatorname{ev}_{\mathrm{mat}}$ replace the formal
arrows and vertices by their values under $\widetilde\Xi$.
After scalar extension the defining formulas give
\[
\operatorname{ev}_{\mathrm{mat}}\bigl(\widehat X(P)\bigr)
=
X\bigl(\operatorname{ev}(P)\bigr).
\]
In particular, the output $\widehat X(P_R)$ of Step 3 is a
matrix with path coefficients whose actual evaluation is zero.

\subsection{Step 4: extracting the path polynomials}
\label{subsec:path-coefficient-extraction}

Let $R$ have highest Cartan weight $\eta$.
Equivariance makes $\widehat X(P_R)$ highest of the same
weight. In each block and constituent pair, expand it in
the fixed normalized highest matrix:
\[
\boxed{
\widehat X(P_R)_{t\to v}^{\lambda,\mu}
=
C_{t\to v}^{\lambda,\mu}(\eta)
\otimes p_{R;t\to v}^{\lambda,\mu},
\qquad
p_{R;t\to v}^{\lambda,\mu}\in\varepsilon_vKQ\varepsilon_t.
}
\]
If the output type does not occur, this component is zero.
The numerical matrix is already fixed. Its coefficient
polynomial is read at the entry normalized to $1$:
in each factor this is row $1$, column
$1+(\eta_i-\mu_i+\lambda_i)/2$.
For two factors use the fixed tensor-product ordering.
Each exceptional constituent is treated separately.

Since evaluation of the whole matrix is zero and the
normalized numerical matrices are linearly independent,
\[
\widetilde\Xi\bigl(p_{R;t\to v}^{\lambda,\mu}\bigr)=0.
\]
These coefficient polynomials are the output of Step 4.
They are computed by exact arithmetic in the formal paths;
there is no separate search for relations in the unknown algebra $D$.

A zero numerical product contributes zero to a projected
relation. It does not by itself impose that the corresponding
formal path is zero. Path relations come from the coefficient
polynomials of the proved VOA identities and the other specified
identities below.

A short complete example is the first relation in
\texttt{bracket\_exact.json}, group $0$, relation $0$.
It converts to
$C_s-3Z_{1;0,0}$, where
$C_s=J_{H_s}^2+2J_{E_s}J_{F_s}+2J_{F_s}J_{E_s}$.
On a constituent of highest weight $r$ for the first
$\mathfrak{sl}_2$ factor, its path
coefficient is
$r(r+2)\varepsilon_v-3x_{v\to v}^{\lambda,\lambda}(z_1)$.
This becomes a defining relation, expressing a redundant generator
coefficient by the known Casimir scalar.
Appendix~\ref{app:worked-zhu-relation} gives the descriptor,
vector identity, signs, and every conversion step, as well as
saved symmetric and mixed examples.

\subsection{Step 5: the ideal and the upper presentation}
\label{subsec:full-path-relation-ideal}

Let $\mathcal P_{\mathrm{full}}$ consist of all nonzero
coefficient polynomials obtained from the three relation
families, together with the coefficients of the known affine
identities and of the centrality equations for
$\widehat X(Z_2(\omega_U))$.

The additional source data are explicit:
\begin{itemize}
\item Affine blocks obey the source Casimir identities
$C_s(C_s-3)=0$ and
$\prod_{j=0}^{39}(C_t-j(j+2))=0$ on the listed source tops,
with the more selective source projectors of
Appendix~\ref{app:source-projectors}.
\item The affine weight-two vectors and conformal classes are
substituted by the identities in
Appendix~\ref{app:conformal-substitutions}; for example,
$[z_1]=C_s/3$.
\item The total conformal class is central. After reduction its
coefficient equation for $x:s\to t$ is $H_tx-xH_s=0$.
\end{itemize}
Equivariance, the matrix-unit identities, and the prescribed
normalization to coefficient one are already built into $\widehat X$ in
Subsection~\ref{subsec:universal-path-matrices}. They determine
which coefficient is extracted, rather than contributing
unproved extra relations. The listed source identities and
conformal substitutions hold in the actual source action,
so their extracted coefficients also evaluate to zero.

Use the affine and conformal coordinates of
Appendix~\ref{app:zhu-coordinates}.
Define
\[
\mathcal I=\langle\mathcal P_{\mathrm{full}}\rangle\subseteq KQ.
\]
Each polynomial evaluates to zero, so evaluation descends to
\[
\boxed{
(KQ/\mathcal I)\otimes_K\mathbb C\twoheadrightarrow D.
}
\]
Surjectivity is inherited from the coefficient generation result.
It is enough that the relations hold and that the coefficients
generate $D$; equality with the entire kernel is not required.
The lattice-vector relation calculations and their projected
coefficients are the C11 input. \calc{C11}

\subsection{Vertex removal and the reduced presentation}
\label{subsec:zhu-vertex-removal}

Vertex removal occurs after the full path relations have been
constructed. The C12 calculation supplies exact ideal-membership
witnesses over $K$ which kill the vertices in four successive pairs:
\[
(10,11),\qquad(9,12),\qquad(8,13),\qquad(7,14).
\]
At each stage the witnesses may use the vertices killed at the
earlier stages. Induction therefore gives
$\varepsilon_v\in\mathcal I$ for every excluded vertex,
and evaluation gives $e_v=0$ in $D$. \calc{C12}
These are consequences of the path relations; the numerical
matrix table does not independently remove a coefficient vertex.

For a concrete typed witness, take the vertex-$10$ record in
\path{shared/rank12/certificates/global_vertex_exact.json}.
If $p_o$ denotes the projected relation with the recorded origin
$o$ and $c_o$ its exact coefficient, the checked identity is
\[
 \sum_{(o,c_o)\in\texttt{witness\_terms}} c_o p_o
       =\varepsilon_{10}\quad
 \text{in }\varepsilon_{10}KQ\varepsilon_{10}.
\]
Each term is reconstructed with its declared corner, not merely
as an untyped empty word. Appendix~\ref{app:typed-exclusions}
decodes an actual origin and explains the full sum.
If $\varepsilon_v\in\mathcal I$, an incident arrow
$x=\varepsilon_{t(x)}x\varepsilon_{s(x)}$ vanishes in the
quotient, and so does every path through $v$.
The cascade repeats this argument in each surviving quotient.
These are exclusions of eight affine source vertices, not a
count of eight ordinary $U$-modules.

Let $Q_{\mathrm{surv}}$ be obtained by deleting those vertices
and their incident arrows. Because their idempotents are already
zero in $KQ/\mathcal I$, passing to the surviving quiver preserves
the upper presentation and its surjection onto $D$.
After the affine and conformal substitutions, we use the
reduced generators below. This is the point at which the
twenty-vertex presentation becomes a twelve-vertex presentation.
Appendix~\ref{app:zhu-coordinates} and the C12 witnesses specify
the exclusion calculation and its order.
\paragraph{The generators and their actual values.}
After the eight exclusions, the vertex labels are
\[
V=\{0,1,2,3,4,5,6,15,16,17,18,19\}.
\]
The affine type at $v$ is
\[
(r_v,j_v)=
\begin{cases}
(0,2v),&0\le v\le6,\\
(1,39-2v),&15\le v\le19.
\end{cases}
\]
Continue to write $e_v=E_{11}^{(v)}\in D$. These idempotents are orthogonal
and sum to the unit $e_{\rm Z}$ of $D$. A vertex labels an affine
block, not a simple $U$-module.\calc{C12}

The affine identities and conformal coordinates in
Appendix~\ref{app:zhu-coordinates} leave the following nine highest-weight vectors, together with the total conformal class:
\begin{center}
\begin{tabular}{c*{9}{c}}
\toprule
$k$&4&8&9&10&11&12&13&14&15\\
$(\ell_1(k),\ell_2(k))$&(0,0)&(0,4)&(1,13)&(1,7)&(1,5)&(1,1)&(0,12)&(0,8)&(0,8)\\
\bottomrule
\end{tabular}
\end{center}
Let $Q_{\mathrm{red}}$ have one loop $H_v$ at each $v\in V$ and
one arrow $x_{k;t,s}:s\to t$ for each listed vector and each pair
satisfying
\[
\begin{aligned}
|r_t-r_s|&\le\ell_1(k)\le r_t+r_s,
&r_t+r_s-\ell_1(k)&\in2\mathbb Z,\\
|j_t-j_s|&\le\ell_2(k)\le j_t+j_s,
&j_t+j_s-\ell_2(k)&\in2\mathbb Z.
\end{aligned}
\]
These are precisely the conditions for the corresponding highest
rectangular matrix to exist. There are $356$ arrows in total.

Each arrow has a specified value in $D$. The value of $H_v$ is
$e_v[\omega_U]e_v$. For $x_{k;t,s}$ put
\[
\delta_1=\frac{\ell_1(k)-r_t+r_s}{2},\qquad
\delta_2=\frac{\ell_2(k)-j_t+j_s}{2},\qquad
\mu=1+\delta_1(j_s+1)+\delta_2.
\]
In the unnormalized tensor-product lowering basis, with the second
Lie algebra factor varying fastest and indices starting at one, the
normalized highest rectangular matrix has entry one in row $1$,
column $\mu$. Its coefficient in the Zhu class of $z_k$ is therefore
\[
\xi_{k;t,s}=E_{11}^{(t)}[z_k]E_{\mu1}^{(s)}\in e_tDe_s.
\]
The normalization recurrences and the matrix-unit reconstruction
above show that these coefficients and the $e_v$ generate $D$.
\calc{C11}

\paragraph{The reduced relation polynomials.}
Let $\mathcal P$ be all nonzero highest matrix coefficients of the
Zhu-converted relation families above, using the affine and
conformal substitutions of Appendix~\ref{app:zhu-coordinates},
together with the relations $H_t x-xH_s$ for every generator arrow
$x:s\to t$. These are $11{,}293$ polynomials in $KQ_{\mathrm{red}}$.

The total is $10{,}949$ projected family rows and $344$
centrality rows, one for each generator arrow; the remaining twelve
arrows are the $H_v$ loops. Substitution of the seven redundant
highest-weight vectors is a change of presentation, preserving the
surjection onto $D$. Exact row operations then remove
$43+29+1=73$ arrows, leaving $356-73=283$ active arrows.
The $6{,}745$ monic rules count rewritten relations on these
active arrows, not a new count of kernel families.
Appendix~\ref{app:typed-exclusions} records the stages.

The intermediate algebra is, by definition,
\[
R_{\mathrm{red}}=KQ_{\mathrm{red}}/\langle\mathcal P\rangle.
\]
Here and below the brackets denote the two-sided ideal generated
by the displayed relations. Evaluating the formal vertices and
arrows at the idempotents and entries just specified gives
\[
R_{\mathrm{red}}\otimes_K\mathbb C\twoheadrightarrow D.
\]
This map is well defined because the equations come from identities
in the VOA, and is onto because their entries generate $D$.

Exact row operations over $K$ successively express $73$ generators
in terms of the remaining generators and vertex idempotents.
The resulting presentation has $283$ active arrows and $6{,}745$
monic quadratic rules. Its derivation and the linear eliminations
are the content of C13.\calc{C13} These eliminations are performed
in characteristic zero; the integral algebra is defined from the
resulting rules.

\subsection{The integral presentation}
\label{subsec:integral-zhu-presentation}
Put
\[
p=10009,\qquad
R=\mathbb Z[\theta]_{(p,\theta-2914)}\subset K,\qquad
\mathfrak m=(p,\theta-2914)R.
\]
This is the DVR of Appendix~\ref{app:local-ring}, with fraction
field $K$ and residue field $\mathbb F_p$.\calc{C17}
The following finite data specify the generators and every relation:
\path{shared/rank12/new_results/exact_upper_rules.json} in the rank package
\textsf{R12} identified in Appendix~\ref{app:certificate-status}.
Let $\Lambda$ be exactly its list \texttt{active\_arrows}.
The array \texttt{arrows} gives the endpoints and generator label of
each index; its $356$ records retain the original numbering.
Let $Q_{\mathrm{act}}$ have vertices $V$ and only the arrows indexed
by $\Lambda$.

For clarity, $RQ_{\mathrm{act}}$ is the algebra generated by formal
idempotents $\varepsilon_v$ and formal entries $x_a$, subject to
\[
\varepsilon_v\varepsilon_w=\delta_{vw}\varepsilon_v,\qquad
\sum_{v\in V}\varepsilon_v=1,\qquad
x_a=\varepsilon_{t(a)}x_a\varepsilon_{s(a)}.
\]
Here $s(a)$ and $t(a)$ are the initial and terminal vertices of
arrow $a$. Thus $x_ax_b$ is zero unless $s(a)=t(b)$; a path is
simply a product with matching indices.

Each record in \texttt{rules}, with \texttt{leading=[a,b]} and
right-hand terms $(w,c)$ under \texttt{rhs}, specifies the polynomial
\[
\rho=x_ax_b-\sum_{(w,c)\in\texttt{rhs}}c(\theta)x_w.
\]
A word $w=[a_1,\ldots,a_n]$ means $x_w=x_{a_1}\cdots x_{a_n}$.
An empty word denotes the vertex idempotent at the endpoints of
that diagonal relation. A coefficient list $[c_0,\ldots,c_d]$ is
read in descending powers, as $c_0\theta^d+\cdots+c_d$.

For example, the actual record
\texttt{leading=[229,195], rhs=[]} is the relation
$x_{229}x_{195}=0$. Arrow $195$ travels $19\to1$ and arrow
$229$ travels $1\to5$, so this relation lies in the
$(5,19)$ corner; its empty right-hand array means zero.
An empty \emph{word} on a diagonal right-hand side instead
means its vertex unit. A saved linear elimination is
$x_{80}=(-11\theta^2+308)x_{120}$, read from
\texttt{[-11,0,308]}. Substituting it in a word means replacing
every occurrence of $x_{80}$ and multiplying the coefficients.

The row order used by the program has key $(-|w|,w)$:
longer words lead, and equal-length words are lexicographic in
their integer arrow labels. A rewrite replaces a leading word
by shorter words or lexicographically larger words of the same
length. This terminates at any fixed initial length. Saturation
means repeatedly substituting linear eliminations in every
row, collecting terms, and recomputing quadratic row echelon
form until the presentation stabilizes.

Let $\mathscr R$ be exactly these $6{,}745$ polynomials.
All their coefficients lie in $R$.\calc{C14}

This is a local integrality assertion, not a claim that every
displayed rational denominator is prime to $p$.
The simple root $\theta\equiv2914\pmod p$ chooses the local
embedding; its Hensel lifts test cancellation in any numerator
whose denominator contains $p$. The resulting residues agree
with the modular rules. Likewise, a nonzero determinant modulo
$p$ makes the corresponding lifted determinant a unit in $R$.
Appendix~\ref{app:local-ring} gives the coefficient algorithm,
and Appendix~\ref{app:integral-shortening} applies it to the
overlap equations. No flatness of $S_R$ is needed.
Define
\[
\boxed{\displaystyle
S_R=RQ_{\mathrm{act}}/\langle\mathscr R\rangle,\qquad
S_K=S_R\otimes_RK.}
\]
The eliminated arrows are not additional generators of $S_R$.
When discussing these algebras, we also write $e_v$ for the formal
vertex idempotent $\varepsilon_v$.

For every active arrow let $\xi_a$ be its previously specified
value in $D$. Evaluation
\[
\varepsilon_v\longmapsto e_v,\qquad x_a\longmapsto\xi_a
\]
annihilates $\mathscr R$, since these rules are exact consequences
of the projected VOA identities. The successive eliminations show
that the active entries still generate $D$. Hence evaluation gives
the required surjection, using the fixed embedding $K\subset\mathbb C$:
\[
\boxed{\displaystyle S_K\otimes_K\mathbb C\twoheadrightarrow D.}
\]
Additional relations may hold in $D$; equality with this presented
algebra is not needed.

\paragraph{The purpose of the integral presentation.}
The low-weight identities give equations of degree at most two
in these entries. They allow exact reduction of words, while
associativity supplies further relations between different
reduction orders. The next proposition proves that these relations
shorten every path to a combination of $1{,}081$ specified paths
of length at most two, over $R$ itself. This makes $S_R$ finite
as an $R$-module.\calc{C14}

The same presentation can then be reduced modulo $\mathfrak m$.
Computations over $\mathbb F_p$ prove that
$S_R/\mathfrak mS_R$ is split semisimple.\calc{C15}
The prime is useful because the rule coefficients are integral
there and the determinants used in the integral shortening are
units there. Both conditions are verified. The integral spanning
bound and the semisimple special fiber together allow
Lemma~\ref{lem:integral-descent} to prove that $S_K$ is absolutely
semisimple. Its complex quotient $D$ is then semisimple, and the
fullness of $e_{\rm Z}$ transfers this conclusion to $A(U)$.
The descent lemma allows $R$-torsion; which matrix blocks survive
in $D$ is determined by the subsequent argument in
Section~\ref{sec:rank12}.

The proof below has two outputs with different status.
The integral calculation gives a spanning set of
$12+283+786=1{,}081$ paths; it does not assert their independence.
The special-fiber calculation gives a basis of
$12+282+252=546$ normal paths, after completing the relations
modulo $\mathfrak m$. Their respective methods are
Appendices~\ref{app:integral-shortening}
and~\ref{app:special-fiber-method}.

\subsection{Finiteness and the semisimple special fiber}
\begin{proposition}\label{prop:finite-presentation}
Put $p=10009$ and
\[
R=\mathbb Z[\theta]_{(p,\theta-2914)}\subset K.
\]
This is a DVR with residue field $\mathbb F_p$; the field polynomial
has a simple root at $2914$ modulo $p$, as explained in
Appendix~\ref{app:local-ring}.\calc{C17} There is an $R$-algebra $S_R$ with the following properties.
\begin{enumerate}
\item $S_K=S_R\otimes_RK$ surjects onto the actual complex corner
$D$ after extension of scalars;
\item $S_R$ is finite as an $R$-module;
\item Its special fiber is split semisimple with block sizes
\[
1,1,1,1,2,3,4,6,9,10,10,14.
\]
In particular, its dimension is $546$. The certificate also records
all ranks of the affine block idempotents on these simple blocks.
\end{enumerate}
\end{proposition}
\begin{proof}
The exact quadratic rules are consequences of the proved Zhu
relations.\calc{C13} Their coefficients are integral in $R$,\calc{C14} so they define
an algebra $S_R$ whose generic fiber surjects onto $D$.

The crucial finiteness check is a reduction of every three-letter
path to paths of length at most two. It comes from the associativity
relations between the two quadratic reduction orders. The selected
coefficient minors are units in $R$, so this reduction holds over
$R$ itself. Replacing a three-letter subpath shortens any longer
path. Induction therefore proves that the $1{,}081$ paths of length
at most two span $S_R$.\calc{C14}

For an overlap $x_ax_bx_c$, write the quadratic rules as
$x_ax_b=\sum_u A_ux_u$ and
$x_bx_c=\sum_v B_vx_v$.
Reducing their difference gives the exact equation
\[
 \operatorname{NF}\left(
     \sum_u A_ux_ux_c-\sum_v B_vx_ax_v
                   \right)=0.
\]
Both the cubic coefficients and the shorter terms are retained.
Within each endpoint corner, the matrix on normal cubic
columns has a selected unit minor; the $53$ endpoint blocks
cover all $1{,}364$ cubic columns. Solving these equations over
$R$ therefore expresses every remaining cubic in shorter paths.
Appendix~\ref{app:integral-shortening} decodes the saved
$(0,0)$ overlap block and its nonzero determinant.

In the special fiber, the completed rules terminate and every
critical overlap has zero remainder.\calc{C15}
The endpoint version of the Diamond Lemma
\cite[Theorem 1.2]{Bergman} gives independence as well as
spanning of the irreducible paths: every ambiguity is
resolvable in a compatible terminating order.
The resulting $546$ normal paths are therefore a basis.
The regular trace pairing
\[
(x,y)\longmapsto\operatorname{Tr}(L_{xy})
\]
is nondegenerate. If $x$ belongs to the radical, then $xy$ is
nilpotent for every $y$, so $\operatorname{Tr}(L_{xy})=0$.
Nondegeneracy forces $x=0$. Thus the special fiber is semisimple.
Splitting is a further step. A separating central element has
twelve distinct eigenvalues in $\mathbb F_p$. Interpolation
produces its primitive central projectors, and the checked
dimensions of their regular blocks are squares $d_i^2$.
The explicit block data identify these as $M_{d_i}(\mathbb F_p)$.
For a source idempotent, its rank on the regular block is
$d_i m_v$, since the left regular module is $d_i$ copies of
the simple module. Dividing by $d_i$ gives the recorded source
multiplicity $m_v$.
Appendix~\ref{app:special-fiber-method} separates this splitting
calculation from the trace test.\calc{C15}

Appendix~\ref{app:zhu-coordinates} gives the word counts, overlap
counts, and integral coefficient checks; the witnesses and replay
programs are listed in Appendix~\ref{app:certificate-status}.
\end{proof}

\subsection{Semisimplicity in characteristic zero}
Specialization can lose blocks: $R/\mathfrak m$ has a nonzero special
fiber and zero generic fiber. The next lemma shows that this is the
only kind of loss we need to allow. A later Galois argument proves
that every block survives here.

For instance, put $k=R/\mathfrak m$. The algebra
$S=R\times(R/\mathfrak m)$ has special fiber $k\times k$ but
generic fiber $K$: its second summand is torsion.
Thus a split special fiber need not have every block in the
generic fiber. The lemma proves semisimplicity while allowing
this precise possibility.

\begin{lemma}[Integral semisimple descent]\label{lem:integral-descent}
Let $R$ be a DVR with residue field $k=R/\mathfrak m$, and let $S$
be an $R$-algebra finite as an $R$-module.
If $S/\mathfrak mS$ is split semisimple, then the generic fiber is
absolutely semisimple. Its absolute matrix blocks form a subcollection
of the special-fiber blocks. For fixed idempotents of $S$, the ranks
on each surviving simple block are preserved.
\end{lemma}
\begin{proof}
Let $T=\{s\in S:\mathfrak m^n s=0\text{ for some }n\}$.
Centrality of $R$ makes $T$ a two-sided ideal. The quotient
$C=S/T$ is finite torsion-free over a DVR, hence finite free,
and $C\otimes_RK=S\otimes_RK$.
The map $S/\mathfrak mS\twoheadrightarrow C/\mathfrak mC$
has a two-sided ideal as kernel. In a product of simple matrix
algebras such an ideal is a product of whole summands.
Consequently $C/\mathfrak mC$ retains a subcollection of
the original blocks, without shrinking a surviving block.

Pass to the $\mathfrak m$-adic completion of $R$, retaining
the notation for the completed free algebra. Completion is
faithfully flat, so it suffices to establish the asserted
absolute generic structure after this field extension.
Newton iteration for $e^2=e$
lifts the block idempotents, successively in complementary corners,
to an orthogonal family. For distinct lifts, $e_iCe_j$ has zero
special fiber, so Nakayama gives $e_iCe_j=0$. The lifts are therefore
central: different blocks cannot become linked.

The mixed-corner argument is important: it proves centrality
of the lifted block units rather than presupposing it.
Each mixed corner is finite over the complete local ring,
and its zero residue module forces it to vanish by Nakayama.

In a component reducing to $M_d(k)$, lift a rank-one idempotent $f$.
The module $C_if$ is free of rank $d$. The action map
\[
C_i\longrightarrow\End_R(C_if)
\]
is an isomorphism modulo $\mathfrak m$ between free modules of rank
$d^2$. Its determinant is a unit, so $C_i\cong M_d(R)$.
Thus the completed generic fiber is split semisimple. Descending
along the field extension gives absolute semisimplicity and the same
absolute block sizes over the original fraction field.

The completion may split a generic central simple algebra
that was not already split over $K$. After passage to an
algebraic closure the same matrix sizes occur; this is why
the conclusion is \emph{absolute} semisimplicity rather than
an assertion that every block is already $M_d(K)$.

Each fixed source idempotent acts on $C_if$ with a direct-summand
image. Its rank is unchanged between the two fibers. These ranks
are exactly the source profile of the surviving simple block.
\end{proof}

Apply the lemma to Proposition~\ref{prop:finite-presentation}.
After extension of scalars to $\mathbb C$, $S_K$ and its quotient $D$
are semisimple, with dimension at
most $546$ and at most twelve simples.

\begin{corollary}\label{cor:strong-rational}
The VOA $U$ is strongly rational.
\end{corollary}
\begin{proof}
The exact presentation,\calc{C13} the integral spanning bound,\calc{C14}
and the split semisimple special fiber,\calc{C15} together with
Lemma~\ref{lem:integral-descent}, make $D$ semisimple.
Let $J$ be the radical of $A(U)$, which is finite-dimensional
by $C_2$-cofiniteness. The nilpotent ideal $e_{\rm Z}Je_{\rm Z}$
in the semisimple corner is zero. Fullness gives
$1=\sum_i x_i e_{\rm Z}y_i$, and hence, for $z\in J$,
\[
z=\sum_{i,j}x_i e_{\rm Z}(y_i z x_j)e_{\rm Z}y_j=0.
\]
Thus $J=0$, so $A(U)$ is semisimple as well.

All hypotheses of the rationality criterion are now available:
the positive-form argument proves simplicity and
self-contragredience (Section~\ref{sec:HGR-UASSUMP-v1});
the lattice grading is nonnegative and integral with $U_0=\mathbb C\one$;
Section~\ref{sec:c2} proves $C_2$-cofiniteness;
and the preceding full-corner argument proves semisimplicity
of the finite-dimensional Zhu algebra. In particular, the
criterion is being used only after Zhu semisimplicity has
been established.

McRae's rationality theorem
\cite[Corollary 5.19]{McRae} now applies: $U$ is simple,
self-contragredient and $C_2$-cofinite, its grading is nonnegative
and integral with $U_0=\mathbb C\one$, and its
Zhu algebra is semisimple.
Thus $U$ is strongly rational.
\end{proof}

Rationality is now proved before module exhaustion.

\part{Modules and exhaustion}

\section{Six lattice modules}\label{sec:actual-modules}

The lattice construction gives six concrete irreducible representations
of $U$ without assuming rationality. The following section uses the
Zhu-algebra presentation to identify six further modules and prove
exhaustion.
\subsection{The modules supplied by lattice cosets}
Choose minuscule representatives $\lambda_E,\lambda_A$ of the two
nonzero discriminant classes, of squared norms $4/3$ and $2/3$, and set
\[
W_{e,a}=V_{L+e\lambda_E+a\lambda_A},\qquad e,a\in\{0,1,-1\}.
\]

Use simple-root coordinates in the order of
Appendix~\ref{app:lattice-conventions}. The fixed representatives
are
\[
3\lambda_A=(2,1,0,0,0,0,0,0),\qquad
3\lambda_E=(0,0,4,3,5,6,4,2).
\]
Thus all nine coset labels are obtained by the stated choices of
$e,a$, including zero. Their minimum shells are Weyl orbits
of $e\lambda_E+a\lambda_A$; we sort $3p$ lexicographically to
order the lowest-weight exponentials. Appendix~\ref{app:lowest-weight-shells}
gives the reflection algorithm and an actual zero-mode entry.

Their nonvacuum lowest spaces have weights and dimensions
$(1/3,3)$, $(2/3,27)$, and $(1,81)$, according as only $a$, only $e$,
or both coset labels are nonzero. Define the cyclic $U$-modules
\[
\begin{aligned}
B&=\langle W_1\cap U_1^\perp\rangle_U,&
P&=\langle(W_{0,1})_{1/3}\rangle_U,&
Q&=\langle(W_{1,0})_{2/3}\rangle_U,\\
X_+&=\langle(W_{1,1})_1\rangle_U,&
X_-&=\langle(W_{1,-1})_1\rangle_U.
\end{aligned}
\]
The orthogonal complement defining $B$ is inside the invariant
$U$-module $U^\perp\subset W$. It is a genuine lowest space and has
dimension $86-6=80$. For calculations it can be represented by the
isomorphic quotient $W_1/H$.

\begin{proposition}\label{prop:known-modules}
The modules $U,B,P,Q,X_+,X_-$ are pairwise nonisomorphic irreducible
ordinary $U$-modules, all self-contragredient. Their lowest weights
and top dimensions are
\[
\begin{array}{c|rrrrrr}
&U&B&P&Q&X_+&X_-\\\hline
h&0&1&1/3&2/3&1&1\\
\dim\mathrm{top}&1&80&3&27&81&81.
\end{array}
\]
They give a simultaneous quotient
\begin{equation}\label{eq:known-zhu-quotient}
A(U)\twoheadrightarrow
\mathbb C\oplus M_{80}(\mathbb C)\oplus M_3(\mathbb C)
\oplus M_{27}(\mathbb C)\oplus M_{81}(\mathbb C)^{\oplus2}.
\end{equation}
\end{proposition}
\begin{proof}
The zero-mode matrices in Appendix~\ref{app:module-matrices} have
a one-dimensional commutant on each of the five lattice lowest
spaces. The rank
certificates modulo $10009$ give an upper bound one on its
characteristic-zero dimension; the identity gives the matching lower
bound. Since the action is adjoint-closed for a positive form,\calc{C08} a
proper invariant subspace would have an invariant orthogonal
complement and a nonscalar commuting projection. Hence each lowest
space is irreducible. Complete reducibility of the lattice
restrictions, Lemma~\ref{lem:unitary-restriction}, then makes its
cyclic module irreducible at every weight.

In the commutant solve an unknown matrix entry is allowed only
between equal pairs of Cartan weights. The exact weights have
no aliases at the chosen prime. A selected nonzero minor gives
a characteristic-zero lower bound on the equation rank, while
the identity matrix lies in the exact kernel. Together these
prove that the commutant consists of scalars.
Positivity and adjoint closure are the extra ingredients that
turn this calculation into irreducibility: a reducible action
would supply an orthogonal commuting projection.
Appendix~\ref{app:lowest-weight-shells} specifies both the matrix
construction and the rank test.

Let $\gamma=(0,1),(1,0),(1,1),(1,-1)$, write $T_\gamma$ for
the corresponding lattice lowest space, and put
$M_\gamma=\langle T_\gamma\rangle_U$. For each pair, the exact
matrices in Appendix~\ref{app:module-matrices} give a nonzero map
\[
F_\gamma:T_\gamma\longrightarrow T_{-\gamma},\qquad
F_\gamma o_\gamma(g)=o_{-\gamma}(g)F_\gamma
\]
for all $22$ generating classes $g$.\calc{C09} Thus $F_\gamma$ is an
$A(U)$-homomorphism. Its kernel and image are submodules of the
simple tops, so it is an isomorphism. Zhu's correspondence now gives
$M_\gamma\cong M_{-\gamma}$.

There is a separate duality argument. The standard invariant lattice
pairing between $W_\gamma$ and $W_{-\gamma}$ pairs $e^p$ with
$e^{-p}$ by a nonzero scalar, and is nondegenerate on their whole
lowest spaces. Its restriction to $M_\gamma\times M_{-\gamma}$
is therefore nonzero. The two radicals are $U$-submodules;
simplicity makes them zero. This invariant pairing identifies
$M_{-\gamma}$ with the restricted contragredient $M_\gamma'$.
Consequently
\[
M_\gamma\cong M_{-\gamma}\cong M_\gamma'.
\]
The contragredient action and the lattice pairing are recalled in
Appendix~\ref{app:contragredient-action}.

The two constructions have different roles:
\begin{center}\small
\begin{tabular}{p{.31\linewidth}p{.31\linewidth}p{.29\linewidth}}
\toprule
Construction&Input&Conclusion\\\midrule
Ordinary-top intertwiner $F_\gamma$&Two matrices for the ordinary Zhu action&$M_\gamma\cong M_{-\gamma}$.\\
Invariant lattice pairing $B_\gamma$&Opposite-coset lattice Heisenberg modules and contragredient action&$M_{-\gamma}\cong M_\gamma'$.\\
\bottomrule
\end{tabular}
\end{center}
The first has no dual-action transpose in its equations.
The second uses that transpose, with the signs in
Appendix~\ref{app:contragredient-action}.

For $B$, the involution $\phi$ of Proposition~\ref{prop:structure}
preserves $U,H$ and the positive form, hence preserves
$B_1=W_1\cap H^\perp$. Since it preserves vertex modes, it also
preserves $B=\langle B_1\rangle_U$. For $0\ne x\in B$,
$B_W(x,\phi x)=H_\chi(x,x)>0$. Thus the invariant bilinear form
is nondegenerate on each grade of $B$, proving $B\cong B'$.

The cross-Hom between the two $81$-dimensional tops is zero, as
certified by a full-rank minor.\calc{C08} Thus $X_+\not\cong X_-$.
Lowest weights or top dimensions distinguish all other pairs.
Finally, the image of a finite-dimensional complex algebra on a
simple space is the full matrix algebra. The six distinct maximal
two-sided ideals therefore give \eqref{eq:known-zhu-quotient} by
Chinese remainders.
\end{proof}

The quotient has dimension $20{,}261$. It supplies a lower bound on
$A(U)$, rather than an exhaustion theorem. The remaining work must
bound the whole algebra, including any unseen simple blocks or
radical.

Taking the highest-weight corner of the quotient supplied by these modules gives
\begin{equation}\label{eq:known-corner-quotient}
D\twoheadrightarrow \mathbb C\oplus M_9(\mathbb C)\oplus\mathbb C\oplus M_4(\mathbb C)\oplus M_{10}(\mathbb C)^{\oplus2}.
\end{equation}
The summands correspond respectively to $U,B,P,Q,X_+,X_-$.

If the lowest space decomposes under the affine source as
$\bigoplus_vT_v\otimes\mathbb C^{m_v}$, the selected rank-one
idempotent in each block gives
\[
\dim e_{\rm Z}\operatorname{top}(M)=\sum_vm_v,\qquad
\dim\operatorname{top}(M)=\sum_v(\dim T_v)m_v.
\]
For example, $Q$ has four source copies of sizes
$1,5,9,12$, so its corner dimension is $4$ while its top
dimension is $27$. Appendix~\ref{app:source-projectors}
gives the decompositions producing $1,9,1,4,10,10$ in the
displayed corner quotient.

\section{Exhaustion of the ordinary modules}
\label{sec:rank12}
\subsection{The conformal weights are forced by traces}

We will use three dimensions, each with a different meaning.
The \emph{corner dimension} $d$ is the dimension of a simple
$D$-module. The \emph{full top dimension} is the dimension
after inflation to an $A(U)$-module. The \emph{categorical
dimension} is a pivotal trace in $\Rep(U)$ and will be treated
in the next subsection. Only the first two enter the ordinary
matrix traces below.

Let $Z$ denote the total conformal class in the corner, the image of
$[\omega_U]$. It is central. The certificate gives an exact identity
in the cocenter of $S_K$:
\begin{equation}\label{eq:cocenter-conformal}
Z\equiv\sum_v\alpha_v e_v\pmod{[S_K,S_K]}.
\end{equation}
Here $[S_K,S_K]$ is the linear span of $xy-yx$, not a
two-sided ideal. Every finite-dimensional representation trace
kills it, because $\operatorname{tr}(xy)=\operatorname{tr}(yx)$.
Thus the congruence gives an equality of traces without asserting
equality of the two elements in the algebra.
The coefficients and source ranks are listed in
Appendix~\ref{app:conformal-cocenter}.
Its witness expresses the difference as a sum of explicit arrow
commutators, with zero residual over $K$.\calc{C16}

If a simple corner module has dimension $d$, source ranks $m_v$,
and actual lowest conformal weight $h$, the class $Z$ acts as
$h\,\mathrm{id}$: the Zhu action of $[\omega_U]$ is $L_0$ on the
lowest space. Taking the ordinary trace
in \eqref{eq:cocenter-conformal} gives
\begin{equation}\label{eq:weight-from-profile}
hd=\sum_v\alpha_v m_v.
\end{equation}
Profile preservation in Lemma~\ref{lem:integral-descent} therefore
fixes every possible additional lowest weight:
\[
\frac5{13},\quad\frac6{13},\quad\frac7{13},\quad\frac8{13},
\quad\frac{11}{13},\quad\frac{15}{13}.
\]
The full lowest-space dimension is $\sum_v s_vm_v$, where $s_v$ is
the affine source matrix size. This differs from the corner dimension
$d$. The profile calculation is in Appendix~\ref{app:zhu-coordinates}.\calc{C16}
For example, one allowed profile has $m_2=m_{18}=1$. Its corner
dimension is $2$, but its full top dimension is $5+8=13$; its
conformal weight is
\[
h=\frac{5/13+9/13}{2}=\frac7{13}.
\]

For reference, the six possible new profiles are visible here.
They are conditional on survival at this point.
\begin{center}\small
\begin{tabular}{rrrp{.52\linewidth}}
\toprule
$h$&$d=\sum m_v$&$\sum\alpha_vm_v$&Nonzero source multiplicities\\\midrule
$5/13$&1&$5/13$&$m_2=1$\\
$6/13$&1&$6/13$&$m_3=1$\\
$7/13$&2&$14/13$&$m_2=m_{18}=1$\\
$8/13$&3&$24/13$&$m_1=m_3=m_{19}=1$\\
$11/13$&6&$66/13$&$m_0=m_2=m_3=m_4=m_{16}=m_{19}=1$\\
$15/13$&14&$210/13$&$m_v=1$ for $v=0,1,6,15,16,17,18,19$;
 $m_2=m_3=m_4=2$\\
\bottomrule
\end{tabular}
\end{center}
The weights come from dividing the trace numerator by $d$;
the special-fiber numerical eigenvalue hints are not used
to justify their characteristic-zero lifts.

All possible nonvacuum lowest weights, including the five known ones,
are strictly positive.

\subsection{Positive categorical dimensions}\label{sec:positive}
\begin{lemma}\label{lem:positive}
For a simple, self-contragredient, strongly rational VOA
whose nonvacuum simples have strictly positive lowest weights,
the existing VOA spherical dimensions are positive and equal to
Frobenius--Perron dimensions. In particular this applies to $U$.
\end{lemma}
\begin{proof}
The VOA trace-function $S$ matrix agrees, up to a common sign, with
the normalized categorical matrix \cite[Theorems 3.9--3.10]{DLN}.
This statement uses all trace functions with insertions, so it does
not require distinct scalar characters.

No positive Hermitian form on every ordinary $U$-module is
being assumed. Positivity here comes first from ordinary
character coefficients, then from the agreement of trace and
categorical modular matrices. Insertions make that agreement
applicable even if scalar characters coincide.
On the positive imaginary
axis, modular transformation gives
\[
\chi_Y(it)=\sum_Z S^{\mathrm{tr}}_{YZ}\chi_Z(i/t).
\]

For $t$ small, $\chi_Z(i/t)$ has exponential leading factor
$\exp(2\pi(c/24-h_Z)/t)$ times its positive top dimension.
Each nonvacuum term is smaller than the vacuum term by
$\exp(-2\pi h_Z/t)$. This is the local reason that the
following ratio reads the vacuum column of the $S$ matrix.

Since every other lowest weight is positive, the vacuum alone gives
the leading term as $t\to0^+$. Thus
\[
\lim_{t\to0^+}\frac{\chi_Y(it)}{\chi_U(it)}
 =\frac{S^{\mathrm{tr}}_{Y0}}{S^{\mathrm{tr}}_{00}}
 =\dim_{\mathrm{VOA}}Y
\]
by \cite[Proposition 3.11]{DLN}. The characters are positive there,
so the limit is nonnegative.
A simple pivotal dimension is nonzero: its trace pairs two nonzero
maps through the unique copy of the tensor unit in
$Y^{**}\otimes Y^*$. Semisimplicity makes this pairing nonzero.
Hence the limit is strictly positive. The vacuum asymptotic also
fixes $S^{\mathrm{tr}}_{00}>0$.

Positive spherical dimensions give a positive dimension homomorphism
of the fusion ring, so they equal the unique Frobenius--Perron
homomorphism. The specified VOA pivotal structure is therefore the
unique positive one \cite[Proposition 8.23]{ENO}.
All possible nonvacuum weights of $U$ have already been shown positive,
so the argument applies before deciding which new blocks survive.
\end{proof}

\subsection{The lattice extensions and their branching identities}
\label{sec:lattice-extension-lemma}
Before using a branching matrix, we need the extension to define a
separable algebra in the modular category. The positive dimensions
just proved supply this point without an assumption that every
$U$-module is unitary.

\begin{lemma}\label{lem:lattice-extension}
Let $V$ be $W=V_{E_6\oplus A_2}$ or either of its two $E_8$ lattice
extensions. The inherited vertex products make $V\downarrow_U$ a
connected commutative separable algebra of trivial twist in $\Rep(U)$.
Its local-module category is $\Rep(V)$. If $b$ is its full branching
matrix, then
\[
bS_U=S_Vb,\qquad bT_U=T_Vb.
\]
\end{lemma}

Here \emph{connected} means
$\Hom_{\Rep(U)}(\one,A_V)=\mathbb C$;
\emph{separable} means that multiplication has a bimodule
section. A module is \emph{local} when its action is unchanged
by double braiding with the algebra. All algebra modules and
local algebra modules therefore have different roles: the
latter are the ordinary modules of the extension.

\begin{proof}
The restriction is a finite semisimple ordinary module by
Lemma~\ref{lem:unitary-restriction}. The conformal inclusion and the
actual extension products give the algebra by
\cite[Theorem 3.2]{HKL}; \cite[Theorem 3.4]{HKL} identifies
its local modules with $\Rep(V)$. Since $V_0=\mathbb C\one$, it is connected;
since $V$ is integrally graded, its twist is trivial.

Write $A_V=V\downarrow_U$. The normalized invariant vacuum pairing
of the lattice VOA gives a nondegenerate symmetric Frobenius pairing
on $A_V$. Normalize
the counit $\epsilon$ by $\epsilon\eta=1$ and let $\Delta$ be the
corresponding coproduct. The Frobenius identities make $m\Delta$ a
bimodule endomorphism of the regular module. Connectedness gives
$\End_{A_V}(A_V)\cong\Hom_{\Rep(U)}(\one,A_V)=\mathbb C$, so write
$m\Delta=\lambda\mathrm{id}_{A_V}$. The pairing $\epsilon m$ and
copairing $\Delta\eta$ are its symmetric duality maps. Taking their
closed trace gives
\[
\lambda=\epsilon m\Delta\eta=\dim_{\Rep(U)}A_V.
\]
This dimension is positive by
Lemma~\ref{lem:positive}. Thus
\[
\frac{\Delta}{\dim_{\Rep(U)}A_V}:A_V\longrightarrow A_V\otimes A_V
\]
is a bimodule section of multiplication. This proves separability.
The Frobenius and local-module conventions are those of \cite{KO,HKL}.
The categorical branching identities now apply
\cite[Equation (1.1)]{Gannon}.
\end{proof}

\subsection{One new block must survive}
\begin{lemma}\label{lem:proper-six}
The semisimple corner has more than the six known simple blocks.
\end{lemma}
\begin{proof}
Suppose there were exactly six simples. Since the inclusion is
conformal, their lowest weights and the actual lattice lowest-weight spaces
force full branching: $W$ restricts as $U\oplus B$, and the eight
nonzero lattice coset modules restrict as two copies each of $P,Q,X_+,X_-$.
There is no other module of an eligible weight residue or higher
integral lowest weight.

In the hypothetical six-module situation the complete matrix is
\[
\begin{array}{c|rrrrrr}
(e,a)&U&B&P&Q&X_+&X_-\\\hline
(0,0)&1&1&0&0&0&0\\
(0,\pm1)&0&0&1&0&0&0\\
(\pm1,0)&0&0&0&1&0&0\\
(1,1),(-1,-1)&0&0&0&0&1&0\\
(1,-1),(-1,1)&0&0&0&0&0&1
\end{array}
\]
Each paired row occurs twice. This is the matrix under the
six-module assumption; the actual post-exhaustion branching
table is in Lemma~\ref{lem:branch}.

Let $b$ be this branching matrix, in column order
$U,B,P,Q,X_+,X_-$. It has equal columns for $U$ and $B$, and
distinguishes the other four columns. Therefore
\[
\ker b=\mathbb Cv,\qquad v=(1,-1,0,0,0,0)^{\mathsf T}.
\]
The branching identity $bS_U=S_Wb$ preserves this kernel, so
$S_Uv=\lambda v$. Thus the difference between the vacuum and $B$
would have to be an $S$-eigenvector.
All six modules are self-dual, hence $S_U^2=I$ and $\lambda=\pm1$.

By Lemma~\ref{lem:positive}, let $d_Y>0$ be their categorical
dimensions and $\mathcal D_0^2=\sum_Yd_Y^2$. The vacuum coordinate is
\[
\lambda=\frac{1-d_B}{\mathcal D_0},\qquad
\mathcal D_0^2\ge1+d_B^2>(1-d_B)^2.
\]
This contradicts $|\lambda|=1$.
\end{proof}

\subsection{One Galois orbit forces all six new blocks}\label{subsec:module-galois}

The character matrix uses
$T_{MM}=e^{2\pi i(h_M-c/24)}$, with $c=8$.
It differs from the ribbon twist $e^{2\pi ih_M}$.
The six candidate entries have the following labels:
\begin{center}\small
\begin{tabular}{rrr}
\toprule
$h$&$h-c/24$&Exponent $a\bmod13$\\\midrule
$5/13$&$2/39$&5\\
$6/13$&$5/39$&6\\
$7/13$&$8/39$&7\\
$8/13$&$11/39$&8\\
$11/13$&$20/39$&11\\
$15/13$&$32/39$&2\\
\bottomrule
\end{tabular}
\end{center}
The conductor is $39$. By the Chinese remainder theorem each
unit modulo $13$ lifts to a cyclotomic unit modulo $39$;
its square is one modulo $3$. Hence the square action fixes
the common factor $\zeta_3^{-1}$ and acts on $a$ through
the six quadratic residues modulo $13$.
This is the modular Galois permutation of actual simples
\cite[Corollary 4.4]{DLN}, distinct from conjugating the
definition field in Appendix~\ref{sec:galois-conjugates}.
Appendix~\ref{app:local-ring} and the C17 guide record the
finite arithmetic.

Take one additional actual simple, whose existence is now proved.
Its normalized genus-one $T$ eigenvalue is
\[
\zeta_3^{-1}\zeta_{13}^a,\qquad
 a\in\{2,5,6,7,8,11\}.
\]
By VOA Galois symmetry, the diagonal entries of $\sigma^2(T)$ are
permutations of those of $T$ \cite[Corollary 4.4]{DLN}.
Squares of cyclotomic units fix $\zeta_3^{-1}$ and act modulo $13$
through the square subgroup $\{1,3,4,9,10,12\}$.
Its orbit on any of these six nonresidues is the entire set
$\{2,5,6,7,8,11\}$. Thus six distinct new $T$ eigenvalues occur.\calc{C17}
None is an eigenvalue of a known module. The upper presentation
allows at most six additional blocks, so every one survives.
This simultaneously rules out loss through torsion and loss through
the quotient map to the actual corner.

\begin{theorem}\label{thm:rank12}
The VOA $U$ is strongly rational and has exactly twelve simple ordinary
modules, with the following lowest weights and top dimensions:
\begin{center}
\begin{tabular}{lrrr}
\toprule
Module&$h$&Top dimension&Corner dimension\\\midrule
$U$&0&1&1\\
$P$&$1/3$&3&1\\
$M_{5/13}$&$5/13$&5&1\\
$M_{6/13}$&$6/13$&7&1\\
$M_{7/13}$&$7/13$&13&2\\
$M_{8/13}$&$8/13$&14&3\\
$Q$&$2/3$&27&4\\
$M_{11/13}$&$11/13$&42&6\\
$B$&1&80&9\\
$X_+,X_-$&1&81 each&10 each\\
$M_{15/13}$&$15/13$&119&14\\\bottomrule
\end{tabular}
\end{center}
All are self-contragredient. The semisimple Zhu algebra and its full
corner have dimensions $36{,}625$ and $546$, respectively; their
matrix-block decompositions are in Appendix~\ref{app:zhu-coordinates}.
\end{theorem}
\begin{proof}
The preceding arguments prove rationality and the complete simple
list. Every allowed corner block survives, so the upper bound $546$
is attained. The surjection
$S_K\otimes_K\mathbb C\twoheadrightarrow D$ is between
semisimple algebras with the same twelve absolute block sizes
and total dimension $546$, so it is an isomorphism.
This equality is asserted after the indicated scalar extension.
The six additional modules exist by survival and Zhu's
correspondence; the concrete lattice realizations supplied
above are for the first six modules.
Inflation through the source matrix units gives the full top dimensions
and the matrix-block decomposition of $A(U)$ in
Appendix~\ref{app:zhu-coordinates}.
\calc{C16} The six old modules are self-contragredient by
Proposition~\ref{prop:known-modules}. The restricted contragredient
of an ordinary simple is simple with the same lowest weight
(Appendix~\ref{app:contragredient-action}). Each new weight belongs
to exactly one simple, so its contragredient is that same module.
\end{proof}

The listed top dimensions are dimensions of Zhu representations.
Categorical dimensions are computed in Section~\ref{sec:lattice-algebras}.

\part{Proof of Equivalence}
\label{part:cat_equiv}

\section{Recovering a Haagerup fusion category}\label{sec:lattice-algebras}

Put $\C=\Rep(U)$ with its actual VOA ribbon structure.
The categorical route uses the lattice extensions themselves, including
their multiplication. The modular matrix will enter only to determine
a dimension, while the associator is handled separately.

\subsection{The full lattice branching}\label{subsec:canonical-branching}
\begin{lemma}\label{lem:branch}
The nine restrictions are
\[
\begin{aligned}
W_{0,0}\!\downarrow_U&=U\oplus B,&
W_{0,\pm1}\!\downarrow_U&=P,&
W_{\pm1,0}\!\downarrow_U&=Q,\\
W_{1,1}\!\downarrow_U=W_{-1,-1}\!\downarrow_U&=X_+,&
W_{1,-1}\!\downarrow_U=W_{-1,1}\!\downarrow_U&=X_-.
\end{aligned}
\]
\end{lemma}
\begin{proof}
Rationality makes each restriction semisimple, and the conformal
inclusion preserves its actual $L_0$. The twelve-module list leaves
only $P$ in weight residue $1/3$ and only $Q$ in residue $2/3$;
their tops already exhaust the corresponding lattice lowest-weight spaces.
In a nonzero lattice coset module of integral lowest weight, the embedded $X_+$ or $X_-$ exhausts
all $81$ vectors of weight one. The vacuum module cannot occur there,
and no simple has a higher integral lowest weight.
Finally, $W_0=\mathbb C$ and $\dim W_1=86$ are exhausted by the
embedded $U$ and $B$, with dimensions $1$ and $6+80$ in these grades.
The exhaustive weight list excludes any further constituent.\calc{C08}\calc{C16}
\end{proof}

The canonical coset label table, used for branching below and for
the algebra vectors in Appendix~\ref{app:complete-modular}, is
\begin{center}\small
\begin{tabular}{lll}
\toprule
Coset labels $(e,a)$&Restriction to $U$&Lowest lattice weight\\\midrule
$(0,0)$&$U\oplus B$&0\\
$(0,1),(0,-1)$&$P$ in each coset module&$1/3$\\
$(1,0),(-1,0)$&$Q$ in each coset module&$2/3$\\
$(1,1),(-1,-1)$&$X_+$ in each coset module&1\\
$(1,-1),(-1,1)$&$X_-$ in each coset module&1\\
\bottomrule
\end{tabular}
\end{center}
Each pair represents two rows of the full nine-row branching
matrix. The new weights have nonzero denominator-$13$
residues, so none can occur in an integrally graded lattice
coset module or a coset module with residue $1/3$ or $2/3$.
This explains why the same table, first considered under the
six-module hypothesis, is now the proved full restriction.

The discriminant group and its quadratic form are
\[
G=L^*/L=\mathbb Z_3^2,\qquad
q(e,a)=\frac{2e^2+a^2}{3}\pmod{\mathbb Z}.
\]
The two lines $H_+=\langle(1,1)\rangle$ and
$H_-=\langle(1,-1)\rangle$ are isotropic. Their index-three
overlattices are even unimodular lattices of rank eight, hence $E_8$.
The holomorphic lattice VOAs restrict as
\[
V_{E_8,\pm}\!\downarrow_U=U\oplus B\oplus2X_\pm.
\]
Call the corresponding algebra objects $A_\pm$.

\begin{lemma}\label{lem:center}
The actual $E_8$ products make $A_\pm$ Lagrangian algebras, and
\[
\C\simeq_{\br}Z(\D_\pm),\qquad \D_\pm=\C_{A_\pm}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:lattice-extension}, $A_\pm$ are connected
commutative separable algebras of trivial twist, with local modules
given by the actual $E_8$ extensions.
Holomorphicity makes the local-module category $\Vec$.
The local-module dimension formula gives
$\FPdim(A)^2=\FPdim(\C)$, so $A$ is Lagrangian. The center theorem
then gives the stated braided equivalence
\cite[Corollaries 3.32 and 4.1]{DMNO}.
\end{proof}

The algebras here include their inherited multiplication:
the underlying direct sums alone would not specify an
extension. In the modular category $\C=\Rep(U)$,
Lemma~\ref{lem:lattice-extension} supplies connected
commutative separable algebras and the equivalence
$\C_{A_\pm}^{0}\simeq\Rep(V_{E_8,\pm})=\Vec$.
The dimension formula
\cite[Corollary 3.32]{DMNO} reads
\[
\FPdim(\C_A^0)=
 \frac{\FPdim(\C)}{\FPdim(A)^2}.
\]
Thus its value one is exactly the Lagrangian dimension
condition. The center equivalence then applies to the
category of \emph{all} right $A$-modules $\C_A$,
by \cite[Corollary 4.1(i)]{DMNO}.

Fix $A=A_+$ and $\D=\C_A$, using right modules.
If $r_M:M\otimes A\to M$ is the action, convert it to a
left action by
\[
\ell_M^-=r_M\circ c_{M,A}^{-1}:A\otimes M\longrightarrow M.
\]
The braiding here is that of $\C$. This fixes the relative
tensor product $M\otimes_A N$ and the orientation of the
central free-module functor from its first use; see
Section~\ref{sec:ribbon} for the ribbon comparison.
Its induced spherical dimensions are
\[
\dim_\D M=\frac{\dim_\C(\For M)}{\dim_\C A}>0
\]
\cite[Theorems 1.17--1.18]{KO}. We work with this positive pivotal
structure. The other sign exchanges $X_+$ and $X_-$.

\subsection{Why there are six simples, including three invertibles}

We distinguish the four functors:
\begin{center}\small
\begin{tabular}{lll}
\toprule
Functor&Source and target&Purpose\\\midrule
$F$&$Z(\D)\to\D$&Forget the half-braiding\\
$I$&$\D\to Z(\D)$&Right adjoint of $F$\\
$F_A$&$\C\to\D$&Free right module $Y\mapsto Y\otimes A$\\
$\For$&$\D\to\C$&Underlying $U$-object\\
\bottomrule
\end{tabular}
\end{center}
Under $\C\simeq Z(\D)$, $F_A$ corresponds to $F$
and $\For$ to $I$. The intermediate algebra
$R_0=\one\oplus B$ corresponds to $W$, not to the
full $E_8$ algebra $A$.

Let $F:Z(\D)\to\D$ be forgetful and $I$ its right adjoint.
Under the center equivalence, $I(\one)=A$. Since
$FI(\one)=\bigoplus_Y Y\otimes Y^*$, adjunction gives
\begin{equation}\label{eq:cat-rankD}
\rank(\D)=\dim\End_\C(A)=1^2+1^2+2^2=6.
\end{equation}
This count uses the actual algebra's underlying object.

Indeed
$\End_{Z(\D)}(I\one)\cong\Hom_\D(FI\one,\one)$.
The latter has dimension one from each summand
$Y\otimes Y^*$, by simplicity of $Y$. It therefore counts
the simple objects of $\D$.
On the $\C$ side the multiplicities in
$A=\one\oplus B\oplus2X_+$ are $1,1,2$, giving
$1+1+4=6$. The same three multiplicities will determine
the Grothendieck algebra in Section~\ref{sec:haagerup-fusion}.

The intermediate lattice VOA $W$ gives the algebra $R_0=\one\oplus B$.
Its local-module category is the pointed metric-group category
$\mathcal E=\Rep(W)$ on $G$. The extension from $W$ to $E_8$ is the
algebra $S$ supported on $H_+$. Viewing an $S$-module as an $A$-module
embeds $\mathcal E_S$ as a tensor subcategory of $\C_A$. Indeed, an
$A$-linear map is $R_0$-linear, hence a $W$-module map; its remaining
condition is exactly $S$-linearity. This proves fullness. Successive
tensor products over $R_0$ and $S$ give the tensor product over $A$.

\begin{lemma}\label{lem:pointed}
The category $\D$ contains distinct invertibles
$\one,\alpha,\alpha^2$, with $\alpha^3=\one$, and their pointed
subcategory is the untwisted $\Vec_{\mathbb Z_3}$. Their underlying
$\C$-objects are
\[
\For(\one)=\one\oplus B\oplus2X_+,
\qquad \For(\alpha)=\For(\alpha^2)=P\oplus Q\oplus X_-.
\]
\end{lemma}
\begin{proof}
The three $G/H_+$ coset modules are distinct simple $S$-modules of
dimension one; full faithfulness retains their distinctness in $\D$.
Each nontrivial coset contains one lattice coset label of each type
$P,Q,X_-$, giving their underlying objects.

The algebra $S=\bigoplus_{h\in H_+}h$ has its actual
lattice-extension product inside the local $R_0$-module
category $\E=\Rep(W)$.
Induction transitivity identifies successive free modules
over $R_0$ and $S$ with free modules over $A$.
The fully faithful embedding above retains the tensor
structure, not just the three coset labels.

To fix the associator, realize the pointed metric group with trivial
associator and braiding
$c((e,a),(f,c))=\zeta_3^{2ef+ac}$. Its trace is the stated quadratic
form. The complementary isotropic line $H_-$ has trivial braiding
and associator, and meets each coset of $H_+$ exactly once.

The identification with this explicit braided model is the
metric-group classification
\cite[Proposition 2.41 and Appendix D.1]{DGNO}.
For example, $(1,-1)$ generates $H_-$, and its self-braiding
is $\zeta_3^{2+1}=1$. Its three coset labels are a coherent
complement to $H_+$: the quotient map
$H_-\to G/H_+$ is an isomorphism.
Multiplication on this line has trivial associator, so the
tensor constraints of induction can be chosen coherently
with its group multiplication.

Free induction restricted to $H_-$ is therefore a tensor equivalence
onto $\mathcal E_S$, proving the assertion.

This fixes the associator only on the pointed
$\mathbb Z_3$ subcategory. The associator involving
noninvertible objects is determined separately below.

\end{proof}

The group acts freely on the six simples. Indeed, adjunction gives
\[
\Hom_\D(FI(\one),\alpha)=\Hom_\C(A,\For\alpha)=0.
\]
A fixed simple $\alpha Y\cong Y$ would contribute to
$\Hom_\D(Y\otimes Y^*,\alpha)$, contradicting this vanishing.

Explicitly, rigidity gives
$\Hom_\D(Y\otimes Y^*,\alpha)
\cong\Hom_\D(Y,\alpha\otimes Y)$.
A fixed point would make this space nonzero.
But $Y\otimes Y^*$ is a summand of
$FI(\one)=\bigoplus_ZZ\otimes Z^*$, whose Hom to
$\alpha$ was just shown zero. Thus no such fixed point
can occur. A free action of a group of order three has
orbits of size three, so the remaining three simples
form exactly one orbit.

The same holds for $\alpha^2$, and for right action by duality.
Thus the simples form two three-element orbits: the invertibles
already exhibited, and one further orbit.

\subsection{One dimension fixes the second orbit}
Let $b$ be the full branching matrix of Lemma~\ref{lem:branch}.
Lemma~\ref{lem:lattice-extension} gives
\begin{equation}\label{eq:cat-branch}
bS_\C=S_Wb,\qquad bT_\C=T_Wb,
\qquad (S_W)_{(e,a),(f,c)}=\tfrac13\zeta_3^{-(ef-ac)}.
\end{equation}
This is the categorical branching identity, which applies even
when some scalar characters coincide.
All simples are self-dual, so $S_\C^2=I$. Their fusion matrices are
real symmetric. Verlinde eigenvalues are therefore real; positivity
of the vacuum row makes $S_\C$ real. It is consequently orthogonal.

The branching determines its action on the five-dimensional row space
\[
E_5=\operatorname{span}\{e_0+e_B,e_P,e_Q,e_{X_+},e_{X_-}\}.
\]
The remaining space is
$K_7=\operatorname{span}\{v,e_{\mu_1},\ldots,e_{\mu_6}\}$,
where $v=(e_0-e_B)/\sqrt2$ and the $\mu_j$ are ordered by twist
exponents $2j^2\bmod13$. Its $T$ spectrum is
\[
\zeta_3^{-1}(1,\zeta_{13}^{2},\zeta_{13}^{8},\zeta_{13}^{5},
\zeta_{13}^{6},\zeta_{13}^{11},\zeta_{13}^{7}).
\]

For the usual orthonormal inner product on the module-label
space, $E_5$ has normalized basis
$(e_0+e_B)/\sqrt2,e_P,e_Q,e_{X_+},e_{X_-}$.
It is invariant under $S$ by the branching identity and
under $T$ by the listed weights. Since $S$ is orthogonal
and $T$ is diagonal unitary, its orthogonal complement
$K_7$ is invariant too.
The congruence representation on this complement, rather
than the full twelve-dimensional space, is what the
finite-group degree calculation identifies.

\begin{lemma}\label{lem:weil}
On this seven-dimensional space, $S_{vv}=-1/\sqrt{13}$.
\end{lemma}
\begin{proof}
The congruence theorem makes the genus-one representation factor
through $\mathrm{SL}_2(\mathbb Z/39)$ \cite[Theorem 3.10]{DLN}.
The $3$-factor acts by a scalar character: its unipotent $T^{13}$
is scalar, and the normal conjugates generate that factor.
The character has $S$ value one. Removing it leaves a
seven-dimensional representation of $\mathrm{PSL}_2(\mathbb F_{13})$.

The factorization uses
$\mathrm{SL}_2(\mathbb Z/39)\cong
\mathrm{SL}_2(\mathbb F_3)\times\mathrm{SL}_2(\mathbb F_{13})$.
Normal conjugates of the scalar unipotent make the
$3$-factor scalar. Its character has order dividing three,
whereas $S$ has order dividing four, so that character
takes $S$ to one. Finally the central $-I$ on the
$13$-factor acts as $S^2=I$, giving the projective group.

The only nontrivial irreducibles of dimension at most seven are the
two even Weil representations. Their degrees and their realization
are checked in Appendix~\ref{app:modular}.\calc{C18} Since our $T$ action is
nontrivial, the representation has a nontrivial
constituent. Maschke's theorem makes it a direct sum of
irreducibles, and the finite-group degree list has no
nontrivial degree below seven. Since its total dimension
is seven, it is irreducible and must be one of the two
degree-seven models.

The model is the space of even functions on $\mathbb F_{13}$.
Its $T$ action multiplies the value at $x$ by $\zeta_{13}^{a x^2}$,
with $a=1$ or $2$. Its $S$ action is a normalized finite Fourier
transform. Our exponents select $a=2$, the nonresidue orbit.
The exponent-zero line is the delta function at zero, and the
Fourier coefficient on that line is $-1/\sqrt{13}$.
Appendix~\ref{app:modular} gives the Fourier formula and an elementary
Gauss-sum calculation fixing its sign.\calc{C18} This line corresponds to
$\mathbb Cv$, and rescaling it does not change the diagonal entry.
\end{proof}

Put $u=(e_0+e_B)/\sqrt2$, so $e_0=(u+v)/\sqrt2$.
The two invariant spaces are orthogonal, hence
$S_{uv}=S_{vu}=0$ and
$S_{00}=(S_{uu}+S_{vv})/2$.

Branching gives $S$ entry $1/3$ on $(e_0+e_B)/\sqrt2$. Therefore
\begin{equation}\label{eq:cat-dimension}
S_{00}=\frac16-\frac1{2\sqrt{13}},\qquad
\Dim(\D)=\sqrt{\Dim(\C)}=\frac1{S_{00}}
 =\frac{39+9\sqrt{13}}2.
\end{equation}

Here $\Dim(\C)=S_{00}^{-2}$ is the modular global
dimension. The center identity
$\Dim(Z(\D))=\Dim(\D)^2$ and positivity choose the
positive square root, so $\Dim(\D)=S_{00}^{-1}$.
These are categorical dimensions; the top and corner
dimensions of Section~\ref{sec:rank12} have no role
in this projection.

The second orbit has common dimension $d$. It cannot be invertible,
since this global dimension is not six. Hence
\begin{equation}\label{eq:cat-d}
3+3d^2=\Dim(\D),\qquad
 d=\frac{3+\sqrt{13}}2,\qquad d^2=1+3d.
\end{equation}
The same branching and Weil calculation gives
\begin{equation}\label{eq:cat-cdims}
\dim B=d^2,\quad
\dim P=\dim Q=\dim X_+=\dim X_-=1+d^2,
\quad \dim\mu_j=3d.
\end{equation}
The auxiliary full matrix and its exact checks are in
Appendix~\ref{app:modular}.\calc{C19}

\subsection{The fusion rules follow from these constraints}
\label{sec:haagerup-fusion}
Duality acts as an involution on the three noninvertibles, so choose
a self-dual one $\rho$. Its left orbit is
$\rho,\alpha\rho,\alpha^2\rho$. The free right action commutes with
the left action, so it is one of the two cyclic shifts.
The multiplicities $1,1,2$ in $I(\one)$ are the dimensions of the
irreducible representations of the Grothendieck algebra
\cite[Theorem 2.13]{Ostrik}. Its block decomposition is therefore
\begin{equation}\label{eq:cat-k0}
K_0(\D)\otimes\mathbb C
 \cong\mathbb C\oplus\mathbb C\oplus M_2(\mathbb C).
\end{equation}
It is noncommutative. If right multiplication by $\alpha$ gave the
same shift as left multiplication, the two generators $\alpha,\rho$
would commute. Thus the right shift is opposite:
\begin{equation}\label{eq:cat-cross}
\alpha\rho=\rho\alpha^2.
\end{equation}

By self-duality and the free action,
\[
\dim\Hom(\alpha^i,\rho^2)=\dim\Hom(\alpha^i\rho,\rho)
 =\delta_{i,0}.
\]
Thus the unit is the only invertible constituent, with multiplicity
one. The relation \eqref{eq:cat-cross} makes $\rho^2$ commute with
$\alpha$. Conjugation by $\alpha$ fixes $\rho^2$ and cycles the three
noninvertibles. Their multiplicities must therefore be equal, say
$m$. Positive dimensions give
$d^2=1+3md=1+3d$, so $m=1$. We have proved the actual fusion rules
\begin{equation}\label{eq:cat-fusion}
\boxed{\alpha^3=\one,\qquad\alpha\rho=\rho\alpha^2,\qquad
\rho^2=\one\oplus\rho\oplus\alpha\rho\oplus\alpha^2\rho.}
\end{equation}
All three noninvertibles are consequently self-dual.

For later identification it is useful to know the free-module functor.
Put $X=\rho\oplus\alpha\rho\oplus\alpha^2\rho$.
The half-braiding makes every free image invariant under conjugation
by $\alpha$, so its noninvertible multiplicities are equal.
Adjunction with the underlying objects in Lemma~\ref{lem:pointed}
fixes the invertible multiplicities, and
\eqref{eq:cat-cdims} fixes the remainder:
\begin{center}
\begin{tabular}{ll}
\toprule
$U$-module&Free $A_+$-module\\\midrule
$U$&$\one$\\
$B$&$\one\oplus X$\\
$X_+$&$2\one\oplus X$\\
$P,Q,X_-$&$\alpha\oplus\alpha^2\oplus X$\\
Each $\mu_j$&$X$\\\bottomrule
\end{tabular}
\end{center}

For example, adjunction gives one unit in $F_A(B)$
from $\Hom_\C(B,\For\one)=\mathbb C$, and gives no
$\alpha$ or $\alpha^2$ from their underlying objects.
Conjugation invariance makes its three noninvertible
multiplicities equal, say $m$. Since a tensor functor
preserves the positive dimension homomorphism,
$\dim_\D F_A(B)=\dim_\C B=d^2=1+3d$.
Thus $1+3md=1+3d$ and $m=1$, proving
$F_A(B)=\one\oplus\rho\oplus\alpha\rho\oplus\alpha^2\rho$.

In particular $\rho$ is an actual summand of $B\otimes A$:
its endomorphism algebra is $\mathbb C^4$, and the three nonvacuum
primitive projectors give the three noninvertibles.

This is an existence statement about projectors in a
semisimple categorical endomorphism algebra. It does not
assert that coordinate matrices for those VOA projectors
are among the exported lattice certificates.

Adjunction also gives their underlying $U$-objects:
\begin{equation}\label{eq:cat-underlying}
\For(\alpha^i\rho)=B\oplus P\oplus Q\oplus X_+\oplus X_-
 \oplus\bigoplus_{j=1}^6\mu_j.
\end{equation}

\subsection{The associator and the classification bridge}
\label{sec:normalization}
Fusion rules alone do not identify a tensor category. We must also
determine how the decompositions of triple products agree. Every
object is built from $\alpha$ and $\rho$, and every word reduces
by splitting $\rho^2$. Once those four split maps are chosen,
the associator is recorded by how left tensoring with $\rho$ acts
on them and their projections. Comparing these actions gives the
classification equations below; we do not need a separate list of
VOA $F$-symbols.

The bridge has the following local route.
Coherent pointed normalization gives strict tensor words
(Appendix~\ref{app:coherent-words}); padding embeds their
actual Hom spaces faithfully in an algebra
(Appendix~\ref{app:padded-morphisms}); the four summands
of $\rho^2$ give an injective Leavitt subalgebra
(Appendix~\ref{app:split-maps}); typed coefficient
comparisons give the classification equations
(Appendix~\ref{app:typed-coefficients}); reconstruction
and a recursive split prove full equivalence
(Appendix~\ref{app:full-word-equivalence}).

Locally, choose $s:\one\to\rho^2$ and
$t_g:\alpha_g\rho\to\rho^2$ with inverse projections
$s',t_g'$. For instance,
$(s'\otimes\mathrm{id}_\rho)
\circ(\mathrm{id}_\rho\otimes s):\rho\to\rho$
is a scalar $a$ because $\rho$ is simple.
The subsequent comparisons determine $a$, the normalization scalars,
and the matrix entries in specified finite Hom spaces.

\begin{proposition}[Normalization into the algebraic classification]
\label{prop:normalize}
A complex fusion category with \eqref{eq:cat-fusion} and untwisted
pointed subcategory $\Vec_{\mathbb Z_3}$ is tensor equivalent to one
of the Evans--Gannon categories
$\mathcal T(\mathbb Z_3;\pm,\omega,M)$.
\end{proposition}
\begin{proof}
Appendix~\ref{app:categorical-normalization} proves the normalization
from the actual categorical splitting maps. Coherent invertible
actions and the four summands of $\rho^2$ reduce the associator to
finite coefficient comparisons. They give $a^2+3a=1$, a cube root
$\omega$, and the matrix equations of
Appendix~\ref{app:normalization-equations}.
For $\mathbb Z_3$, two quadratic entries already force $\omega=1$,
as shown there.\calc{C20}

Evans--Gannon reconstruction \cite[Theorem 2]{EG} then gives a
category with the same six simple types. The appendix proves tensor
compatibility of the faithful functor and expands each word morphism
into matrix entries between those types. The entries are scalar or
zero in both categories, so the functor is full and gives the
claimed tensor equivalence.\calc{C21}
\end{proof}

\begin{corollary}\label{cor:classify}
The fusion categories $\D_\pm$ are tensor equivalent to $\HH_2$ or
$\HH_3$, and $\Rep(U)\simeq_{\br}Z(\HH_3)$.
\end{corollary}
\begin{proof}
For $\mathbb Z_3$, Evans--Gannon's classification has four classes:
$\HH_2,\HH_3$ and their negative-dimension Galois associates
\cite[Theorem 3(ii)]{EG}.\calc{C20} Our category has its positive pivotal
structure. That structure is unique here even without positivity:
a tensor automorphism of the identity has scalar $z$ on $\rho$;
the appearances of $\one$ and $\rho$ in $\rho^2$ force
$z^2=1$ and $z^2=z$, so $z=1$. The remaining summands force its
scalars on every invertible to be one. Thus a tensor equivalence
cannot replace the positive dimensions by the negative branch.
Only $\HH_2,\HH_3$ remain.

To see the pivotal uniqueness explicitly, a tensor
automorphism $\eta$ acts by scalar $z$ on $\rho$ and
by $z^2$ on every summand of $\rho^2$.
The summands $\one$ and $\rho$ force $z^2=1=z$.
The other two noninvertible summands then also have
scalar one. Tensoring $\rho$ by $\alpha$ shows that
the scalar on $\alpha$ is one, and likewise for
$\alpha^2$. Thus the automorphism is the identity
on all six simples. The positive pivotal structure
therefore selects the positive classification branch,
without altering the associator on the pointed
subcategory already fixed.

These two categories are Morita equivalent
\cite[Theorem 1.4]{GS}, so their Drinfeld centers are braided
equivalent. Combine this with Lemma~\ref{lem:center}.
\end{proof}

\section{Why the equivalence preserves the ribbon structure}
\label{sec:ribbon}

The remaining point is the twist, rather than another comparison of
matrices. Positivity makes the answer automatic once the braided
equivalence has been established.

Section~\ref{sec:rank12} used character $T$ to establish
module survival, whereas ribbon compatibility concerns
the twist $\vartheta$. Removing the common
$e^{-2\pi ic/24}$ character factor gives the VOA twists.
The remaining step is to compare the specified positive
pivotal structures; Appendix~\ref{app:ribbon-comparisons}
gives the duality maps that make this comparison precise.

\begin{lemma}\label{lem:ribbon}
A complex-linear braided tensor equivalence between fusion categories
with positive spherical dimensions preserves their specified pivotal
structures and their corresponding ribbon twists.
\end{lemma}
\begin{proof}
Transport the target pivotal structure through the equivalence and
its canonical duality comparisons. It becomes a spherical structure
on the source with positive simple dimensions. A pseudounitary fusion
category has a unique positive pivotal structure
\cite[Proposition 8.23]{ENO}; thus the transported structure is the
specified source structure.

The Drinfeld isomorphism $u_X:X\to X^{**}$ is natural under braided
functors with these duality comparisons. With the convention
$j_X=u_X\vartheta_X$, preservation of $j$ and $u$ gives preservation
of $\vartheta$. Appendix~\ref{app:ribbon-comparisons} writes the duality
comparisons explicitly.
\end{proof}

\begin{corollary}\label{cor:ribbon}
The braided equivalence $\Rep(U)\simeq Z(\HH_3)$ is ribbon for the
existing VOA structure and the standard positive structure on the
Haagerup center.
\end{corollary}
\begin{proof}
The VOA dimensions are positive by Lemma~\ref{lem:positive}.
The standard center pivotal structure has the same dimension as
its underlying object in the unitary category $\HH_3$, hence is
positive \cite[Remark 2.35(i)]{DGNO}. Apply Lemma~\ref{lem:ribbon}.
\end{proof}

\paragraph{Braiding convention.}
For right $A$-modules, the tensor product uses the left action
$\ell_M^-=r_M\circ c_{M,A}^{-1}$.
With this convention the central free-module functor
$\C\to Z(\C_A)$ is braided for the given braiding on $\C$
\cite[Sections 3.3--3.4 and Corollary 4.1]{DMNO}.
The tensor and Morita equivalences used above induce braided center
equivalences with this orientation.

\paragraph{Twists versus character $T$.}
For a simple module of lowest weight $h$,
\[
\vartheta^{\mathrm{VOA}}=e^{2\pi iL_0}=e^{2\pi ih}\mathrm{id},
\qquad T_{\mathrm{character}}=e^{-2\pi ic/24}\operatorname{diag}(\vartheta)
 =\zeta_3^{-1}\operatorname{diag}(\vartheta).
\]
The vacuum twist is one; its character $T$ eigenvalue is
$\zeta_3^{-1}$. This common character factor is not part of the
ribbon twist. At $c=8$ the multiplicative anomaly
$e^{2\pi ic/8}$ is one, as required for a center.

The completed dependencies can be read as follows:
\begin{center}\small
\begin{tabular}{p{.42\linewidth}p{.5\linewidth}}
\toprule
Main assertion&Established input\\\midrule
VOA properties and positive form&Proposition~\ref{prop:structure}\\
Affine Lie algebra and lattice definition&Section~\ref{sec:definition-U}\\
Strong generation and $C_2$-cofiniteness&Theorems~\ref{thm:strong}, \ref{thm:c2}\\
Rationality and the twelve-module list&Corollary~\ref{cor:strong-rational}, Theorem~\ref{thm:rank12}\\
Braided Haagerup-center equivalence&Lemma~\ref{lem:center}, Proposition~\ref{prop:normalize}, Corollary~\ref{cor:classify}\\
Preservation of the ribbon structure&Corollary~\ref{cor:ribbon}\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:realization}]
Proposition~\ref{prop:structure}, Theorem~\ref{thm:strong}, and
Theorem~\ref{thm:c2} prove the structural and finiteness claims for
the explicitly defined lattice subalgebra. The full-corner argument
and Theorem~\ref{thm:rank12} prove rationality and exhaust its simples.
The $E_8$ extensions, the actual fusion rules, and the associator
normalization give the braided equivalence by
Corollary~\ref{cor:classify}. Corollary~\ref{cor:ribbon} upgrades it to
the stated ribbon equivalence.
\end{proof}

\clearpage
\appendix
\part*{Appendix}
\addcontentsline{toc}{part}{Appendix}

\section{The sixteen certificate-normalized highest-weight vectors}
\label{app:z-highest-vectors}

This appendix specifies the actual vectors $z_0,\ldots,z_{15}\in S_2$
used in the certificates, in their original order and normalization.
Their Zhu classes, together with the six affine generator classes, are the
$22$ generators used in the reduction.
The short formulas and sparse tables below define every vector without
requiring the reader to reconstruct an unnamed certificate basis.

\subsection{Coordinates, arithmetic, and lattice vectors}
\label{app:zgen-conventions}

We use the same simple-root coordinates $\alpha_0,\ldots,\alpha_7$
as Appendix~\ref{app:lattice-conventions}: the first two coordinates belong to $A_2$
and the last six to $E_6$. A tuple $\beta=(\beta_0,\ldots,\beta_7)$
denotes $\sum_i\beta_i\alpha_i$. The Gram matrix is
\begin{equation}\label{eq:zgen-gram}
Q=\begin{pmatrix}
2&-1&0&0&0&0&0&0\\
-1&2&0&0&0&0&0&0\\
0&0&2&0&-1&0&0&0\\
0&0&0&2&0&-1&0&0\\
0&0&-1&0&2&-1&0&0\\
0&0&0&-1&-1&2&-1&0\\
0&0&0&0&0&-1&2&-1\\
0&0&0&0&0&0&-1&2
\end{pmatrix}.
\end{equation}
Thus $(\beta,\gamma)=\beta^TQ\gamma$.
The cocycle, including the signs of bare exponentials, is
\begin{equation}\label{eq:zgen-cocycle}
\varepsilon(\beta,\gamma)
=(-1)^{\sum_i\beta_i\gamma_i+
\sum_{i>j}\beta_iQ_{ij}\gamma_j}.
\end{equation}

Fix
\begin{equation}\label{eq:zgen-field}
r=\sqrt{13}>0,\qquad q=\sqrt{-3}=i\sqrt3,\qquad
\theta=r+q,\qquad K=\mathbb Q(r,q).
\end{equation}
In particular, $r^2=13$, $q^2=-3$, and
$\theta^4-20\theta^2+256=0$.
The sparse tables express coefficients in the basis $1,r,q,rq$ of $K$.
The certificate instead stores a list of coefficients in descending
powers of $\theta$, with leading zeros omitted. The conversion is
\begin{equation}\label{eq:zgen-field-conversion}
c_0+c_1\theta+c_2\theta^2+c_3\theta^3
=(c_0+10c_2)+(c_1+4c_3)r+(c_1+36c_3)q+2c_2rq.
\end{equation}

For an ordered list $\nu=((n_1,i_1),\ldots,(n_k,i_k))$, put
\begin{equation}\label{eq:zgen-lattice-monomial}
\mathsf M(\beta;\nu)
=\alpha_{i_1}(-n_1)\cdots\alpha_{i_k}(-n_k)e^\beta.
\end{equation}
An empty list gives $\mathsf M(\beta;\varnothing)=e^\beta$,
and $e^{\mathbf0}=\mathbf1$.
All exponentials in this appendix are the bare exponentials for
\eqref{eq:zgen-cocycle}; no transported seven-coordinate signs are
implicit in the tables.

\subsection{The affine generators and the short formulas}
\label{app:zgen-short-formulas}

For completeness, the roots appearing in the affine generators are
\begin{align*}
s&=\alpha_2,\qquad
(c_0,\ldots,c_6)=(2,2,5,8,9,8,5),\\
\rho_0&=\alpha_0,&\rho_1&=\alpha_1,&\rho_2&=\alpha_3,\\
\rho_3&=\alpha_5,&\rho_4&=\alpha_6,&\rho_5&=\alpha_7,\\
\rho_6&=\alpha_2+\alpha_3+2\alpha_4+2\alpha_5+\alpha_6.
\end{align*}
Write $t=\sum_{i=0}^6c_i\rho_i=(2,2,5,10,10,18,14,8)$.
The six affine generators are
\begin{equation}\label{eq:zgen-affine-generators}
\begin{aligned}
E_s&=e^s,& F_s&=-e^{-s},& H_s&=s(-1)\mathbf1,\\
E_t&=\sum_{i=0}^6e^{\rho_i},&
F_t&=-\sum_{i=0}^6c_i e^{-\rho_i},&
H_t&=t(-1)\mathbf1.
\end{aligned}
\end{equation}
The ambient conformal vector and the level-$39$ Sugawara vector are
\begin{align}
\omega_W
&=\frac12\sum_{i,j=0}^7(Q^{-1})_{ij}
\alpha_i(-1)\alpha_j(-1)\mathbf1,
\label{eq:zgen-omega-W}\\
\omega_t
&=\frac1{82}\left(
\frac12(H_t)_{(-1)}H_t+(E_t)_{(-1)}F_t+(F_t)_{(-1)}E_t
\right).
\label{eq:zgen-omega-t}
\end{align}

The following eight vectors have short expressions:
\begin{align}
z_0&=s(-1)e^s=TE_s,
\label{eq:zgen-z0}\\
z_1&=s(-1)^2\mathbf1=(H_s)_{(-1)}H_s,
\label{eq:zgen-z1}\\
z_2&=\frac14\left(
\frac12(H_t)_{(-1)}H_t+(E_t)_{(-1)}F_t+(F_t)_{(-1)}E_t
\right)=\frac{41}{2}\omega_t,
\label{eq:zgen-z2}\\
z_3&=\frac3{20}z_1+\frac15z_2-\frac35\omega_W,
\label{eq:zgen-z3}\\
z_5&=\sum_{i=0}^6\rho_i(-1)e^{\rho_i}=TE_t,
\label{eq:zgen-z5}\\
z_6&=(E_s)_{(-1)}E_t
=\sum_{i=0}^6\varepsilon(s,\rho_i)e^{s+\rho_i},
\label{eq:zgen-z6}\\
z_7&=(E_t)_{(-1)}E_t,
\label{eq:zgen-z7}\\
z_9&=e^{\beta_1}+\frac{7-3rq}{20}e^{\beta_2}
-\frac{r+3q}{2}e^{\beta_3}.
\label{eq:zgen-z9}
\end{align}
Here $T=L_{-1}^W$ and the three lattice vectors are
\begin{equation}\label{eq:zgen-seed-vectors}
\begin{aligned}
\beta_1&=(0,0,1,2,1,3,2,1),\\
\beta_2&=(0,0,2,2,3,4,3,2),\\
\beta_3&=(1,1,1,1,1,2,2,1).
\end{aligned}
\end{equation}
Thus $z_9$ is precisely the normalized seed $v'$ of the certificates:
\begin{equation}\label{eq:zgen-z9-theta}
z_9=e^{\beta_1}
+\left(\frac{11}{10}-\frac{3\theta^2}{40}\right)e^{\beta_2}
-\left(\frac{\theta^3}{32}+\frac{3\theta}{8}\right)e^{\beta_3}.
\end{equation}

The normal product in \eqref{eq:zgen-z7} can also be written
entirely in lattice coordinates:
\begin{equation}\label{eq:zgen-z7-expanded}
\begin{aligned}
z_7={}&\sum_{\substack{0\leq i<j\leq6\\(\rho_i,\rho_j)=-1}}
\varepsilon(\rho_i,\rho_j)(\rho_i-\rho_j)(-1)e^{\rho_i+\rho_j}\\
&+2\sum_{\substack{0\leq i<j\leq6\\(\rho_i,\rho_j)=0}}
\varepsilon(\rho_i,\rho_j)e^{\rho_i+\rho_j}.
\end{aligned}
\end{equation}

\subsection{The ordering and highest weights}
\label{app:zgen-order}

Write $(r_a,j_a)$ for the highest weight of $z_a$ under the
zeroth modes of the two affine generator triples. The ordered list is
\begin{center}
\begin{tabular}{@{}crr@{\qquad}crr@{}}
\toprule
$a$&$(r_a,j_a)$&$(r_a+1)(j_a+1)$&
$a$&$(r_a,j_a)$&$(r_a+1)(j_a+1)$\\
\midrule
0&$(2,0)$&3&8&$(0,4)$&5\\
1&$(0,0)$&1&9&$(1,13)$&28\\
2&$(0,0)$&1&10&$(1,7)$&16\\
3&$(0,0)$&1&11&$(1,5)$&12\\
4&$(0,0)$&1&12&$(1,1)$&4\\
5&$(0,2)$&3&13&$(0,12)$&13\\
6&$(2,2)$&9&14&$(0,8)$&9\\
7&$(0,4)$&5&15&$(0,8)$&9\\
\bottomrule
\end{tabular}
\end{center}
In particular,
\begin{equation}\label{eq:zgen-highest-equations}
(E_s)_{(0)}z_a=(E_t)_{(0)}z_a=0,\qquad
(H_s)_{(0)}z_a=r_a z_a,\qquad (H_t)_{(0)}z_a=j_a z_a.
\end{equation}
The zero-mode lowering vectors are the unnormalized vectors
\begin{equation}\label{eq:zgen-lowering-vectors}
(F_s)_{(0)}^p(F_t)_{(0)}^b z_a,
\qquad 0\leq p\leq r_a,\quad 0\leq b\leq j_a.
\end{equation}
Their $120$ members form a basis of $S_2$.
Here ``highest weight'' refers to the finite-dimensional Lie algebra $\mathfrak g$;
it does not assert that all positive affine modes act by zero.

\subsection{How the certificate obtained these vectors}
\label{app:zgen-calculation}

The source is calculation C03 in the active lattice tree
\path{shared/lattice/}.
Its exact vector file is
\begin{quote}\small
\path{shared/lattice/research/results/haagerup_c8_degree_two_exact_basis.json}.
\end{quote}
The index $a$ in this appendix is exactly the zero-based index in
that file's \texttt{highest\_weight\_vectors} array.
An entry \texttt{[i, coefficients]} in its
\texttt{basis\_coordinates} denotes a multiple of the zero-based
entry $i$ in its \texttt{basis} array. The displayed lattice
formulas are obtained by substituting those basis entries, multiplying
the exact coefficients in $K$, and collecting equal lattice monomials.

The construction is implemented in
\begin{quote}\small
\path{shared/lattice/research/haagerup_c8_closure_exact.py}.
\end{quote}
Its method \texttt{lift} reconstructs the ordered $120$-vector basis
over $K$ from the generation words stored in
\begin{quote}\small
\path{shared/lattice/research/results/haagerup_c8_modp_basis_10009_0_1.json}.
\end{quote}
The initial words are derivatives and normal products of affine generators,
the coset conformal vector, the chosen axis, and the seed.
Further words are affine generator zeroth products and first products of
previously constructed weight-two vectors.
Each word is reduced against the previously accepted rows of its
Cartan weight, and its first remaining lattice-monomial coefficient is normalized
to one. The prime-$10009$ calculation supplies the words and pivots;
the vectors and reductions are recomputed over $K$.

The method \texttt{highest\_vectors} then computes the affine generator
zeroth-mode matrices. On each nonnegative Cartan-weight subspace it
forms the stacked equations for $(E_s)_{(0)}$ and $(E_t)_{(0)}$,
and solves their joint kernel by exact row reduction over $K$.
For each nonpivot coordinate it sets that coordinate to one and the
other nonpivot coordinates to zero. This determines the displayed
ordered kernel basis, including the choices among repeated highest
weights. The entries called \texttt{dimensions} in the JSON are
$(r_a+1,j_a+1)$, rather than $(r_a,j_a)$.

The closure results are recorded separately in
\begin{quote}\small
\path{shared/lattice/research/results/haagerup_c8_closure_exact.json}.
\end{quote}
To check the formulas directly, apply the affine generator zeroth modes using
\begin{equation}\label{eq:zgen-lattice-mode}
Y(e^\alpha,z)e^\beta
=\varepsilon(\alpha,\beta)z^{(\alpha,\beta)}
\exp\left(\sum_{n>0}\frac{\alpha(-n)}n z^n\right)e^{\alpha+\beta},
\end{equation}
together with the Heisenberg commutator and positive-mode exponential.
The tables satisfy \eqref{eq:zgen-highest-equations}; their
unnormalized lowering vectors \eqref{eq:zgen-lowering-vectors} have exact rank
$120$. The short conformal and normal-product formulas above agree
with the same expanded certificate vectors.

\subsection{Complete sparse expansions of the remaining vectors}
\label{app:zgen-sparse-tables}

For $a\in\{4,8,10,11,12,13,14,15\}$, the following table for $z_a$
is its definition as an explicit lattice vector:
\begin{equation}\label{eq:zgen-sparse-definition}
z_a=\frac1{D_a}
\sum_{(\beta,\nu)\text{ in the table for }z_a}
p_a(\beta,\nu;r,q)\,\mathsf M(\beta;\nu).
\end{equation}
The table header gives $D_a$, and the last column gives the integer
polynomial $p_a$ in $1,r,q,rq$. Every nonzero term is listed;
unlisted coefficients are zero. The prefactor $1/D_a$ is part of
the formula and preserves the certificate normalization.

For example, the first row of the $z_4$ table has
$\beta=(-1,-1,0,0,0,0,1,1)$, no Heisenberg-mode factors, and coefficient $39$.
It therefore contributes $(39/130)e^\beta=(3/10)e^\beta$ to $z_4$.
A nonempty $\nu$ inserts the listed Heisenberg modes in
\eqref{eq:zgen-lattice-monomial}; equal lattice vector and Heisenberg-mode labels
are collected. The symbols $D_a$ here are normalization denominators,
not the coefficient spaces $D_3,D_4$ of strong generation.

\subsubsection{The vector \texorpdfstring{$z_{4}$}{z4}: \texorpdfstring{$D_{4}=130$}{D4=130}}
\label{app:zgen-table-4}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}p{0.38\linewidth}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}@{}}
\toprule
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endfirsthead
\toprule
\multicolumn{3}{l}{\textit{The vector $z_{4}$, continued; $D_{4}=130$}}\\
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
$ (-1,-1,0,0,0,0,1,1) $ & $ \varnothing $ & $ 39 $\\
$ (-1,-1,0,0,0,1,1,0) $ & $ \varnothing $ & $ 39 $\\
$ (-1,-1,0,1,0,1,0,0) $ & $ \varnothing $ & $ 39 $\\
$ (-1,-1,1,1,2,2,1,1) $ & $ \varnothing $ & $ -39 $\\
$ (-1,0,0,0,0,0,0,1) $ & $ \varnothing $ & $ -39 $\\
$ (-1,0,0,0,0,1,0,0) $ & $ \varnothing $ & $ 39 $\\
$ (-1,0,0,1,0,0,0,0) $ & $ \varnothing $ & $ 78 $\\
$ (-1,0,1,1,2,2,1,0) $ & $ \varnothing $ & $ -78 $\\
$ (0,-1,0,0,0,0,0,1) $ & $ \varnothing $ & $ 39 $\\
$ (0,-1,0,0,0,1,0,0) $ & $ \varnothing $ & $ -39 $\\
$ (0,-1,0,1,0,0,0,0) $ & $ \varnothing $ & $ -78 $\\
$ (0,-1,1,1,2,2,1,0) $ & $ \varnothing $ & $ 78 $\\
$ (0,0,-1,-1,-2,-2,0,0) $ & $ \varnothing $ & $ 15r $\\
$ (0,0,-1,-1,-2,-1,-1,0) $ & $ \varnothing $ & $ 15r $\\
$ (0,0,-1,0,-2,-2,-1,0) $ & $ \varnothing $ & $ -15r $\\
$ (0,0,-1,0,-2,-1,-1,-1) $ & $ \varnothing $ & $ 30r $\\
$ (0,0,0,-1,0,0,0,1) $ & $ \varnothing $ & $ -15r $\\
$ (0,0,0,-1,0,0,1,0) $ & $ \varnothing $ & $ -15r $\\
$ (0,0,0,0,0,-1,0,1) $ & $ \varnothing $ & $ 6r $\\
$ \mathbf 0 $ & $ \bigl((1,0),(1,2)\bigr) $ & $ 65 $\\
$ \mathbf 0 $ & $ \bigl((1,0),(1,4)\bigr) $ & $ 130 $\\
$ \mathbf 0 $ & $ \bigl((1,0),(1,5)\bigr) $ & $ 78 $\\
$ \mathbf 0 $ & $ \bigl((1,0),(1,6)\bigr) $ & $ 65 $\\
$ \mathbf 0 $ & $ \bigl((1,0),(1,7)\bigr) $ & $ 52 $\\
$ \mathbf 0 $ & $ \bigl((1,1),(1,2)\bigr) $ & $ -65 $\\
$ \mathbf 0 $ & $ \bigl((1,1),(1,4)\bigr) $ & $ -130 $\\
$ \mathbf 0 $ & $ \bigl((1,1),(1,5)\bigr) $ & $ -78 $\\
$ \mathbf 0 $ & $ \bigl((1,1),(1,6)\bigr) $ & $ -65 $\\
$ \mathbf 0 $ & $ \bigl((1,1),(1,7)\bigr) $ & $ -52 $\\
$ \mathbf 0 $ & $ \bigl((1,2),(1,2)\bigr) $ & $ -10r $\\
$ \mathbf 0 $ & $ \bigl((1,2),(1,3)\bigr) $ & $ -21r $\\
$ \mathbf 0 $ & $ \bigl((1,2),(1,4)\bigr) $ & $ -40r $\\
$ \mathbf 0 $ & $ \bigl((1,2),(1,5)\bigr) $ & $ -27r $\\
$ \mathbf 0 $ & $ \bigl((1,2),(1,6)\bigr) $ & $ -8r $\\
$ \mathbf 0 $ & $ \bigl((1,2),(1,7)\bigr) $ & $ -4r $\\
$ \mathbf 0 $ & $ \bigl((1,3),(1,3)\bigr) $ & $ -21r $\\
$ \mathbf 0 $ & $ \bigl((1,3),(1,4)\bigr) $ & $ -42r $\\
$ \mathbf 0 $ & $ \bigl((1,3),(1,5)\bigr) $ & $ -33r $\\
$ \mathbf 0 $ & $ \bigl((1,3),(1,6)\bigr) $ & $ 3r $\\
$ \mathbf 0 $ & $ \bigl((1,3),(1,7)\bigr) $ & $ 9r $\\
$ \mathbf 0 $ & $ \bigl((1,4),(1,4)\bigr) $ & $ -40r $\\
$ \mathbf 0 $ & $ \bigl((1,4),(1,5)\bigr) $ & $ -54r $\\
$ \mathbf 0 $ & $ \bigl((1,4),(1,6)\bigr) $ & $ -16r $\\
$ \mathbf 0 $ & $ \bigl((1,4),(1,7)\bigr) $ & $ -8r $\\
$ \mathbf 0 $ & $ \bigl((1,5),(1,5)\bigr) $ & $ -18r $\\
$ \mathbf 0 $ & $ \bigl((1,5),(1,6)\bigr) $ & $ -6r $\\
$ \mathbf 0 $ & $ \bigl((1,5),(1,7)\bigr) $ & $ -6r $\\
$ \mathbf 0 $ & $ \bigl((1,6),(1,6)\bigr) $ & $ -7r $\\
$ \mathbf 0 $ & $ \bigl((1,6),(1,7)\bigr) $ & $ -7r $\\
$ \mathbf 0 $ & $ \bigl((1,7),(1,7)\bigr) $ & $ -4r $\\
$ (0,0,0,0,0,1,0,-1) $ & $ \varnothing $ & $ 6r $\\
$ (0,0,0,1,0,0,-1,0) $ & $ \varnothing $ & $ -27r $\\
$ (0,0,0,1,0,0,0,-1) $ & $ \varnothing $ & $ -24r $\\
$ (0,0,1,0,2,1,1,1) $ & $ \varnothing $ & $ 30r $\\
$ (0,0,1,0,2,2,1,0) $ & $ \varnothing $ & $ -15r $\\
$ (0,0,1,1,2,1,1,0) $ & $ \varnothing $ & $ 24r $\\
$ (0,0,1,1,2,2,0,0) $ & $ \varnothing $ & $ 27r $\\
$ (0,1,-1,-1,-2,-2,-1,0) $ & $ \varnothing $ & $ 195 $\\
$ (0,1,0,-1,0,0,0,0) $ & $ \varnothing $ & $ -195 $\\
$ (0,1,0,0,0,-1,0,0) $ & $ \varnothing $ & $ -156 $\\
$ (0,1,0,0,0,0,0,-1) $ & $ \varnothing $ & $ 156 $\\
$ (1,0,-1,-1,-2,-2,-1,0) $ & $ \varnothing $ & $ -195 $\\
$ (1,0,0,-1,0,0,0,0) $ & $ \varnothing $ & $ 195 $\\
$ (1,0,0,0,0,-1,0,0) $ & $ \varnothing $ & $ 156 $\\
$ (1,0,0,0,0,0,0,-1) $ & $ \varnothing $ & $ -156 $\\
$ (1,1,-1,-1,-2,-2,-1,-1) $ & $ \varnothing $ & $ -390 $\\
$ (1,1,0,-1,0,-1,0,0) $ & $ \varnothing $ & $ 390 $\\
$ (1,1,0,0,0,-1,-1,0) $ & $ \varnothing $ & $ 702 $\\
$ (1,1,0,0,0,0,-1,-1) $ & $ \varnothing $ & $ 702 $\\
\end{longtable}
\endgroup

\subsubsection{The vector \texorpdfstring{$z_{8}$}{z8}: \texorpdfstring{$D_{8}=6177600$}{D8=6177600}}
\label{app:zgen-table-8}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}p{0.38\linewidth}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}@{}}
\toprule
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endfirsthead
\toprule
\multicolumn{3}{l}{\textit{The vector $z_{8}$, continued; $D_{8}=6177600$}}\\
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
$ (-1,-1,0,1,0,1,1,1) $ & $ \varnothing $ & $ -335530r\allowbreak +1220960q $\\
$ (-1,-1,1,1,2,3,2,1) $ & $ \varnothing $ & $ 335530r\allowbreak -1220960q $\\
$ (-1,0,0,0,0,1,1,1) $ & $ \varnothing $ & $ 1342120\allowbreak -1408800r\allowbreak -1677650q\allowbreak -375680rq $\\
$ (-1,0,0,1,0,1,1,0) $ & $ \varnothing $ & $ 1342120\allowbreak -1744330r\allowbreak -456690q\allowbreak -375680rq $\\
$ (-1,0,1,1,2,2,2,1) $ & $ \varnothing $ & $ 1342120\allowbreak -1073270r\allowbreak -2898610q\allowbreak -375680rq $\\
$ (0,-1,0,0,0,1,1,1) $ & $ \varnothing $ & $ 1342120\allowbreak +1408800r\allowbreak +1677650q\allowbreak -375680rq $\\
$ (0,-1,0,1,0,1,1,0) $ & $ \varnothing $ & $ 1342120\allowbreak +1744330r\allowbreak +456690q\allowbreak -375680rq $\\
$ (0,-1,1,1,2,2,2,1) $ & $ \varnothing $ & $ 1342120\allowbreak +1073270r\allowbreak +2898610q\allowbreak -375680rq $\\
$ (0,0,-1,0,-2,-1,0,0) $ & $ \varnothing $ & $ -9308195\allowbreak -1613055rq $\\
$ (0,0,0,0,0,0,1,1) $ & $ \bigl((1,0)\bigr) $ & $ 671060\allowbreak -536635r\allowbreak -1449305q\allowbreak -187840rq $\\
$ (0,0,0,0,0,0,1,1) $ & $ \bigl((1,1)\bigr) $ & $ 671060\allowbreak +536635r\allowbreak +1449305q\allowbreak -187840rq $\\
$ (0,0,0,0,0,0,1,1) $ & $ \bigl((1,2)\bigr) $ & $ 5340530\allowbreak -134070rq $\\
$ (0,0,0,0,0,0,1,1) $ & $ \bigl((1,3)\bigr) $ & $ 7325760\allowbreak +671060rq $\\
$ (0,0,0,0,0,0,1,1) $ & $ \bigl((1,4)\bigr) $ & $ 10681060\allowbreak -268140rq $\\
$ (0,0,0,0,0,0,1,1) $ & $ \bigl((1,5)\bigr) $ & $ 3676855\allowbreak -348795rq $\\
$ (0,0,0,0,0,0,1,1) $ & $ \bigl((1,6)\bigr) $ & $ 8402225\allowbreak -3032325rq $\\
$ (0,0,0,0,0,0,1,1) $ & $ \bigl((1,7)\bigr) $ & $ -4725370\allowbreak +2683530rq $\\
$ (0,0,0,0,0,1,0,1) $ & $ \varnothing $ & $ 17112030\allowbreak -4789920rq $\\
$ (0,0,0,0,0,1,1,0) $ & $ \bigl((1,0)\bigr) $ & $ -671060\allowbreak +872165r\allowbreak +228345q\allowbreak +187840rq $\\
$ (0,0,0,0,0,1,1,0) $ & $ \bigl((1,1)\bigr) $ & $ -671060\allowbreak -872165r\allowbreak -228345q\allowbreak +187840rq $\\
$ (0,0,0,0,0,1,1,0) $ & $ \bigl((1,2)\bigr) $ & $ 5340530\allowbreak -134070rq $\\
$ (0,0,0,0,0,1,1,0) $ & $ \bigl((1,3)\bigr) $ & $ 7325760\allowbreak +671060rq $\\
$ (0,0,0,0,0,1,1,0) $ & $ \bigl((1,4)\bigr) $ & $ 10681060\allowbreak -268140rq $\\
$ (0,0,0,0,0,1,1,0) $ & $ \bigl((1,5)\bigr) $ & $ 22732190\allowbreak -2280610rq $\\
$ (0,0,0,0,0,1,1,0) $ & $ \bigl((1,6)\bigr) $ & $ -8709805\allowbreak +1757595rq $\\
$ (0,0,0,0,0,1,1,0) $ & $ \bigl((1,7)\bigr) $ & $ -3984435\allowbreak -925935rq $\\
$ (0,0,0,1,0,0,0,1) $ & $ \varnothing $ & $ 27102465\allowbreak -3912165rq $\\
$ (0,0,0,1,0,0,1,0) $ & $ \varnothing $ & $ 16127800\allowbreak -5603080rq $\\
$ (0,0,0,1,0,1,0,0) $ & $ \bigl((1,0)\bigr) $ & $ -2013180\allowbreak +2616495r\allowbreak +685035q\allowbreak +563520rq $\\
$ (0,0,0,1,0,1,0,0) $ & $ \bigl((1,1)\bigr) $ & $ -2013180\allowbreak -2616495r\allowbreak -685035q\allowbreak +563520rq $\\
$ (0,0,0,1,0,1,0,0) $ & $ \bigl((1,2)\bigr) $ & $ -3967665\allowbreak -1747125rq $\\
$ (0,0,0,1,0,1,0,0) $ & $ \bigl((1,3)\bigr) $ & $ 6098235\allowbreak -4564725rq $\\
$ (0,0,0,1,0,1,0,0) $ & $ \bigl((1,4)\bigr) $ & $ -7935330\allowbreak -3494250rq $\\
$ (0,0,0,1,0,1,0,0) $ & $ \bigl((1,5)\bigr) $ & $ -12012000\allowbreak +96360rq $\\
$ (0,0,0,1,0,1,0,0) $ & $ \bigl((1,6)\bigr) $ & $ 2021565\allowbreak -974115rq $\\
$ (0,0,0,1,0,1,0,0) $ & $ \bigl((1,7)\bigr) $ & $ -3984435\allowbreak -925935rq $\\
$ (0,0,1,0,2,2,2,1) $ & $ \varnothing $ & $ 13401661\allowbreak +467231rq $\\
$ (0,0,1,1,2,2,1,1) $ & $ \bigl((1,0)\bigr) $ & $ -2013180\allowbreak +1609905r\allowbreak +4347915q\allowbreak +563520rq $\\
$ (0,0,1,1,2,2,1,1) $ & $ \bigl((1,1)\bigr) $ & $ -2013180\allowbreak -1609905r\allowbreak -4347915q\allowbreak +563520rq $\\
$ (0,0,1,1,2,2,1,1) $ & $ \bigl((1,2)\bigr) $ & $ 10065900\allowbreak -2817600rq $\\
$ (0,0,1,1,2,2,1,1) $ & $ \bigl((1,3)\bigr) $ & $ 21482331\allowbreak -3155499rq $\\
$ (0,0,1,1,2,2,1,1) $ & $ \bigl((1,4)\bigr) $ & $ 20131800\allowbreak -5635200rq $\\
$ (0,0,1,1,2,2,1,1) $ & $ \bigl((1,5)\bigr) $ & $ 27136005\allowbreak -5554545rq $\\
$ (0,0,1,1,2,2,1,1) $ & $ \bigl((1,6)\bigr) $ & $ 2868762\allowbreak -3252498rq $\\
$ (0,0,1,1,2,2,1,1) $ & $ \bigl((1,7)\bigr) $ & $ -17263038\allowbreak +2382702rq $\\
$ (0,0,1,1,2,2,2,0) $ & $ \varnothing $ & $ -21988408\allowbreak +5066232rq $\\
$ (0,0,1,1,2,3,1,0) $ & $ \varnothing $ & $ -7322913\allowbreak +5724027rq $\\
$ (0,0,1,2,2,2,1,0) $ & $ \varnothing $ & $ -11273808\allowbreak +3155712rq $\\
$ (0,1,0,0,0,0,0,1) $ & $ \varnothing $ & $ 14092260\allowbreak -1771215r\allowbreak +321555q\allowbreak -3944640rq $\\
$ (0,1,0,0,0,0,1,0) $ & $ \varnothing $ & $ 13421200\allowbreak -3381120r\allowbreak -4026360q\allowbreak -3756800rq $\\
$ (0,1,0,0,0,1,0,0) $ & $ \varnothing $ & $ 14092260\allowbreak -764625r\allowbreak -3341325q\allowbreak -3944640rq $\\
$ (0,1,0,1,0,0,0,0) $ & $ \varnothing $ & $ 16105440\allowbreak +7084860r\allowbreak -1286220q\allowbreak -4508160rq $\\
$ (0,1,1,1,2,2,1,0) $ & $ \varnothing $ & $ 16105440\allowbreak +3058500r\allowbreak +13365300q\allowbreak -4508160rq $\\
$ (1,0,0,0,0,0,0,1) $ & $ \varnothing $ & $ 14092260\allowbreak +1771215r\allowbreak -321555q\allowbreak -3944640rq $\\
$ (1,0,0,0,0,0,1,0) $ & $ \varnothing $ & $ 13421200\allowbreak +3381120r\allowbreak +4026360q\allowbreak -3756800rq $\\
$ (1,0,0,0,0,1,0,0) $ & $ \varnothing $ & $ 14092260\allowbreak +764625r\allowbreak +3341325q\allowbreak -3944640rq $\\
$ (1,0,0,1,0,0,0,0) $ & $ \varnothing $ & $ 16105440\allowbreak -7084860r\allowbreak +1286220q\allowbreak -4508160rq $\\
$ (1,0,1,1,2,2,1,0) $ & $ \varnothing $ & $ 16105440\allowbreak -3058500r\allowbreak -13365300q\allowbreak -4508160rq $\\
$ (1,1,0,0,0,0,0,0) $ & $ \bigl((1,0)\bigr) $ & $ 28184520\allowbreak -7889280rq $\\
$ (1,1,0,0,0,0,0,0) $ & $ \bigl((1,1)\bigr) $ & $ -28184520\allowbreak +7889280rq $\\
$ (1,1,0,0,0,0,0,0) $ & $ \bigl((1,2)\bigr) $ & $ 1206630r\allowbreak +16021590q $\\
$ (1,1,0,0,0,0,0,0) $ & $ \bigl((1,3)\bigr) $ & $ 8452800r\allowbreak +10065900q $\\
$ (1,1,0,0,0,0,0,0) $ & $ \bigl((1,4)\bigr) $ & $ 2413260r\allowbreak +32043180q $\\
$ (1,1,0,0,0,0,0,0) $ & $ \bigl((1,5)\bigr) $ & $ 2735880r\allowbreak +22704240q $\\
$ (1,1,0,0,0,0,0,0) $ & $ \bigl((1,6)\bigr) $ & $ -3865050r\allowbreak +9982050q $\\
$ (1,1,0,0,0,0,0,0) $ & $ \bigl((1,7)\bigr) $ & $ -3703740r\allowbreak +5312580q $\\
\end{longtable}
\endgroup

\subsubsection{The vector \texorpdfstring{$z_{10}$}{z10}: \texorpdfstring{$D_{10}=132$}{D10=132}}
\label{app:zgen-table-10}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}p{0.38\linewidth}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}@{}}
\toprule
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endfirsthead
\toprule
\multicolumn{3}{l}{\textit{The vector $z_{10}$, continued; $D_{10}=132$}}\\
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
$ (-1,0,1,1,1,2,2,1) $ & $ \varnothing $ & $ -66\allowbreak -2q $\\
$ (0,-1,1,1,1,2,2,1) $ & $ \varnothing $ & $ -66\allowbreak +2q $\\
$ (0,0,0,0,-1,0,1,1) $ & $ \varnothing $ & $ -6\allowbreak -14rq $\\
$ (0,0,1,0,1,2,2,1) $ & $ \varnothing $ & $ 6\allowbreak -14rq $\\
$ (0,0,1,1,1,1,2,1) $ & $ \varnothing $ & $ 36\allowbreak +4rq $\\
$ (0,0,1,1,1,2,1,1) $ & $ \bigl((1,0)\bigr) $ & $ 66\allowbreak +2q $\\
$ (0,0,1,1,1,2,1,1) $ & $ \bigl((1,1)\bigr) $ & $ 66\allowbreak -2q $\\
$ (0,0,1,1,1,2,1,1) $ & $ \bigl((1,2)\bigr) $ & $ 6\allowbreak +14rq $\\
$ (0,0,1,1,1,2,1,1) $ & $ \bigl((1,3)\bigr) $ & $ 12 $\\
$ (0,0,1,1,1,2,1,1) $ & $ \bigl((1,4)\bigr) $ & $ 12\allowbreak +28rq $\\
$ (0,0,1,1,1,2,1,1) $ & $ \bigl((1,5)\bigr) $ & $ -24\allowbreak +24rq $\\
$ (0,0,1,1,1,2,1,1) $ & $ \bigl((1,6)\bigr) $ & $ -66\allowbreak +14rq $\\
$ (0,0,1,1,1,2,1,1) $ & $ \bigl((1,7)\bigr) $ & $ -36\allowbreak +4rq $\\
$ (0,0,1,1,1,2,2,0) $ & $ \varnothing $ & $ -36\allowbreak +4rq $\\
$ (0,0,1,2,1,2,1,0) $ & $ \varnothing $ & $ 48\allowbreak -24rq $\\
$ (0,0,2,2,3,3,2,1) $ & $ \varnothing $ & $ -48\allowbreak -24rq $\\
$ (0,1,1,1,1,1,1,1) $ & $ \varnothing $ & $ -33\allowbreak +33r\allowbreak +3q\allowbreak +33rq $\\
$ (0,1,1,1,1,2,1,0) $ & $ \varnothing $ & $ -33\allowbreak -33r\allowbreak +3q\allowbreak -33rq $\\
$ (1,0,1,1,1,1,1,1) $ & $ \varnothing $ & $ -33\allowbreak -33r\allowbreak -3q\allowbreak +33rq $\\
$ (1,0,1,1,1,2,1,0) $ & $ \varnothing $ & $ -33\allowbreak +33r\allowbreak -3q\allowbreak -33rq $\\
$ (1,1,0,0,-1,0,0,0) $ & $ \varnothing $ & $ 66r\allowbreak +162q $\\
$ (1,1,1,0,1,1,1,1) $ & $ \varnothing $ & $ -66r\allowbreak +162q $\\
$ (1,1,1,1,1,1,1,0) $ & $ \varnothing $ & $ 168q $\\
\end{longtable}
\endgroup

\subsubsection{The vector \texorpdfstring{$z_{11}$}{z11}: \texorpdfstring{$D_{11}=278720$}{D11=278720}}
\label{app:zgen-table-11}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}p{0.38\linewidth}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}@{}}
\toprule
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endfirsthead
\toprule
\multicolumn{3}{l}{\textit{The vector $z_{11}$, continued; $D_{11}=278720$}}\\
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
$ (-1,-1,1,1,1,2,2,1) $ & $ \varnothing $ & $ -13871r\allowbreak -13351q $\\
$ (-1,0,1,1,1,2,1,1) $ & $ \varnothing $ & $ -13871r\allowbreak -13351q $\\
$ (0,-1,1,1,1,2,1,1) $ & $ \varnothing $ & $ 13871r\allowbreak +13351q $\\
$ (0,0,0,0,-1,0,0,1) $ & $ \varnothing $ & $ 26975\allowbreak +5235rq $\\
$ (0,0,0,0,-1,0,1,0) $ & $ \varnothing $ & $ 26975\allowbreak +5235rq $\\
$ (0,0,0,1,-1,0,0,0) $ & $ \varnothing $ & $ 38506\allowbreak -19166rq $\\
$ (0,0,1,0,1,1,2,1) $ & $ \varnothing $ & $ -42380\allowbreak +100rq $\\
$ (0,0,1,0,1,2,1,1) $ & $ \varnothing $ & $ -42380\allowbreak +100rq $\\
$ (0,0,1,1,1,1,1,1) $ & $ \bigl((1,0)\bigr) $ & $ 138710\allowbreak +14638r\allowbreak -28002q\allowbreak +10270rq $\\
$ (0,0,1,1,1,1,1,1) $ & $ \bigl((1,1)\bigr) $ & $ 138710\allowbreak -14638r\allowbreak +28002q\allowbreak +10270rq $\\
$ (0,0,1,1,1,1,1,1) $ & $ \bigl((1,2)\bigr) $ & $ 26182\allowbreak -14898rq $\\
$ (0,0,1,1,1,1,1,1) $ & $ \bigl((1,3)\bigr) $ & $ -70122\allowbreak -1954rq $\\
$ (0,0,1,1,1,1,1,1) $ & $ \bigl((1,4)\bigr) $ & $ 52364\allowbreak -29796rq $\\
$ (0,0,1,1,1,1,1,1) $ & $ \bigl((1,5)\bigr) $ & $ -57824\allowbreak -29536rq $\\
$ (0,0,1,1,1,1,1,1) $ & $ \bigl((1,6)\bigr) $ & $ -57044\allowbreak -21060rq $\\
$ (0,0,1,1,1,1,1,1) $ & $ \bigl((1,7)\bigr) $ & $ -13884\allowbreak -12684rq $\\
$ (0,0,1,1,1,2,1,0) $ & $ \bigl((1,0)\bigr) $ & $ -138710\allowbreak -767r\allowbreak +41353q\allowbreak -10270rq $\\
$ (0,0,1,1,1,2,1,0) $ & $ \bigl((1,1)\bigr) $ & $ -138710\allowbreak +767r\allowbreak -41353q\allowbreak -10270rq $\\
$ (0,0,1,1,1,2,1,0) $ & $ \bigl((1,2)\bigr) $ & $ 793\allowbreak +20133rq $\\
$ (0,0,1,1,1,2,1,0) $ & $ \bigl((1,3)\bigr) $ & $ 54717\allowbreak +7289rq $\\
$ (0,0,1,1,1,2,1,0) $ & $ \bigl((1,4)\bigr) $ & $ 1586\allowbreak +40266rq $\\
$ (0,0,1,1,1,2,1,0) $ & $ \bigl((1,5)\bigr) $ & $ 70928\allowbreak +33744rq $\\
$ (0,0,1,1,1,2,1,0) $ & $ \bigl((1,6)\bigr) $ & $ 84019\allowbreak +26295rq $\\
$ (0,0,1,1,1,2,1,0) $ & $ \bigl((1,7)\bigr) $ & $ 70135\allowbreak +13611rq $\\
$ (0,0,2,1,3,3,2,1) $ & $ \varnothing $ & $ -66248\allowbreak +17112rq $\\
$ (0,1,0,0,-1,0,0,0) $ & $ \varnothing $ & $ -77090\allowbreak -6235r\allowbreak -132275q\allowbreak -31610rq $\\
$ (0,1,1,0,1,1,1,1) $ & $ \varnothing $ & $ 200330\allowbreak -52450r\allowbreak +75790q\allowbreak -11070rq $\\
$ (0,1,1,1,1,1,1,0) $ & $ \varnothing $ & $ 61620\allowbreak -8536r\allowbreak -8216q\allowbreak -21340rq $\\
$ (1,0,0,0,-1,0,0,0) $ & $ \varnothing $ & $ -77090\allowbreak +6235r\allowbreak +132275q\allowbreak -31610rq $\\
$ (1,0,1,0,1,1,1,1) $ & $ \varnothing $ & $ 200330\allowbreak +52450r\allowbreak -75790q\allowbreak -11070rq $\\
$ (1,0,1,1,1,1,1,0) $ & $ \varnothing $ & $ 61620\allowbreak +8536r\allowbreak +8216q\allowbreak -21340rq $\\
$ (1,1,0,0,-1,-1,0,0) $ & $ \varnothing $ & $ 12470r\allowbreak +264550q $\\
$ (1,1,1,0,1,1,1,0) $ & $ \varnothing $ & $ -104900r\allowbreak +151580q $\\
$ (1,1,1,1,1,1,0,0) $ & $ \varnothing $ & $ -134442r\allowbreak -129402q $\\
\end{longtable}
\endgroup

\subsubsection{The vector \texorpdfstring{$z_{12}$}{z12}: \texorpdfstring{$D_{12}=384912000$}{D12=384912000}}
\label{app:zgen-table-12}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}p{0.38\linewidth}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}@{}}
\toprule
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endfirsthead
\toprule
\multicolumn{3}{l}{\textit{The vector $z_{12}$, continued; $D_{12}=384912000$}}\\
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
$ (-1,-1,1,1,1,1,1,1) $ & $ \varnothing $ & $ 12322194r\allowbreak +63544962q $\\
$ (-1,-1,1,1,1,2,1,0) $ & $ \varnothing $ & $ -12322194r\allowbreak -63544962q $\\
$ (-1,0,0,0,-1,0,0,0) $ & $ \varnothing $ & $ -61610970\allowbreak +31874490r\allowbreak +47115370q\allowbreak -24440370rq $\\
$ (-1,0,1,0,1,1,1,1) $ & $ \varnothing $ & $ -61610970\allowbreak +7230102r\allowbreak -79974554q\allowbreak -24440370rq $\\
$ (-1,0,1,1,1,1,1,0) $ & $ \varnothing $ & $ -61610970\allowbreak +19552296r\allowbreak -16429592q\allowbreak -24440370rq $\\
$ (0,-1,0,0,-1,0,0,0) $ & $ \varnothing $ & $ -61610970\allowbreak -31874490r\allowbreak -47115370q\allowbreak -24440370rq $\\
$ (0,-1,1,0,1,1,1,1) $ & $ \varnothing $ & $ -61610970\allowbreak -7230102r\allowbreak +79974554q\allowbreak -24440370rq $\\
$ (0,-1,1,1,1,1,1,0) $ & $ \varnothing $ & $ -61610970\allowbreak -19552296r\allowbreak +16429592q\allowbreak -24440370rq $\\
$ (0,0,0,-1,-1,-1,0,1) $ & $ \varnothing $ & $ 286919325\allowbreak -32757175rq $\\
$ (0,0,0,-1,-1,0,0,0) $ & $ \varnothing $ & $ 348530295\allowbreak -8316805rq $\\
$ (0,0,0,0,-1,-1,0,0) $ & $ \bigl((1,0)\bigr) $ & $ -61610970\allowbreak +31874490r\allowbreak +47115370q\allowbreak -24440370rq $\\
$ (0,0,0,0,-1,-1,0,0) $ & $ \bigl((1,1)\bigr) $ & $ -61610970\allowbreak -31874490r\allowbreak -47115370q\allowbreak -24440370rq $\\
$ (0,0,0,0,-1,-1,0,0) $ & $ \bigl((1,3)\bigr) $ & $ 348530295\allowbreak -8316805rq $\\
$ (0,0,0,0,-1,-1,0,0) $ & $ \bigl((1,5)\bigr) $ & $ 176378700\allowbreak +11337500rq $\\
$ (0,0,0,0,-1,-1,0,0) $ & $ \bigl((1,6)\bigr) $ & $ -172151595\allowbreak +19654305rq $\\
$ (0,0,0,0,-1,-1,0,0) $ & $ \bigl((1,7)\bigr) $ & $ -229535460\allowbreak +26205740rq $\\
$ (0,0,0,0,-1,0,-1,0) $ & $ \varnothing $ & $ -172151595\allowbreak +19654305rq $\\
$ (0,0,0,0,-1,0,0,-1) $ & $ \varnothing $ & $ -229535460\allowbreak +26205740rq $\\
$ (0,0,1,0,1,0,1,1) $ & $ \varnothing $ & $ 278824236\allowbreak -6653444rq $\\
$ (0,0,1,0,1,1,0,1) $ & $ \varnothing $ & $ 209118177\allowbreak -4990083rq $\\
$ (0,0,1,0,1,1,1,0) $ & $ \bigl((1,0)\bigr) $ & $ 61610970\allowbreak -7230102r\allowbreak +79974554q\allowbreak +24440370rq $\\
$ (0,0,1,0,1,1,1,0) $ & $ \bigl((1,1)\bigr) $ & $ 61610970\allowbreak +7230102r\allowbreak -79974554q\allowbreak +24440370rq $\\
$ (0,0,1,0,1,1,1,0) $ & $ \bigl((1,2)\bigr) $ & $ 286919325\allowbreak -32757175rq $\\
$ (0,0,1,0,1,1,1,0) $ & $ \bigl((1,3)\bigr) $ & $ 286919325\allowbreak -32757175rq $\\
$ (0,0,1,0,1,1,1,0) $ & $ \bigl((1,4)\bigr) $ & $ 573838650\allowbreak -65514350rq $\\
$ (0,0,1,0,1,1,1,0) $ & $ \bigl((1,5)\bigr) $ & $ 295014414\allowbreak -58860906rq $\\
$ (0,0,1,0,1,1,1,0) $ & $ \bigl((1,6)\bigr) $ & $ 77801148\allowbreak -27767092rq $\\
$ (0,0,1,0,1,1,1,0) $ & $ \bigl((1,7)\bigr) $ & $ 77801148\allowbreak -27767092rq $\\
$ (0,0,1,1,1,1,0,0) $ & $ \bigl((1,0)\bigr) $ & $ 184832910\allowbreak -58656888r\allowbreak +49288776q\allowbreak +73321110rq $\\
$ (0,0,1,1,1,1,0,0) $ & $ \bigl((1,1)\bigr) $ & $ 184832910\allowbreak +58656888r\allowbreak -49288776q\allowbreak +73321110rq $\\
$ (0,0,1,1,1,1,0,0) $ & $ \bigl((1,2)\bigr) $ & $ 516454785\allowbreak -58962915rq $\\
$ (0,0,1,1,1,1,0,0) $ & $ \bigl((1,3)\bigr) $ & $ -110899746\allowbreak -43992666rq $\\
$ (0,0,1,1,1,1,0,0) $ & $ \bigl((1,4)\bigr) $ & $ 1032909570\allowbreak -117925830rq $\\
$ (0,0,1,1,1,1,0,0) $ & $ \bigl((1,5)\bigr) $ & $ 577706634\allowbreak -122609886rq $\\
$ (0,0,1,1,1,1,0,0) $ & $ \bigl((1,6)\bigr) $ & $ 405555039\allowbreak -102955581rq $\\
$ (0,0,1,1,1,1,0,0) $ & $ \bigl((1,7)\bigr) $ & $ 307336608\allowbreak -53972832rq $\\
$ (0,1,0,-1,-1,-1,0,0) $ & $ \varnothing $ & $ 154027425\allowbreak +146642220r\allowbreak -123221940q\allowbreak +61100925rq $\\
$ (0,1,0,0,-1,-1,-1,0) $ & $ \varnothing $ & $ 92416455\allowbreak +51018750r\allowbreak -264568050q\allowbreak +36660555rq $\\
$ (0,1,1,0,1,1,0,0) $ & $ \varnothing $ & $ 92416455\allowbreak +124951914r\allowbreak +116701722q\allowbreak +36660555rq $\\
$ (1,0,0,-1,-1,-1,0,0) $ & $ \varnothing $ & $ 154027425\allowbreak -146642220r\allowbreak +123221940q\allowbreak +61100925rq $\\
$ (1,0,0,0,-1,-1,-1,0) $ & $ \varnothing $ & $ 92416455\allowbreak -51018750r\allowbreak +264568050q\allowbreak +36660555rq $\\
$ (1,0,1,0,1,1,0,0) $ & $ \varnothing $ & $ 92416455\allowbreak -124951914r\allowbreak -116701722q\allowbreak +36660555rq $\\
$ (1,1,0,-1,-1,-1,-1,0) $ & $ \varnothing $ & $ -293284440r\allowbreak +246443880q $\\
$ (1,1,0,0,-1,-1,-1,-1) $ & $ \varnothing $ & $ -395321940r\allowbreak +775579980q $\\
$ (1,1,1,0,1,0,0,0) $ & $ \varnothing $ & $ 543188268r\allowbreak -13040436q $\\
\end{longtable}
\endgroup

\subsubsection{The vector \texorpdfstring{$z_{13}$}{z13}: \texorpdfstring{$D_{13}=260$}{D13=260}}
\label{app:zgen-table-13}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}p{0.38\linewidth}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}@{}}
\toprule
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endfirsthead
\toprule
\multicolumn{3}{l}{\textit{The vector $z_{13}$, continued; $D_{13}=260$}}\\
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
$ (0,0,0,1,0,2,2,1) $ & $ \varnothing $ & $ 260 $\\
$ (0,0,1,1,2,3,3,2) $ & $ \varnothing $ & $ 91\allowbreak -39rq $\\
$ (0,0,1,2,2,3,2,2) $ & $ \varnothing $ & $ -195\allowbreak +15rq $\\
$ (0,0,1,2,2,3,3,1) $ & $ \varnothing $ & $ -104\allowbreak -24rq $\\
$ (0,0,1,2,2,4,2,1) $ & $ \varnothing $ & $ 156\allowbreak -24rq $\\
$ (0,1,1,2,2,3,2,1) $ & $ \varnothing $ & $ -312\allowbreak +108r\allowbreak -156q\allowbreak -72rq $\\
$ (1,0,1,2,2,3,2,1) $ & $ \varnothing $ & $ -312\allowbreak -108r\allowbreak +156q\allowbreak -72rq $\\
$ (1,1,0,1,0,1,1,1) $ & $ \varnothing $ & $ 30r\allowbreak -390q $\\
$ (1,1,1,1,2,3,2,1) $ & $ \varnothing $ & $ 186r\allowbreak +78q $\\
\end{longtable}
\endgroup

\subsubsection{The vector \texorpdfstring{$z_{14}$}{z14}: \texorpdfstring{$D_{14}=7800$}{D14=7800}}
\label{app:zgen-table-14}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}p{0.38\linewidth}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}@{}}
\toprule
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endfirsthead
\toprule
\multicolumn{3}{l}{\textit{The vector $z_{14}$, continued; $D_{14}=7800$}}\\
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
$ (-1,0,1,2,2,3,2,1) $ & $ \varnothing $ & $ 7752\allowbreak +1968r\allowbreak +684q\allowbreak +192rq $\\
$ (0,-1,1,2,2,3,2,1) $ & $ \varnothing $ & $ -312\allowbreak -48r\allowbreak -4524q\allowbreak -1152rq $\\
$ (0,0,0,0,0,1,2,1) $ & $ \varnothing $ & $ 8990\allowbreak +2320r\allowbreak -4640q\allowbreak -1160rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,0)\bigr) $ & $ -7620\allowbreak -2100r\allowbreak +1530q\allowbreak +480rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,1)\bigr) $ & $ 3900\allowbreak +1140r\allowbreak +390q $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,2)\bigr) $ & $ 1125\allowbreak +360r\allowbreak +1080q\allowbreak +315rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,3)\bigr) $ & $ -5695\allowbreak -1400r\allowbreak +4600q\allowbreak +1195rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,4)\bigr) $ & $ 2250\allowbreak +720r\allowbreak +2160q\allowbreak +630rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,5)\bigr) $ & $ -2415\allowbreak -600r\allowbreak +1800q\allowbreak +465rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,6)\bigr) $ & $ 7260\allowbreak +1920r\allowbreak -2640q\allowbreak -630rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,7)\bigr) $ & $ 7945\allowbreak +2120r\allowbreak -2440q\allowbreak -565rq $\\
$ (0,0,0,1,0,2,1,0) $ & $ \varnothing $ & $ 8645\allowbreak +2440r\allowbreak +520q\allowbreak +265rq $\\
$ (0,0,1,1,2,2,2,2) $ & $ \varnothing $ & $ -221\allowbreak +152r\allowbreak +5096q\allowbreak +1409rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,0)\bigr) $ & $ -132\allowbreak +132r\allowbreak -2214q\allowbreak -672rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,1)\bigr) $ & $ -3588\allowbreak -1092r\allowbreak +4134q\allowbreak +1152rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,2)\bigr) $ & $ -6820\allowbreak -1760r\allowbreak +3520q\allowbreak +880rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,3)\bigr) $ & $ -8503\allowbreak -2264r\allowbreak +2728q\allowbreak +637rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,4)\bigr) $ & $ -13640\allowbreak -3520r\allowbreak +7040q\allowbreak +1760rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,5)\bigr) $ & $ -8503\allowbreak -2264r\allowbreak +2728q\allowbreak +637rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,6)\bigr) $ & $ 251\allowbreak +88r\allowbreak +424q\allowbreak +121rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,7)\bigr) $ & $ 15\allowbreak +120r\allowbreak +2760q\allowbreak +765rq $\\
$ (0,0,1,2,2,2,2,1) $ & $ \varnothing $ & $ 472\allowbreak -64r\allowbreak -4672q\allowbreak -1288rq $\\
$ (0,0,1,2,2,3,1,1) $ & $ \varnothing $ & $ 13206\allowbreak +3408r\allowbreak -6816q\allowbreak -1704rq $\\
$ (0,0,1,2,2,3,2,0) $ & $ \varnothing $ & $ 7960\allowbreak +2240r\allowbreak +320q\allowbreak +200rq $\\
$ (0,1,0,0,0,1,1,1) $ & $ \varnothing $ & $ 860\allowbreak +280r\allowbreak -8810q\allowbreak -2240rq $\\
$ (0,1,0,1,0,1,1,0) $ & $ \varnothing $ & $ -14560\allowbreak -4100r\allowbreak -8060q\allowbreak -1760rq $\\
$ (0,1,1,1,2,2,2,1) $ & $ \varnothing $ & $ 7904\allowbreak +2596r\allowbreak -19292q\allowbreak -5216rq $\\
$ (1,0,0,0,0,1,1,1) $ & $ \varnothing $ & $ 15260\allowbreak +3880r\allowbreak +490q\allowbreak +160rq $\\
$ (1,0,0,1,0,1,1,0) $ & $ \varnothing $ & $ 34400\allowbreak +9220r\allowbreak -2180q\allowbreak -800rq $\\
$ (1,0,1,1,2,2,2,1) $ & $ \varnothing $ & $ 11936\allowbreak +2524r\allowbreak +9052q\allowbreak +2656rq $\\
$ (1,1,0,0,0,0,1,1) $ & $ \varnothing $ & $ 10320\allowbreak +2730r\allowbreak +3090q\allowbreak +720rq $\\
$ (1,1,0,0,0,1,1,0) $ & $ \varnothing $ & $ -4080\allowbreak -870r\allowbreak -6210q\allowbreak -1680rq $\\
$ (1,1,0,1,0,1,0,0) $ & $ \varnothing $ & $ -53040\allowbreak -14190r\allowbreak -12090q\allowbreak -2640rq $\\
$ (1,1,1,1,2,2,1,1) $ & $ \varnothing $ & $ -14352\allowbreak -2658r\allowbreak -31434q\allowbreak -8592rq $\\
\end{longtable}
\endgroup

\subsubsection{The vector \texorpdfstring{$z_{15}$}{z15}: \texorpdfstring{$D_{15}=1560$}{D15=1560}}
\label{app:zgen-table-15}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}p{0.38\linewidth}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}@{}}
\toprule
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endfirsthead
\toprule
\multicolumn{3}{l}{\textit{The vector $z_{15}$, continued; $D_{15}=1560$}}\\
$\beta$&$\nu$&$p_a(\beta,\nu;r,q)$\\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
$ (-1,0,1,2,2,3,2,1) $ & $ \varnothing $ & $ 165\allowbreak +423r\allowbreak +369q\allowbreak -285rq $\\
$ (0,-1,1,2,2,3,2,1) $ & $ \varnothing $ & $ 165\allowbreak -423r\allowbreak -369q\allowbreak -285rq $\\
$ (0,0,0,0,0,1,2,1) $ & $ \varnothing $ & $ 740\allowbreak -610rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,0)\bigr) $ & $ -960\allowbreak -300r\allowbreak +810q\allowbreak +240rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,1)\bigr) $ & $ -960\allowbreak +300r\allowbreak -810q\allowbreak +240rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,2)\bigr) $ & $ 1455\allowbreak -15rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,3)\bigr) $ & $ 860\allowbreak +440rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,4)\bigr) $ & $ 2910\allowbreak -30rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,5)\bigr) $ & $ 1320\allowbreak +30rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,6)\bigr) $ & $ 2055\allowbreak -525rq $\\
$ (0,0,0,1,0,1,1,1) $ & $ \bigl((1,7)\bigr) $ & $ 2050\allowbreak -470rq $\\
$ (0,0,0,1,0,2,1,0) $ & $ \varnothing $ & $ 3185\allowbreak -175rq $\\
$ (0,0,1,1,2,2,2,2) $ & $ \varnothing $ & $ 1729\allowbreak +259rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,0)\bigr) $ & $ 795\allowbreak -123r\allowbreak -1179q\allowbreak +45rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,1)\bigr) $ & $ 795\allowbreak +123r\allowbreak +1179q\allowbreak +45rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,2)\bigr) $ & $ -595\allowbreak +455rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,3)\bigr) $ & $ -1948\allowbreak +542rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,4)\bigr) $ & $ -1190\allowbreak +910rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,5)\bigr) $ & $ -1948\allowbreak +542rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,6)\bigr) $ & $ -229\allowbreak +41rq $\\
$ (0,0,1,1,2,3,2,1) $ & $ \bigl((1,7)\bigr) $ & $ 750\allowbreak +150rq $\\
$ (0,0,1,2,2,2,2,1) $ & $ \varnothing $ & $ -2348\allowbreak -308rq $\\
$ (0,0,1,2,2,3,1,1) $ & $ \varnothing $ & $ 966\allowbreak -924rq $\\
$ (0,0,1,2,2,3,2,0) $ & $ \varnothing $ & $ 2800\allowbreak -320rq $\\
$ (0,1,0,0,0,1,1,1) $ & $ \varnothing $ & $ 260\allowbreak -900r\allowbreak -450q\allowbreak -640rq $\\
$ (0,1,0,1,0,1,1,0) $ & $ \varnothing $ & $ 1220\allowbreak -1800r\allowbreak +1980q\allowbreak -880rq $\\
$ (0,1,1,1,2,2,2,1) $ & $ \varnothing $ & $ -535\allowbreak -1269r\allowbreak -3987q\allowbreak -685rq $\\
$ (1,0,0,0,0,1,1,1) $ & $ \varnothing $ & $ 260\allowbreak +900r\allowbreak +450q\allowbreak -640rq $\\
$ (1,0,0,1,0,1,1,0) $ & $ \varnothing $ & $ 1220\allowbreak +1800r\allowbreak -1980q\allowbreak -880rq $\\
$ (1,0,1,1,2,2,2,1) $ & $ \varnothing $ & $ -535\allowbreak +1269r\allowbreak +3987q\allowbreak -685rq $\\
$ (1,1,0,0,0,0,1,1) $ & $ \varnothing $ & $ 1380r\allowbreak +840q $\\
$ (1,1,0,0,0,1,1,0) $ & $ \varnothing $ & $ -420r\allowbreak -60q $\\
$ (1,1,0,1,0,1,0,0) $ & $ \varnothing $ & $ -4020r\allowbreak +3900q $\\
$ (1,1,1,1,2,2,1,1) $ & $ \varnothing $ & $ -3918r\allowbreak -8814q $\\
\end{longtable}
\endgroup

\section{Lattice conventions and affine verification}
\label{app:lattice-conventions}

\subsection{The ambient lattice and its cocycle}
Fix simple-root coordinates \(\alpha_0,\ldots,\alpha_7\), with the first
two spanning \(A_2\) and the last six spanning \(E_6\). The Gram matrix is
\begin{equation}
Q=\begin{pmatrix}
2&-1&0&0&0&0&0&0\\
-1&2&0&0&0&0&0&0\\
0&0&2&0&-1&0&0&0\\
0&0&0&2&0&-1&0&0\\
0&0&-1&0&2&-1&0&0\\
0&0&0&-1&-1&2&-1&0\\
0&0&0&0&0&-1&2&-1\\
0&0&0&0&0&0&-1&2
\end{pmatrix}.
\label{eq:lattice-gram}
\end{equation}
A coordinate vector \(x\in\mathbb Z^8\) represents
\(\sum_i x_i\alpha_i\), and \((x,y)=x^TQy\). For a lattice vector,
\[
\operatorname{wt}(e^\lambda)=\frac{(\lambda,\lambda)}2,
\qquad
\operatorname{wt}\bigl(\alpha_{i_1}(-n_1)\cdots
\alpha_{i_m}(-n_m)e^\lambda\bigr)
=\frac{(\lambda,\lambda)}2+\sum_j n_j.
\]
Put $\mathfrak h=L\otimes_{\mathbb Z}\mathbb C$. The underlying vector
space is
\[
W=\operatorname{Sym}\bigl(\mathfrak h\otimes t^{-1}\mathbb C[t^{-1}]\bigr)
   \otimes\mathbb C_\varepsilon[L].
\]
Here $\mathbb C_\varepsilon[L]$ is the twisted group algebra defined
below, and $h(-n)$, for $n>0$, acts by multiplication by
$h\otimes t^{-n}$ in the symmetric-algebra factor. The products
$\alpha_{i_1}(-n_1)\cdots\alpha_{i_m}(-n_m)e^\lambda$, with mode
labels ordered lexicographically, form the \emph{lattice-monomial basis}.
Their \emph{Heisenberg degree} is $\sum_j n_j$.
We fix the normalized bimultiplicative cocycle
\begin{equation}
\varepsilon(a,b)=(-1)^{\sum_i a_i b_i+
\sum_{i>j}a_iQ_{ij}b_j}.
\label{eq:lattice-cocycle}
\end{equation}
Its commutator is \((-1)^{(a,b)}\), as verified below.
This fixes the signs of the root generators.

For example, $\varepsilon(s,-s)=-1$ and $F_s=-e^{-s}$ give
\[
Y(E_s,z)F_s=z^{-2}
\bigl(\one+s(-1)\one\,z+O(z^2)\bigr).
\]
The coefficients of $z^{-2}$ and $z^{-1}$ are respectively
$(E_s)_{(1)}F_s=\one$ and $(E_s)_{(0)}F_s=H_s$.
This one coefficient extraction illustrates the primitive mode
calculation used throughout the finite-dimensional computations.

The conformal vector is
\begin{equation}
\omega_W=\frac12\sum_{i,j=0}^7(Q^{-1})_{ij}
\alpha_i(-1)\alpha_j(-1)\mathbf1.
\label{eq:ambient-omega}
\end{equation}
Thus \(W\) has central charge eight and
\(W\cong L_1(E_6)\otimes L_1(A_2)\). The standard simplicity and
regularity results apply to this positive definite even lattice VOA
\cite{FLM,DLM}.

\paragraph{Why the finite enumeration is complete.}
Positive definiteness gives
$|x_i|^2\leq (x^TQx)(Q^{-1})_{ii}$ by Cauchy--Schwarz.
For a norm bound $B$, enumerate integers in the resulting finite
coordinate box and retain exactly those with $x^TQx\leq B$.
Rational ellipsoid enumeration is a faster version of this same
complete search. For each retained lattice vector, enumerate partitions
of the remaining weight $d-(x,x)/2$, assigning a simple-root index
to each negative Heisenberg mode.
This constructs the whole lattice-monomial basis in weight $d$, not a sample
of lattice vectors suggested by the defining generators.

\subsection{The chosen roots}
The level-one root is $s=(0,0,1,0,0,0,0,0)$.
Introduce the seven roots
\begin{equation}
\begin{aligned}
\rho_0&=(1,0,0,0,0,0,0,0),&\rho_1&=(0,1,0,0,0,0,0,0),\\
\rho_2&=(0,0,0,1,0,0,0,0),&\rho_3&=(0,0,0,0,0,1,0,0),\\
\rho_4&=(0,0,0,0,0,0,1,0),&\rho_5&=(0,0,0,0,0,0,0,1),\\
\rho_6&=(0,0,1,1,2,2,1,0).
\end{aligned}
\label{eq:rho-roots}
\end{equation}
Their Gram matrix is that of \(A_2\oplus A_5\), in the order with edges
\(\{0,1\},\{2,3\},\{3,4\},\{4,5\},\{5,6\}\), and each is
orthogonal to \(s\). Write
\begin{equation}
(c_0,\ldots,c_6)=(2,2,5,8,9,8,5),\qquad
t:=\sum_i c_i\rho_i=(2,2,5,10,10,18,14,8).
\label{eq:large-cartan}
\end{equation}
Then \((s,s)=2\), \((t,t)=78\), and \((s,t)=0\).

\subsection{Lattice mode formulas}
We use
\(Y(a,z)=\sum_{n\in\mathbb Z}a_{(n)}z^{-n-1}\), with
\(T=L_{-1}^W\). The Heisenberg relations are
\[
[h(m),k(n)]=m(h,k)\delta_{m+n,0},\qquad
h(0)e^\lambda=(h,\lambda)e^\lambda.
\]
The twisted group algebra has multiplication
\(e^a e^b=\varepsilon(a,b)e^{a+b}\). On a pure exponential,
\begin{equation}
Y(e^a,z)e^b=\varepsilon(a,b)z^{(a,b)}
\exp\left(\sum_{m>0}\frac{a(-m)}m z^m\right)e^{a+b}.
\label{eq:exponential-product}
\end{equation}
On vectors containing negative Heisenberg modes, one also applies
the positive-mode exponential
\[
\exp\left(-\sum_{m>0}\frac{a(m)}m z^{-m}\right).
\]
The programs expand both exponential factors directly and compute
their coefficients exactly.

The exponent defining \(\varepsilon\) is bilinear modulo two, so it
is a normalized cocycle. Its antisymmetrization is
\[
\frac{\varepsilon(a,b)}{\varepsilon(b,a)}=(-1)^{(a,b)},
\]
because the diagonal contribution \(2\sum_i a_i b_i\) is even.
For every root used here, \(\varepsilon(\rho,-\rho)=-1\).
Thus the minus signs in \(F_s,F_t\) give the positive levels.
The leading principal minors of \(Q\) are
\(2,3,6,12,18,15,12,9\); hence \(Q\) is positive definite and
\(\det Q=9\).\calc{C01}

For either triple \((E,F,H)\) at level \(k\), the nonzero
singular products are
\[
H_{(0)}E=2E,\quad H_{(0)}F=-2F,\quad E_{(0)}F=H,
\qquad H_{(1)}H=2k\mathbf1,\quad E_{(1)}F=k\mathbf1.
\]
The reverse zero-mode products are their negatives, and the reverse
first-mode pairings agree. Other first-mode products vanish. All
cross-products between the two triples vanish in modes zero and one;
higher nonnegative modes vanish by weight. The exact checker evaluates
every entry of both bracket and pairing tables in the rank-eight
lattice, obtaining \(k=1,39\).\calc{C01}

For the simple affine identification, apply \cite[Theorem~3.1]{DM} to
each of the two simple Lie subalgebras of \(W_1\). Its hypotheses
hold for the ambient \(W\): it is simple and self-contragredient, with
nonnegative integral grading and $W_0=\mathbb C\one$ by the lattice
construction \cite{FLM}; it is regular by
\cite{DLM}, hence \(C_2\)-cofinite by \cite[Theorem~4.5]{ABD}.
The theorem identifies the two generated affine VOAs with
\(L_1(\mathfrak{sl}_2)\) and \(L_{39}(\mathfrak{sl}_2)\), using
the levels computed above. Their commuting images define a nonzero
map from the simple tensor product, so that map is injective. These
hypotheses concern the known ambient lattice VOA, and do not assume
\(C_2\)-cofiniteness or rationality of \(U\).

For \(k=1,39\), write
\begin{equation}
\omega_k=\frac1{2(k+2)}\left(
\frac12H_{(-1)}H+E_{(-1)}F+F_{(-1)}E\right),\qquad
\omega_{\mathcal A}=\omega_1+\omega_{39}.
\label{eq:sugawara-formula}
\end{equation}
The checker expands this expression as lattice vectors and compares it
with \(\omega_W-\omega_C\), without using the Griess product table
to define either Sugawara vector.\calc{C01}

\section{The complete sparse coset basis}
\label{app:coset-basis}

Put \(M\gamma=\sum_{i=0}^6\gamma_i\rho_i\), and use the ordered
\(A_2\oplus A_5\) coordinates \(\gamma=(\gamma_0,\ldots,\gamma_6)\).
The notation in the tables is
\begin{equation}
P_{ij}=\rho_i(-1)\rho_j(-1)\mathbf1,\qquad
X_\gamma=\eta(\gamma)e^{M\gamma},\qquad
\eta(\gamma)=(-1)^{\gamma_6(\gamma_2+\gamma_3+\gamma_4+\gamma_5)}.
\label{eq:transported-basis-vectors}
\end{equation}
In particular, an \(X_\gamma\) in the tables is a signed lattice
exponential, not the bare exponential in the ambient eight coordinates.
The matrices \(M^TQM\) and the Gram matrix of the ordered root system
\(A_2\oplus A_5\) agree.

To explain the sign, let \(\varepsilon_\rho\) denote the same
lower-triangular cocycle formula in these seven simple-root coordinates.
The ratio between \(\varepsilon(Ma,Mb)\) and
\(\varepsilon_\rho(a,b)\) differs on the unordered pairs
\(\{2,6\},\{3,6\},\{4,6\},\{5,6\}\). The displayed quadratic
sign is its coboundary:
\[
\eta(a)\eta(b)\varepsilon(Ma,Mb)
=\varepsilon_\rho(a,b)\eta(a+b).
\]
Checking this identity on basis pairs checks its bilinear exponent
identically. Thus the tables specify vectors for precisely the ambient
cocycle \eqref{eq:lattice-cocycle}.\calc{C01}

For \(k=0,1,2,3\), define
\begin{equation}
b_k=\sum_{i\leq j}a_{ij}^{(k)}P_{ij}
+\sum_\gamma d_\gamma^{(k)}X_\gamma.
\label{eq:complete-coset-basis}
\end{equation}
The next two tables list every nonzero contribution. Unlisted
coefficients are zero. Quadratic off-diagonal coefficients occur once;
they are not entries of a symmetrized matrix. There are no derivative
\(\rho_i(-2)\mathbf1\) terms.\calc{C01}

As a decoding example, the $(0,1)$ quadratic row contributes
$(35/3)\rho_0(-1)\rho_1(-1)\one$ to $b_2$, with no additional
factor of two. In the first exponential row,
$\gamma=(-1,-1,0,0,0,1,1)$ has $\eta(\gamma)=-1$ and
$M\gamma=(-1,-1,1,1,2,2,1,1)$. Its coefficient $-1$ in $b_2$
therefore contributes the positive bare exponential $e^{M\gamma}$.
For the opposite row $\eta(-\gamma)=\eta(\gamma)$; its own listed
coefficient must still be read separately. These tables define a
chosen basis; Appendix~\ref{app:coset-products} proves that it is
the entire coset space.

\subsection{Quadratic Heisenberg coefficients}
\begingroup\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}crrrr@{}}
\toprule
\((i,j)\)&\(a^{(0)}_{ij}\)&\(a^{(1)}_{ij}\)&\(a^{(2)}_{ij}\)&\(a^{(3)}_{ij}\)\\
\midrule
\endfirsthead
\toprule
\((i,j)\)&\(a^{(0)}_{ij}\)&\(a^{(1)}_{ij}\)&\(a^{(2)}_{ij}\)&\(a^{(3)}_{ij}\)\\
\midrule
\endhead
\midrule
\multicolumn{5}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
\((0,0)\) & \(0\) & \(0\) & \(35/3\) & \(-35/6\)\\
\((0,1)\) & \(0\) & \(0\) & \(35/3\) & \(-35/6\)\\
\((0,2)\) & \(0\) & \(0\) & \(-10/3\) & \(5/6\)\\
\((0,3)\) & \(0\) & \(0\) & \(-20/3\) & \(8/3\)\\
\((0,4)\) & \(0\) & \(0\) & \(-9\) & \(9/2\)\\
\((0,5)\) & \(0\) & \(0\) & \(-28/3\) & \(16/3\)\\
\((0,6)\) & \(0\) & \(0\) & \(-20/3\) & \(25/6\)\\
\((1,1)\) & \(0\) & \(0\) & \(35/3\) & \(-35/6\)\\
\((1,2)\) & \(0\) & \(0\) & \(-20/3\) & \(25/6\)\\
\((1,3)\) & \(0\) & \(0\) & \(-28/3\) & \(16/3\)\\
\((1,4)\) & \(0\) & \(0\) & \(-9\) & \(9/2\)\\
\((1,5)\) & \(0\) & \(0\) & \(-20/3\) & \(8/3\)\\
\((1,6)\) & \(0\) & \(0\) & \(-10/3\) & \(5/6\)\\
\((2,2)\) & \(1/3\) & \(4/9\) & \(5/3\) & \(-5/6\)\\
\((2,3)\) & \(1/3\) & \(2/9\) & \(8/3\) & \(-4/3\)\\
\((2,4)\) & \(0\) & \(-4/9\) & \(2\) & \(-1\)\\
\((2,5)\) & \(-1/3\) & \(-5/9\) & \(4/3\) & \(-2/3\)\\
\((2,6)\) & \(-2/3\) & \(-1/9\) & \(2/3\) & \(-1/3\)\\
\((3,3)\) & \(1/3\) & \(2/9\) & \(8/3\) & \(-4/3\)\\
\((3,4)\) & \(0\) & \(1/9\) & \(4\) & \(-2\)\\
\((3,5)\) & \(-2/3\) & \(-2/9\) & \(8/3\) & \(-4/3\)\\
\((3,6)\) & \(-1/3\) & \(-5/9\) & \(4/3\) & \(-2/3\)\\
\((4,4)\) & \(0\) & \(1/3\) & \(3\) & \(-3/2\)\\
\((4,5)\) & \(0\) & \(1/9\) & \(4\) & \(-2\)\\
\((4,6)\) & \(0\) & \(-4/9\) & \(2\) & \(-1\)\\
\((5,5)\) & \(1/3\) & \(2/9\) & \(8/3\) & \(-4/3\)\\
\((5,6)\) & \(1/3\) & \(2/9\) & \(8/3\) & \(-4/3\)\\
\((6,6)\) & \(1/3\) & \(4/9\) & \(5/3\) & \(-5/6\)\\
\end{longtable}
\endgroup
\subsection{Signed exponential coefficients}
\begingroup\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}crrrr@{}}
\toprule
\(\gamma\)&\(d^{(0)}_\gamma\)&\(d^{(1)}_\gamma\)&\(d^{(2)}_\gamma\)&\(d^{(3)}_\gamma\)\\
\midrule
\endfirsthead
\toprule
\(\gamma\)&\(d^{(0)}_\gamma\)&\(d^{(1)}_\gamma\)&\(d^{(2)}_\gamma\)&\(d^{(3)}_\gamma\)\\
\midrule
\endhead
\midrule
\multicolumn{5}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
\((-1,-1,0,0,0,1,1)\) & \(0\) & \(0\) & \(-1\) & \(1\)\\
\((-1,-1,0,0,1,1,0)\) & \(0\) & \(0\) & \(-1\) & \(1\)\\
\((-1,-1,0,1,1,0,0)\) & \(0\) & \(0\) & \(-1\) & \(1\)\\
\((-1,-1,1,1,0,0,0)\) & \(0\) & \(0\) & \(-1\) & \(1\)\\
\((-1,0,0,0,0,0,1)\) & \(0\) & \(0\) & \(4\) & \(-3\)\\
\((-1,0,0,0,0,1,0)\) & \(0\) & \(0\) & \(3\) & \(-2\)\\
\((-1,0,0,0,1,0,0)\) & \(0\) & \(0\) & \(2\) & \(-1\)\\
\((-1,0,0,1,0,0,0)\) & \(0\) & \(0\) & \(1\) & \(0\)\\
\((-1,0,1,0,0,0,0)\) & \(0\) & \(0\) & \(0\) & \(1\)\\
\((0,-1,0,0,0,0,1)\) & \(0\) & \(0\) & \(0\) & \(1\)\\
\((0,-1,0,0,0,1,0)\) & \(0\) & \(0\) & \(1\) & \(0\)\\
\((0,-1,0,0,1,0,0)\) & \(0\) & \(0\) & \(2\) & \(-1\)\\
\((0,-1,0,1,0,0,0)\) & \(0\) & \(0\) & \(3\) & \(-2\)\\
\((0,-1,1,0,0,0,0)\) & \(0\) & \(0\) & \(4\) & \(-3\)\\
\((0,0,-1,-1,0,1,1)\) & \(-1\) & \(8/9\) & \(0\) & \(0\)\\
\((0,0,-1,0,0,0,1)\) & \(1\) & \(-1/3\) & \(0\) & \(0\)\\
\((0,0,-1,0,0,1,0)\) & \(0\) & \(5/9\) & \(0\) & \(0\)\\
\((0,0,-1,0,1,0,0)\) & \(0\) & \(5/9\) & \(0\) & \(0\)\\
\((0,0,0,-1,0,0,1)\) & \(0\) & \(8/9\) & \(0\) & \(0\)\\
\((0,0,0,-1,0,1,0)\) & \(1\) & \(0\) & \(0\) & \(0\)\\
\((0,0,0,0,-1,0,1)\) & \(0\) & \(1\) & \(0\) & \(0\)\\
\((0,0,0,0,1,0,-1)\) & \(0\) & \(5/9\) & \(0\) & \(0\)\\
\((0,0,0,1,0,-1,0)\) & \(1\) & \(0\) & \(0\) & \(0\)\\
\((0,0,0,1,0,0,-1)\) & \(0\) & \(5/9\) & \(0\) & \(0\)\\
\((0,0,1,0,-1,0,0)\) & \(0\) & \(1\) & \(0\) & \(0\)\\
\((0,0,1,0,0,-1,0)\) & \(0\) & \(8/9\) & \(0\) & \(0\)\\
\((0,0,1,0,0,0,-1)\) & \(1\) & \(-1/3\) & \(0\) & \(0\)\\
\((0,0,1,1,0,-1,-1)\) & \(-1\) & \(8/9\) & \(0\) & \(0\)\\
\((0,1,-1,0,0,0,0)\) & \(0\) & \(0\) & \(10\) & \(-15/2\)\\
\((0,1,0,-1,0,0,0)\) & \(0\) & \(0\) & \(12\) & \(-8\)\\
\((0,1,0,0,-1,0,0)\) & \(0\) & \(0\) & \(9\) & \(-9/2\)\\
\((0,1,0,0,0,-1,0)\) & \(0\) & \(0\) & \(4\) & \(0\)\\
\((0,1,0,0,0,0,-1)\) & \(0\) & \(0\) & \(0\) & \(5/2\)\\
\((1,0,-1,0,0,0,0)\) & \(0\) & \(0\) & \(0\) & \(5/2\)\\
\((1,0,0,-1,0,0,0)\) & \(0\) & \(0\) & \(4\) & \(0\)\\
\((1,0,0,0,-1,0,0)\) & \(0\) & \(0\) & \(9\) & \(-9/2\)\\
\((1,0,0,0,0,-1,0)\) & \(0\) & \(0\) & \(12\) & \(-8\)\\
\((1,0,0,0,0,0,-1)\) & \(0\) & \(0\) & \(10\) & \(-15/2\)\\
\((1,1,-1,-1,0,0,0)\) & \(0\) & \(0\) & \(-10\) & \(10\)\\
\((1,1,0,-1,-1,0,0)\) & \(0\) & \(0\) & \(-18\) & \(18\)\\
\((1,1,0,0,-1,-1,0)\) & \(0\) & \(0\) & \(-18\) & \(18\)\\
\((1,1,0,0,0,-1,-1)\) & \(0\) & \(0\) & \(-10\) & \(10\)\\
\end{longtable}
\endgroup

\section{Coset dimension, products, and Virasoro checks}
\label{app:coset-products}

For the vectors $e,f$ of \eqref{eq:chosen-axis}, the singular products are
\begin{equation}
\begin{aligned}
e_{(0)}e&=Te,& e_{(1)}e&=2e,& e_{(2)}e&=0,&
e_{(3)}e&=\frac{35}{31}\mathbf1,\\
f_{(0)}f&=Tf,& f_{(1)}f&=2f,& f_{(2)}f&=0,&
f_{(3)}f&=\frac{1200}{1271}\mathbf1.
\end{aligned}
\label{eq:virasoro-identities}
\end{equation}
All \(e_{(n)}f\) and \(f_{(n)}e\) for \(n\geq0\) vanish. For
\(n\geq4\), this follows from the weight grading; the four remaining
modes are computed exactly.\calc{C01}

The ambient dimension check is performed in \(W_2\). Rational
ellipsoid enumeration of \(x^TQx\leq4\) gives 78 norm-two vectors
and 702 norm-four vectors. Together with the Heisenberg vectors this
gives the complete weight-two basis of dimension
\(8+36+8\cdot78+702=1370\).
The simultaneous zero-Cartan-weight subspace for \(s,t\) has dimension
86. On that whole subspace, the matrix of the conditions
\[
x_{(n)}b=0\quad
(x\in\{E_s,F_s,H_s,E_t,F_t,H_t\},\ n=0,1,2)
\]
has rank 82 over \(\mathbb Q\). Larger affine modes have negative
output weight and vanish. Thus the kernel has dimension four. The
four vectors of Appendix~\ref{app:coset-basis} lie in this kernel and
are independent, so they are a basis of \((C_W)_2\). Commuting with
the affine generators is equivalent to commuting with the vertex
algebra they generate.\calc{C01}

One can assemble the constraint matrix without knowing the answer:
for each candidate column of zero Cartan weight, expand every displayed affine generator
mode in the full output lattice-monomial basis and stack those coefficients.
For a quadratic Heisenberg candidate, for example,
\[
(E_s)_{(1)}
\bigl(\alpha_i(-1)\alpha_j(-1)\one\bigr)
=(s,\alpha_i)(s,\alpha_j)e^s.
\]
This follows by commuting the two Heisenberg modes past $Y(e^s,z)$
and reading $z^{-2}$. The selected rank-$82$ minor gives a lower
rank bound; the four explicit independent null vectors give the
upper bound. Only after both checks do we use the first-mode table
to compute $e_{(1)}e=2e$ and the mode-three pairings to obtain
the central charges.

The table below gives \(((b_i)_{(1)}b_j)\) in the ordered basis
\((b_0,b_1,b_2,b_3)\). The product is symmetric on these basis vectors;
the mode-two products vanish, as checked separately.\calc{C01}
\begingroup\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}crrrr@{}}
\toprule
\((i,j)\)&\(b_0\)&\(b_1\)&\(b_2\)&\(b_3\)\\
\midrule
\endfirsthead
\toprule
\((i,j)\)&\(b_0\)&\(b_1\)&\(b_2\)&\(b_3\)\\
\midrule
\endhead
\midrule
\multicolumn{5}{r}{Continued on the next page}\\
\endfoot
\bottomrule
\endlastfoot
\((0,0)\) & \(10\) & \(0\) & \(0\) & \(0\)\\
\((0,1)\) & \(-2/3\) & \(0\) & \(0\) & \(0\)\\
\((0,2)\) & \(8\) & \(0\) & \(-2\) & \(-4\)\\
\((0,3)\) & \(-4\) & \(0\) & \(2\) & \(4\)\\
\((1,1)\) & \(16/27\) & \(74/9\) & \(0\) & \(0\)\\
\((1,2)\) & \(0\) & \(8\) & \(-5/3\) & \(-10/3\)\\
\((1,3)\) & \(0\) & \(-4\) & \(5/3\) & \(10/3\)\\
\((2,2)\) & \(-12\) & \(-36\) & \(78\) & \(-24\)\\
\((2,3)\) & \(-20\) & \(0\) & \(-43/2\) & \(55\)\\
\((3,3)\) & \(36\) & \(18\) & \(6\) & \(-45\)\\
\end{longtable}
\endgroup
The bilinear pairings \((b_i)_{(3)}b_j=G_{ij}\mathbf1\) are
\[
G=\begin{pmatrix}
10&-2/3&8&-4\\
-2/3&104/9&32/3&-16/3\\
8&32/3&1965&-2245/2\\
-4&-16/3&-2245/2&2805/4
\end{pmatrix}.
\]

Here \(G\) denotes the VOA bilinear pairing, not a coordinate-wise
Hermitian form on the multiplicity space of Appendix~\ref{app:seed-checks}.
Using the explicit lattice vectors, the calculation verifies
\[
\frac{8b_0+9b_1+2b_2+2b_3}{41}
=\omega_W-\omega_{\mathcal A}.
\]
It then computes modes zero through three of each ordered pair
\((e,e),(f,f),(e,f),(f,e)\). These are exactly
\eqref{eq:virasoro-identities} and the vanishing mixed singular products.
The mode-zero checks use the full weight-three lattice expressions;
they are not inferred solely from a Griess idempotent equation.
All arithmetic uses the basis \((1,r,q,rq)\) with
\(r^2=13\) and \(q^2=-3\).\calc{C01}

\section{Highest-weight space and seed verification}
\label{app:seed-checks}

\subsection{Lattice vectors and arithmetic normalization}
Put
\begin{equation}
\begin{aligned}
\beta_1&=(0,0,1,2,1,3,2,1),\\
\beta_2&=(0,0,2,2,3,4,3,2),\\
\beta_3&=(1,1,1,1,1,2,2,1).
\end{aligned}
\label{eq:beta-vectors}
\end{equation}
The same line, with coefficient of \(u_1\) normalized to one, is
represented by
\begin{equation}
v'=u_1+\left(\frac{11}{10}-\frac{3\theta^2}{40}\right)u_2
-\left(\frac{\theta^3}{32}+\frac{3\theta}{8}\right)u_3.
\label{eq:theta-seed}
\end{equation}
The calculation below verifies that $v'=((-r+3q)/20)^{-1}v$.\calc{C01}

\subsection{The eigenvalue calculation}
In the ordered basis $u_1,u_2,u_3$,
\[
e_{(1)}=\frac1{93}
\begin{pmatrix}29&10&-r\\10&29&r\\-10r&10r&26\end{pmatrix},
\qquad
\det(x-e_{(1)})=(x-13/31)^2(x-2/31).
\]\calc{C01}

The repeated eigenvalue has the explicitly parametrized eigenspace
\[
(a,b,c)=(A-rC/20,\ A+rC/20,\ C).
\]
Indeed the first two rows of $93e_{(1)}-39I$ say
$10(b-a)=rc$, and the third follows from $r^2=13$.
The defining seed takes $A=3q/20$, $C=1$, and then rescaling
its first coefficient gives $v'$.
The matrix acts on columns. With the transported Hermitian form its
Gram matrix is $34560\,\operatorname{diag}(10,10,1)$, as follows
from the three character values in Appendix~\ref{app:HGR-UASSUMP-v1}.
For instance, the unequal entries $-r$ and $-10r$ become equal
after multiplying by those Gram weights. Thus coordinate asymmetry
is consistent with self-adjointness.

Let \(u_i=e^{\beta_i}\), in the order of
\eqref{eq:beta-vectors}. The checker enumerates every lattice vector
of norm at most four by rational ellipsoid enumeration. It then forms
the complete lattice weight-two basis: eight \(\alpha_i(-2)\)
vectors, 36 quadratic Heisenberg vectors, all root exponentials with one
Heisenberg-mode factor, and all norm-four exponentials. Its subspace with Cartan
weights \((1,13)\) is exactly
\(\mathbb C u_1\oplus\mathbb C u_2\oplus\mathbb C u_3\).
For each \(u_i\), it verifies
\[
(E_s)_{(0)}u_i=(E_t)_{(0)}u_i=0,\qquad
(H_s)_{(0)}u_i=u_i,\qquad (H_t)_{(0)}u_i=13u_i,
\]
and \(x_{(n)}u_i=0\) for each of the six affine generators and \(n=1,2\).
All larger positive modes have negative output weight. Thus these
three vectors form the whole affine highest-weight multiplicity space
of type \((1,13)\) in \(W_2\).\calc{C01}

With columns denoting the images of \(u_j\), the operators
\((b_i)_{(1)}\) on this space are
\begin{align*}
B_0&=\begin{pmatrix}1&-1&0\\-1&1&0\\0&0&0\end{pmatrix},&
B_1&=\begin{pmatrix}8/9&8/9&0\\8/9&8/9&0\\0&0&1/3\end{pmatrix},\\
B_2&=\begin{pmatrix}7&0&-1\\0&7&1\\-10&10&20\end{pmatrix},&
B_3&=\begin{pmatrix}-7/2&0&1\\0&-7/2&-1\\10&-10&-10\end{pmatrix}.
\end{align*}
These matrices are recomputed from the cocycle-corrected lattice
vectors, then compared with the displayed entries.\calc{C01} In particular,
\[
\frac{8B_0+9B_1+2B_2+2B_3}{41}=\frac{23}{41}I_3.
\]
Substitution of the coefficients of \(e\) and \(v\) gives
\eqref{eq:seed-eigenvalues}. The affine Sugawara weight is independently
\[
\frac{1(1+2)}{4(1+2)}+\frac{13(13+2)}{4(39+2)}
=\frac{59}{41}.
\]
The total weight is consistent with
\(59/41+23/41=2\), and
\(13/31+180/1271=23/41\).

The coefficient field is biquadratic. Its four embeddings send
\((r,q)\) to \((\pm r,\pm q)\), and the corresponding values of
\(\theta=r+q\) are distinct. Also
\[
\theta^2=10+2rq,\quad \theta^3=4r+36q,\qquad
r=\frac{9\theta}{8}-\frac{\theta^3}{32},\quad
q=\frac{\theta^3}{32}-\frac{\theta}{8}.
\]
Thus \(\mathbb Q(\theta)=\mathbb Q(r,q)\), with minimal polynomial
\(X^4-20X^2+256\). If \(a=(-r+3q)/20\), then
\[
a^{-1}=-\frac{r+3q}{2}
=-\left(\frac{\theta^3}{32}+\frac{3\theta}{8}\right),
\qquad
\frac{r+3q}{20a}=\frac{11}{10}-\frac{3\theta^2}{40}.
\]
Consequently \(v'=a^{-1}v\), proving the normalization in
\eqref{eq:theta-seed}. A nonzero rescaling of a generator gives the same
generated vertex subalgebra.

\section{Coefficient-field conjugate choices}
\label{app:galois-conjugates}
\label{sec:galois-conjugates}

For \(\sigma,\tau\in\{1,-1\}\), define
\[
e_\sigma=\frac2{31}b_0+\frac6{31}b_1+
\frac{2-\sigma r}{93}b_2+\frac{2-2\sigma r}{93}b_3,
\qquad f_\sigma=\omega_C-e_\sigma,
\]
and
\[
v_{\sigma,\tau}=\frac{-\sigma r+3\tau q}{20}u_1+
\frac{\sigma r+3\tau q}{20}u_2+u_3.
\]
The choice in Definition~\ref{def:U} is \((\sigma,\tau)=(1,1)\).
The four choices are
\begin{center}
\begin{tabular}{cccc}
\toprule
\(\sigma\)&\(\tau\)&Axis&Seed coefficients in \((u_1,u_2,u_3)\)\\
\midrule
\(1\)&\(1\)&\(e_+\)&\(\bigl((-r+3q)/20,(r+3q)/20,1\bigr)\)\\
\(1\)&\(-1\)&\(e_+\)&\(\bigl((-r-3q)/20,(r-3q)/20,1\bigr)\)\\
\(-1\)&\(1\)&\(e_-\)&\(\bigl((r+3q)/20,(-r+3q)/20,1\bigr)\)\\
\(-1\)&\(-1\)&\(e_-\)&\(\bigl((r-3q)/20,(-r-3q)/20,1\bigr)\)\\
\bottomrule
\end{tabular}
\end{center}
The affine generators and \(b_i\) have rational coefficients. Applying these
four automorphisms of \(K\) to the exact defining identities gives the
same central charges and seed eigenvalues for every choice. The checker
also evaluates each conjugate seed eigenvalue directly.\calc{C01} Complex
conjugation fixes \(r\) and sends \(q\) to \(-q\), exchanging the
two seed lines for a fixed axis.

These are conjugates over the coefficient field. No complex-linear
isomorphism between the generated VOAs is claimed here. This field
conjugation is distinct from the modular-Galois symmetry of a rational
VOA, which is used only after rationality has been proved in
Section~\ref{sec:rank12}.

In particular no permutation of ordinary module labels is inferred
from this table. The later Galois argument acts on character-$T$
eigenvalues at conductor $39$, after Corollary~\ref{cor:strong-rational},
and is explained independently in Section~\ref{sec:rank12}.

\section{Finite checks for the positive form}
\label{app:HGR-UASSUMP-v1}

All vectors, cocycle signs, and \(\beta_i\) are those of the actual
nine-generator definition. The replay reconstructs them directly from
\path{shared/definition/data/definition.json}. It uses exact rational arithmetic in
\(\mathbb Q(r,q)\), with \(r^2=13\), \(q^2=-3\), and
complex conjugation \((r,q)\mapsto(r,-q)\).

\paragraph{The lattice character and generator images.}
For the positive character in
\eqref{eq:HGR-UASSUMP-v1-character}, the relevant values are
\[
\begin{aligned}
\chi(s)&=1,\\
(\chi(\rho_0),\ldots,\chi(\rho_6))&=(2,2,5,8,9,8,5),\\
(\chi(\beta_1),\chi(\beta_2),\chi(\beta_3))
&=(345600,345600,34560).
\end{aligned}
\]
The displayed conjugation formulas for the affine generators now follow term by term.
For example,
\(\phi(E_t)=\sum_i\chi(\rho_i)e^{-\rho_i}=-F_t\).
Every \(b_i\) has real rational coefficients, quadratic Heisenberg
terms, and norm-four exponential terms. The quadratic terms are fixed.
The cocycle-transport sign satisfies \(\eta(-\gamma)=\eta(\gamma)\),
so the exponential coefficient test can be performed directly in the
seven \(\rho\)-coordinates:
\[
d^{(i)}_{-\gamma}
=d^{(i)}_\gamma\prod_{j=0}^6 c_j^{\gamma_j}.
\]
For each pair of opposite exponential lattice vectors, the two
coefficients satisfy exactly the relation imposed by \(\phi\).
Replaying the complete sparse tables gives
\[
\phi(b_0)=b_0,\quad\phi(b_1)=b_1,\quad
\phi(b_2)=b_2,\quad\phi(b_3)=b_3.
\]
The real coefficients of \(e\) and \(f\) then prove they are fixed.\calc{C02}

\paragraph{The only nontrivial generator image.}
Put \(u_i=e^{\beta_i}\) and
\(D=(F_s)_{(0)}(F_t)_{(0)}^{13}\).
The exact lowering calculation is
\begin{equation}
\frac{D u_1}{13!}=345600e^{-\beta_2},\qquad
\frac{D u_2}{13!}=345600e^{-\beta_1},\qquad
\frac{D u_3}{13!}=-34560e^{-\beta_3}.
\label{eq:HGR-UASSUMP-v1-lowering}
\end{equation}\calc{C02}
Write
\[
a=\frac{-r+3q}{20},\qquad b=\frac{r+3q}{20},\qquad
v=au_1+bu_2+u_3.
\]
Since \(\overline a=-b\) and \(\overline b=-a\), equation
\eqref{eq:HGR-UASSUMP-v1-lowering} gives
\[
\frac{Dv}{13!}
=345600b\,e^{-\beta_1}+345600a\,e^{-\beta_2}
-34560e^{-\beta_3}=-\phi(v).
\]
There is no need to assume that \(U\) contains the conjugate
highest-weight line: its image under $\phi$ is this explicit
lowest-weight lowering vector already in \(U\).
For an independent normalization check,
\[
H_\chi(v,v)=345600|a|^2+345600|b|^2+34560
=103680>0,
\]
because \(|a|^2=|b|^2=1/10\).
The replay also checks \(v_{(3)}\phi(v)=103680\mathbf1\).\calc{C02}

The finite computation has three stages: fix the character and
cocycle, iterate the root zero-mode formula on each of the three
seed exponentials, and compare the final coefficient at the opposite
lattice vector. For example, the $u_3$ trace ends at
$-34560\cdot13!\,e^{-\beta_3}$ before division by $13!$.
The negative sign is essential: it combines with the conjugate
coefficients of $v$ to give $Dv/13!=-\phi(v)$.

\paragraph{How to verify the lowering calculation.}
The certificate records all thirteen successive \((F_t)_{(0)}\)
images of each \(u_i\), followed by its \((F_s)_{(0)}\) image.
At each step it uses the inherited lattice mode formula. On an
exponential this is
\[
Y(e^\rho,z)e^\lambda
=\varepsilon(\rho,\lambda)z^{(\rho,\lambda)}
\exp\left(\sum_{m>0}\frac{\rho(-m)}{m}z^m\right)e^{\rho+\lambda}.
\]
For vectors containing negative Heisenberg modes, a factor \(h(-n)\) is either
retained or replaced by the scalar
\(-(\rho,h)z^{-n}\). Expanding these choices and taking the
coefficient of \(z^{-1}\) gives the zero mode exactly.
Thus all intermediate calculations in
\eqref{eq:HGR-UASSUMP-v1-lowering} are independently replayable;
no saved product table or modular rank is an input.

\paragraph{Replay and scope.}
Run, from the publication root,
\begin{verbatim}
python3 verify_certificate.py C02
\end{verbatim}
Use Python~3.12 with \texttt{sympy} and assertions enabled.
The supplied witness is
\path{shared/positive/certificates/HGR_UASSUMP_v1_report.json}.
The entry point stages fresh computation and writes
\path{replay/C02_latest.json}; it preserves the supplied witness.
The witness includes all residuals, full lowering traces, input SHA-256 hashes,
and execution metadata. It also checks \(L_1\) on every member of
the complete \(86\)-dimensional ambient weight-one lattice basis.
This argument does not use the later established value \(\dim U_1=6\).
The finite certificate together with the structural proof establishes
the proposition in Section~\ref{sec:HGR-UASSUMP-v1}.
The remaining inputs to rationality are proved separately:
$C_2$-cofiniteness in Section~\ref{sec:c2} and Zhu semisimplicity
in Section~\ref{sec:relations}.

\paragraph{Independent structural audit.}
The following file provides a separate implementation:
\begin{verbatim}
shared/positive/scripts/audit_HGR_UASSUMP_v1_independent.py
\end{verbatim}
It imports neither the original lattice-mode implementation nor its coefficient-field
class. It derives root zero modes directly from the following
weight-two cases. Let \(\rho\) be a root and let
\(d=(\rho,p)\). For \((p,p)=4\),
\[
(e^\rho)_{(0)}e^p=
\begin{cases}
\varepsilon(\rho,p)e^{p+\rho},&d=-1,\\
\varepsilon(\rho,p)\rho(-1)e^{p+\rho},&d=-2,\\
0,&d\geq0.
\end{cases}
\]
For \((p,p)=2\) and one Heisenberg-mode factor \(h(-1)\), the cases used
in the lowering subspace are
\[
(e^\rho)_{(0)}h(-1)e^p=
\begin{cases}
\varepsilon(\rho,p)\bigl(h(-1)-(\rho,h)\rho(-1)\bigr)e^{p+\rho},&d=-1,\\
-\varepsilon(\rho,p)(\rho,h)e^{p+\rho},&d=0,\\
0,&d\geq1.
\end{cases}
\]
The \(d=-2\) case has \(p=-\rho\), hence \((s,p)=0\),
and cannot arise in this \((s,p)=1\) lowering subspace for the
\(t\)-affine generators. The implementation also handles it explicitly.
These closed formulas independently reproduce all 45 recorded vectors
in the three lowering traces, including their initial vectors and their
final \((F_s)_{(0)}\) images.

The audit independently checks every coefficient pair for opposite lattice vectors
of the four \(b_i\), reconstructs the Sugawara subtraction, and
recomputes the four first-mode action matrices on the seed multiplicity
space. Their positive Hermitian Gram matrix is
\[
G_{\rm top}=\operatorname{diag}(345600,345600,34560),
\qquad B_i^{\mathsf T}G_{\rm top}=G_{\rm top}B_i.
\]
Here \(B_i\) denotes the recomputed first-mode matrix of \(b_i\).
The audit also checks \((F_t)_{(0)}^*=(E_t)_{(0)}\) on an invariant
\(340\)-dimensional weight-two subspace and rejects nine deliberately
corrupted conventions. Those finite adjoint checks are supplementary;\calc{C02}
the all-weight unitary proof is the transport argument in the main text.
Run the independent audit after the main replay:
\begin{verbatim}
python3 shared/positive/scripts/audit_HGR_UASSUMP_v1_independent.py
\end{verbatim}
Its report is
\begin{verbatim}
shared/positive/certificates/HGR_UASSUMP_v1_independent_audit_r2.json
\end{verbatim}

\section{Strong-generation coordinates and mode closure}
\label{app:strong-coordinates}

This appendix supplies the coordinate choices and mode calculations
used in Section~\ref{sec:strong}, together with the ordered
weight-three basis and highest-weight lifts used in
Section~\ref{sec:relations}. The normal-space calculation makes
the weight-three quotient explicit; the later relation ranks give
upper bounds on new generators.

The explicit finite feedback conditions are
\[
\begin{gathered}
H_{(n)}S_i\subset S_{i-n}\quad(i=2,3;\ n\ge0),\\
(S_2)_{(1)}S_2\subset S_2,\qquad (S_2)_{(2)}S_2\subset H,\\
(S_2)_{(1)}S_3\subset S_3,\qquad (S_2)_{(2)}S_3\subset S_2,
\qquad (S_2)_{(3)}S_3\subset H,\\
L_1S_2\subset H,\qquad L_1S_3\subset S_2.
\end{gathered}
\]
Use the lattice formula \eqref{eq:exponential-product}, the Heisenberg
commutator, and the complete exact lattice-monomial bases. Each required
product reduces with zero residual against the indicated basis.
$\mathfrak g$-equivariance reduces the left inputs to sixteen highest vectors;
lowering spans each of their irreducible $\mathfrak g$-modules.
The weight-three check includes all $16\cdot956$ products in each of
modes $1,2,3$. The basis data, zero-residual records, and reproduction
scripts are specified in Appendix~\ref{app:certificate-status}.\calc{C03}\calc{C04}

The four raising and lowering Lie algebra actions give all six zeroth
actions by their commutators. Positive affine modes require no
additional containment table: $TH\subset S_2$ and
$(Th)_{(n+1)}=-(n+1)h_{(n)}$ turn the mode-closure checks into
the required affine generator containments. The remaining scalar outputs
and larger modes follow from weight grading.

The $L_1$ containment in weight three also follows on its defining
summands $TS_2$, $H_{(-1)}S_2$, and $(S_2)_{(0)}S_2$.
Use $[L_1,T]=2L_0$, $[L_1,h_{(-1)}]=h_{(0)}$, and
$[L_1,a_{(0)}]=2a_{(1)}+(L_1a)_{(0)}$, together with the
weight-two feedback. Skew symmetry gives $(S_2)_{(0)}H\subset S_2$,
so every resulting term lies in $S_2$. This includes weight-two
vectors without any assumption that positive Virasoro modes act by zero on them.

\subsection{The finite-dimensional \texorpdfstring{$\mathfrak g$}{g}-modules}
\label{app:finite-generator-spaces}
The constructed space $S_2$ has dimension $120$.
Its decomposition is
\[
\begin{split}
S_2\cong{}& V_{2,0}\oplus4V_{0,0}\oplus V_{0,2}\oplus V_{2,2}
 \oplus2V_{0,4}\oplus V_{1,13}\oplus V_{1,7}\\
 &\oplus V_{1,5}\oplus V_{1,1}\oplus V_{0,12}\oplus2V_{0,8}.
\end{split}
\]\calc{C03}

\subsection{The ordered weight-three basis and its certificate}
\label{app:ordered-s3-basis}

There are three useful descriptions of the same vector: its raw
generation word, its normalized lattice-monomial residual, and its coefficients
in a zero-mode lowering basis. For example, the origin
\texttt{["translation",0]} means $Ty_0$; subtracting accepted rows
and dividing by its pivot gives its lattice-monomial coordinate vector. Expanding that
vector in the $u_{b;i,j}$ below gives its coordinates in the Lie algebra module basis.
These conversions are exact linear algebra, not changes to the
underlying lattice vector. Lists of field coefficients here use
descending powers of $\theta$.

The ordered exact basis $x_0,\ldots,x_{955}$ of $S_3$ is stored
in the \textsf{C04} certificate, not as a list of formulas in this
appendix. Its precise locator in the \textsf{LAT} package is
\begin{center}
\path{shared/lattice/research/results/haagerup_c8_grade_three_exact_basis.json}.
\end{center}
The top-level array \texttt{basis} has $956$ entries, and
$x_\ell$ is, by definition, entry \texttt{basis[}\(\ell\)\texttt{]}.
All array indices in this subsection start at zero. Each entry is
a sparse list of pairs consisting of a lattice-monomial label and its
coefficient. A label records the integral lattice coordinates in the fixed
$A_2$-then-$E_6$ simple-root order, followed by the sorted tuple of
Heisenberg-mode labels $(n,i)$; the latter denotes the $(-n)$ mode of
the $i$th simple-root Heisenberg vector. The coefficient list
$[c_d,\ldots,c_0]$ denotes $\sum_{k=0}^d c_k\theta^k$, with rational
$c_k$ and
\[
\theta=\sqrt{13}+\sqrt{-3},\qquad
\theta^4-20\theta^2+256=0.
\]
Thus the file specifies every $x_\ell$ as a complete lattice vector
over $K$, including its normalization.\calc{C04}

\paragraph{Generation order and normalization.}
Let $y_0,\ldots,y_{119}$ be the entries, in their saved order, of
the array \texttt{basis} in the \textsf{C03} file
\begin{center}
\path{shared/lattice/research/results/haagerup_c8_degree_two_exact_basis.json}.
\end{center}
These form the normalized basis of $S_2$ in lattice-monomial coordinates; their
indices are not the indices $(a,i,j)$ of its zero-mode lowering basis. The highest vectors $z_a$ are expressed in the $y_i$
basis by the array \texttt{highest\_weight\_vectors}, using the
entry \texttt{basis\_coordinates} for each vector.
The six affine generators are ordered as
\[
(h_0,h_1,h_2,h_3,h_4,h_5)
=(E_s,F_s,H_s,E_t,F_t,H_t).
\]
The companion file is
\begin{center}
\path{shared/lattice/research/results/haagerup_c8_grade_three_basis_modp.json}.
\end{center}
It contains an array \texttt{origins} in the same $956$-row order.
Its entries prescribe the raw vectors $w_\ell$ as follows:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Row range & Saved origin & Raw vector $w_\ell$\\
\midrule
$0\leq\ell<120$
 & \texttt{["translation", i]} & $Ty_i$\\
$120\leq\ell<634$
 & \texttt{["current\_minus\_one", k, i]} & $(h_k)_{(-1)}y_i$\\
$634\leq\ell<956$
 & \texttt{["weight\_two\_zero\_mode", i, j]} & $(y_i)_{(0)}y_j$\\
\bottomrule
\end{tabular}
\end{center}
The indices $i,j,k$ are read from the corresponding origin entry;
the order is the saved array order, not a new sorting of these
tuples. Although this file was produced in characteristic $10009$,
it is used here only to prescribe the generation words and their
order.

The basis row $x_\ell$ is the normalized residual of $w_\ell$, rather than the raw vector itself. More precisely, reconstruct
$w_\ell$ over $K$ and reduce it against the previously accepted
rows. At each step, take the lexicographically least lattice-monomial label
in the residual. If that label is the leading pivot of an earlier
row, subtract the corresponding multiple of that row and continue;
otherwise stop. The comparison is the lexicographic comparison of
the tuple of lattice coordinates followed by the Heisenberg-mode tuple. If $r_\ell$
is the resulting residual, $p_\ell$ its least label, and
$\gamma_\ell$ the coefficient of $p_\ell$, set
\[
x_\ell=\gamma_\ell^{-1}r_\ell.
\]
The \textsf{C04} calculation reconstructs nonzero residuals with
distinct normalized pivots and compares their complete coefficients
with the saved rows. The reconstruction is implemented by
\texttt{ExactSpan.replay} and \texttt{ExactSpan.reduce} in
\begin{center}
\path{shared/lattice/research/haagerup_c8_grade_three_exact.py}.
\end{center}
The same class supplies the exact translation and mode operations.
The finite-field discovery of the ordered origins is in
\path{shared/lattice/research/haagerup_c8_grade_three.py}.\calc{C04}
In particular,
\[
\begin{aligned}
\langle x_0,\ldots,x_{119}\rangle_K&=TS_2,\\
\langle x_0,\ldots,x_{633}\rangle_K
 &=TS_2+H_{(-1)}S_2=N_3.
\end{aligned}
\]
The normal-prefix rank and the $322$-dimensional quotient are
checked separately in \textsf{C05}, as explained below.\calc{C05}

\subsection{The highest-weight lifts used in the mixed family}
\label{app:s3-highest-lifts}

The mixed-relation code uses a zero-mode lowering basis of the same
space $S_3$, rather than the coordinate-pivot basis just defined.
Its ordered list of $87$ highest vectors and their formal
preimages is encoded in the \textsf{R12} file
\begin{center}
\path{shared/rank12/certificates/mixed_exact.json}.
\end{center}
Specifically, entry \texttt{basis3[}\(b\)\texttt{]}, for
$0\leq b<87$, records a highest weight $(r_b,j_b)$ and an index
$\kappa_b$ in its \texttt{descriptor} field.
The formal highest vector $\delta_{\kappa_b}\in L_3$ is described
by entry $\kappa_b$ of the top-level array
\texttt{basis3\_descriptors}. That array contains all $495$
highest-weight domain descriptors, not merely the $87$ selected
ones. Its three kinds, \texttt{derivative},
\texttt{normal\_current}, and \texttt{alternating}, specify the
three summands of $L_3$; the \texttt{a} or \texttt{terms} entries
give the explicit highest vector. A \texttt{derivative} descriptor
with index $a$ denotes $z_a$ in the first summand, whose vector
image is $Tz_a$. For the other two kinds, decode each stored term
as its rational coefficient times, respectively,
\[
h_{\epsilon;i,j}\otimes z_{a;k,l}
\quad\text{or}\quad
z_{a;i,j}\wedge z_{d;k,l},
\]
where the affine generator tag \texttt{["current", epsilon, i, j]} means
\[
h_{0;i,0}=(F_s)_{(0)}^iE_s\quad(0\leq i\leq2),
\qquad
h_{1;0,j}=(F_t)_{(0)}^jE_t\quad(0\leq j\leq2).
\]
These are the unnormalized adjoint lowering bases, as used in
\texttt{Triple.current\_vectors}.
The selection order is obtained by traversing the \texttt{groups}
of \path{shared/rank12/certificates/bracket_discovery.json} in their saved order
and concatenating their \texttt{selected\_columns} arrays.
This is precisely the order retained by \texttt{basis3}.\calc{C11}

Put
\[
u_{b;i,j}:=(F_s)_{(0)}^i(F_t)_{(0)}^j
             \Phi_3(\delta_{\kappa_b}),
\qquad 0\leq i\leq r_b,\quad 0\leq j\leq j_b.
\]
The exact bracket calculation identifies these selected images
and their zero-mode lowering vectors as a basis of $S_3$, with
\[
\sum_{b=0}^{86}(r_b+1)(j_b+1)=956.
\]
They determine the equivariant section used in Section~\ref{sec:relations}
by the explicit rule
\[
\sigma_3(u_{b;i,j})
=(F_s)_{(0)}^i(F_t)_{(0)}^j\delta_{\kappa_b},
\]
where the zero modes on the right act on the formal domain $L_3$.
Equivariance of $\Phi_3$ gives
$\Phi_3\sigma_3(u_{b;i,j})=u_{b;i,j}$, and hence
$\Phi_3\sigma_3=\operatorname{id}_{S_3}$.

For an $x_\ell$ in the coordinate-pivot basis, the corresponding lift is
obtained by its unique expansion in the $u_{b;i,j}$ basis:
\[
x_\ell=\sum_{b,i,j}\eta_{\ell;b,i,j}u_{b;i,j}
\quad\Longrightarrow\quad
\sigma_3(x_\ell)=\sum_{b,i,j}\eta_{\ell;b,i,j}
       (F_s)_{(0)}^i(F_t)_{(0)}^j\delta_{\kappa_b}.
\]
The coefficients $\eta_{\ell;b,i,j}$ are determined by exact
linear algebra in the complete lattice coordinates.
The certificate encodes $\sigma_3$ through the selected
descriptors and zero-mode lowering; it does not contain a separate
table of the $956$ expressions $\sigma_3(x_\ell)$.
The implementation is \texttt{Mixed.\_\_init\_\_} and
\texttt{Mixed.u3} in \path{shared/rank12/certificates/mixed_weight4.py}, using
\texttt{Triple.image} in \path{shared/rank12/certificates/bracket_relations.py}.
Thus the stored descriptors supply the actual formal lifts used
for Zhu conversion in the mixed calculation.\calc{C11}

\paragraph{Paths in the organized certificate bundle.}
Every displayed path is already relative to the extracted publication
root, including its \path{shared/} prefix. No additional LAT or R12
directory is to be inserted.
The corresponding entry points are \textsf{C04} for the exact
basis and feedback, \textsf{C05} for the normal prefix, and
\textsf{C11} for the highest-weight lifts and relations.
From the organized bundle root, run
\begin{verbatim}
python3 verify_certificate.py C04
python3 verify_certificate.py C05
python3 verify_certificate.py C11
\end{verbatim}
The prefix checker is \path{shared/lattice/check_normal_prefix.py}.
It checks the rank and support interface of the basis and bracket
certificates; the complete lattice-vector identities are reconstructed
by the separate \textsf{C04} and \textsf{C11} replays.

\subsection{The projected Jacobi relations}\label{app:jacobi-proof}
\begin{proof}[Detailed proof of Proposition~\ref{prop:jacobi-obstructions}]
First remove brackets with a normal expression as input. The
derivation and normal-product identities, with
Proposition~\ref{prop:feedback}, give
\begin{equation}\label{eq:automatic-normal}
(S_2)_{(0)}N_3\subset N_4,\quad (S_2)_{(0)}N_4\subset N_5,
\quad (N_3)_{(0)}S_3\subset N_5.
\end{equation}
The affine weight-two vectors and $\omega_W$ also contribute only
normal expressions. The mode expansions below cover both input orders.

For weight four, the map
\[
\mu:E\otimes D_3\longrightarrow S_4/N_4,
\qquad a\otimes x\longmapsto a_{(0)}x
\]
is onto. Jacobi kills the rows
\begin{equation}\label{eq:quartic-jacobi}
J(a,b,c)=a\otimes\beta(b,c)+b\otimes\beta(c,a)+c\otimes\beta(a,b).
\end{equation}
Indeed, replace $\beta$ by the actual zeroth product modulo $N_3$.
The commutator identity and skew symmetry give the cyclic relation
modulo $TS_3\subset N_4$.

The selected Jacobi relations leave three coefficient
representatives, denoted $D_4$. Exact elimination defines a
projection $\Gamma:E\otimes D_3\to D_4$ and a lift
$\rho$ with
\begin{equation}\label{eq:quartic-reduction}
a_{(0)}x\equiv\rho\Gamma(a\otimes x)\pmod{N_4}.
\end{equation}\calc{C06}
This proves the assertion about weight four. There may be further
relations; the three representatives are an upper bound on new generators.

For weight five, any $r=\sum_i a_i\wedge b_i\in\ker\beta$ and
$x\in D_3$ give a coefficient row
\begin{equation}\label{eq:quintic-jacobi}
j(r,x)=\sum_i\bigl(a_i\otimes\Gamma(b_i\otimes x)
                  -b_i\otimes\Gamma(a_i\otimes x)\bigr)
 \in E\otimes D_4.
\end{equation}
Under $a\otimes d\mapsto a_{(0)}\rho(d)\bmod N_5$, its image is
\[
\sum_i((a_i)_{(0)}(b_i)_{(0)}x-(b_i)_{(0)}(a_i)_{(0)}x)
 =\left(\sum_i (a_i)_{(0)}b_i\right)_{(0)}x.
\]
The vector in parentheses lies in $N_3$, and
\eqref{eq:automatic-normal} therefore makes the image zero.
The second relation matrix has full column rank: these rows span
$E\otimes D_4$.\calc{C06} Thus every weight-five obstruction vanishes.
Together with \eqref{eq:automatic-normal} and the affine and conformal
terms, this gives \eqref{eq:weight-five-closure}.

The relations above are defined over $K$ and follow from actual
vertex identities. Nonzero minors modulo $10009$ certify their
independence over $K$ and supply the exact inverses used in
$\Gamma$ and $\ker\beta$. This gives an upper bound on new generators
because the independent rows are relations between them.
The next subsection records the ranks, selected columns, and lifts.
\end{proof}

\subsection{The representatives and their integral lifts}
\label{app:strong-lifts}
The three rank assertions used in the main proof are\calc{C06}
\begin{center}
\begin{tabular}{lrrl}
\toprule
Map or relation matrix&Columns&Selected rank&Consequence\\\midrule
$\beta$&$4{,}656$&$322$&Onto $D_3$\\
Quartic Jacobi relations&$31{,}234$&$31{,}231$&Three representatives\\
Quintic Jacobi relations&$291$&$291$&No new representative\\\bottomrule
\end{tabular}
\end{center}
Here $4{,}656=\dim\Lambda^2E$, $31{,}234=\dim(E\otimes D_3)$,
and $291=\dim(E\otimes D_4)$.

In the original highest-vector list of $S_2$, choose indices
\[
4,8,9,10,11,12,13,14,15.
\]
For each highest-weight vector $z$ of type $(r,j)$, take the unnormalized
lowering vectors $(F_s)_{(0)}^a(F_t)_{(0)}^b z$, in order
$0\le a\le r$, $0\le b\le j$.
Their $97$ vectors span $E$, with decomposition
\[
V_{0,0}\oplus V_{0,4}\oplus V_{1,13}\oplus V_{1,7}
\oplus V_{1,5}\oplus V_{1,1}\oplus V_{0,12}\oplus2V_{0,8}.
\]
A nonzero $97\times97$ complement minor gives
$S_2=B_2+K\omega_W+E$.\calc{C06}
Use the ordered exact $S_3$ basis
$x_0,\ldots,x_{955}$ fixed in Subsection~\ref{app:ordered-s3-basis}.
Its first $120$ rows come from $TS_2$ and the next $514$ from
$H_{(-1)}S_2$, so the first $634$ rows lie in $N_3$.
They span it: the derivative and affine-generator normal-product inputs have total
dimension $840$, and their $18$ exact highest-weight relation
families have total dimension $206$. Each relation uses only normal
columns and has its own nonpivot column, so their lowering vectors give
$206$ independent input relations. This bounds $\dim N_3$ by $634$;
the first $634$ basis rows give the reverse bound.
The final $322$ rows consequently give a basis of $S_3/N_3$, denoted
$D_3$. This is a characteristic-zero quotient calculation.\calc{C05}

The rank statements have two logically distinct ingredients.
The complete lattice/VOA identities show that each row is a valid
relation. The selected minors show that sufficiently many such rows
are independent. Their indices are distinct and weight-homogeneous;
their covered columns are exactly the quartic complement of the three
listed free columns, or all quintic columns. Nonzero determinants
without these coverage checks would not give the stated quotient bound.
The three quartic representatives require no converse independence
assertion in the VOA.

At $p=10009$ use $r\mapsto825$, $q\mapsto2089$, and
$\theta\mapsto2914$. Work in the DVR
$R=\mathbb Z[\theta]_{(p,\theta-2914)}$, whose DVR property is
proved in Appendix~\ref{app:local-ring}.
The ordered $S_3$ basis has coefficients in $R$ and distinct
normalized coordinate pivots. Hence reduction of any integral normal input
uses only $R$-coefficients; its last $322$ coordinates are zero by
the calculation above. The same normal prefix therefore gives a
direct summand over $R$, with free quotient of rank $322$.
The selected bracket minor is a unit and defines an exact inverse.
For each nonpivot pair $a\wedge b$, subtract its exact expansion in
that pivot-pair basis to obtain an element of $\ker\beta$.
This defines every kernel row before reduction modulo $p$.
The $4{,}334$-dimensional kernel is not constructed by interpreting
saved finite-field entries as rational coefficients.

The selected quartic Jacobi rows give a unit $31{,}231$-column minor.
The free columns, in $(E\text{ index},D_3\text{ index})$ notation, are
\[
(96,287),\qquad(96,147),\qquad(96,145).
\]
Projection along their exact row span defines $\Gamma$.
If $a$ is the $96$th $E$ vector, the lifts are
\[
q_-=a_{(0)}x_{921},\qquad
q_0=a_{(0)}x_{781},\qquad
q_+=a_{(0)}x_{779}.
\]
Their Cartan weights are $(0,-2),(0,0),(0,2)$.
They span $S_4$ modulo $N_4$; independence is unnecessary.

The quintic rows \eqref{eq:quintic-jacobi} use the exact inverse
bracket matrix and exact $\Gamma$. Their $291\times291$ determinant
has nonzero reduction. The stored block computation and its inverse
therefore specialize correctly even if entries that vanish modulo
$p$ do not vanish over $K$.\calc{C06}
The independent verifier reconstructs $149$ quartic and $47$
quintic square minors with a separate Bareiss determinant algorithm.
All are nonzero. It also checks all $147{,}440$ modular quartic
Jacobi rows against the saved remainder map.\calc{C06}

\subsection{Affine generator and normal-product closure}

For a typical derivative input, $a_{(0)}Tb=T(a_{(0)}b)$ lies in
$TS_3\subset N_4$ when $a,b\in S_2$. For a typical affine generator normal
input, the derivation formula gives
\[
a_{(0)}(h_{(-1)}b)
=(a_{(0)}h)_{(-1)}b+h_{(-1)}(a_{(0)}b).
\]
Skew symmetry and finite mode closure put the first factor
$a_{(0)}h$ in $S_2$, up to affine generator derivatives, while the second
bracket lies in $S_3$. Thus both terms have the weight-four normal
forms used in $N_4$. The following expansions include the reversed
orders and the weight-five cases as well.

We first justify the normal-input containments
\eqref{eq:automatic-normal}. A zeroth mode commutes with $T$ and
acts as a derivation on normal products. Applying this to the
definitions of $N_3$ and $N_4$ gives
$(S_2)_{(0)}N_3\subset N_4$ and $(S_2)_{(0)}N_4\subset N_5$.
Reversed normal products differ by derivatives of the singular
products already controlled by finite mode closure.

For the remaining containment, $(Tb)_{(0)}v=0$, while
\[
(h_{(-1)}b)_{(0)}v
 =\sum_{j\ge0}h_{(-1-j)}b_{(j)}v
  +\sum_{j\ge0}b_{(-1-j)}h_{(j)}v.
\]
The first $j=0$ term uses $b_{(0)}v\in S_4$; the second uses
$h_{(0)}v\in S_3$. All other terms use finite mode closure and
derivatives of lower-weight normal products. Each lies in $N_5$.
Hence $(N_3)_{(0)}S_3\subset N_5$.

The finite mode closure and the definitions give
\[
H_{(m)}S_4\subset S_{4-m}\quad(m\ge0).
\]
For a new zeroth product, expand
\[
h_{(m)}(a_{(0)}x)=a_{(0)}h_{(m)}x+
 \sum_{j=0}^m\binom mj(h_{(j)}a)_{(m-j)}x.
\]
Here $h_{(0)}a\in S_2$, $h_{(1)}a\in H$,
$h_{(2)}a$ is scalar, and higher terms vanish.
For $m=1$, the new term lies in $(S_2)_{(0)}S_2\subset S_3$;
for $m=2,3$ it uses the stated feedback.
Translation and normal-product terms follow from the same
commutator identity and the normal-product formula.
The latter also gives
$(B_2)_{(0)}S_3\subset N_4$ and $(B_2)_{(0)}S_4\subset N_5$;
derivatives of affine generators have zeroth mode zero, and
$(\omega_W)_{(0)}=T$.

All parenthesized normal expressions of weights at most four lie
in the constructed spaces. At weight five their span is $N_5$:
the root splits are $1+4$ and $2+3$, and reversals differ by derivatives
of controlled singular products. This justifies the normal spans
used in \eqref{eq:automatic-normal}.

\subsection{Recovering positive \texorpdfstring{$S_2$}{S2}-modes on \texorpdfstring{$S_4$}{S4}}
\label{app:positive-mode-recovery}

The purpose of this subsection is to turn zeroth-mode closure into
all the positive-mode closure needed by Lemma~\ref{lem:triangular}.
Each commutator isolates the next mode, except at the zero coefficient
where an $L_2$ commutator is used. It is a formal VOA deduction from
the finite input, not an additional unrecorded high-weight computation.

The definitions and low feedback give
\[
L_1S_4\subset S_3,\qquad L_2S_4\subset S_2,
\qquad L_1N_5\subset S_4.
\]
For every weight-two vector $a$,
\[
\begin{aligned}
[L_1,a_{(n)}]&=(2-n)a_{(n+1)}+(L_1a)_{(n)},\\
[L_2,a_{(n)}]&=(3-n)a_{(n+2)}+3(L_1a)_{(n+1)}+(L_2a)_{(n)}.
\end{aligned}
\]
Use $L_1a\in H$, $L_2a\in K\one$, $[L_1,T]=2L_0$, and
$[L_2,T]=3L_1$. On $a_{(0)}x$, for instance,
$L_1(a_{(0)}x)=a_{(0)}L_1x+2a_{(1)}x+(L_1a)_{(0)}x$.
On $(S_2)_{(-1)}S_3$, the only additional $L_1$ term is
$3(S_2)_{(0)}S_3\subset S_4$.

For $a\in S_2$, $x\in S_4$, the established zeroth-product
containment and these inclusions yield successively
\[
\begin{aligned}
2a_{(1)}x&=L_1(a_{(0)}x)-a_{(0)}L_1x-(L_1a)_{(0)}x\in S_4,\\
a_{(2)}x&=L_1(a_{(1)}x)-a_{(1)}L_1x-(L_1a)_{(1)}x\in S_3,\\
2a_{(3)}x&=L_2(a_{(1)}x)-a_{(1)}L_2x
 -3(L_1a)_{(2)}x-(L_2a)_{(1)}x\in S_2,\\
-a_{(4)}x&=L_1(a_{(3)}x)-a_{(3)}L_1x-(L_1a)_{(3)}x\in H.
\end{aligned}
\]
The fifth product is scalar; higher ones vanish by weight.
The $L_2$ step is needed because the coefficient of $a_{(3)}$
in $[L_1,a_{(2)}]$ is zero.
These computations verify every singular $H+S_2$ action on the
chosen finite set, as required by Lemma~\ref{lem:triangular}.

\subsection{The all-weight induction and normal form}\label{app:triangular-proof}
\begin{proof}[Detailed proof of Lemma~\ref{lem:triangular}]

A normal word is a product of derivatives of generators; its
parenthesization is initially arbitrary. We first prove singular
closure using a well-founded weight order, and only then change
parenthesizations to a right-nested form. This separates the
all-weight closure claim from the normal-form claim.

The zeroth modes of $A$ preserve $\mathcal N(G)$: they commute with
$T$, are derivations of every normal product, and send each
generator into $\mathcal N(G)$ by hypothesis 1.
Delete vacuum factors from normal expressions. Prove closure under
singular products
$x_{(n)}y$, $n\ge0$, by induction on the ordered pair
$(\mathrm{wt}(x)+\mathrm{wt}(y),\mathrm{wt}(x))$.
The vacuum cases are zero. Derivatives reduce the first coordinate,
by
\[
(Tp)_{(n)}y=-n p_{(n-1)}y,\qquad
x_{(n)}Tq=T(x_{(n)}q)+n x_{(n-1)}q.
\]
For a normal product in the first argument, use
\[
(p_{(-1)}q)_{(n)}y
 =\sum_{j\ge0}p_{(-1-j)}q_{(n+j)}y
  +\sum_{j\ge0}q_{(n-1-j)}p_{(j)}y.
\]
Every inner singular product, and every remaining outer singular
product, has smaller total input weight. Outer negative products
are normal expressions.

For any first argument $x$, expand a normal product in the second:
\[
x_{(n)}(p_{(-1)}q)=p_{(-1)}(x_{(n)}q)
 +\sum_{j=0}^n\binom nj(x_{(j)}p)_{(n-1-j)}q.
\]
The nested products have smaller total input weight because $p,q$
have positive weight. In each outer product in the correction sum the total
weight has dropped by $j+1$. Thus both inputs reduce to generators.
When the first is in $A$, hypothesis 1 applies.

For a remaining generator, hypothesis 2 reduces the problem to a
bracket $a_{(0)}b$. Its action is
\[
(a_{(0)}b)_{(n)}y
 =a_{(0)}(b_{(n)}y)-b_{(n)}(a_{(0)}y).
\]
Here $\mathrm{wt}(b)=\mathrm{wt}(a_{(0)}b)-\mathrm{wt}(a)+1$
is strictly smaller than the weight of the bracket. In the first
term, $b_{(n)}y$ therefore has smaller total input weight, and the
outer $a_{(0)}$ preserves $\mathcal N(G)$. In the second term, the
total input weight is unchanged but the first input is $b$.
This is the purpose of the second induction coordinate. Both terms
are controlled, proving closure.

For a concrete comparison, if the second input is $p_{(-1)}q$,
the outer inputs in the correction term have total weight
$\mathrm{wt}(x)+\mathrm{wt}(p)+\mathrm{wt}(q)-j-1$.
Thus their first induction coordinate decreases. For a bracket
first input, only the second coordinate may decrease; this is why
an induction solely on total weight would not explain that case.

To obtain the usual right-nested normal form, assign each generator
its conformal weight as degree and let differentiation preserve degree.
A homogeneous normal expression has degree at most its conformal
weight. A singular product of two generators therefore lowers degree
by at least one. The two mode identities just used extend this bound
from generator pairs to all normal expressions. Quasi-associativity
and skew symmetry therefore make the associated graded algebra
commutative and associative. Its monomials lift to right-nested normal
products. Subtracting their leading symbols and inducting on the
filtration degree proves ordinary strong generation.
\end{proof}

More explicitly, if $F_p$ bounds the sum of undifferentiated generator
weights in a normal expression, the mode identities give
\[
(F_p)_{(n)}F_q\subset F_{p+q-1}\ (n\ge0),\qquad
(F_p)_{(n)}F_q\subset F_{p+q}\ (n<0).
\]
Induct on total leaf weight, then derivative count: a singular
product lowers the former, and sesquilinearity lowers the latter.

\subsection{How the coset-square witnesses are computed}
\label{app:coset-square-method}
The input is the exact $120$-vector and $956$-vector bases and the
explicit axes $e,f$. The output sought is a full lattice identity
placing each square in the span of terms already known to vanish
in the reduced $C_2$ algebra. Only zero-Cartan-weight columns are
needed, since both axes are invariant vectors.

\paragraph{Construct the candidate columns.}
There are $58$ derivatives $Tx_i$ of weight-three zero-weight
basis vectors and $238$ affine generator products $(h_k)_{(-1)}x_i$ whose
Cartan weights add to zero. For each pair of weight-two
highest-weight vectors of irreducible $\mathfrak g$-modules of the same nontrivial type $(j,k)$, take the
invariant normal-product sum
\[
\sum_{a=0}^{j}\sum_{b=0}^{k}(-1)^{a+b}
\bigl((F_s)_{(0)}^a(F_t)_{(0)}^b z\bigr)_{(-1)}
\bigl((F_s)_{(0)}^{j-a}(F_t)_{(0)}^{k-b}z'\bigr).
\]
The raising relations
cancel adjacent terms, so this is an invariant vector. The saved ordering gives
$14$ such columns. The total is $58+238+14=310$; independence of
all $310$ is neither asserted nor required.

\paragraph{Reduce in complete lattice-monomial coordinates.}
Expand the candidates with the lattice mode formulas. Traverse them
in the saved order, subtract previously accepted normalized rows,
and divide each nonzero residual by its first lattice-monomial coefficient.
The span of derivatives and normal products with affine generators
has rank $217$; the invariant products
increase the accepted row count to $222$. Call the resulting rows
$b_0^{\mathrm{sq}},\ldots,b_{221}^{\mathrm{sq}}$.
Expand $e_{(-1)}e$ and $f_{(-1)}f$, solve for their coefficients in
these rows, and reassemble every ambient coefficient independently.
Both residuals are exactly zero over $K$.

\paragraph{Read a witness.}
The coefficient file is
\path{shared/lattice/research/results/haagerup_c8_c2_axis_exact.json}.
Its \texttt{echelon\_basis\_origins} and
\texttt{exact\_normalization\_pivots} reconstruct the rows by the
preceding reduction, and \texttt{quadratic\_witnesses} gives their
coefficients. For instance, row $6$ comes from
\texttt{["derivative\_S3",22]} with normalization pivot $2$:
it is the normalized residual of $Tx_{22}$ after earlier rows.
The $e^2$ witness includes the term
\[
\frac{86485}{674622}\,b_6^{\mathrm{sq}}.
\]
This is one term of the recorded sum, not a stand-alone square
identity. The file supplies all other terms in descending
$\theta$-coefficient order; the independent audit replays all $222$
rows and reconstructs the full sum.\calc{C07}

\paragraph{Why this span vanishes in the reduced quotient.}
Derivatives have zero $C_2$ class. The class of a normal product
with a weight-one generator has that generator's nilpotent class
as a factor. Each invariant normal-product sum consists of
products of vectors in nontrivial irreducible $\mathfrak g$-modules, whose classes
are in the Poisson nilradical by Section~\ref{sec:c2}.
Thus every accepted row vanishes in the reduced quotient.
The two square identities prove that the axis classes vanish there
too. Strong generation, proved independently, is the additional
input that turns these finite identities into $C_2$-cofiniteness.

\section{The lattice lowest-space matrices}
\label{app:module-matrices}

\subsection*{Lowest-weight lattice vectors and matrix construction}
\label{app:lowest-weight-shells}
Let $Q$ be the simple-root Gram matrix of
Appendix~\ref{app:lattice-conventions}. Choose
$\lambda_A=Q^{-1}e_0$ and $\lambda_E=Q^{-1}e_2$,
where $e_i$ is the coordinate unit vector (indices start at
zero). Their triples are the integer vectors displayed in
Section~\ref{sec:actual-modules}.
For coset label $(e,a)$ start with
$v_0=3(e\lambda_E+a\lambda_A)$ and repeatedly apply
\[
 v\longmapsto v-(Qv)_i e_i,\qquad 0\le i\le7.
\]
This enumerates the finite Weyl orbit. The chosen fundamental
weights are minuscule, so these orbits are exactly the minimum
shells, of sizes $3$, $27$, and $81$ for the nonzero coset labels.
Sort the vectors $v=3p$ lexicographically. Then
$p=\lambda+\beta$, with
$\beta=(v-v_0)/3\in L$, fixes the module cochain through
$\varepsilon(\alpha,\beta)$; it is not obtained by feeding
a fractional lattice vector into the lattice cocycle.

For an actual entry take coset label $(1,0)$ and
$p=\lambda_E-s$, with $s=\alpha_2$.
Since $(s,\lambda_E)=1$, both $p$ and $p+s$ lie in the
minimum shell. Here $\beta=-s$ and
$\varepsilon(s,-s)=-1$, so
$o(E_s)e^{\lambda_E-s}=-e^{\lambda_E}$.
This is a lowest-space entry of the matrix of an affine generator.
Expanding each of the sixteen highest-weight vectors by the same
recipe gives the other matrices.

The unknown commutant entries join equal exact Cartan-weight
pairs. The constraints $Mo(g)-o(g)M=0$ are linear in those
unknowns. Selected minors certify their rank after reduction
at the good prime, and all field coefficients are regular
there. The tables below give the rank lower bound; the
identity supplies the exact one-dimensional kernel.

The following formulas determine every entry of the $22$ zero-mode
matrices used in Proposition~\ref{prop:known-modules}.
Write a minimum-norm lattice vector in a lattice coset as $p=\lambda+\beta$, with $\beta\in L$.
With the lattice-module cocycle convention, the lowest-space
contributions are
\[
\begin{aligned}
o(e^\alpha)e^p&=\varepsilon(\alpha,\beta)e^{p+\alpha},\\
o(h_i(-1)e^\alpha)e^p&=(h_i,p)\varepsilon(\alpha,\beta)e^{p+\alpha},\\
o(h_i(-2)\one)e^p&=-(h_i,p)e^p,\\
o(h_i(-1)h_j(-1)\one)e^p&=(h_i,p)(h_j,p)e^p.
\end{aligned}
\]
The first line is used when the destination is another minimum-norm lattice vector in the same coset;
the second is for a root $\alpha$. Other contributions vanish.
For $B_1\cong W_1/H$, the full lattice mode engine is used at output
weight one, and the invariance of $H$ is checked before quotienting.
The two affine generator triples and their Cartan weights are also checked.\calc{C08}

At $p=10009$, $\theta\mapsto2914$, the commutant systems have\calc{C08}
\begin{center}
\begin{tabular}{lrrr}
\toprule
Top&Cartan-compatible variables&Equation rank&Nullity\\\midrule
$B_1$&282&281&1\\
Each $3$-dimensional top&3&2&1\\
Each $27$-dimensional top&41&40&1\\
Each $81$-dimensional top&331&330&1\\\bottomrule
\end{tabular}
\end{center}
The exact Cartan weights have no modular aliasing. All selected
coordinate denominators are good at the prime. Thus the minors prove
characteristic-zero rank lower bounds, not just modular nullities.
The independent verifier reconstructs all $21$ selected rank minors.
Example determinants for $B,P,Q,X_+,X_-$ are
$5307,10008,7033,2058,9805$ modulo $10009$.
The cross-Hom of $X_+$ and $X_-$ has a $331\times331$ nonzero minor,
with determinant $3629$.\calc{C08}

\subsection{The exact opposite-coset maps}\label{app:opposite-coset-maps}
For opposite-coset identifications, positive modular Hom dimensions
would be insufficient. The four maps $F_\gamma$ are solved over
$K$, with rows in the target top and columns in the source top:
\begin{center}
\begin{tabular}{lrrr}
\toprule
Coset labels $\gamma\to-\gamma$&Top dimension&Lie algebra Hom dimension&Nonzero entries\\\midrule
$(0,1)\to(0,-1)$&3&1&3\\
$(1,0)\to(-1,0)$&27&4&41\\
$(1,1)\to(-1,-1)$&81&14&331\\
$(1,-1)\to(-1,1)$&81&14&331\\\bottomrule
\end{tabular}
\end{center}
The Lie algebra Hom spaces reduce to dimension one after imposing the
sixteen weight-two equations.\calc{C09} The first map is $I_3$.

For instance, the saved entry \texttt{[0,0,["1"]]} in the
first pair of \path{shared/modules/exact_pair_audit.json}
means row $0$ of coset label $(0,-1)$, column $0$ of coset label
$(0,1)$, with coefficient $1$. Rows and columns are zero
based in these arrays. For an affine generator $g$, its residual is
$(I_3o_{(0,1)}(g)-o_{(0,-1)}(g)I_3)_{rc}=0$;
the saved map and the independently reconstructed matrices
check the same identity for every entry and all $22$ classes.
For every map,
all $22$ residuals
\[
F_\gamma o_\gamma(g)-o_{-\gamma}(g)F_\gamma
\]
vanish over $K$. Their determinants modulo $10009$ are, in the
same order, $1,1513,803,5805$, all nonzero.\calc{C09}
These are maps between two ordinary top actions;
the pairing used to identify the contragredient is a separate object.

The complete entry lists are in the actual-module package's
\path{shared/modules/exact_pair_audit.json}. Its bases indexed by lattice vectors are the
lexicographically ordered Weyl orbits returned by
\path{shared/modules/top_audit.py}, with lattice vectors stored as $3p$.
An entry $[r,c,[a_0,\ldots,a_m]]$ means
$(F_\gamma)_{rc}=a_0\theta^m+\cdots+a_m$.
The script \path{shared/modules/exact_pair_audit.py} reconstructs the zero-mode
matrices from the formulas above and solves the four systems over $K$.
The bundle's \path{shared/modules/check_top_identifications.py} reads the
saved maps, checks every exact residual against freshly reconstructed
matrices, and tests invertibility at the good prime. These finite checks
establish the top identifications; Zhu's simple-module correspondence
is the theorem that identifies their generated simple modules.

\subsection{Contragredients and the invariant lattice pairing}
\label{app:contragredient-action}
For an ordinary module $M=\bigoplus_{n\ge0}M_{h+n}$, the restricted
contragredient is the graded dual
$M'=\bigoplus_{n\ge0}M_{h+n}^*$ with action
\begin{equation}\label{eq:contragredient-action}
\langle Y_{M'}(a,z)\ell,m\rangle
=\left\langle\ell,
Y_M\bigl(e^{zL_1}(-z^{-2})^{L_0}a,z^{-1}\bigr)m\right\rangle.
\end{equation}
This is the standard contragredient definition
\cite[Section 2.2, equation (2.1)]{McRae}.
In particular, $L_0$ acts by the transpose of $L_0$ on $M$, so the
lowest weight stays $h$. If $M$ is simple, so is $M'$: a proper
nonzero submodule of $M'$ would have a proper nonzero annihilator
in $M$, invariant by \eqref{eq:contragredient-action}. The finite
dimensions of the grades ensure both assertions about the annihilator.

The standard lattice construction supplies a bilinear pairing
\[
B_\gamma:W_\gamma\times W_{-\gamma}\longrightarrow\mathbb C
\]
\cite{FLM}. In the module cocycle convention used above, normalize
$B_\gamma(e^p,e^{-p})=1$, set it to zero on other pairs of lowest-weight exponentials,
and extend to Heisenberg-mode factors by
\[
B_\gamma(h(-n)x,y)=-B_\gamma(x,h(n)y),\qquad n>0.
\]

For example, in the lowest-weight bases the pairing entry joining
$e^{\lambda_E}$ to $e^{-\lambda_E}$ is $1$, and it is zero
for any other target lattice vector. This is a bilinear duality
pairing, not the positive Hermitian form.
For a weight-one generator $g$ with $L_1g=0$, invariance gives
$o_{M'}(g)=-o_M(g)^{\mathsf T}$ in dual bases; for the
conformal element it gives the positive transpose of $L_0$.
These signs come from the factor $(-z^{-2})^{L_0}$ in
\eqref{eq:contragredient-action}.

The Heisenberg relations make this nondegenerate on each paired Heisenberg module
component. For the exponential vertex operators, the adjoint sign is supplied by
\[
\varepsilon(\alpha,-\beta-\alpha)
=(-1)^{(\alpha,\alpha)/2}\varepsilon(\alpha,\beta).
\]
Together with the adjoints of the Heisenberg modes, this gives invariance directly
from the two exponential factors in \eqref{eq:exponential-product}.
Invariance takes the form
\[
B_\gamma(x,Y(a,z)y)=
B_\gamma\bigl(Y(e^{zL_1}(-z^{-2})^{L_0}a,z^{-1})x,y\bigr).
\]
Restrict this identity to the cyclic $U$-modules
$M_\gamma,M_{-\gamma}$. The pairing is still nonzero on the tops,
and its radicals are submodules, so simplicity makes both radicals
zero. It pairs equal conformal grades, each finite-dimensional;
hence $y\mapsto B_\gamma(-,y)$ is an isomorphism
$M_{-\gamma}\to M_\gamma'$. This proves the second isomorphism
in $M_\gamma\cong M_{-\gamma}\cong M_\gamma'$ independently
of the top-intertwiner computation.\calc{C09}

\section{Affine source identities and the full idempotent}
\label{app:affine-source}

\subsection{The cubic seed witness}
\label{app:cubic-seed}
The Heisenberg degree in $(e^a)_{(n)}e^b$ is
$-n-1-(a,b)$. Since $(\beta_i,\beta_i)=4$ and
$(\beta_i,\beta_j)=2$ for $i\ne j$, the two seed products have
only the following nonzero contributions:
\begin{center}
\begin{tabular}{lll}
\toprule
Step&Surviving lattice vectors&Heisenberg degree\\\midrule
$v'_{(-3)}v'$&$\beta_j+\beta_k$, $j\ne k$&$2-2=0$\\
$v'_{(-5)}(v'_{(-3)}v')$&$\beta_1+\beta_2+\beta_3=w+s$&$4-4=0$\\
$(F_s)_{(2)}e^{w+s}$&$w$&$-3-(-3)=0$\\\bottomrule
\end{tabular}
\end{center}
Repeated lattice vectors give negative Heisenberg degree and hence zero.
For every permutation $(i,j,k)$ of $(1,2,3)$, the fixed cocycle gives
\[
-\varepsilon(-s,w+s)\varepsilon(\beta_i,\beta_j+\beta_k)
 \varepsilon(\beta_j,\beta_k)=1.
\]
The minus sign is the one in $F_s=-e^{-s}$. Thus all six terms add,
and their common coefficient is $\gamma_2\gamma_3$.
Reducing this product by the field polynomial gives the complete
vector identity
\begin{equation}\label{eq:affine-extension-witness}
(F_s)_{(2)}\bigl(v'_{(-5)}(v'_{(-3)}v')\bigr)
 =6\gamma_2\gamma_3e^w
 =\left(\frac{39\theta^3}{160}-\frac{243\theta}{40}\right)e^w.
\end{equation}
Both seed coefficients are nonzero, so there is no cancellation to
check beyond these six cocycle signs.\calc{C10}

\subsection{Affine orbits and source idempotents}
\label{app:source-projectors}
The twenty local affine orbits are represented by $(0,j)$,
$j=0,2,\ldots,38$. Their paired affine weight difference is
$10-j/2$. Only $j=20$ ties, giving the exceptional top
$(0,20)\oplus(1,19)$ of dimension $61$.
Consequently the source Lie algebra module types on the whole Zhu algebra are
\[
(0,0),(0,2),\ldots,(0,20),\qquad
(1,1),(1,3),\ldots,(1,19).
\]
The exceptional two types have equal multiplicities in any source
representation. In this paragraph, $E_i,F_i,H_i$ denote their Zhu classes,
for $i\in\{s,t\}$. With $C_i=H_i^2+2H_i+4F_iE_i$ and $p_0=1-C_s/3$, $p_1=C_s/3$, the
source identities in $A(U)$ are
\begin{gather}
C_s(C_s-3)=0,\qquad
p_0\prod_{a=0}^{10}(C_t-(2a)(2a+2))=0,\notag\\
p_1\prod_{a=0}^{9}(C_t-(2a+1)(2a+3))=0,
\qquad E_t^{21}=F_t^{21}=0.
\label{eq:source-identities}
\end{gather}
The affine Sugawara class $\Omega=[\omega_{\mathcal A}]$ satisfies
\[
\prod_{n\in\mathscr T}(41\Omega-n)=0,
\quad
\mathscr T=\{0,2,6,11,12,14,19,20,26,30,35,42,46,56,59,72,74,90,91,110\}.
\]
This class need not be central in $A(U)$; the total conformal class is.\calc{C10}

For $\mathscr J_0=\{0,2,\ldots,20\}$ and
$\mathscr J_1=\{1,3,\ldots,19\}$, set
\[
q_{r,j}(x)=\prod_{k\in\mathscr J_r\setminus\{j\}}
\frac{x-k(k+2)}{j(j+2)-k(k+2)},\qquad
\ell_j(x)=\prod_{m=-j,-j+2,\ldots,j-2}\frac{x-m}{j-m}.
\]

The Casimir $C_s$ has eigenvalues $0,3$, so $p_r$ selects the
type for the first $\mathfrak{sl}_2$ factor. The Lagrange polynomial $q_{r,j}$ is one at
$j(j+2)$ and zero at every other allowed Casimir of the second Lie algebra factor.
Within the selected type, $\ell_j$ is one at the highest Cartan
weight $j$ and zero at its other weights. For example,
$p_0q_{0,2}(C_t)\ell_2(H_t)$ selects exactly the highest line in
type $(0,2)$. These projectors act blockwise; cross-constituent
matrix units in the exceptional full block come from its full
$A(\mathcal A^+)$ action, not from the zero-mode raising and lowering operators alone.

Then
$e_{r,j}=p_rq_{r,j}(C_t)\ell_r(H_s)\ell_j(H_t)$ selects the highest
line of that type. The sum over all permitted types except $(1,19)$
is $e_{\rm Z}$: in the exceptional source block it uses $(0,20)$.
This is one rank-one idempotent per source matrix block and hence is
full. These formulas define it independently of whether a source
block survives in $A(U)$.\calc{C10}

The known tops have finite $\mathfrak g$-module decompositions
\[
\begin{aligned}
U_0 &: (0,0),\\
B_1 &: (1,9)+(1,5)+(1,3)+(0,10)+(0,8)+(0,6)+2(0,4)+(0,2),\\
P_{1/3} &: (0,2),\\
Q_{2/3} &: (1,5)+(0,8)+(0,4)+(0,0),\\
(X_\pm)_1 &: (1,7)+(1,5)+(1,3)+(0,10)+(0,8)+2(0,6)+(0,4)+2(0,2).
\end{aligned}
\]
These decompositions contain respectively $1,9,1,4,10,10$ highest
lines, giving the corner dimensions in
\eqref{eq:known-corner-quotient}.\calc{C08}\calc{C10}

For example, the lowest space $Q_{2/3}$ has four selected highest lines, one in each
of types $(1,5),(0,8),(0,4),(0,0)$. Its corner dimension is therefore
$4$, whereas its full lowest-space dimension is
$12+9+5+1=27$. In general, if type $v$ has size $s_v$ and
multiplicity $m_v$, the two counts are $\sum_vm_v$ and
$\sum_vs_vm_v$. This is the conversion used in
Sections~\ref{sec:actual-modules} and \ref{sec:rank12}.

\section{Zhu coordinates, reduction sizes, and source profiles}
\label{app:zhu-coordinates}

\subsection{Zhu conversion}\label{app:zhu-conversion}
Zhu conversion retains the lower-mode correction. For weight-two
$a,b$, the star-product and commutator identities give directly
\begin{align}
\left[\frac{a_{(-1)}b+b_{(-1)}a}{2}\right]
 &=\frac{[a]*[b]+[b]*[a]}2
   +\left[\frac{a_{(1)}b+b_{(1)}a}{2}\right],\label{eq:zhu-sym}\\
\left[\frac{a_{(0)}b-b_{(0)}a}{2}\right]
 &=[a]*[b]-[b]*[a]
   -\left[\frac{a_{(1)}b-b_{(1)}a}{2}\right].\label{eq:zhu-alt}
\end{align}
For example, adding the commutator formula in both orders gives
$[a_{(0)}b]+[b_{(0)}a]=-[a_{(1)}b]-[b_{(1)}a]$; substitution into
the two star products proves \eqref{eq:zhu-sym}.
This avoids discarding higher-translation terms in a skew-symmetry
expansion. For an affine generator, $[h_{(-1)}b]=[b]*[h]$.

\subsubsection{A saved relation through all five steps}
\label{app:worked-zhu-relation}
All array indices in this example are zero based. In
\path{shared/rank12/certificates/bracket_exact.json},
group $0$, relation $0$ has
\texttt{relation=[[1,["3/2"]],[18,["1"]]]}
and an empty alternating mode-one correction.
Descriptor $1$ is $Tz_1$. Descriptor $18$ is
\[
(E_s)_{(-1)}(F_s)_{(0)}^2z_0
 -( (F_s)_{(0)}E_s)_{(-1)}(F_s)_{(0)}z_0
 +((F_s)_{(0)}^2E_s)_{(-1)}z_0.
\]
Since $z_0=TE_s$, $(F_s)_{(0)}E_s=-H_s$ and
$(F_s)_{(0)}^2E_s=-2F_s$, the exact vector relation is
\begin{equation}\label{eq:worked-bracket-vector}
\frac32Tz_1-2(E_s)_{(-1)}TF_s
 -(H_s)_{(-1)}TH_s-2(F_s)_{(-1)}TE_s=0.
\end{equation}
Its complete weight-three lattice-monomial residual is zero; the input
does not rely on a selected subset of coordinates.

Translation gives $[Tz_1]=-2[z_1]$ and $[Th]=-[h]$ for
an affine generator. Affine generator normal products reverse the star order,
$[h_{(-1)}b]=[b]*[h]$. Thus \eqref{eq:worked-bracket-vector}
becomes
\[
P=-3Z_{1;0,0}
   +J_{H_s}^2+2J_{F_s}J_{E_s}+2J_{E_s}J_{F_s}
   =C_s-3Z_{1;0,0}.
\]
This is a formal polynomial whose actual Zhu evaluation is zero.
On a Lie algebra module constituent $\lambda=(r,j)$ inside vertex $v$,
$\widehat X(P)$ has component
\[
 \mathrm{id}_{V(r,j)}\otimes
  \bigl(r(r+2)\varepsilon_v
       -3x_{v\to v}^{\lambda,\lambda}(z_1)\bigr).
\]
The identity matrix is the normalized highest matrix of type
$(0,0)$, with entry $(1,1)$ equal to one. Extraction therefore
gives precisely the displayed coefficient polynomial.
It is one of the generators of $\mathcal I$, because it was
obtained from a proved VOA kernel identity. The substitution
$[z_1]=C_s/3$ removes this redundant coefficient later.
This example illustrates all five steps without claiming a
new source-vertex exclusion.

The other families can be read in the same convention.
Let $N_d$ be the symmetric normal-product expression
specified by descriptor $d$ of
\texttt{quadratic\_exact.json}. Its first relation is
\[
-16380N_1+16380N_{23}+6720N_{24}-256N_{38}
 +36N_{78}-280N_{112}+N_{152}=0.
\]
For example,
$N_1=N(z_0,(F_s)_{(0)}^2z_0)
-N((F_s)_{(0)}z_0,(F_s)_{(0)}z_0)
+N((F_s)_{(0)}^2z_0,z_0)$.
On replacing each $N$ by its symmetrized star polynomial,
the additional \emph{total} correction is
$-65520Z_{1;0,0}+384Z_{2;0,0}$.
Both the weight-four vector residual and the weight-two
correction residual are checked exactly. The latter term
must not be dropped.

Finally, group $0$, relation $0$ of
\texttt{mixed\_exact.json} is
$3D_0+2D_{193}+D_{196}=0$, with no mode-one correction.
Here $D_0=Tu_0$ and $u_0=Tz_1$; descriptors $193,196$
are the recorded invariant normal products of affine generators with
the highest-weight vectors $u_{75},u_{76}$ in weight three.
Their affine generator terms use coefficients $1,-1,1$ in the
unnormalized lowering basis. Conversion sends
$3D_0$ to $-9Z_3(u_0)$ and each affine generator product
$h_{(-1)}u$ to $Z_3(u)J_h$. The chosen section
expresses every $Z_3(u)$ in the original symbols, so no
new associative generator appears.

\subsection{The lattice-vector relation families}\label{app:kernel-construction}
The computation uses three $\mathfrak g$-equivariant families:
\begin{center}
\begin{tabularx}{\linewidth}{@{}Xrr@{}}
\toprule
Map or relation space&Kernel dimension&Highest families\\
\midrule
Symmetrized normal products of $S_2$&$2{,}053$&$66$\\
Translations, affine generator products, and alternating zeroth products&$7{,}024$&$408$\\
Mixed weight-four relations&$7{,}945$&$446$\\
\bottomrule
\end{tabularx}
\end{center}
All $920$ highest families are identities of complete lattice vectors
over $K$. Their zero-mode lowering vectors span the full $\mathfrak g$-equivariant families.
The first map has domain dimension $7{,}260$ and rank $5{,}207$.
The second has domain dimension $7{,}980$ and rank $956$.

The mixed map has domain dimension $13{,}952$ and rank
$6{,}007$. To obtain these kernels, enumerate the highest
input descriptors in each Lie algebra module type, including every
multiplicity; expand each descriptor as a complete lattice
vector; choose independent image columns; and solve for the
dependent columns over $K$. Modular discovery only proposes
the image columns. The exact solve verifies both the
coefficient relations and their residuals in lattice coordinates.
Lowering the highest kernel vectors recovers their entire
irreducible $\mathfrak g$-modules. Mode-one corrections are separately
expanded and solved in the exact $120$-vector $S_2$ basis,
with full lattice-monomial residual zero. This last check certifies the
lower-weight part used in Zhu conversion.

Each asserted relation is checked separately with exact zero residual.\calc{C11}

\subsection{\texorpdfstring{$\mathfrak g$}{g}-equivariance and conformal coordinates}\label{app:conformal-substitutions}
The sixteen highest-weight vectors have types
\[
(2,0),4(0,0),(0,2),(2,2),2(0,4),(1,13),(1,7),(1,5),(1,1),(0,12),2(0,8).
\]
Lowering vectors are obtained using unnormalized powers of the lowering operators. For a highest tensor
of weights $m,n$ with component index $k$, use $c_0=1$ and
\[
\frac{c_{i+1}}{c_i}
 =-\frac{(k-i)(n-k+i+1)}{(i+1)(m-i)}.
\]
Take the product of these coefficients in the two Lie algebra factors.
In the symmetric square, the sum of the component indices for the two
Lie algebra factors is even; in the exterior square, it is odd.
For a highest rectangular matrix of weight $\ell$, between source
weights $n$ and $m$, put $\delta=(\ell-m+n)/2$ and normalize the
first entry to one. Its one-based nonzero positions are $(i+1,i+\delta+1)$ with
\[
\frac{r_{i+1}}{r_i}
 =\frac{(i+\delta+1)(n-i-\delta)}{(i+1)(m-i)}.
\]
It exists for $|m-n|\le\ell\le m+n$ with even $m+n-\ell$.
The matrix lowering action is $F_mR-RF_n$; take Kronecker products for two factors.
Their coefficients define the corner arrows.

The complete lattice-vector conformal coordinates are
\[
\omega_s=z_1/4,\qquad\omega_t=2z_2/41,
\qquad\omega_U=z_1/4+z_2/3-5z_3/3.
\]
Their source Zhu coordinates are
\[
\begin{aligned}
[z_0]&=-[E_s],&[z_1]&=C_s/3,&[z_2]&=C_t/8,&[z_5]&=-[E_t],\\
[z_6]&=[E_s]*[E_t],&[z_7]&=[E_t]*[E_t],&&\\
[z_3]&=C_s/20+C_t/40-3[\omega_U]/5.&&&&&
\end{aligned}
\]
The free generator labels are $4,8,9,10,11,12,13,14,15$.

The first display concerns equalities of lattice vectors;
the second concerns their Zhu classes, with $C_s,C_t$
the Lie algebra Casimir classes. On each source constituent
these Casimirs act by $r(r+2)$ and $j(j+2)$.
Thus seven of the original sixteen highest-weight vectors are
substituted by known polynomials in the affine generators and the total
conformal class. The latter is retained through its vertex
loops $H_v$. Normalized multiplication and its remaining highest-weight tensor-product components
are given in Appendix~\ref{app:highest-matrix-products}.

Every projected relation uses the exact mode-one corrections in
\eqref{eq:zhu-sym}--\eqref{eq:zhu-alt}; translations contribute
$-2$ or $-3$ according to the original vector weight.\calc{C11}

\subsection{Exclusions and the quadratic presentation}\label{app:typed-exclusions}
Number the twenty source vertices by $j=2v$, $0\le v\le19$.
Explicit exact combinations of the projected relations kill the
vertices in four successive pairs:
\[
(10,11),\qquad(9,12),\qquad(8,13),\qquad(7,14).
\]
After these exclusions, the surviving source vertices are
$0,\ldots,6,15,\ldots,19$, with $356$ arrows.
They correspond to Lie algebra module types $(0,0),(0,2),\ldots,(0,12)$ and
$(1,9),(1,7),\ldots,(1,1)$. A source vertex is not a $U$-simple:
a single simple top can occupy several vertices.

Here is a decoding of the first unit witness.
The vertex-$10$ record in
\path{shared/rank12/certificates/global_vertex_exact.json}
has $83$ terms $[o,c]$ and verifies
$\sum_ocp_o=\varepsilon_{10}$ in the $(10,10)$ corner.
One genuine term has origin
\texttt{["mixed",0,15,20,20]} and coefficient
$6982268347739/2287521789574258944000$.
The origin means mixed family, highest-weight group $0$,
relation $15$, target constituent $20$, source constituent
$20$. In the initial constituent order, index $20$ is
$(1,19)$, belonging to vertex $10$.
The verifier reconstructs that kernel relation and its
correction, applies the normalized matrices, and checks all
path endpoints before adding the coefficient.
All $83$ terms are included in the identity, not merely the
one printed here. The empty constant is stored with its
$(10,10)$ type; it cannot be substituted at another vertex.
The subsequent three files record the next pairs with the
preceding exclusions as verified premises.

As a quadratic-substitution example,
\texttt{exact\_upper\_rules.json} records
$x_{80}=(-11\theta^2+308)x_{120}$ in the $(6,17)$ corner.
Consequently a composable term $x_bx_{80}$ becomes
$(-11\theta^2+308)x_bx_{120}$ with the same endpoints.
The replacement is made in every row, and the resulting
row echelon system is solved again. This is the saturation
procedure whose stage ranks follow.

The successive exact identity witnesses at the excluded vertex pairs
use $(83,111)$, $(80,98)$, $(80,98)$, and $(80,95)$ relation terms.
Each is checked after the preceding exclusions.\calc{C12} Quadratic saturation
then processes $11{,}293$ rows: $10{,}949$ nonzero family projections
and $344$ centrality equations. Its stages are
\begin{center}
\begin{tabular}{rrr}
\toprule
Stage&Exact row rank&New eliminated arrows\\\midrule
0&9,859&43\\
1&7,950&29\\
2&6,787&1\\
3&6,745&0\\\bottomrule
\end{tabular}
\end{center}
No source idempotent is killed at these stages.\calc{C13} The exact portable
rules and all $73$ linear eliminations are in
\path{shared/rank12/new_results/exact_upper_rules.json} of the rank package.
The coefficient polynomial at $2914$ has derivative $7285\ne0$
modulo $10009$, giving the unramified local specialization.\calc{C17}
Local integrality tests use a Hensel lift where a canonical rational
denominator contains $10009$; this tests valuation rather than
mistakenly excluding an integral field element.\calc{C14}

\subsection{The integral word bound and the special fiber}
\subsubsection{Coefficient regularity}\label{app:integral-coefficients}
The monic quadratic presentation has $283$ arrows and $6{,}745$
rules. All $151{,}115$ right-side coefficients are integral at the
chosen prime. \calc{C14}

The input is the portable exact quadratic rule array,
not its modular discovery table. A descending coefficient
list represents a polynomial in $\theta$.
Appendix~\ref{app:local-ring} describes the Hensel residue
test when numerator and denominator have positive
$p$-valuation. Each residue is compared with the modular
rule before any modular minor is used.

\subsubsection{Cubic shortening over the DVR}
\label{app:integral-shortening}

After quadratic reduction, the numbers of normal
paths are
\begin{center}
\begin{tabular}{rrrr}
\toprule
Length&0&1&2\\\midrule
Number of paths&12&283&786\\\bottomrule
\end{tabular}
\end{center}
There are $1{,}364$ normal cubic paths. For an overlap with both
adjacent quadratic pairs reducible, associativity equates the two
reduction orders. The resulting relations contain $53$ selected
square minors with unit determinants in $R$; together they cover
all $1{,}364$ normal cubic columns. Solving expresses every cubic
path as a combination of paths of length at most two. Thus
$12+283+786=1{,}081$ paths span $S_R$ as an $R$-module.\calc{C14}

More explicitly, for a selected overlap $abc$ use the exact
rules $ab=\sum_uA_uu$, $bc=\sum_vB_vv$ and form
\[
\Delta_{abc}=
\operatorname{NF}\!\left(\sum_u A_uuc-\sum_vB_vav\right).
\]
Normal form here reduces quadratic subwords only, retaining
all coefficients of both cubic and shorter words. Associativity
makes $\Delta_{abc}=0$ in the presented algebra.
For each endpoint pair, collect the cubic coefficients into
$M$ and the shorter terms into $b$. A unit minor of $M$
solves $M\,(\text{cubics})=-b$ over $R$.
Replacing a cubic subword in a longer path reduces its length;
induction yields the finite spanning assertion.

The first block in
\path{shared/rank12/new_results/finite_bound_certificate.json}
has endpoints $[0,0]$, twelve cubic columns, and twelve
selected overlaps, starting with $[0,0,0]$.
For this overlap the two reductions are
$\operatorname{NF}((\sum_uA_uu)x_0)$ and
$\operatorname{NF}(x_0(\sum_uA_uu))$, where
$\sum_uA_uu$ is the complete saved rule for $[0,0]$.
Thus the row coefficient on a normal cubic $w$ is
$\sum_uA_u(\operatorname{NF}(ux_0)_w
-\operatorname{NF}(x_0u)_w)$; the shorter coefficients
are kept by the same formula. This describes the row with
its coefficients, not only its word labels.
The selected matrix determinant is $8842\bmod10009$.
The recorded matrix hash pins its entries; replay reconstructs
them from the rules. The $53$ blocks together cover all
$1{,}364$ cubic columns.

\subsubsection{Confluence and the special-fiber basis}
\label{app:special-fiber-method}

In the special fiber, completion leaves
$12+282+252=546$ normal paths. The order is degree followed by the
fixed lexicographic path order, so reduction terminates. All
$184{,}016$ quadratic overlaps and $1{,}653$ higher overlaps
resolve with zero remainder. The Diamond Lemma \cite[Theorem 1.2]{Bergman}, with
the endpoint units fixed, says that a compatible terminating
system with all overlap and inclusion ambiguities resolved
has its irreducible paths as a basis. This gives dimension
$546$, not merely a spanning upper bound.
\subsubsection{Trace test, central projectors, and splitting}\label{app:block-splitting}

The regular trace pairing has rank $546$, hence the
special fiber is semisimple. Its center has dimension twelve;
a separating central element gives twelve orthogonal projectors
summing to one. Their checked regular and source ranks identify
the split matrix blocks and the profiles used below.\calc{C15}

If $Z_{\rm sep}$ is the separating central element with
distinct eigenvalues $\lambda_i\in\mathbb F_p$, its
projectors can be obtained by
\[
P_i=\prod_{j\ne i}
  \frac{Z_{\rm sep}-\lambda_j}{\lambda_i-\lambda_j}.
\]
This central element distinguishes all twelve blocks;
the conformal element alone has only ten eigenvalues.
The projectors are checked as orthogonal central idempotents
summing to one. Their regular-block ranks are $d_i^2$,
and the checked split block actions give
$M_{d_i}(\mathbb F_p)$.
A source idempotent has rank $d_i m_v$ on that regular
block, giving $m_v$ on a simple module.

For example, the first block in
\path{shared/rank12/new_results/modular_blocks.json}
has $d_i=1$ and separating eigenvalue $3063$.
Its projector is
$\varepsilon_0+5204x_0+4255x_{12}
+432x_{304}x_{319}$ over $\mathbb F_p$.
The record $[0,[],1]$ is the typed unit at vertex $0$;
the other records supply their vertex, word, and residue
coefficient. This is modular data, not a displayed exact
characteristic-zero projector. The descent lemma transports
the possible sizes and profiles, allowing torsion loss.

\subsection{Conformal trace and surviving block profiles}\label{app:conformal-cocenter}
The coefficients are
\begin{center}
\begin{tabular}{rrrr}
\toprule
$v$&$\alpha_v$&$v$&$\alpha_v$\\\midrule
0&0&6&$86/13$\\
1&$1/3$&15&$4/13$\\
2&$5/13$&16&$35/39$\\
3&$6/13$&17&0\\
4&$89/39$&18&$9/13$\\
5&$54/13$&19&$41/39$\\\bottomrule
\end{tabular}
\end{center}

To construct the witness, expand the total conformal loops
and the source units in the exact quadratic normal coordinates.
Expand composable arrow commutators in the same coordinates,
solve the resulting linear system over $K$, and retain a
sparse solution. Discovery chooses candidates, but the
conclusion is checked by reducing the \emph{raw} difference
with the exact rules.
For example, the record with
\texttt{arrows=[98,135]} and
\texttt{coefficient\_descending=["131/165110400"]}
in \path{shared/rank12/new_results/trace_conformal_witness.json}
contributes
\[
\frac{131}{165110400}
  (x_{98}x_{135}-x_{135}x_{98}).
\]
The two products occupy their own diagonal corners; the
global identity is a sum in the full algebra. All $134$
commutators are included before the exact zero residual
is checked. Taking a simple-module trace kills each
commutator and gives $hd=\sum_v\alpha_vm_v$.

The total conformal class satisfies \eqref{eq:cocenter-conformal}.
Its exact witness is a sum of $134$ arrow commutators, with zero
residual over $K$. Taking traces with the following profiles gives
the possible weights.\calc{C16}

The surviving source sizes are
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$v$&Type&$s_v$&$v$&Type&$s_v$\\\midrule
0&(0,0)&1&6&(0,12)&13\\
1&(0,2)&3&15&(1,9)&20\\
2&(0,4)&5&16&(1,7)&16\\
3&(0,6)&7&17&(1,5)&12\\
4&(0,8)&9&18&(1,3)&8\\
5&(0,10)&11&19&(1,1)&4\\\bottomrule
\end{tabular}
\end{center}
The potential new profiles, conditional on survival, have
\begin{center}
\begin{tabular}{rrp{0.62\linewidth}}
\toprule
$h$&$d$&Nonzero ranks $m_v$\\\midrule
$5/13$&1&$m_2=1$\\
$6/13$&1&$m_3=1$\\
$7/13$&2&$m_2=m_{18}=1$\\
$8/13$&3&$m_1=m_3=m_{19}=1$\\
$11/13$&6&$m_0=m_2=m_3=m_4=m_{16}=m_{19}=1$\\
$15/13$&14&$m_0=m_1=m_6=m_{15}=m_{16}=m_{17}=m_{18}=m_{19}=1$,
 and $m_2=m_3=m_4=2$\\\bottomrule
\end{tabular}
\end{center}
Substitute these into \eqref{eq:weight-from-profile} to recover the
weights, and into $\sum_vs_vm_v$ to recover top dimensions.\calc{C16}

For reference, the six additional profiles give
\begin{center}
\begin{tabular}{rrrr}
\toprule
$h$&Full top dimension&Corner dimension&Twist exponent modulo $13$\\
\midrule
$5/13$&5&1&5\\
$6/13$&7&1&6\\
$7/13$&13&2&7\\
$8/13$&14&3&8\\
$11/13$&42&6&11\\
$15/13$&119&14&2\\
\bottomrule
\end{tabular}
\end{center}

The matrix blocks after exhaustion are
\[
\begin{split}
A(U)\cong{}&\mathbb C\oplus M_3\oplus M_5\oplus M_7\oplus M_{13}
 \oplus M_{14}\oplus M_{27}\oplus M_{42}\\
 &\oplus M_{80}\oplus M_{81}^{\oplus2}\oplus M_{119},\\
D\cong{}&\mathbb C^4\oplus M_2\oplus M_3\oplus M_4\oplus M_6
 \oplus M_9\oplus M_{10}^{\oplus2}\oplus M_{14}.
\end{split}
\]
Their dimensions are $36{,}625$ and $546$.\calc{C16}

The total conformal class consequently has minimal polynomial
\[
t(t-1)(3t-1)(3t-2)
(13t-5)(13t-6)(13t-7)(13t-8)(13t-11)(13t-15),
\]
up to a nonzero scalar. Its degree is ten because three simples
have lowest weight one. The top dimensions above are dimensions
of Zhu representations, not categorical dimensions.

For completeness, the all-even actual quotient after exhaustion is
\[
A(U)/A(U)p_1A(U)\cong\mathbb C\oplus M_3\oplus M_5\oplus M_7.
\]
Its dimension is $84$, and its full corner has dimension four.
In particular the $5/13$ and $6/13$ blocks are nonzero in the actual
quotient, not merely in the modular presentation.

This all-even quotient is an additional structural check
after exhaustion. The proof of survival uses branching and
Galois symmetry, not this supplementary quotient dimension.

\section{Normalized highest-weight matrices and their products}
\label{app:highest-matrix-products}

This appendix specifies the numerical matrix calculus used in
Subsection~\ref{subsec:normalized-highest-matrices}.
Throughout,
$\fr{g}=A_1\oplus A_1$, where $A_1=\mathfrak{sl}_2$.
We first give the formulas for one copy of $A_1$, then take
tensor products.

\subsection{The one-factor normalization}

In $V(n)$ use the basis $v_i=f^iv_0$, for $0\leq i\leq n$.
The $A_1$-action is
\[
fv_i=v_{i+1},\qquad
ev_i=i(n-i+1)v_{i-1},\qquad
hv_i=(n-2i)v_i,
\]
with vectors outside the stated range interpreted as zero.
On $\operatorname{Hom}_K(V(n),V(m))$, the action is
\[
x\cdot C=\rho_m(x)C-C\rho_n(x).
\]

For
$\ell=|m-n|,|m-n|+2,\ldots,m+n$, put
\[
\delta=\frac{\ell-m+n}{2}.
\]
The normalized highest-weight matrix $C_{n\to m}^{\ell}$
has entries
\[
C_{n\to m}^{\ell}(i+1,i+\delta+1)=r_i,
\qquad
0\leq i\leq\min(m,n-\delta),
\]
and all other entries zero, where
\[
\boxed{
r_i=
\frac{\binom{\delta+i}{i}\binom{n-\delta}{i}}
     {\binom{m}{i}}
}.
\]
In particular, $r_0=1$.

The weight equation $h\cdot C=\ell C$ forces the indicated
positions. The highest-weight equation $e\cdot C=0$ gives
\[
(i+1)(m-i)r_{i+1}
=
(i+\delta+1)(n-i-\delta)r_i.
\]
Starting with $r_0=1$ yields the displayed entry formula.
Thus the normalization determines the matrix uniquely.

\subsection{The multiplication table}

Consider two composable normalized matrices
\[
C_{m\to p}^{b},
\qquad
C_{n\to m}^{a},
\]
and put
\[
r=\frac{b-p+m}{2},
\qquad
s=\frac{a-m+n}{2}.
\]
Their product is
\[
\boxed{
C_{m\to p}^{b}C_{n\to m}^{a}
=
\frac{\binom{r+s}{r}\binom{n-s}{r}}
     {\binom{m}{r}}\,
C_{n\to p}^{a+b}
}
\]
when the output type occurs. Otherwise the product is zero.

Indeed, the $A_1$-action on matrices is a derivation, so
the product is highest of weight $a+b$.
If that type occurs, its highest-weight line is
one-dimensional. The normalized output position is row $1$,
column $r+s+1$. At this position the product has the single
contribution
\[
C_{m\to p}^{b}(1,r+1)\,
C_{n\to m}^{a}(r+1,r+s+1).
\]
The first factor is $1$, and the entry formula for the second
gives the displayed structure coefficient.
If the output type does not occur, the product must vanish.

For example, the fixed normalization gives
\[
C_{4\to4}^{2}C_{4\to4}^{2}
=\frac32\,C_{4\to4}^{4}.
\]

\subsection{Two factors and the algebra presentation}

For $\lambda\in\Lambda_t$, $\mu\in\Lambda_v$, and
$\nu=(\nu_1,\nu_2)$, use
\[
C_{t\to v}^{\lambda,\mu}(\nu)
=
C_{\lambda_1\to\mu_1}^{\nu_1}
\otimes
C_{\lambda_2\to\mu_2}^{\nu_2},
\]
with the second factor varying fastest.

In a source of type $(n_1,n_2)$, a lowering pair $(i,j)$
has one-based column $1+i(n_2+1)+j$.
For example, in type $(2,4)$ the pair $(1,2)$ is column $8$.
An output matrix whose normalized offsets are $(1,2)$ has
entry one in row $1$, column $8$, so its coefficient is read
there. This is the convention for path-coefficient extraction.
At the exceptional block, numerical products must match
the intermediate constituent, although formal paths match
only the intermediate block. A numerical zero is therefore
not itself a formal path relation.

Tensor-product multiplication shows that the two-factor
structure coefficient is the product of the two one-factor
coefficients.

All admissible matrices of this form constitute a basis of
the numerical highest-weight algebra.
Products with nonmatching intermediate block or constituent
labels are zero. For matching labels, use the multiplication
rule above in each $A_1$ factor.
The identity is
\[
1=
\sum_t\sum_{\lambda\in\Lambda_t}
C_{t\to t}^{\lambda,\lambda}((0,0)).
\]
These multiplication rules and the identity relation give a
complete generators-and-relations presentation:
every word reduces to a linear combination of the basis
matrices, and those matrices are linearly independent.

\subsection{Lowering and the remaining tensor-product components}

The ordinary multiplication table concerns products of highest
matrices. To evaluate highest-weight expressions involving
lowered inputs, define
\[
\mathcal L(C)=\rho_m(f)C-C\rho_n(f)
\qquad
\bigl(C\in\operatorname{Hom}_K(V(n),V(m))\bigr).
\]
An unnormalized lowering power is represented by
$\mathcal L^i(C)$.

Let $A,B$ be composable highest matrices of weights $a,b$.
For $0\leq k\leq\min(a,b)$, the product associated with the highest-weight component of weight $a+b-2k$ is
\[
\sum_{i=0}^{k}
u_i\,\mathcal L^i(A)\mathcal L^{k-i}(B),
\]
where
\[
u_0=1,\qquad
u_{i+1}
=
-u_i\frac{(k-i)(b-k+i+1)}{(i+1)(a-i)}
\qquad(0\leq i<k).
\]
The recurrence is obtained by applying $e$ and canceling
consecutive terms. The resulting matrix is highest of
weight $a+b-2k$.

For a worked lowered example set $k=1$ and
$A=B=C_{4\to4}^{2}$. Then $u_0=1$, $u_1=-1$, and
$\mathcal L(A)=\operatorname{diag}(-1,-1/2,0,1/2,1)$.
The resulting entries in positions
$(1,2),(2,3),(3,4),(4,5)$ are
$1/2,3/4,3/4,1/2$, respectively. Hence
\[
A\mathcal L(A)-\mathcal L(A)A
   =\tfrac12 C_{4\to4}^{2}.
\]
The scalar is read at $(1,2)$, whereas the ordinary product
$A^2=(3/2)C_{4\to4}^{4}$ was read at $(1,3)$.
This distinguishes the component with $k=1$ from the
product of highest-weight matrices.

If this output type occurs, the expression is a scalar
multiple of its normalized highest matrix. Read the scalar
at the output entry normalized to $1$.
If the output type does not occur, the expression is zero.
For $A_1\oplus A_1$, perform this construction independently
in the two factors and multiply their scalar coefficients.

The entry formulas, ordinary products, and products of the remaining highest-weight components
therefore determine every numerical coefficient needed in the
relation calculation by exact arithmetic.
These are numerical matrix identities; relations among formal
paths are obtained separately by extracting coefficients from
the converted VOA identities.

\section{The associator normalization in detail}\label{app:categorical-normalization}
We give the detailed proof of Proposition~\ref{prop:normalize} in five stages.
Let $\mathcal T$ be a complex fusion category with the fusion rules
\eqref{eq:cat-fusion} and untwisted pointed subcategory
$\Vec_{\mathbb Z_3}$. Write $\alpha_g=\alpha^g$ for $g\in\mathbb Z_3$.
\subsection{Coherent tensor words}\label{app:coherent-words}
Fix coherent multiplication isomorphisms for the pointed subcategory. Choose isomorphisms $w_g:\alpha_g\rho\to\rho\alpha_{-g}$. The two ways to move $\alpha_g\alpha_h$ across $\rho$ differ by a scalar $2$-cocycle. Since $H^2(\mathbb Z_3,\mathbb C^\times)=0$, rescale the $w_g$ so that these two ways agree. Concretely, choose the map for a generator, rescale it by a cube root so that moving three copies past $\rho$ gives the identity, and define the other maps by composition. This is the vanishing of Izumi's $c_{1,2}$ obstruction \cite[Section 2.1]{Izumi}; the pointed associator has already made $c_{0,3}$ zero.

The tensor-word category can now be transported to a strict category with objects
\[
 M=\mathbb Z_3\rtimes_{-1}\mathbb N,
 \qquad(g,n)(h,m)=(g+(-1)^n h,n+m),
\]
representing $\alpha_g\rho^n$. Its tensor structure maps are obtained by moving every invertible to the left and combining group labels. The only critical overlaps are three group labels, and two group labels crossing one $\rho$; these are precisely pointed associativity and the normalized $2$-cocycle identity. Consequently the rewriting is coherent and gives strict associativity. In particular $\alpha_g\alpha_h=\alpha_{g+h}$ and $\alpha_g\rho=\rho\alpha_{-g}$ are literal object equalities. Morphism spaces retain the actual spaces in $\mathcal T$.

In detail, three group labels reduce consistently because
their multiplication maps obey
$m_{g+h,k}\circ(m_{g,h}\otimes1)
=m_{g,h+k}\circ(1\otimes m_{h,k})$.
For two labels crossing $\rho$, write the discrepancy as
$c(g,h)$. Its normalized cocycle equation is
$c(g,h)c(g+h,k)=c(h,k)c(g,h+k)$, with
$c(0,g)=c(g,0)=1$. Rescaling
$w_g$ by a one-cochain replaces $c$ by its coboundary;
the chosen cube-root normalization makes $c(g,h)=1$.
These resolve the two possible overlaps in moving
invertibles left. Transport then makes the word product
strict, while leaving each actual Hom space and its
composition intact. This transports the tensor structure;
it does not assert a trivial associator for the full
fusion category.

\subsection{A faithful algebra of padded morphisms}\label{app:padded-morphisms}
Here is an explicit algebra that makes the subsequent coefficient calculation legitimate. Let $\Gamma=\mathbb Z_3\rtimes_{-1}\mathbb Z$, and denote $u_n=(0,n)=\rho^n$. For $\gamma\in\Gamma$ put
\begin{equation}
 \mathscr B_\gamma=\varinjlim_{n}\Hom_{\mathcal T}(u_n,\gamma u_n),
 \qquad \mathscr B=\bigoplus_{\gamma\in\Gamma}\mathscr B_\gamma,\label{eq:cat-padded}
\end{equation}
where $n$ is sufficiently large that both objects lie in $M$, and the transition map is right tensoring by $\rho$. These maps are injective for a simple reason: $\one$ is a split summand of $\rho^2$. If $f\otimes\mathrm{id}_\rho=0$, tensor once more by $\rho$ and restrict to that unit summand to recover $f=0$.

For $x=(g,n)$, right tensor by $\alpha_{-(-1)^n g}$ to make the source of $f:x\to y$ equal to $u_n$. This embeds its morphism space into degree $yx^{-1}$ of \eqref{eq:cat-padded}; call the embedding $\iota$. It is invariant under further right padding: an invertible pad cancels in this normalization, and a $\rho$ pad gives the transition map. To multiply $\iota(f)$, for $f:x\to y$, and $\iota(h)$, for $h:u\to v$, choose a common right multiple $vp=xq$ in $M$ and set
\begin{equation}
 \iota(f)\iota(h)=\iota\bigl((f\otimes\mathrm{id}_q)
                      \circ(h\otimes\mathrm{id}_p)\bigr).\label{eq:cat-multiply}
\end{equation}

For example, $v=\rho^2$ and $x=\alpha\rho$ have the
common right multiple $v\one=x(\alpha\rho)=\rho^2$.
An instructive typed product takes
$f=s':\rho^2\to\one$ and
$h=\mathrm{id}_\rho\otimes s:\rho\to\rho^3$.
Writing $\lambda_\rho(\iota(s))$ for the image of
$\mathrm{id}_\rho\otimes s$, the choice $p=\one$, $q=\rho$ gives
\[
\iota(s')\lambda_\rho(\iota(s))
=\iota\bigl((s'\otimes\mathrm{id}_\rho)
       \circ(\mathrm{id}_\rho\otimes s)\bigr),
\]
an endomorphism of $\rho$.
Thus multiplication can require padding even when the
written algebra product has only two factors.

Such multiples always exist: match the powers of $\rho$, then correct the group label. Any two choices have a further common right multiple; cancellation in $M\subset\Gamma$ makes their two pairs of pads agree there. Thus \eqref{eq:cat-multiply} is independent of the choice, and the same argument proves associativity. Identity morphisms all give the nonzero unit $1$. Left tensoring respects padding and induces algebra endomorphisms
\begin{equation}
 \lambda_x(\iota f)=\iota(\mathrm{id}_x\otimes f),\qquad
 \lambda_x\lambda_y=\lambda_{xy}.\label{eq:cat-left}
\end{equation}
The tensor-product identity is
\[
 \iota(f\otimes h)=\iota(f)\lambda_x(\iota(h)),
 \qquad f:x\to y,\quad h:u\to v.
\]
Indeed, the right side is represented by
$(f\otimes\mathrm{id}_v)\circ(\mathrm{id}_x\otimes h)$.
Interchange therefore makes $\iota(f)$ an intertwiner from
$\lambda_x$ to $\lambda_y$, and makes the resulting functor strict
tensor. Injectivity on each original Hom space gives faithfulness.

The roles are separate: the split unit in $\rho^2$
makes each padding map injective; common right multiples
make the product independent of its representatives;
further common multiples make triple products associative;
and interchange gives tensor compatibility.
Together they yield a faithful functor from the actual
word category, rather than a claim about arbitrary
endomorphism intertwiners of $\mathscr B$.

\subsection{Split maps and the Leavitt algebra}\label{app:split-maps}
Choose splitting inclusions $s:\one\to\rho^2$, $t_g:\alpha_g\rho\to\rho^2$ and inverse projections $s',t_g'$. Their images in $\mathscr B$ obey
\begin{equation}
 s's=1,\quad s't_g=t_g's=0,\quad t_g't_h=\delta_{g,h},
 \qquad ss'+\sum_g t_gt_g'=1.\label{eq:cat-leavitt}
\end{equation}
They therefore define a unital map from the Leavitt algebra $L(1,4)$ to $\mathscr B$. This map is injective, since $L(1,4)$ is simple \cite[Theorem 3.11 and Corollary 3.13(iii)]{Abrams}. Thus reduced Leavitt monomials can be compared without introducing additional relations.

The primes denote inverse projections in an algebraic
direct-sum splitting; they need not be Hermitian adjoints.
The first relations recover a summand after projecting
back to it, and the last reconstructs the identity on
$\rho^2$. Since the resulting map is unital and the unit
of $\mathscr B$ is nonzero, its kernel cannot be all of
the simple Leavitt algebra. Its kernel is therefore zero.
This is the comparison tool needed below; simplicity of
all ambient intertwiner spaces is not asserted.

The intertwiner identities and \eqref{eq:cat-leavitt} also give the endomorphism fusion decomposition
\[
 \lambda_{\rho^2}(z)=szs'+\sum_g t_g\lambda_{\alpha_g\rho}(z)t_g',
 \qquad z\in\mathscr B.
\]
This is equation (4.2) of \cite{EG} for our explicitly constructed algebra.

\subsection{Typed coefficient definitions and equations}
\label{app:typed-coefficients}

We now perform the coefficient comparison from
\cite[Section 4, proof of Theorem 1]{EG} in the actual categorical
morphism spaces. We do not invoke that theorem on $\mathscr B$:
it requires simplicity of all endomorphism intertwiners in the ambient
algebra, which has not been asserted for $\mathscr B$.
Instead, each expression below is a composite of categorical maps
with a specified source and target. Its comparison space is therefore
the following finite-dimensional categorical Hom space, embedded
injectively in $\mathscr B$.

For example, the four actions to be determined have the types
\begin{center}
\begin{tabular}{llr}
\toprule
Expression&Categorical Hom space&Dimension\\\midrule
$\lambda_\rho(s)$&$\Hom(\rho,\rho^3)$&4\\
$\lambda_\rho(s')$&$\Hom(\rho^3,\rho)$&4\\
$\lambda_\rho(t_g)$&$\Hom(\alpha_{-g}\rho^2,\rho^3)$&11\\
$\lambda_\rho(t_g')$&$\Hom(\rho^3,\alpha_{-g}\rho^2)$&11\\\bottomrule
\end{tabular}
\end{center}
Indeed, the fusion rules give
\[
\rho^3\cong\one\oplus\alpha\oplus\alpha^2
 \oplus4\rho\oplus3\alpha\rho\oplus3\alpha^2\rho.
\]
The first pair of Hom spaces therefore has dimension $4$.
For the second pair, $\alpha_{-g}\rho^2$ contains one invertible
and one copy of each noninvertible, giving dimension $1+4+3+3=11$.
Composing with the split projections reduces these
spaces to scalar spaces and to
\begin{equation}
 \Hom(\one,\rho^2)=\mathbb Cs,\quad
 \Hom(\alpha_g\rho,\rho^2)=\mathbb Ct_g,\quad
 \Hom(\rho^2,\alpha_h\rho^2)
   =\mathbb C ss'\,\delta_{h,0}\oplus
                         \bigoplus_k\mathbb C t_{h+k}t_k'.\label{eq:cat-hom}
\end{equation}
Products in \eqref{eq:cat-hom} have the right padding prescribed by \eqref{eq:cat-multiply}. For example, $s'\lambda_\rho(s)$ is the endomorphism
\[
 (s'\otimes\mathrm{id}_\rho)\circ(\mathrm{id}_\rho\otimes s):\rho\to\rho,
\]
and $t_g'\lambda_\rho(s)$ has source $\rho$ and target $\rho^2\alpha_g$; its comparison vector is $t_g\otimes\mathrm{id}_{\alpha_g}$. Likewise $t_h'\lambda_\rho(t_0)$ lies in the third space of \eqref{eq:cat-hom}.

To remove any ambiguity in the raw coefficients, define them
by the following cut-downs, using the padded product
\eqref{eq:cat-multiply} throughout. Before the pointed
character $\psi$ is shown trivial, the unprimed expansions are
\begin{align}
\lambda_\rho(s)&=as+b\sum_g\psi(g)t_gt_g,\\
\lambda_\rho(s')&=a's'+b'\sum_g\psi(-g)t_g't_g',\\
\lambda_\rho(t_g)&=\psi(-g)cs t_{-g}'
 +d_0t_{-g}ss'
 +\sum_{h,k}M_{h+g,k+g}t_ht_{h+k+g}t_k',\\
\lambda_\rho(t_g')&=d_0'ss't_{-g}'
 +\psi(g)c't_{-g}s'
 +\sum_{h,k}M'_{k+g,h+g}t_kt_{g+h+k}'t_h'.
\label{eq:raw-split-actions}
\end{align}
The group indices are in $\mathbb Z_3$. Each action has the
source and target in the preceding four-row Hom table.
The coefficients are uniquely specified by projection onto
the splitting basis, equivalently by
\begin{align*}
s'\lambda_\rho(s)&=a,&
\lambda_\rho(s')s&=a',\\
t_0'\lambda_\rho(s)&=bt_0,&
\lambda_\rho(s')t_0&=b't_0',\\
s'\lambda_\rho(t_0)&=ct_0',&
s'\lambda_\rho(t_0')&=d_0's't_0',\\
t_h'\lambda_\rho(t_g)&=
d_0\delta_{h,-g}ss'
+\sum_kM_{h+g,k+g}t_{h+g+k}t_k',\\
t_h'\lambda_\rho(t_g')&=
\psi(g)c'\delta_{g,-h}s'
+\sum_kM'_{k+g,h+g}t_{g+h+k}'t_k'.
\end{align*}
For the penultimate line, right transport of the source to
$\rho^2$ places the comparison in
$\Hom(\rho^2,\alpha_{h+g}\rho^2)$, with the basis
\eqref{eq:cat-hom}. In particular, at $g=h=0$ its
$ss'$ coefficient is $d_0$ and its $t_kt_k'$ coefficient
is $M_{0,k}$. The last line likewise defines $c'$ and
the primed matrix entries. These conventions are the
cut-down identities \cite[Equations (4.16)--(4.18)]{EG},
now interpreted in our actual categorical Hom spaces.

Here is one full scalar comparison. The intertwiner
identity gives $s'\lambda_{\rho^2}(s)=ss'$ in the
transported space $\Hom(\rho^2,\rho^2)$.
Substitute \eqref{eq:raw-split-actions} and the cut-downs:
\[
s'\lambda_{\rho^2}(s)
=a^2+bc\left(3d_0ss'
       +\sum_gM_{0,g}\sum_kt_kt_k'\right).
\]
Replace $\sum_kt_kt_k'$ by $1-ss'$.
The constant coefficient and the $ss'$ coefficient give
\[
bc\sum_gM_{0,g}=-a^2,\qquad
a^2+3bcd_0=1.
\]
The $st_0'$ coefficient of
$t_0'\lambda_{\rho^2}(s)=\lambda_\rho(s)t_0'$
gives $a=bcd_0$, hence $a^2+3a=1$.
The primed comparison gives $(a')^2+3a'=1$.
In particular both $a$ and $a'$ are nonzero, as are
$b,c,d_0$ and their primed partners.
These are the comparisons
\cite[Equations (4.19)--(4.20) and preceding coefficient comparison]{EG}.

Preservation of $s's=1$ gives another transparent equation:
\[
\lambda_\rho(s')\lambda_\rho(s)=aa'+3bb'=1,
\]
since each $t_g't_h$ reduces to $\delta_{g,h}$.
Preservation of the complete splitting identity gives
$aa'+3cc'=1$ and $d_0d_0'=1$ from its constant and
diagonal coefficients.

For the normalization, replace
$s\mapsto\lambda s$ and $s'\mapsto\lambda^{-1}s'$,
leaving $t_g,t_g'$ fixed. All splitting identities remain
valid, and the coefficients change by
\[
b\mapsto\lambda b,\quad c\mapsto\lambda^{-1}c,\quad
b'\mapsto\lambda^{-1}b',\quad c'\mapsto\lambda c'.
\]
Choose $\lambda^2=c/b$, possible because $b,c\ne0$.
Then $c=b$, and $bb'=cc'$ forces $c'=b'$.
The equations $a=bcd_0$, $a'=b'c'd_0'$ now give
$aa'=(bb')^2$. Put $x=bb'$. Then $x^2+3x=1$.
If $a,a'$ were the two different roots, $aa'=-1$,
so $x^2=-1$ and $-1+3x=1$, giving $x=2/3$,
a contradiction. Thus $a=a'$, and $x=a$ follows by
comparing $x^2+3x=1$ with $a^2+3a=1$.

The nonzero scalar comparison $s'\lambda_\rho(s)=a$
then forces the pointed character to be trivial, as in
\cite[Equation (4.6) and the discussion following (4.19)]{EG}.
The remaining linear and quadratic coefficient
comparisons give
$b'=bd_0$, $M'_{g,h}=M_{h,g}$, and $d_0^3=1$.
Their exact reduction is
\cite[Equations (4.20)--(4.27)]{EG}.
Set $\delta=a^{-1}$ and $\omega=d_0$.
Then $b^2=a/\omega=1/(\omega\delta)$, and the actions
are exactly the normalized ones in
Appendix~\ref{app:normalization-equations}.

The matrix constraints come from the same typed
intertwiner identities: the row sum from the
$t_0'\lambda_{\rho^2}(s)$ comparison; the quadratic
identity from the complete splitting relation; cyclic
symmetry from the $st'_{h-g}t'_h$ coefficients of
$t_0'\lambda_{\rho^2}(t_g)=\lambda_\rho(t_g)t_0'$;
and the quartic identity from the
$t_ht_{i-g+h}t'_{k+i}t'_k$ coefficient of the same
identity with $t_{-g}$.
The full equations and their index conventions are in
Appendix~\ref{app:normalization-equations};
the imported final reductions are
\cite[Equations (4.7)--(4.10) and the final paragraph of Section 4]{EG}.
They are mathematical coefficient deductions.
C20 checks the finite solution system and C21 checks
the normalized actions; neither replaces this bridge.
\calc{C20}\calc{C21}
The displayed actions show that every $\lambda_\rho$
and $\lambda_{\alpha_g}$ preserves the embedded
$L(1,4)$.

\subsection{Full equivalence on tensor words}\label{app:full-word-equivalence}

The source is the tensor-word subcategory of the given
fusion category $\mathcal T$; the target is the word
subcategory in the reconstruction
\cite[Theorem 2]{EG}. Both have the six simple types
$\alpha_g,\alpha_g\rho$.
For word powers zero and one their Hom spaces are scalar
on equal types and zero on unequal types, so this is the
base case of the comparison.

Here is a direct proof that every word morphism lies in this algebra
and that the functor is full. For $x=\alpha_g\rho^n$ with $n\ge2$,
split the last $\rho^2$. The resulting summands have powers $n-2$
and $n-1$, so repetition terminates at the six simple types.

For instance, $\alpha_g\rho^3$ splits as
$\alpha_g\rho$ and the three words
$\alpha_{g-h}\rho^2$, by moving $\alpha_h$ across the
remaining $\rho$. Each power has dropped from three
to one or two. This gives an explicit induction on
the word power, with all splitting maps in the preserved
Leavitt algebra.

The inclusions and projections are composites of left tensors of
$s,s',t_h,t_h'$. Their images belong to the preserved Leavitt algebra.

Write the resulting split maps as $q_i^x:X_i\to x$ and
$p_i^x:x\to X_i$, where $X_i$ is simple. They satisfy
$p_i^xq_j^x=\delta_{ij}\mathrm{id}_{X_i}$ and
$\sum_iq_i^xp_i^x=\mathrm{id}_x$. For any $f:x\to y$,
\[
 f=\sum_{i,j}q_i^y\bigl(p_i^y f q_j^x\bigr)p_j^x.
\]
Each middle map is zero between different simple types and scalar
between equal types. Hence every $\iota(f)$ lies in the Leavitt
algebra, defining the faithful tensor functor on every word Hom space.
Evans--Gannon reconstruction gives the same six simple types with
exactly these scalar and zero Hom spaces. The same formula therefore
expresses every target morphism as the image of a source morphism.
This proves fullness. Direct sums and idempotent completion give
the required tensor equivalence.

On direct sums the functor acts on the resulting block
matrices. Full faithfulness transports idempotents and
their images, so passing to additive and idempotent
completions reaches both fusion categories.
Faithfulness came from the padded embedding; fullness
came from the displayed split-map expansion. The two
conclusions are therefore independently accounted for.

\hfill\(\square\)

\section{The normalized categorical presentation}\label{app:normalization-equations}

\subsection{Actions, conventions, and their status}
\label{app:normalized-actions}
The parameters $a=\delta^{-1}$ and $\omega=d_0$ are
defined by the scalar comparisons of
Appendix~\ref{app:typed-coefficients}. Inverse rescaling
chooses $c=b$, after which $b'=\omega b$ and
$d_0'=\omega^{-1}$. These are normalization and
constraint statements, not definitions of a new
adjoint operation: primes still mean splitting
projections. The positive branch $\delta>0$ is
selected only when this presentation is applied to
the positive category in Section~\ref{sec:normalization}.

These endomorphism formulas are consequences of the actual categorical splitting maps, not a fit to modular data. Let $G=\mathbb Z_3$, $a=\delta^{-1}$, $a^2+3a=1$, $\omega^3=1$, and $b^2=1/(\omega\delta)$. On the embedded Leavitt generators the normalized actions are
\begin{align}
\lambda_\rho(s)&=as+b\sum_gt_gt_g,&
\lambda_\rho(s')&=as'+\omega b\sum_gt_g't_g',\\
\lambda_\rho(t_g)&=bs t_{-g}'+\omega t_{-g}ss'
 +\sum_{h,k}M_{h+g,k+g}t_ht_{h+k+g}t_k',\\
\lambda_\rho(t_g')&=\omega b t_{-g}s'+\omega^{-1}ss't_{-g}'
 +\sum_{h,k}M_{k+g,h+g}t_kt_{g+h+k}'t_h'.
\end{align}
Here $d_0d_0'=1$ forces the inverse coefficient.\calc{C21}
The pointed action fixes $s,s'$ and translates $t_h,t_h'$ by $2g$,
with indices modulo three.
\subsection{Matrix constraints and coefficient origins}
\label{app:matrix-equations}
The matrix equations are
\begin{align}
M_{g,h}&=\omega M_{-h,g-h}=\omega^{-1}M_{h-g,-g},\\
\sum_hM_{h,0}&=-\omega^{-1}a,\\
\sum_gM_{h+g,k}M_{k,g}&=\delta_{h,0}-a\delta_{k,0},\\
\sum_{l,m}M_{l,m}M_{l+g,h}M_{h+m,l+i}M_{i,k+m}
 &=M_{h-g,i-g}\delta_{k,g}-\omega^{-1}a\delta_{h,0}M_{i,k}
   -\omega aM_{g,h}\delta_{i,0}.
\end{align}
These are equations (4.7)--(4.10) of \cite{EG}. The reconstruction
theorem is applied to these verified generator actions on the
embedded Leavitt algebra. The coefficient comparisons that obtain
the actions are made in the original categorical Hom spaces, as
typed in Appendix~\ref{app:categorical-normalization}; they do not
require a simplicity assertion for all intertwiners in the larger
padded algebra.

Each matrix equation comes from a splitting identity. The following
table records the identities whose coefficients are compared; the
cyclic symmetry also uses the quadratic identity.
\begin{center}\small
\begin{tabular}{@{}p{0.29\linewidth}p{0.65\linewidth}@{}}
\toprule Matrix condition&Splitting identity\\\midrule
Row sum&$t_0'\lambda_{\rho^2}(s)=\lambda_\rho(s)t_0'$\\
Quadratic identity&$\lambda_\rho(ss'+\sum_gt_gt_g')=1$\\
Cyclic symmetry and $\omega^3=1$&$t_0'\lambda_{\rho^2}(t_g)=\lambda_\rho(t_g)t_0'$\\
Quartic identity&$t_0'\lambda_{\rho^2}(t_{-g})=\lambda_\rho(t_{-g})t_0'$\\\bottomrule
\end{tabular}
\end{center}

The actions on $s,s'$ are defined by the dimension-four
comparison spaces; those on $t_g,t_g'$ by the
dimension-eleven spaces in Appendix~\ref{app:typed-coefficients}.
The row-sum, symmetry, quadratic, and quartic lines
are constraints obtained after normalization, not
additional arbitrary choices of $M$.
For the quartic line, $g,h,i,k$ are fixed labels and
$l,m$ run independently over the three group elements.
Expansion of two applications of $\lambda_\rho$
gives four matrix factors; summing their intermediate
labels $l,m$ gives the left-hand coefficient.
The right-hand coefficient comes from the shorter
splitting terms. The compared reduced word is
$t_ht_{i-g+h}t'_{k+i}t'_k$ in the
$t_0'\lambda_{\rho^2}(t_{-g})$ identity, as identified
in \cite[final paragraph of Section 4]{EG}.

For a representative comparison, $s'\lambda_{\rho^2}(s)=ss'$ gives
\[
bc\sum_gM_{0,g}=-a^2=3bcd_0-1,
\]
and the $st_0'$ coefficient of $t_0'\lambda_{\rho^2}(s)=\lambda_\rho(s)t_0'$ gives $a=bcd_0$. Hence $a^2+3a=1$. Since $a\ne0$, applying the pointed action to $s'\lambda_\rho(s)=a$ forces the character on $s$ to be trivial. Preservation of the Leavitt relations gives $aa'+3bb'=aa'+3cc'=1$ and $d_0d_0'=1$. Inverse rescaling of dual splitting maps makes $c=b$, $c'=b'$, so $aa'=(bb')^2$. Opposite roots would give $aa'=-1$ and $bb'=2/3$, a contradiction. With the same root the equations give $a=a'=bb'$. Further comparisons yield $b'=bd_0$, $M'_{g,h}=M_{h,g}$ and $d_0^3=1$.

For $\mathbb Z_3$, two quadratic entries already force $\omega=1$.

An entry fixed by the order-three cyclic index
permutation satisfies $M_{g,h}=\omega M_{g,h}$.
For a nontrivial cube root this forces that entry
to vanish. These fixed positions are exactly
$(0,0),(1,2),(2,1)$ in the following calculation.

If $\omega\ne1$, cyclic symmetry makes the entries at
$(0,0),(1,2),(2,1)$ zero and determines the matrix from
$x=M_{0,1}$ and $y=M_{0,2}$:
\[
 M=\begin{pmatrix}
 0&x&y\\
 \omega x&\omega^2y&0\\
 \omega y&0&\omega^2x
 \end{pmatrix}.
\]
The quadratic identity with $(h,k)=(0,0)$ and $(0,1)$ now gives
\[
 \omega(x^2+y^2)=1-a,\qquad \omega(x^2+y^2)=1.
\]
Thus $a=0$, contradicting $a^2+3a=1$. No elimination computation
is needed to exclude the nontrivial cube roots of unity.\calc{C20}

The split-map expansion at the end of
Appendix~\ref{app:categorical-normalization} then gives full
faithfulness on every word Hom space, and hence the tensor equivalence.

\section{Auxiliary modular data and fusion checks}\label{app:modular}
\subsection{The seven-dimensional Fourier model}\label{app:fourier-method}

Enumerate determinant-one $2\times2$ matrices over
$\mathbb F_{13}$, identifying $g$ with $-g$ by taking the
lexicographically smaller representative. Conjugation partitions
the $1092$ elements into nine classes. For class sums $K_i$,
count products in two classes and divide the count in class $k$
by its size to obtain $K_iK_j=\sum_kn_{ij}^kK_k$.
The exported matrices are multiplication by these sums in
the nine-dimensional rational center of the group algebra.

For an actual entry, class $1$ has size $91$, and the identity
coefficient of $K_1^2$ is $91$. It is matrix $1$, row $0$,
column $1$ in
\path{shared/category/verification/psl2_13_certificate.json}.
A square-free separating central operator gives rational
central projectors. For a projector with factor degree $f$
and identity coefficient $\beta$, the complex irreducible
degree satisfies $d^2=1092\,\beta/f$. The factor degree
counts the Galois-conjugate characters in that rational block.
The resulting list passes the completeness check
\[
1^2+2\cdot7^2+3\cdot12^2+13^2+2\cdot14^2=1092.
\]

The exact class-algebra calculation for
$\mathrm{PSL}_2(\mathbb F_{13})$ gives complex irreducible degrees
\[
1,7,7,12,12,12,13,14,14.
\]\calc{C18}
The two degree-seven representations act on even functions on
$\mathbb F_{13}$. For $a=1,2$, put
$G(a)=\sum_x\zeta_{13}^{a x^2}$ and write their generators as
\[
(T_af)(x)=\zeta_{13}^{a x^2}f(x),\qquad
(S_af)(x)=\frac{G(a)}{13}\sum_y\zeta_{13}^{-2axy}f(y).
\]
The finite-group certificate verifies these actions against both
generators on all $1092$ group elements. The seven $T$ eigenvalues
are distinct. The $S$ entries from the zero eigenline to every other
eigenline are nonzero, so each representation is irreducible.
Their $T$ spectra distinguish them, and the degree list shows that
they exhaust the possibilities in dimension seven.\calc{C18}

Use the orthonormal even-function basis
$\delta_0,(\delta_j+\delta_{-j})/\sqrt2$, $1\le j\le6$.
The implementation uses unnormalized sums
$\delta_j+\delta_{-j}$ for exact cyclotomic arithmetic;
diagonal change of basis gives this orthonormal model.
The zero-line diagonal entry is unchanged.
The code evaluates a matrix on every canonical group element
and checks right multiplication by both generators $S,T$.
The simple $T$ spectrum and nonzero $S_{0j}$ entries prove
irreducibility: an invariant subspace is a sum of $T$
eigenlines, and the unitary $S$ cannot separate any of them
from the zero line.

Here the Fourier sign can be obtained without a choice of square root.
Since $-1$ is a square modulo $13$, $G(a)$ is real. The change of
variables $u=x-y$, $v=x+y$ gives
\[
|G(a)|^2=\sum_{u,v}\zeta_{13}^{auv}=13.
\]
The square and nonsquare orbits partition the nonzero residues,
so $G(1)+G(2)=0$. Moreover
\[
G(1)=1+4\left(\cos\frac{2\pi}{13}
 +\cos\frac{6\pi}{13}+\cos\frac{8\pi}{13}\right)>0:
\]
the first cosine is greater than $1/2$, the second is positive,
and the third is greater than $-1/2$.
Thus $G(1)=\sqrt{13}$ and $G(2)=-\sqrt{13}$.
The coefficient of the delta function at zero in its own $S_a$
image is $G(a)/13$. This proves the diagonal entry used in
Lemma~\ref{lem:weil}.\calc{C18}

\subsection{The complete modular matrix}\label{app:complete-modular}
Use the order
\[
 (U,B,P,Q,X_+,X_-,\mu_1,\ldots,\mu_6),
\]
with $(\mu_1,\ldots,\mu_6)=(M_{15/13},M_{8/13},M_{5/13},M_{6/13},M_{11/13},M_{7/13})$. Set $s_\mp=1/6\mp1/(2\sqrt{13})$. The upper $6\times6$ block is
\[
 \begin{pmatrix}
 s_-&s_+&1/3&1/3&1/3&1/3\\
 s_+&s_-&1/3&1/3&1/3&1/3\\
 1/3&1/3&-1/3&2/3&-1/3&-1/3\\
 1/3&1/3&2/3&-1/3&-1/3&-1/3\\
 1/3&1/3&-1/3&-1/3&2/3&-1/3\\
 1/3&1/3&-1/3&-1/3&-1/3&2/3
 \end{pmatrix}.
\]
The other entries are
\[
 S_{0\mu_j}=\frac1{\sqrt{13}},\qquad S_{B\mu_j}=-\frac1{\sqrt{13}},
 \qquad S_{P\mu_j}=S_{Q\mu_j}=S_{X_+\mu_j}=S_{X_-\mu_j}=0,
\]
\[
 S_{\mu_i\mu_j}=-\frac{\zeta_{13}^{4ij}+\zeta_{13}^{-4ij}}{\sqrt{13}},
 \qquad\vartheta=\operatorname{diag}
  (1,1,\zeta_3,\zeta_3^2,1,1,\zeta_{13}^{2j^2}:1\le j\le6).
\]

The $j$-th nonzero Fourier line has twist exponent
$2j^2\bmod13$, namely $2,8,5,6,11,7$.
These are the weights of the ordered $\mu_j$ modulo integers.
The matrix $\vartheta$ here is the ribbon twist; character
$T$ is $\zeta_3^{-1}\vartheta$. The zero line corresponds
to $(e_U-e_B)/\sqrt2$, and the other eigenvectors are rescaled to make the
vacuum row positive.

These formulas follow from the orthogonal branching decomposition and the even Weil representation in Lemma~\ref{lem:weil}. The rescalings by complex numbers of modulus one on the six nontrivial Weil eigenlines are fixed by symmetry and the strictly positive vacuum row. In exact arithmetic the script verifies $S^2=1$, $(S\vartheta)^3=1$, and all $12^3$ Verlinde coefficients as nonnegative integers.\calc{C19}

Writing $\Sigma_\mu=\bigoplus_j\mu_j$, the particular products relevant to $A_+$ are
\begin{align*}
 B^2&=U\oplus B\oplus P\oplus Q\oplus X_+\oplus X_-\oplus\Sigma_\mu,\\
 BX_+&=B\oplus P\oplus Q\oplus2X_+\oplus X_-\oplus\Sigma_\mu,\\
 X_+^2&=U\oplus2B\oplus P\oplus Q\oplus2X_+\oplus X_-\oplus\Sigma_\mu.
\end{align*}
Thus $\dim\End_A(F_A(B))=1+N_{BB}^{B}+2N_{BX_+}^{B}=4$, confirming the split established categorically in Section~\ref{sec:haagerup-fusion}. Both vectors $e_0+e_B+2e_{X_\pm}$ are fixed by $S$.\calc{C19}

For a direct Verlinde example, orthogonality and self-duality
give $N_{BB}^{U}=\sum_jS_{Bj}^2=1$.
The displayed products give $N_{BB}^{B}=N_{BX_+}^{B}=1$,
so the free-$B$ endomorphism dimension is $1+1+2=4$.
The full $12^3$ calculation checks consequences of the
modular formulas. Actual lattice multiplication and the
main categorical arguments establish the algebra objects,
fusion category, and associator equivalence.

\section{Independent positive-solution check}\label{app:positive-solutions}
To avoid confusing the algebra $A$ with the classification matrix, denote the latter by $M$. In the $\omega=1$ presentation it has the shape
\[
 M=\begin{pmatrix}c&p&q\\p&q&f\\q&g&p\end{pmatrix},\qquad
 a=\frac1{\dim\rho},\qquad a^2+3a=1.
\]
The script forms all linear, quadratic and quartic matrix equations, not only a selected necessary subset. The resulting quotient has dimension eight. A separating multiplication operator has a square-free degree-eight characteristic polynomial, so the quotient is reduced and has exactly eight labeled points. Multiplication by $a$ has characteristic polynomial $(x^2+3x-1)^4$. Inversion sends $(c,p,q,f,g)$ to $(c,q,p,g,f)$, and imposing its fixed-point equations gives the unit ideal.\calc{C20}

The polynomial ring is over $\mathbb Q$ with lexicographic
variable order $(g,f,e,d,c,a)$; program variables $d,e$
are the manuscript's $p,q$. For example, the row-sum equation is
$a+c+d+e=0$, or $a+c+p+q=0$ in the manuscript variables. The complete matrix equations give
$52$ distinct nonzero polynomials and a nine-element
Gr\"obner basis. Its leading monomials leave the eight
standard monomials
\[
1,\ a,\ c,\ ac,\ d,\ ad,\ f,\ af.
\]
Their exponent vectors are recorded in the declared order in
\path{shared/category/verification/haagerup_classification_check.json}.
Gr\"obner reduction of the products of
$32a+c+2d+4e+8f+16g$ with these monomials gives an
eight-dimensional multiplication operator.
Its square-free degree-eight characteristic polynomial
has eight distinct eigenvalues over $\mathbb C$.
The quotient is therefore reduced and is a product of
eight copies of $\mathbb C$, not merely a scheme of
length eight.

The inversion-fixed ideal is the unit ideal, so inversion
pairs the eight labeled points into four orbits.
Multiplication by $a$ has characteristic polynomial
$(x^2+3x-1)^4$; the positive reciprocal-dimension root
selects four points and two orbits.
Their interpretation as tensor-equivalence classes uses
\cite[Theorems 2(b) and 3(ii)]{EG}.

For the positive root, write $r=\sqrt{13}$ and $a=(r-3)/2$. The four labeled points are the two sign choices in each of the following rows:
\begin{align*}
 c&=(2-r)/3,&
 p&=(5-r\pm\sqrt{6+6r})/12,&
 q&=(5-r\mp\sqrt{6+6r})/12,&
 f=g&=(1+r)/6;\\
 c&=(7-r)/6,&
 p=q&=(1-r)/6,&
 f&=(r-1)/12\pm i\sqrt{2+2r}/4,&
 g&=\overline f.
\end{align*}
Every displayed matrix is Hermitian. The two signs in each row are interchanged by inversion, giving exactly two positive tensor-equivalence classes by the reconstruction equivalence criterion. The names $\HH_3$ and $\HH_2$, respectively, are the identifications in \cite[Theorem 3(ii)]{EG}. This table lists the classification alternatives; it does not assert which matrix is produced by either lattice gluing.\calc{C20}

\section{Explicit ribbon comparisons}\label{app:ribbon-comparisons}

Let $F:\mathcal A\to\mathcal B$ be the braided tensor
equivalence in the lemma. This $F$ is the equivalence
being compared, rather than the center forgetful
functor of Section~\ref{sec:lattice-algebras}.
The maps below first compare chosen duals, then
double duals, then pivotal structures, and finally
twists. All braidings have the orientation fixed by
$\ell_M^-=r_Mc_{M,A}^{-1}$ in the module category.

\begin{proof}[Explicit duality comparisons for Lemma~\ref{lem:ribbon}]
Choose duals with evaluation $\mathrm{ev}_X:X^*\otimes X\to\one$ and
coevaluation $\mathrm{coev}_X:\one\to X\otimes X^*$. Write
$F_2(X,Y):F(X)\otimes F(Y)\to F(X\otimes Y)$ and
$F_0:\one\to F(\one)$ for the tensor constraints. The canonical duality
comparison $\delta_X:F(X^*)\to F(X)^*$ is characterized by
\[
 \mathrm{ev}_{F(X)}\circ(\delta_X\otimes\mathrm{id}_{F(X)})
 =F_0^{-1}\circ F(\mathrm{ev}_X)\circ F_2(X^*,X),
\]
and the corresponding coevaluation identity. The double-dual comparison
is
\[
 \kappa_X=(\delta_X^*)^{-1}\circ\delta_{X^*}:
       F(X^{**})\longrightarrow F(X)^{**}.
\]

The evaluation equation characterizes
$\delta_X:F(X^*)\to F(X)^*$ by the uniqueness of
a dual object. Its dual has type
$\delta_X^*:F(X)^{**}\to F(X^*)^*$, so the displayed
composition defining $\kappa_X$ has exactly the
stated source $F(X^{**})$ and target $F(X)^{**}$.
This comparison is required before pivotal maps
with those targets can be equated.

Transport the target pivotal structure $j^{\mathcal B}$ to the source:
full faithfulness determines $j^{\mathrm{tr}}$ uniquely from
\[
 \kappa_X\circ F(j^{\mathrm{tr}}_X)=j^{\mathcal B}_{F(X)}.
\]
Transport of duality and trace makes $j^{\mathrm{tr}}$ spherical, with
$\dim_{j^{\mathrm{tr}}}(X)=\dim_{j^{\mathcal B}}(F(X))>0$ for every simple
$X$. The specified source structure is also positive. Both are the
unique positive pivotal structure of the pseudounitary source category
\cite[Proposition 8.23]{ENO}, so $j^{\mathrm{tr}}=j^{\mathcal A}$.

Having identified the pivotal structures through
$\kappa_X$, it remains to compare the braiding-defined
Drinfeld maps $u_X:X\to X^{**}$. The following formula
does that comparison locally and then recovers the twist.

Use the Drinfeld isomorphism and twist convention of
\cite[Section 2.8.2, equations (12)--(16)]{DGNO}:
\begin{align*}
 u_X&=(\mathrm{ev}_X\otimes\mathrm{id}_{X^{**}})
       \circ(c_{X,X^*}\otimes\mathrm{id}_{X^{**}})
       \circ(\mathrm{id}_X\otimes\mathrm{coev}_{X^*}),\\
 j_X&=u_X\circ\vartheta_X,\qquad \vartheta_X=u_X^{-1}\circ j_X.
\end{align*}
Associativity and unit constraints are suppressed here. Braidedness and
the duality comparisons give
$\kappa_X\circ F(u_X^{\mathcal A})=u_{F(X)}^{\mathcal B}$. Therefore
\[
 u_{F(X)}^{\mathcal B}\circ F(\vartheta_X^{\mathcal A})
   =\kappa_X\circ F(j_X^{\mathcal A})
   =j_{F(X)}^{\mathcal B}
   =u_{F(X)}^{\mathcal B}\circ\vartheta_{F(X)}^{\mathcal B}.
\]
Cancel the Drinfeld isomorphism to obtain
$F(\vartheta_X^{\mathcal A})=\vartheta_{F(X)}^{\mathcal B}$ for every object $X$.
\end{proof}

\section{Exact certificates, provenance and reproduction}\label{app:certificate-status}
The finite part of the proof uses exact arithmetic over $K$.
This appendix lists the assertion needed at each step and the program
that verifies it. The companion computational package is available from
\url{https://github.com/Doctorfm98/Haagerup_VOA/releases};
see the \hyperref[sec:certificate-access]{reading guide} for download
instructions and the index of all 21 certificates.
This separate package contains the defining data, selected witnesses
and verification programs. Running the programs
creates the replay records. The manifest records byte counts and SHA-256 hashes.
Each supplied finite equality is checked with exact arithmetic.

\subsection{Arithmetic conventions and good-prime logic}
\label{app:local-ring}
The coefficient field is $K=\mathbb Q[\theta]/(\theta^4-20\theta^2+256)$ with the complex embedding $\theta=\sqrt{13}+i\sqrt3$. The prime is $p=10009$, with $r\mapsto825$, $q\mapsto2089$, $\theta\mapsto2914$. The field polynomial vanishes at $2914$ and its derivative is $7285\ne0$ modulo $p$.\calc{C17}

The local ring is
$R=\mathbb Z[\theta]_{(p,\theta-2914)}$.
To see directly why it is a DVR, write the field polynomial as
$F(X)$. The identity
\[
F(\theta)-F(2914)=(\theta-2914)u(\theta)
\]
has $u(\theta)\equiv F'(2914)\ne0$ in the residue field, so
$u(\theta)$ is a unit in $R$. Since $F(\theta)=0$ and
$p\mid F(2914)$, it follows that $\theta-2914\in pR$.
Thus the maximal ideal is $pR$. The ring is a one-dimensional
Noetherian local domain, finite over $\mathbb Z$ before
localization; its principal maximal ideal makes it a DVR.
In particular its residue field is $\mathbb F_p$, and a nonzero
minor modulo $p$ has unit determinant in this ring.

A nonzero determinant modulo this prime proves a characteristic-zero lower bound for the rank of an exact matrix defined and regular there. It proves an upper bound on a quotient only when the rows are already valid characteristic-zero relations. The strong-generation argument uses exactly this second situation. In the Zhu argument, integral quadratic rules plus unit cubic minors prove a finite model over the local DVR; the proof then removes torsion and lifts split semisimple blocks. Neither step treats an arbitrary modular ambient-span dimension as a characteristic-zero upper bound.

The source files explicitly specify coefficient order. Number-field lists must be interpreted using that metadata: the original SymPy vector representation and the portable four-coordinate arithmetic need not use the same list order. The recurrence formulas, source-vector order and selected minors are part of the certificate definitions.

For a rank comparison, the quartic relation matrix has
$31{,}234$ columns and a selected nonzero $31{,}231$-row
minor. This is a rank lower bound. Since the rows are
valid characteristic-zero relations, their quotient has
dimension at most $31{,}234-31{,}231=3$.
A modular span of arbitrary ambient vectors would not
justify that quotient conclusion.

Coefficient encodings can be decoded explicitly.
In the exact $S_2,S_3$ basis files, kernel files, and
\texttt{exact\_upper\_rules.json}, $[-11,0,308]$ means
$-11\theta^2+308$, with descending powers and leading
zeros omitted. Internally \texttt{K4} in
\path{shared/rank12/certificates/fast_exact.py}
stores ascending numerators $(n_0,n_1,n_2,n_3)$ and
denominator $d$, meaning
$(n_0+n_1\theta+n_2\theta^2+n_3\theta^3)/d$.
Thus $\theta$ has internal tuple $(0,1,0,0)$ but
serialized descending list $[1,0]$.
The C07 nilradical audit also uses four ascending
slots internally. Modular minor and projector coefficients
are residues, not exact lifts. Use each file's metadata
and decoder rather than assuming a universal list order.

\subsection{Calculation locators and verification entries}
\label{app:calculation-locators}
The identifiers below are the targets of the sans-serif \textsf{\textbf{CALC}}
markers throughout the paper. All file paths refer to the root of the
companion computational package downloaded from
\url{https://github.com/Doctorfm98/Haagerup_VOA/releases},
as explained in the \hyperref[sec:certificate-access]{reading guide}.
The input data and substantive programs are under \path{shared/};
\path{CERTIFICATES.md} indexes all 21 individual reader guides.
Each entry below also gives the exact path to its guide.
Use Python 3.12 with assertions enabled and install \path{requirements.txt}.
The root command \path{python3 verify_all.py --jobs 3} runs all finite
checks in dependency order. Each command below runs from that same root;
the runner selects the required arithmetic backend. One full rank-twelve
run verifies C13--C16 together using the source families checked in C11.
\begingroup\small
\noindent\begin{minipage}{\linewidth}
\calcitem{C01}{Definition, coset axes and seed}
\emph{Reader guide.} \path{certificates/C01_definition_coset_axes_seed/README.md}.
\emph{Finite input.} Gram positivity, the fixed cocycle, levels $1,39$, the four-dimensional coset space (rank $82$ on all $86$ zero-Cartan-weight vectors), the axis singular products, and the chosen seed eigenvalues.
\emph{Specification.} Appendices~\ref{app:lattice-conventions}, \ref{app:coset-products}, and \ref{app:seed-checks}; Definition~\ref{def:U}.
\emph{Witnesses.} \path{shared/definition/data/definition.json}; \path{shared/definition/certificates/definition/coset_rank_witness.json}.
\emph{Verify.} \path{python3 verify_certificate.py C01}.
\emph{Generated replay record.} \path{replay/C01_latest.json}.
\emph{Human check.} Expand the displayed lattice vectors by the exponential and Heisenberg formulas; check each residual and the selected coset minor.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C02}{Positive form and the lowering identity}
\emph{Reader guide.} \path{certificates/C02_positive_form_lowering/README.md}.
\emph{Finite input.} All nine conjugation images, the three thirteen-step lowering traces, and $L_1W_1=0$. The second implementation checks $150$ assertions, a $340$-dimensional subspace, and nine corrupted conventions.
\emph{Specification.} Appendix~\ref{app:HGR-UASSUMP-v1}, Equation~\eqref{eq:HGR-UASSUMP-v1-lowering}; Proposition~\ref{prop:structure}.
\emph{Witnesses.} \path{shared/positive/certificates/HGR_UASSUMP_v1_report.json}; \path{shared/positive/certificates/HGR_UASSUMP_v1_independent_audit_r2.json}.
\emph{Verify.} \path{python3 verify_certificate.py C02}.
\emph{Generated replay record.} \path{replay/C02_latest.json}.
\emph{Human check.} Follow the three lowering traces with the closed root-action formulas printed in the appendix.
The all-weight positive form, simplicity and duality follow from transport and invariance in the main proof.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C03}{Weight-two basis and closure}
\emph{Reader guide.} \path{certificates/C03_weight_two_basis_closure/README.md}.
\emph{Finite input.} The ordered $120$-vector space, its $\mathfrak g$-module decomposition, all required mode containments for the affine and weight-two generators.
\emph{Specification.} Appendices~\ref{app:zgen-calculation} and \ref{app:finite-generator-spaces}; Proposition~\ref{prop:feedback}.
\emph{Witnesses.} \path{shared/lattice/research/results/haagerup_c8_degree_two_exact_basis.json}; \path{shared/lattice/research/results/haagerup_c8_closure_exact.json}.
\emph{Verify.} \path{python3 verify_certificate.py C03}.
\emph{Generated replay record.} \path{replay/C03_latest.json}.
\emph{Human check.} Read the generation words, reconstruct the vectors, and reduce each required product against their normalized coordinate pivots.
The driver replaces the primitive product engine; the generation words and linear algebra are reused. The selected complement minor is checked in C06.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C04}{Weight-three basis and feedback}
\emph{Reader guide.} \path{certificates/C04_weight_three_basis_feedback/README.md}.
\emph{Finite input.} The ordered $956$-vector basis, Lie algebra actions, and $15{,}296$ products in each of modes $1,2,3$, with exact zero residuals.
\emph{Specification.} Appendices~\ref{app:ordered-s3-basis} and \ref{app:s3-highest-lifts}; Proposition~\ref{prop:feedback}.
\emph{Witnesses.} \path{shared/lattice/research/results/haagerup_c8_grade_three_exact_basis.json}; \path{shared/lattice/research/results/haagerup_c8_grade_three_exact.json}.
\emph{Verify.} \path{python3 verify_certificate.py C04}.
\emph{Generated replay record.} \path{replay/C04_latest.json}.
\emph{Human check.} Review the complete product loops and output-weight bounds, then compare the rebuilt basis and all feedback residuals.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C05}{The normal prefix and quotient}
\emph{Reader guide.} \path{certificates/C05_normal_prefix_quotient/README.md}.
\emph{Finite input.} $840$ normal inputs, $206$ independent relations in $18$ highest families, and the first $634$ basis rows spanning $N_3$. The remaining $322$ rows represent the free quotient.
\emph{Specification.} Appendices~\ref{app:ordered-s3-basis} and \ref{app:strong-lifts}; Section~\ref{sec:strong}.
\emph{Witnesses.} \path{shared/rank12/certificates/bracket_discovery.json}; \path{shared/rank12/certificates/bracket_exact.json}; \path{shared/lattice/research/results/haagerup_c8_grade_three_basis_modp.json}.
\emph{Verify.} \path{python3 verify_certificate.py C05}.
\emph{Generated replay record.} \path{replay/C05_latest.json}.
\emph{Human check.} Check the support of each normal relation and its distinguished nonpivot column; compare the prefix origins with the exact basis.
Full lattice residuals are independently regenerated in C04 and C11; this checker verifies their rank/support interface.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C06}{Bracket and Jacobi obstructions}
\emph{Reader guide.} \path{certificates/C06_bracket_jacobi_obstructions/README.md}.
\emph{Finite input.} Bracket rank $322$; quartic valid-relation rank $31{,}231$ in $31{,}234$ columns; quintic rank $291$ in $291$ columns. The independent audit checks $149$ quartic and $47$ quintic square minors and all $147{,}440$ quartic remainder rows.
\emph{Specification.} Appendices~\ref{app:jacobi-proof}, \ref{app:strong-lifts}, and \ref{app:positive-mode-recovery}; Lemma~\ref{lem:triangular}.
\emph{Witnesses.} \path{shared/strong_generation/low_bracket.npz}; \path{shared/strong_generation/jacobi_degree3_minor_witnesses.json}; \path{shared/strong_generation/jacobi_weight5_witnesses.json}.
\emph{Verify.} \path{python3 verify_certificate.py C06}.
\emph{Generated replay record.} \path{replay/C06_latest.json}.
\emph{Human check.} Derive the relation rows by Jacobi before checking their selected determinants.
Before determinants, the checker verifies weight homogeneity, distinct row and column indices, the exact quartic complement of three free columns, and all quintic columns. Full mode rebuilds the tensors; --audit-only checks the supplied tensors and minors. The all-weight conclusion is Lemma~\ref{lem:triangular}.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C07}{The two coset-square identities}
\emph{Reader guide.} \path{certificates/C07_coset_square_identities/README.md}.
\emph{Finite input.} $222$ exact rows from $310$ specified nilradical/derivative columns; complete lattice-vector reductions of $e_{(-1)}e$ and $f_{(-1)}f$. The supplementary mixed product is retained.
\emph{Specification.} Appendix~\ref{app:coset-square-method}; Lemma~\ref{lem:c2-nil} and Theorem~\ref{thm:c2}.
\emph{Witnesses.} \path{shared/lattice/research/results/haagerup_c8_c2_axis_exact.json} (coefficient reductions); \path{shared/lattice/research/results/haagerup_c8_c2_nilradical_audit.json} (audit).
\emph{Verify.} \path{python3 verify_certificate.py C07}.
\emph{Generated replay record.} \path{replay/C07_latest.json}.
\emph{Human check.} Inspect the witness columns and verify that each is a derivative, an affine generator product, or an invariant product of nontrivial irreducible $\mathfrak g$-modules.
The nilradical argument proves why these identities imply $C_2$-cofiniteness after strong generation.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C08}{Simple lattice tops and their distinction}
\emph{Reader guide.} \path{certificates/C08_lattice_tops/README.md}.
\emph{Finite input.} The $22$ zero-mode matrices, scalar commutants, all $21$ selected rank minors, and the nonzero cross-Hom minor distinguishing $X_+$ and $X_-$.
\emph{Specification.} Appendix~\ref{app:lowest-weight-shells}; Proposition~\ref{prop:known-modules}.
\emph{Witnesses.} \path{shared/modules/top_audit.json}; \path{shared/modules/independent_top_audit.json}.
\emph{Verify.} \path{python3 verify_certificate.py C08}.
\emph{Generated replay record.} \path{replay/C08_latest.json}.
\emph{Human check.} Reconstruct the matrices on lowest-weight spaces from the printed formulas and inspect the Cartan-compatible commutant equations.
The positive adjoint-closed action turns a scalar commutant into top irreducibility; the main proof then establishes cyclic-module simplicity.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C09}{Exact opposite-coset maps}
\emph{Reader guide.} \path{certificates/C09_opposite_charge_maps/README.md}.
\emph{Finite input.} Four maps over $K$, all $88$ generator-intertwining residuals, and determinants $1,1513,803,5805$ modulo $10009$. The saved-map check also verifies opposite minimum-norm coset vectors and rejects four entry mutations.
\emph{Specification.} Appendices~\ref{app:opposite-coset-maps} and \ref{app:contragredient-action}; Proposition~\ref{prop:known-modules}.
\emph{Witnesses.} \path{shared/modules/exact_pair_audit.json}.
\emph{Verify.} \path{python3 verify_certificate.py C09}.
\emph{Generated replay record.} \path{replay/C09_latest.json}.
\emph{Human check.} Use the stated entry order to multiply each saved map by the freshly reconstructed matrices.
These maps identify ordinary tops. The separate invariant lattice pairing and Zhu correspondence prove self-contragredience in the text.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C10}{The affine extension and source blocks}
\emph{Reader guide.} \path{certificates/C10_affine_extension_source_blocks/README.md}.
\emph{Finite input.} The cubic seed witness, its nonzero coefficient and highest type $(1,39)$, the twenty local orbit tops, source identities, and known corner dimensions.
\emph{Specification.} Appendices~\ref{app:cubic-seed} and \ref{app:source-projectors}; Subsection~\ref{subsec:full-zhu-matrix-coordinates}.
\emph{Witnesses.} \path{shared/affine/affine_extension_audit.json}.
\emph{Verify.} \path{python3 verify_certificate.py C10}.
\emph{Generated replay record.} \path{replay/C10_latest.json}.
\emph{Human check.} Check the six cocycle signs, affine weights and orbit minima; substitute each permitted Lie algebra module type into the source identities.
The matrix-unit identity in the main text proves fullness, including when a source block vanishes.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C11}{Full lattice relations and Zhu coordinates}
\emph{Reader guide.} \path{certificates/C11_full_state_zhu_relations/README.md}.
\emph{Finite input.} $66$ symmetric, $408$ bracket and $446$ mixed highest families, each an identity of complete lattice vectors, with the mode-one Zhu corrections and conformal coordinates.
\emph{Specification.} Appendices~\ref{app:worked-zhu-relation}, \ref{app:kernel-construction}, and \ref{app:conformal-substitutions}; Subsections~\ref{subsec:voa-relation-families}--\ref{subsec:full-path-relation-ideal}.
\emph{Witnesses.} \path{shared/rank12/certificates/quadratic_exact.json}; \path{shared/rank12/certificates/bracket_exact.json}; \path{shared/rank12/certificates/mixed_exact.json}; \path{shared/rank12/certificates/central_coordinates.json}.
\emph{Verify.} \path{python3 verify_certificate.py C11}.
\emph{Generated replay record.} \path{replay/C11_latest.json}.
\emph{Human check.} Take a relation descriptor, expand every term as a lattice vector, and retain the displayed mode-one correction when converting it to a Zhu relation.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C12}{Eight exact vertex exclusions}
\emph{Reader guide.} \path{certificates/C12_vertex_exclusions/README.md}.
\emph{Finite input.} Explicit unit-identity witnesses kill the pairs $(10,11)$, $(9,12)$, $(8,13)$ and $(7,14)$ in that order.
\emph{Specification.} Appendix~\ref{app:typed-exclusions}; Subsection~\ref{subsec:zhu-vertex-removal}.
\emph{Witnesses.} \path{shared/rank12/certificates/global_vertex_exact.json}; \path{shared/rank12/certificates/cascade_vertex_exact_1.json}; \path{shared/rank12/certificates/cascade_vertex_exact_2.json}; \path{shared/rank12/certificates/cascade_vertex_exact_3.json}.
\emph{Verify.} \path{python3 verify_certificate.py C12}.
\emph{Generated replay record.} \path{replay/C12_latest.json}.
Every relation origin and composable projected path is checked in its declared corner $(v,v)$. The unit at each vertex remains distinct, and all preceding exclusions are reverified in the same exact run.\par
\emph{Human check.} Sum each listed characteristic-zero combination of projected relations and obtain exactly its vertex identity, after the preceding exclusions.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C13}{Exact quadratic saturation}
\emph{Reader guide.} \path{certificates/C13_quadratic_saturation/README.md}.
\emph{Finite input.} $11{,}293$ projected rows; exact stage ranks $9859,7950,6787,6745$; all $73$ linear eliminations and $6745$ portable quadratic rules.
\emph{Specification.} Appendix~\ref{app:typed-exclusions}; Subsection~\ref{subsec:integral-zhu-presentation}.
\emph{Witnesses.} \path{shared/rank12/new_results/quadratic_saturation_exact.json}; \path{shared/rank12/new_results/exact_upper_rules.json}.
\emph{Verify.} \path{python3 verify_certificate.py C13}.
\emph{Generated replay record.} \path{replay/RANK12_latest.json}.
\emph{Human check.} Trace each reduction rule to the projected VOA relations and compare its exact coefficients with the portable rule list.
The full driver rederives the upper rules from the archived families verified in C11.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C14}{Integral finiteness over the DVR}
\emph{Reader guide.} \path{certificates/C14_integral_finiteness/README.md}.
\emph{Finite input.} $151{,}115$ coefficients regular at the prime, and $53$ unit-minor blocks covering all $1364$ normal cubic columns. Thus $1081$ paths span the integral algebra.
\emph{Specification.} Appendices~\ref{app:integral-coefficients}, \ref{app:integral-shortening}, and \ref{app:local-ring}; Proposition~\ref{prop:finite-presentation}.
\emph{Witnesses.} \path{shared/rank12/new_results/finite_bound_certificate.json}.
\emph{Verify.} \path{python3 verify_certificate.py C14}.
\emph{Generated replay record.} \path{replay/RANK12_latest.json}.
\emph{Human check.} Form both reductions of each selected overlap, check the unit determinants, and solve for every cubic path over the local ring.
This is an integral spanning bound before using the special fiber; longer paths shorten by the induction in the proof.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C15}{Semisimple special fiber}
\emph{Reader guide.} \path{certificates/C15_semisimple_special_fiber/README.md}.
\emph{Finite input.} All $184{,}016$ quadratic and $1653$ higher overlaps, the $546$ normal paths and trace-pairing rank, and the twelve split blocks with their source ranks.
\emph{Specification.} Appendices~\ref{app:special-fiber-method} and \ref{app:block-splitting}; Proposition~\ref{prop:finite-presentation} and Lemma~\ref{lem:integral-descent}.
\emph{Witnesses.} \path{shared/rank12/new_results/finite_diamond_mod.json}; \path{shared/rank12/new_results/finite_structure_mod.json}; \path{shared/rank12/new_results/modular_blocks.json}.
\emph{Verify.} \path{python3 verify_certificate.py C15}.
\emph{Generated replay record.} \path{replay/RANK12_latest.json}.
\emph{Human check.} Review the terminating order and complete overlap loops, then check the trace matrix and central projectors.
Characteristic-zero semisimplicity follows from the proved integral descent lemma, after removal of torsion.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C16}{Conformal trace and source profiles}
\emph{Reader guide.} \path{certificates/C16_conformal_trace_source_profiles/README.md}.
\emph{Finite input.} $134$ exact arrow commutators give the conformal cocenter identity with zero residual. Source ranks determine all possible new weights and full top dimensions.
\emph{Specification.} Appendix~\ref{app:conformal-cocenter}; Equations~\eqref{eq:cocenter-conformal}--\eqref{eq:weight-from-profile}.
\emph{Witnesses.} \path{shared/rank12/new_results/trace_conformal_witness.json}; \path{shared/rank12/new_results/trace_conformal_exact.json}; \path{shared/rank12/new_results/modular_blocks.json}.
\emph{Verify.} \path{python3 verify_certificate.py C16}.
\emph{Generated replay record.} \path{replay/RANK12_latest.json}.
\emph{Human check.} Reduce the sum of the raw commutators exactly; substitute each source profile into the printed trace formula.
The profile list becomes the actual module list only after branching and the Galois argument.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C17}{Good prime and the Galois orbit}
\emph{Reader guide.} \path{certificates/C17_good_prime_galois_arithmetic/README.md}.
\emph{Finite input.} The field polynomial has a simple root at $2914$ modulo $10009$, with derivative $7285$. The square subgroup modulo $13$ has orbit $\{2,5,6,7,8,11\}$ on any one of these exponents, and fixes the common order-three character factor.
\emph{Specification.} Appendix~\ref{app:local-ring} and Subsection~\ref{subsec:module-galois}; Theorem~\ref{thm:rank12}.
\emph{Witnesses.} \path{shared/category/check_conceptual_arithmetic.py}.
\emph{Verify.} \path{python3 verify_certificate.py C17}.
\emph{Generated replay record.} \path{replay/C17_latest.json}.
\emph{Human check.} Multiply each of the six exponents by the six quadratic residues modulo 13.
The permutation of actual module eigenvalues uses the cited VOA Galois theorem, after strong rationality.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C18}{Finite group and the even Weil models}
\emph{Reader guide.} \path{certificates/C18_finite_group_weil_models/README.md}.
\emph{Finite input.} All $1092$ elements of $\mathrm{PSL}_2(13)$, its rational class algebra and irreducible degrees, and the two exact degree-seven models.
\emph{Specification.} Appendix~\ref{app:fourier-method}; Lemma~\ref{lem:weil}.
\emph{Witnesses.} \path{shared/category/verification/psl2_13_certificate.json}.
\emph{Verify.} \path{python3 verify_certificate.py C18}.
\emph{Generated replay record.} \path{replay/C18_latest.json}.
\emph{Human check.} Inspect the group enumeration and class algebra; check the Fourier matrices on the generators. The Gauss-sum sign also has the printed elementary proof.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C19}{Auxiliary modular and condensation arithmetic}
\emph{Reader guide.} \path{certificates/C19_modular_condensation_arithmetic/README.md}.
\emph{Finite input.} The full modular formulas, both algebra vectors, all $12^3$ Verlinde coefficients, and the displayed induction products.
\emph{Specification.} Appendix~\ref{app:complete-modular}; Section~\ref{sec:haagerup-fusion}.
\emph{Witnesses.} \path{shared/category/verification/e8_condensation_checks.json}.
\emph{Verify.} \path{python3 verify_certificate.py C19}.
\emph{Generated replay record.} \path{replay/C19_latest.json}.
\emph{Human check.} Substitute the exact Fourier entries into the branching and Verlinde identities.
These checks confirm the formulas. Actual lattice multiplication and the categorical arguments establish the algebras and fusion category.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C20}{Classification equations and labeled solutions}
\emph{Reader guide.} \path{certificates/C20_classification_normalization/README.md}.
\emph{Finite input.} All linear, quadratic and quartic classification equations; the reduced eight-point quotient and inversion orbits. The short two-entry argument excludes $\omega\ne1$.
\emph{Specification.} Appendices~\ref{app:typed-coefficients}, \ref{app:matrix-equations}, and \ref{app:positive-solutions}; Proposition~\ref{prop:normalize}.
\emph{Witnesses.} \path{shared/category/verification/haagerup_classification_check.json}; \path{shared/category/check_normalization_phases.py}.
\emph{Verify.} \path{python3 verify_certificate.py C20}.
\emph{Generated replay record.} \path{replay/C20_latest.json}.
\emph{Human check.} Compare coefficients of the typed splitting identities; use the two printed quadratic entries to exclude nontrivial cube roots of unity.
The eight-point arithmetic checks the classification alternatives; the cited reconstruction and classification theorems identify their categories.
\par\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}
\calcitem{C21}{Normalized Leavitt actions}
\emph{Reader guide.} \path{certificates/C21_leavitt_reconstruction/README.md}.
\emph{Finite input.} $138$ exact checks of the normalized actions, Leavitt relations, fusion decomposition, group action and crossing; a sign mutation is rejected.
\emph{Specification.} Appendices~\ref{app:padded-morphisms}, \ref{app:split-maps}, \ref{app:typed-coefficients}, \ref{app:full-word-equivalence}, and \ref{app:normalized-actions}; Proposition~\ref{prop:normalize}.
\emph{Witnesses.} \path{shared/category/check_leavitt_reconstruction.py}.
\emph{Verify.} \path{python3 verify_certificate.py C21}.
\emph{Generated replay record.} \path{replay/C21_latest.json}.
\emph{Human check.} Apply the normalized actions to all eight Leavitt generators and reduce both sides in the Leavitt normal form.
The faithful padded embedding and the full split-map functor are proved in the appendix; these deductions are not replaced by finite residuals.
\par\end{minipage}\par\medskip

\endgroup

\subsection{A second lattice-product implementation}\label{app:independent-lattice-method}
The additional audit evaluates primitive products using the following
normal-product identity. For $h\in\mathfrak h=L\otimes_{\mathbb Z}\mathbb C$,
write
\[
h^-(z)=\sum_{n<0}h(n)z^{-n-1},\qquad
h^+(z)=\sum_{n\geq0}h(n)z^{-n-1}.
\]
For $d\geq1$ and a lattice-VOA vector $u$,
\[
Y(h(-d)u,z)
=\frac{\partial_z^{d-1}h^-(z)}{(d-1)!}Y(u,z)
 +Y(u,z)\frac{\partial_z^{d-1}h^+(z)}{(d-1)!}.
\]
Iterate this identity for
$u=h_{i_2}(-d_2)\cdots h_{i_k}(-d_k)e^\alpha$.
For each Heisenberg-mode factor in the first input, choose its
negative-mode or nonnegative-mode summand; apply the latter to the
second input and expand the negative-mode exponential.
For input lattice vector $\beta$ and requested output
weight $w$, the total Heisenberg degree is exactly
$w-(\alpha+\beta,\alpha+\beta)/2$. This bounds the expansion;
it does not impose an additional truncation.

The routine \path{shared/lattice/independent_wick.py} imports neither
supplied lattice-mode engine. It regenerates the two low-weight bases,
their feedback checks, and the $920$ source relation families using
the supplied generation words and linear algebra. Modular pivots only
choose an ordering; every resulting relation is evaluated on full
characteristic-zero vectors. The reproduced mathematical data agree
with the archived data. The driver and exact comparisons are included
in the bundle, with their scope recorded separately from the
all-weight and categorical proofs.

\subsection{Pinning the two large exact bases}
The SHA-256 values of the lattice basis inputs are
\begin{flushleft}\small
\path{shared/lattice/research/results/haagerup_c8_degree_two_exact_basis.json}:\\
\texttt{390f7471538845638d852fd84e36a56d972d419577cbde29c4d758a0719a449c}\\[5pt]
\path{shared/lattice/research/results/haagerup_c8_grade_three_exact_basis.json}:\\
\texttt{6c7f5e5ef19e23626247c1b2b6042ae13fe8595c6485a296e19837fea5c47ad2}
\end{flushleft}
The manifest in the companion bundle pins the exact rule data, source relation tables, selected determinant files and verification programs. Timestamps and elapsed times are execution metadata; semantic comparison is used when a replay rewrites those fields.

\subsection{Reproduction order and scope}\label{app:reproduction-scope}
Verify the publication manifest before replaying, and use a writable copy
of the extracted tree. Install \path{requirements.txt} with Python 3.12,
with assertions enabled. From the root of the extracted GitHub computational package, run
\begin{verbatim}
python3 verify_manifest.py
python3 verify_all.py --jobs 3
\end{verbatim}
The runner regenerates the definition and structural checks, the
low-weight bases and feedback, the normal quotient and strong-generation
tensors, the module and affine data, all $920$ relation families, the
typed vertex exclusions, the full upper presentation, and the categorical
arithmetic. It enforces their dependency order and selects SymPy's
pure-Python backend for the rank-twelve computation. C13--C16 share one
full replay; no additional archive extraction is required.

There are $21$ logical scopes and $18$ scheduled computations,
because the four rank-twelve scopes share one derivation.
Shipped basis and rule files are inspectable witnesses;
full replay rebuilds the specified components.
Fresh summaries and logs are generated reports, and a
saved status flag is not a replay.
C05 checks a rank/support interface using lattice-vector premises verified by C04 and C11.
C06 full mode rebuilds tensors before testing minors;
audit-only mode checks the supplied tensors and witnesses.
These modes have different replay scopes.

C06 checks distinct minor rows and columns, the exact quartic complement
of three free columns, complete quintic coverage and weight homogeneity
before checking determinants. C12 keeps the vertex units typed, checks
every origin and path endpoint, and re-verifies the complete preceding
exclusion prefix in the same exact run.

The root \path{README.md} gives installation and reproduction commands.
The individual guides linked from \path{CERTIFICATES.md} identify the
active inputs, substantive programs, exact output gates and human checks.
Reproduction records and command logs are written under \path{replay/}.
Each certificate proves its listed finite assertion. Rationality and
category identification also require the mathematical arguments in
Sections~\ref{sec:strong}, \ref{sec:relations}, and \ref{sec:rank12}--\ref{sec:ribbon}, including the all-weight,
descent, survival and categorical reconstruction steps.

\end{document}